\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathmorphing}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{setup}[theorem]{Setup}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Nilp}{\operatorname{Nilp}}
\newcommand{\Bun}{\operatorname{Bun}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Frob}{\operatorname{Frob}}

\setlist{itemsep=3pt,topsep=5pt}
\newcommand{\step}[2]{\medskip\noindent\textit{Step #1: #2.}\ }
\theoremstyle{plain}
\newtheorem{extinput}{Input}
\crefname{extinput}{Input}{Inputs}

\makeatletter
\newcommand{\extlabel}[2]{\expandafter\gdef\csname ext@#1\endcsname{#2}}
\newcommand{\xref}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\textup{#1.\csname ext@#1:#2\endcsname}}}
\newcommand{\xeqref}[2]{\textup{(}\xref{#1}{#2}\textup{)}}
\newcommand{\xnum}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\csname ext@#1:#2\endcsname}}
\makeatother
\newcommand{\seriestitle}{Automorphic realization of Langlands parameters for split groups over global function fields}

\hypersetup{
 pdftitle={\seriestitle, II: The geometric construction},
 pdfauthor={Boyang Hu}
}
\title{\seriestitle\\[6pt]\Large II. The geometric construction}
\author{Boyang Hu\\[3pt]
{\normalsize Tsinghua University}}
\date{12 November 2026}
\begin{document}
\extlabel{I:fl:sec:introduction}{1}
\extlabel{I:fl:def:intro-parameter}{1.1}
\extlabel{I:fl:eq:main-full-label}{1.1}
\extlabel{I:fl:thm:semisimple-elliptic}{A}
\extlabel{I:rw:cor:intro-hecke}{1.2}
\extlabel{I:rw:rem:characteristic-restriction}{1.3}
\extlabel{I:rw:sec:coverage}{1.2}
\extlabel{I:rw:thm:intro-geometric}{1.4}
\extlabel{I:rw:thm:intro-classical}{1.5}
\extlabel{I:rw:sec:general-parameters}{1.3}
\extlabel{I:fl:thm:main}{B}
\extlabel{I:fl:thm:central-period-realization}{C}
\extlabel{I:rw:sec:earlier-work}{1.5}
\extlabel{I:rw:sec:inputs}{2}
\extlabel{I:rw:in:llafforgue}{1}
\extlabel{I:rw:in:vlafforgue}{2}
\extlabel{I:rw:in:xue}{3}
\extlabel{I:rw:in:function-field-forms}{4}
\extlabel{I:fl:sec:parameters-parameters}{3}
\extlabel{I:fl:app:conventions}{3}
\extlabel{I:rw:sec:satake-convention}{3.2}
\extlabel{I:rw:eq:source-bound}{3.1}
\extlabel{I:rw:eq:satake-loop}{3.2}
\extlabel{I:rw:lem:satake-label}{3.1}
\extlabel{I:fl:def:central-period-lattice}{3.2}
\extlabel{I:fl:def:full-excursion-summand}{3.3}
\extlabel{I:rw:sec:chevalley-involution}{3.5}
\extlabel{I:fl:sec:common-arithmetic}{4}
\extlabel{I:fl:sec:arithmetic-purity}{4}
\extlabel{I:fl:lem:arithmetic-finite-coefficients}{4.1}
\extlabel{I:fl:lem:torus-geometric-image}{4.2}
\extlabel{I:fl:lem:finite-centralizer-algebra}{4.3}
\extlabel{I:fl:lem:arithmetic-monodromy-quotient}{4.4}
\extlabel{I:fl:prop:arithmetic-finite-determinants}{4.5}
\extlabel{I:rw:rem:centre-after-extension}{4.6}
\extlabel{I:fl:def:strong-purity}{4.7}
\extlabel{I:fl:thm:arithmetic-strong-purity}{4.8}
\extlabel{I:fl:sec:common-central-normalization}{4.4}
\extlabel{I:fl:eq:two-central-maps}{4.1}
\extlabel{I:fl:def:constant-field-central-homomorphism}{4.10}
\extlabel{I:fl:lem:finite-coefficients}{4.11}
\extlabel{I:fl:sec:compact-foundations}{5}
\extlabel{I:fl:sec:canonical-compact}{5}
\extlabel{I:rw:rem:nonempty-level}{5.1}
\extlabel{I:fl:lem:central-hecke-units}{5.2}
\extlabel{I:fl:lem:central-degree-stacks}{5.3}
\extlabel{I:fl:eq:exact-degree-central-quotient}{5.1}
\extlabel{I:fl:lem:graded-central-period}{5.4}
\extlabel{I:fl:eq:degree-recentering}{5.2}
\extlabel{I:fl:prop:classical-one-place-finiteness}{5.5}
\extlabel{I:fl:rem:deep-periods}{5.6}
\extlabel{I:fl:def:weil-excursion-datum}{5.7}
\extlabel{I:fl:eq:star-label}{5.3}
\extlabel{I:fl:lem:unperiodized-specialization}{5.8}
\extlabel{I:rw:rem:xue-drinfeld}{5.9}
\extlabel{I:fl:prop:canonical-compact}{5.10}
\extlabel{I:fl:prop:compact-excursion-transpose}{5.11}
\extlabel{I:fl:eq:full-transpose}{5.4}
\extlabel{I:fl:def:function-excursion-action}{5.12}
\extlabel{I:fl:eq:function-action}{5.5}
\extlabel{I:fl:eq:chevalley-functional}{5.6}
\extlabel{I:fl:prop:compact-central-twists}{5.13}
\extlabel{I:fl:eq:canonical-finite-twist}{5.7}
\extlabel{I:rw:sec:function-spaces-section}{6}
\extlabel{I:fl:def:finite-hecke-model}{6.1}
\extlabel{I:fl:eq:finite-hecke-quotient}{6.1}
\extlabel{I:fl:lem:finite-module-weil-extension}{6.2}
\extlabel{I:fl:thm:finite-integral-excursion}{6.3}
\extlabel{I:fl:eq:finite-model-unramified-action}{6.2}
\extlabel{I:fl:prop:finite-model-duality}{6.5}
\extlabel{I:fl:eq:periodic-annihilator-dual}{6.3}
\extlabel{I:fl:sec:function-spaces}{6.2}
\extlabel{I:fl:def:finite-integral-orbit}{6.6}
\extlabel{I:fl:lem:all-place-stable-lattice}{6.7}
\extlabel{I:fl:lem:parameter-satake-integrality}{6.8}
\extlabel{I:fl:def:parameter-independent-spaces}{6.9}
\extlabel{I:fl:eq:periodic-function-space}{6.4}
\extlabel{I:fl:eq:continuous-centre-space}{6.5}
\extlabel{I:fl:thm:function-space}{6.10}
\extlabel{I:fl:eq:transported-full-action}{6.6}
\extlabel{I:fl:prop:one-place-automorphicity}{6.11}
\extlabel{I:fl:cor:excursion-space-automorphicity}{6.12}
\extlabel{I:rw:rem:not-all-duals}{6.13}
\extlabel{I:fl:eq:generalized-block}{6.7}
\extlabel{I:fl:cor:weil-to-galois-nonzero}{6.14}
\extlabel{I:rw:sec:example-gm}{6.3}
\extlabel{I:fl:sec:constant-terms-cuspidality}{7}
\extlabel{I:fl:sec:constant-term}{7}
\extlabel{I:fl:thm:normalized-ct}{7.1}
\extlabel{I:fl:eq:normalized-ct-excursion}{7.1}
\extlabel{I:fl:lem:constant-term-haar-measure}{7.2}
\extlabel{I:fl:eq:geometric-test-haar}{7.2}
\extlabel{I:fl:lem:constant-term-arithmetic-restriction}{7.3}
\extlabel{I:fl:eq:geometric-test-satake}{7.3}
\extlabel{I:rw:sec:ct-partial-frobenius}{7.2}
\extlabel{I:fl:lem:constant-term-frobenius-normalization}{7.4}
\extlabel{I:rw:sec:ct-completion}{7.3}
\extlabel{I:fl:lem:finite-row-testing}{7.5}
\extlabel{I:fl:cor:finite-model-ct}{7.6}
\extlabel{I:rw:lem:ct-spherical}{7.7}
\extlabel{I:fl:sec:arithmetic-cuspidality}{8}
\extlabel{I:fl:def:unit-satake-support}{8.1}
\extlabel{I:fl:lem:faithful-satake-model}{8.2}
\extlabel{I:fl:lem:minimal-cuspidal-support}{8.3}
\extlabel{I:fl:def:locally-generalized-weil-label}{8.4}
\extlabel{I:rw:lem:noncuspidal-levi-parameter}{8.5}
\extlabel{I:rw:eq:levi-hecke-equations}{8.1}
\extlabel{I:rw:eq:twisted-satake-values}{8.2}
\extlabel{I:fl:prop:full-label-cuspidality}{8.6}
\extlabel{I:fl:sec:hecke-moment-extraction}{8.3}
\extlabel{I:fl:lem:hecke-moment-extraction}{8.8}
\extlabel{I:fl:sec:arithmetic-excursion}{8.4}
\extlabel{I:fl:prop:cuspidal-excursion-character}{8.10}
\extlabel{I:fl:eq:functional-excursion}{8.3}
\extlabel{I:rw:lem:chevalley-dual-summand}{8.11}
\extlabel{I:fl:sec:unitary-extraction}{9}
\extlabel{I:fl:lem:unitary-admissible-semisimplicity}{9.1}
\extlabel{I:fl:prop:restricted-tensor-unitary-image}{9.3}
\extlabel{I:fl:sec:arithmetic-central}{10}
\extlabel{I:fl:eq:central-twist-operator}{10.1}
\extlabel{I:fl:lem:arithmetic-central-pullback}{10.1}
\extlabel{I:fl:prop:cuspidal-products}{10.2}
\extlabel{I:fl:lem:central-envelope-invariants}{10.3}
\extlabel{I:fl:lem:cuspidal-central-quotient}{10.4}
\extlabel{I:fl:prop:connected-central-character}{10.5}
\extlabel{I:fl:eq:extended-centre-label}{10.2}
\extlabel{I:fl:lem:cuspidal-zero-extension}{10.6}
\extlabel{I:fl:lem:derived-extension}{10.7}
\extlabel{I:fl:cor:generic-derived-extension}{10.8}
\extlabel{I:fl:thm:arithmetic-central-bridge}{10.9}
\extlabel{I:fl:eq:central-envelope}{10.3}
\extlabel{I:fl:eq:dual-central-envelope}{10.4}
\extlabel{I:fl:cor:simple-group-reduction}{10.11}
\extlabel{I:fl:sec:minimal-levi}{11}
\extlabel{I:fl:prop:reductive-centralizer}{11.1}
\extlabel{I:fl:eq:minimal-centralizer}{11.1}
\extlabel{I:fl:eq:minimal-ellipticity}{11.2}
\extlabel{I:fl:cor:elliptic-minimal-levi-parameter}{11.2}
\extlabel{I:fl:eq:minimal-factorization}{11.3}
\extlabel{I:fl:ex:minimal-levi-gl}{11.3}
\extlabel{I:fl:eq:root-bound-values}{11.4}
\extlabel{I:fl:eq:proper-levi-bound}{11.5}
\extlabel{I:fl:prop:levi-root-bound}{11.4}
\extlabel{I:fl:eq:levi-bound-monotonicity}{11.6}
\extlabel{I:fl:eq:product-proper-bound}{11.7}
\extlabel{I:fl:rem:proper-bound-scope}{11.5}
\extlabel{I:fl:sec:eisenstein}{12}
\extlabel{I:fl:thm:eisenstein-full-label}{12.1}
\extlabel{I:fl:eq:eisenstein-full-label}{12.1}
\extlabel{I:fl:lem:eisenstein-relation-specialization}{12.2}
\extlabel{I:rw:lem:compact-cusp-tests}{12.4}
\extlabel{I:rw:lem:eisenstein-relation-mod-cusp}{12.5}
\extlabel{I:fl:lem:faithful-finite-character-fibre}{12.6}
\extlabel{I:fl:sec:semisimple-proof}{13}
\extlabel{I:fl:sec:reductive-proof}{13}
\extlabel{I:rw:sec:proof-semisimple}{13.1}
\extlabel{I:rw:app:partial-frobenius}{A}
\extlabel{I:fl:lem:constant-term-rotation-square}{A.1}
\extlabel{I:fl:eq:ct-framed-rotation-square}{A.1}
\extlabel{I:fl:lem:constant-term-rotation-trace}{A.2}
\extlabel{I:fl:eq:ct-finite-flat-coefficient-trace}{A.2}
\extlabel{I:rw:eq:ct-local-frobenius}{A.3}
\extlabel{I:rw:eq:ct-local-iso}{A.4}
\extlabel{I:rw:eq:ct-coefficient-map}{A.5}
\extlabel{I:fl:eq:ct-coefficient-rotation-identity}{A.6}
\extlabel{I:rw:rem:signed-satake}{A.4}
\extlabel{I:rw:rem:ct-normalization-check}{A.5}
\extlabel{I:rw:sec:notation}{A.2}

\extlabel{III:rw:sec:III-introduction}{1}
\extlabel{III:fl:def:intro-parameter}{1.1}
\extlabel{III:fl:eq:main-full-label}{1.1}
\extlabel{III:rw:thm:III-main}{1.2}
\extlabel{III:rw:sec:earlier-work}{1.2}
\extlabel{III:rw:sec:descent-route}{2}
\extlabel{III:rw:sec:inputs}{3}
\extlabel{III:rw:in:llafforgue}{1}
\extlabel{III:rw:in:descent}{2}
\extlabel{III:rw:sec:from-I}{3.2}
\extlabel{III:fl:sec:parameters-parameters}{4}
\extlabel{III:fl:app:conventions}{4}
\extlabel{III:fl:def:central-period-lattice}{4.1}
\extlabel{III:fl:def:full-excursion-summand}{4.2}
\extlabel{III:fl:sec:classical-descent}{5}
\extlabel{III:fl:sec:parameters}{5}
\extlabel{III:fl:lem:prelim-form}{5.1}
\extlabel{III:fl:prop:prelim-block}{5.2}
\extlabel{III:fl:lem:prelim-pole}{5.4}
\extlabel{III:fl:lem:prelim-coeff}{5.5}
\extlabel{III:fl:prop:prelim-full-parameter}{5.6}
\extlabel{III:fl:sec:type-a}{5.4}
\extlabel{III:fl:lem:central-torus-lift}{5.7}
\extlabel{III:fl:thm:type-a-realization}{5.8}
\extlabel{III:fl:sec:odd-tools}{5.5}
\extlabel{III:fl:lem:odd-exchange}{5.9}
\extlabel{III:fl:lem:odd-averaging}{5.10}
\extlabel{III:fl:cor:jacquet-coset-decomposition}{5.10}
\extlabel{III:fl:sec:common-descent}{6}
\extlabel{III:fl:sec:gl-whittaker}{6.1}
\extlabel{III:fl:lem:gl-whittaker}{6.1}
\extlabel{III:fl:lem:gl-induced-whittaker}{6.2}
\extlabel{III:fl:lem:regularized-eisenstein-family}{6.3}
\extlabel{III:fl:lem:residual-image-square-integrable}{6.4}
\extlabel{III:fl:cor:residual-image-irreducible}{6.5}
\extlabel{III:fl:lem:residual-analytic}{6.6}
\extlabel{III:fl:sec:orthogonal-descent}{7}
\extlabel{III:fl:prop:uniform-b-jacquet}{7.1}
\extlabel{III:rw:eq:descent-roots}{7.1}
\extlabel{III:rw:eq:jacquet-criterion}{7.2}
\extlabel{III:rw:lem:jacquet-double-coset}{7.2}
\extlabel{III:rw:eq:blocks-increase}{7.3}
\extlabel{III:rw:lem:jacquet-intersection}{7.3}
\extlabel{III:rw:lem:jacquet-locus}{7.4}
\extlabel{III:rw:lem:jacquet-characters}{7.5}
\extlabel{III:rw:lem:jacquet-two-parabolics}{7.6}
\extlabel{III:rw:sec:smallest-case}{7.3}
\extlabel{III:fl:lem:uniform-row-separation}{7.8}
\extlabel{III:fl:lem:uniform-interleave}{7.9}
\extlabel{III:rw:fig:interleave}{1}
\extlabel{III:fl:prop:uniform-b-nonzero}{7.10}
\extlabel{III:rw:fig:siegel-exchange}{2}
\extlabel{III:rw:rem:odd-descent-computer}{7.11}
\extlabel{III:fl:sec:odd-symplectic}{8}
\extlabel{III:fl:sec:even-residual}{8.1}
\extlabel{III:fl:sec:even-jacobi}{8.2}
\extlabel{III:fl:lem:even-jacobi-nonzero}{8.1}
\extlabel{III:rw:lem:jacobi-embedding}{8.2}
\extlabel{III:rw:fig:even-groups}{3}
\extlabel{III:fl:eq:even-corrected-period}{8.1}
\extlabel{III:fl:lem:even-period-to-generic}{8.3}
\extlabel{III:rw:tab:even-descent-route}{1}
\extlabel{III:fl:lem:descent-vanishing-and-period}{8.4}
\extlabel{III:fl:prop:even-generic-nonzero}{8.5}
\extlabel{III:fl:sec:char2-d}{9}
\extlabel{III:fl:lem:cartier-character-formula}{9.1}
\extlabel{III:fl:eq:cartier-character}{9.1}
\extlabel{III:fl:lem:char2-cartier}{9.2}
\extlabel{III:fl:eq:cartier-frequency-translation}{9.2}
\extlabel{III:fl:lem:char2-row-iteration}{9.3}
\extlabel{III:fl:eq:char2-root-commutator}{9.3}
\extlabel{III:fl:prop:char2-direct-generic}{9.4}
\extlabel{III:rw:tab:char2-route}{2}
\extlabel{III:rw:fig:char2-cross}{4}
\extlabel{III:rw:eq:terminal-commutator}{9.4}
\extlabel{III:rw:eq:terminal-conjugation}{9.5}
\extlabel{III:fl:cor:char2-descent-split}{9.5}
\extlabel{III:rw:rem:two-frequencies}{9.6}
\extlabel{III:rw:sec:orthogonal-realization}{10}
\extlabel{III:fl:lem:orthogonal-descent-cuspidality}{10.1}
\extlabel{III:fl:thm:orthogonal-realization}{10.2}
\extlabel{III:fl:thm:odd-orthogonal-spin-realization}{10.3}
\extlabel{III:fl:cor:char2-odd-orthogonal-realization}{10.4}
\extlabel{III:fl:sec:odd-theta}{11}
\extlabel{III:fl:eq:quadratic-levi}{11.1}
\extlabel{III:fl:eq:quadratic-unipotent}{11.2}
\extlabel{III:fl:eq:quadratic-fourier}{11.3}
\extlabel{III:fl:lem:theta-jacquet-module}{11.1}
\extlabel{III:fl:eq:quadratic-whittaker-transform}{11.4}
\extlabel{III:rw:lem:whittaker-hecke}{11.2}
\extlabel{III:fl:eq:universal-whittaker-hecke}{11.5}
\extlabel{III:fl:eq:quadratic-interlacing}{11.6}
\extlabel{III:rw:prop:theta-spherical}{11.3}
\extlabel{III:fl:eq:quadratic-lattice-value}{11.7}
\extlabel{III:fl:prop:odd-theta-Whittaker}{11.5}
\extlabel{III:fl:eq:quadratic-global-unfolding}{11.8}
\extlabel{III:fl:cor:odd-theta-moment}{11.6}
\extlabel{III:fl:sec:classical-double-line}{12}
\extlabel{III:fl:lem:generic-double-line-obstruction}{12.1}
\extlabel{III:fl:lem:generic-cuspidal-support}{12.2}
\extlabel{III:fl:prop:classical-doubled-line-extraction}{12.4}
\extlabel{III:fl:thm:symplectic-realization}{12.5}
\extlabel{III:fl:sec:CLA-proof}{13}
\extlabel{III:fl:thm:classical-realization}{13.1}
\extlabel{III:rw:app:computer}{A}
\extlabel{III:rw:sec:notation}{A}

\maketitle
\begin{abstract}
Let \(G\) be a split simply connected semisimple group over a global
function field \(F\) whose characteristic does not divide the order
of the Weyl group of \(G\). We prove that every semisimple elliptic
Langlands parameter
\(\Gamma_F\to\widehat G(\overline{\mathbb Q}_\ell)\) is the
parameter of a cusp form on \(G\), in the sense of V.~Lafforgue's
excursion operators; we call such a form an automorphic realization
of the parameter. The parameter may be ramified at finitely many
places and may have finite monodromy, and neither \(F\) nor its
field of constants is extended.

The starting point is the geometric Langlands correspondence in
characteristic zero. It provides a sheaf, and the function which
the trace of Frobenius attaches to a nonzero sheaf can vanish
identically. The main point of the construction is to arrange that
the trace in question is a determinant \(\det(1-\phi)\) with no
zero factor, and that it stays nonzero under specialization to the
given field.

This is the second of three papers. Together with the first, which
contains the arithmetic foundations, and the third, which treats
classical groups in every characteristic, it gives automorphic
realizations of semisimple parameters on all split reductive groups,
with a restriction on the characteristic for the exceptional types
only.
\end{abstract}

{\small\noindent\textbf{2020 Mathematics Subject Classification.} 11R39, 14D24 (primary); 11F70, 14F20, 22E57 (secondary).

\par}

\tableofcontents
\bigskip

\section{Introduction}
\label{rw:sec:II-introduction}

Let \(F\) be the function field of a curve over a finite field and
let \(G\) be a split reductive group over \(F\). Vincent Lafforgue
decomposed the space of cusp forms on \(G\) according to semisimple
Langlands parameters
\(\Gamma_F\to\widehat G(\overline{\mathbb Q}_\ell)\). His theorem
attaches a parameter to each summand of the decomposition. It does
not say which parameters occur.

We prove that every semisimple elliptic parameter occurs when
\(G\) is simply connected and the characteristic does not divide
the order of the Weyl group. The proof is geometric: it starts from
the geometric Langlands correspondence over a field of
characteristic zero and ends with a function on the points of
\(\operatorname{Bun}_G\) over the given finite field. This is the
second paper of a series of three. The first \cite{HuI} contains
the arithmetic foundations and deduces from the present theorem,
and from its counterpart for classical groups \cite{HuIII}, the
existence of automorphic realizations of semisimple parameters on all
split reductive groups.

\subsection{The theorem}

Let \(X/\mathbb F_q\) be a smooth projective geometrically connected
curve, let \(F=\mathbb F_q(X)\), and put \(p=\operatorname{char}F\).
Fix a prime \(\ell\ne p\), put \(k=\overline{\mathbb Q}_\ell\), and
write \(\Gamma_F=\operatorname{Gal}(F^{\mathrm{sep}}/F)\). For a
split connected reductive group \(G/F\), the dual group
\(\widehat G\) is taken over \(k\).

\begin{definition}\label{fl:def:intro-parameter}
A \emph{parameter} is a continuous homomorphism
\(\sigma:\Gamma_F\to\widehat G(k)\) unramified at all but finitely
many places. It is \emph{semisimple} if the identity component of
the Zariski closure of its image is reductive. It is \emph{elliptic}
if
\[
 C_{\widehat G}(\operatorname{im}\sigma)/Z(\widehat G)
 \quad\text{is finite}.
\]
\end{definition}

The link between cusp forms and parameters is given by excursion
operators. An excursion datum consists of a finite set \(I\), a
function
\(f\in k[\widehat G\backslash\widehat G^I/\widehat G]\), invariant
under simultaneous left and right multiplication, and a tuple
\(\boldsymbol\gamma\in\Gamma_F^I\). Lafforgue's operator
\(S_{I,f,\boldsymbol\gamma}\) acts on cusp forms: it creates an
invariant vector in the cohomology of shtukas with legs indexed by
\(I\), transports it by \(\boldsymbol\gamma\), and contracts with an
invariant covector representing \(f\)
\cite[\S\S0.3--0.5]{VLa18}. These operators commute, and a cusp
form \(\varphi\) has parameter \(\sigma\) when
\begin{equation}\label{fl:eq:main-full-label}
 S^{\mathrm{fun}}_{I,f,\boldsymbol\gamma}\varphi
 =f\bigl((\sigma(\gamma_i))_{i\in I}\bigr)\varphi
 \qquad\text{for every excursion datum }(I,f,\boldsymbol\gamma).
\end{equation}
We write \(\nu_\sigma(I,f,\boldsymbol\gamma)\) for the scalar on the
right. A nonzero cusp form \(\varphi\) which satisfies
\eqref{fl:eq:main-full-label} is called an \emph{automorphic
realization} of \(\sigma\), and we say that it \emph{realizes}
\(\sigma\). The superscript in \(S^{\mathrm{fun}}\) records that we need
these operators on functions that are not yet known to be cuspidal;
on cusp forms \(S^{\mathrm{fun}}\) is Lafforgue's operator, and the
extension is constructed in
\cite[Section~\xnum{I}{fl:sec:compact-foundations}]{HuI}.

\begin{theorem}\label{rw:thm:II-main}
Let \(G/F\) be split, simply connected and semisimple, and suppose
that \(p\) does not divide the order of the Weyl group of \(G\).
Let \(\sigma:\Gamma_F\to\widehat G(k)\) be a semisimple elliptic
parameter. Then there are an open compact subgroup
\(K\subset G(\mathbb A_F)\) and a nonzero cusp form
\(\varphi_\sigma\) on \(G(F)\backslash G(\mathbb A_F)/K\) satisfying
\eqref{fl:eq:main-full-label}.
\end{theorem}

This is Theorem~\ref{fl:thm:weyl-prime-realization}. Three features
of the result should be stated at once. The cusp form lives over
\(F\) itself: neither the field nor its field of constants is
extended. The parameter may be ramified at finitely many places and
may have disconnected, even finite, monodromy. And the parameter is
recovered through every excursion operator, so the form determines
\(\sigma\) up to conjugacy and not only the conjugacy classes of
its Frobenius elements.

For the types \(G_2\) and \(F_4\) the hypothesis is \(p>3\), for
\(E_6\) it is \(p>5\), and for \(E_7\) and \(E_8\) it is \(p>7\).
For a group of classical type it is a condition which grows with
the rank; these groups are treated in every characteristic in
\cite{HuIII}, by a different method, so the theorem is needed in
\cite{HuI} only for the five exceptional types. The hypothesis
belongs to the method. It supplies nondegenerate invariant forms on
the Lie algebra and its Levi subalgebras, and it keeps wild inertia
inside tori when the parameter is lifted to characteristic zero. We
do not expect it to reflect an obstruction to automorphy.

The function \(\varphi_\sigma\) is a nonzero element of the
excursion summand of \(\sigma\), and it is not unique. We do not
determine multiplicities, the structure of packets, or
compatibility with the local correspondence at the ramified
places.

\subsection{Relation to earlier work}
\label{rw:sec:earlier-work}

\emph{General linear groups and excursion operators.}
Laurent Lafforgue proved the correspondence for irreducible
\(\mathrm{GL}_n\)-parameters with finite-order determinant
\cite[Introduction, Theorem \textup{(i)}$_n$--\textup{(ii)}$_n$]{LLa02}.
For a split reductive group, Vincent Lafforgue constructed the
decomposition of cusp forms by parameters \cite[Theorem~0.1]{VLa18}.
That theorem identifies the parameters of the summands that occur;
that the summand of a prescribed parameter is nonzero is a separate
assertion, and it is the subject of this series of papers. For a split
semisimple group and a parameter which is everywhere unramified
and has Zariski dense image, \cite[Theorem~1.1]{BHKT2019} gives,
after a finite Galois extension of the function field, a cuspidal
representation whose unramified components have the Satake
parameters prescribed by the parameter. Our
conclusion keeps the field fixed.

\emph{Geometric Langlands.}
The geometric input is the restricted geometric Langlands
equivalence of Gaitsgory and Raskin over an algebraically closed
field of characteristic zero \cite[Theorem~1.3.9(ii)]{GR2025},
together with its Whittaker functional. In positive characteristic
their theorem gives an equivalence on a union of connected
components of the spectral side, and whether this union is
everything is their Conjecture~1.3.10. The subsequent preprint
\cite[Theorem~1.4]{OpenAIRestricted2026}, by OpenAI, states that it
is, over \(\overline{\mathbb F}_q\) under the four Lie-theoretic
assumptions of the restricted theory, and over an arbitrary
algebraically closed field when in addition \(p\) is very good and
\(p\nmid|W_G|\); its Corollary~8.2 gives the arithmetic formula for
unramified parameters. We do not use that theorem. Our result
concerns arithmetic parameters over \(F\) that are ramified at
finitely many places and may have finite or disconnected monodromy,
and it produces functions, not sheaves.

Our method does, however, owe several ideas to the three Langlands
preprints
\cite{OpenAIRestricted2026,OpenAIConstructible2026,OpenAIFrobenius2026}
in OpenAI's public \emph{math} repository. Testing a Hecke
eigensheaf against a hypersurface transverse to the nilpotent cone,
letting modification points collide, and working with framed
bundles all appear there and are starting points for
the present paper. The statements of those preprints have
different hypotheses from ours: the tame eigensheaf theorem
\cite[Theorem~1.1]{OpenAIConstructible2026} assumes geometrically
dense monodromy and one tame regular-unipotent puncture, and the
Frobenius theorem \cite[Theorem~1.1]{OpenAIFrobenius2026} treats
\(\mathrm{SL}_n\) with \(p>n\) and allows a finite extension of
constants. None of them is used as an input.

What is new in the geometric argument is the combination of three
steps: lifting the ramification of the parameter to a curve in
characteristic zero on which it becomes unramified; constructing a
coefficient whose Frobenius supertrace is a nonzero determinant;
and comparing the whole category of coefficients, not one object,
through specialization, which reduces the ambiguity in the
Frobenius structure to a single scalar. A trace calculation with a
homogeneous test function then yields a bundle defined over
\(\mathbb F_q\) at which the resulting function does not vanish.
That calculation draws on \cite[Appendix~A]{BBMY2026}; the
Whittaker and spectral comparisons use
\cite{AGKRRV2022,NY2019,GKRV2022,GLCI2024,NT2026}.

\subsection{Organization}

Section~\ref{fl:sec:strategy} explains the construction without
proofs and shows how the main results depend on one another.
Section~\ref{rw:sec:inputs} lists the results we import,
including those of \cite{HuI},
Section~\ref{fl:sec:parameters-parameters} fixes conventions, and
Section~\ref{rw:sec:geometric-route} introduces the curves and the
Hecke families which are used throughout. The construction
itself occupies
Sections~\ref{fl:sec:punctured-spectral-fibre}--\ref{fl:sec:exceptional-assembly}.
A parameter over \(\mathbb F_5(t)\) with image
\(S_3\subset\mathrm{PGL}_2(k)\) is followed through the first
steps in Sections~\ref{fl:sec:low-rank-example}
and~\ref{rw:sec:example-curve}. A list of notation is at the end,
and Appendix~\ref{rw:app:computer} lists the identities which were
also checked by computer.

\section{Overview of the construction}
\label{fl:sec:strategy}

This section describes the proof of
Theorem~\ref{rw:thm:II-main} without giving it. Its main
difficulty is not visible from the statement, and the first
subsection explains it. The last subsection lists the statements in
which the steps are carried out and shows how they depend on one
another.

\subsection{The difficulty: a nonzero sheaf can have zero trace}

Geometric Langlands produces sheaves, and we need a function. The
function attached to a complex of sheaves \(\mathcal K\) with an
action of Frobenius is the alternating sum of the traces of
Frobenius on the cohomology of its stalks. This function can vanish
identically for a nonzero \(\mathcal K\): on a point, the complex
\(k\oplus k[-1]\) with the identity as Frobenius already has trace
zero. So a theorem that produces a nonzero Hecke eigensheaf does
not, by itself, produce a nonzero automorphic function. To exclude
this cancellation, over the given finite field and without
enlarging it, is the central problem of the geometric construction.

The way out is to arrange that the alternating trace in question
is a determinant. If \(\phi\) is an endomorphism of a
finite-dimensional vector space \(V\), then the alternating trace
of \(\phi\) on the exterior algebra of \(V\), with \(V\) placed in
degree \(-1\), is
\[
 \sum_i(-1)^i\operatorname{tr}(\phi;\Lambda^iV)=\det(1-\phi;V).
\]
A determinant is nonzero as soon as no eigenvalue of \(\phi\) is
equal to one, and this is a condition that purity can verify.

\subsection{Where the exterior algebra comes from}

The parameter \(\sigma\) lives on an open part of the curve \(X\)
in characteristic \(p\), and may be ramified. The first step of
the construction (Section~\ref{fl:sec:geometrization}) replaces
this situation by an unramified one in characteristic zero: there
is a smooth projective curve \(C\) over an algebraically closed
field of characteristic zero, with an everywhere unramified local
system \(\rho\). This curve degenerates, through a nodal curve in
characteristic zero, to a curve with two components in
characteristic \(p\), which is geometrically reduced and
Gorenstein. One component is \(X\), with the parameter
\(\sigma\); the other is auxiliary. On \(C\) the
geometric Langlands equivalence of Gaitsgory and Raskin is
available. It attaches to a coherent sheaf \(P\) on the space of
local systems an automorphic sheaf \(\mathcal F_P\) on the stack
of \(G\)-bundles on \(C\), and it identifies a certain functional
of \(\mathcal F_P\), its Whittaker coefficient, with the space of
global sections of \(P\).

It remains to choose \(P\). The obvious choice is the structure
sheaf of the residual gerbe of \(\rho\), whose space of global
sections is \(k\). But its direct image on the stack of local
systems need not be compact, and compactness is used twice below:
for constructibility, and for the formula which expresses the
Whittaker coefficient by ordinary global sections. Instead
we remove a few points from the auxiliary component, fix the
restriction of \(\rho\) to the punctured curve, and consider all
ways of extending it across the punctures. As a set this space of
extensions is small. As a derived space it also remembers the
equations which say that the monodromy around each puncture is
trivial, one equation for each direction in the Lie algebra, and
these equations contribute exterior generators: the space is
\[
 \mathfrak F_\rho
   \simeq[\operatorname{Spec}\Lambda(\mathsf B_\rho[1])/Z_\rho],
\]
where \(\mathsf B_\rho\) is the sum of one copy
\(\widehat{\mathfrak g}_x^*\) of the dual of the Lie algebra of
\(\widehat G\) for each point \(x\) which is removed, and
\(Z_\rho\) is the centralizer of the monodromy of \(\rho\)
(Section~\ref{fl:sec:punctured-spectral-fibre}). For an orbit
of length \(d\) of Frobenius on the points which are removed, and
a point \(x\) of the orbit, the \(d\)-th power of Frobenius acts on
the summand \(\widehat{\mathfrak g}_x^*\) by \(q^d\) times
the coadjoint action of the image \(g_D\) of Frobenius under the
parameter. The trace we need is therefore, up to the corrections
discussed in the next paragraph,
\[
\det\bigl(1-q^d\operatorname{Ad}(g_D)^\vee;\widehat{\mathfrak g}_x^*\bigr),
\]
and it is not zero: by the purity theorem of
Section~\xref{I}{fl:sec:arithmetic-purity} the eigenvalues of
\(\operatorname{Ad}(g_D)\) have absolute value one, so none of
them is \(q^{-d}\). In the example of
Section~\ref{fl:sec:low-rank-example}, where \(q=5\), \(d=1\),
\(g_D=1\) and the Lie algebra has dimension three, this determinant
is \((1-5)^3=-64\).

Two corrections are needed because of the quotient by \(Z_\rho\).
Global sections on the quotient are the invariants of \(Z_\rho\),
and taking invariants could reintroduce cancellation. The group of
components \(\Pi_\rho\) of \(Z_\rho\) is finite; we tensor the
structure sheaf with its regular representation,
\[
 P_{\mathrm{reg}}
   =\mathcal O_{\mathfrak F_\rho}\otimes k[\Pi_\rho],
\]
because the invariants of a finite group in a representation
tensored with the regular representation are the representation
itself. The identity component of \(Z_\rho\) is a torus, since
\(\sigma\) is elliptic, and Frobenius fixes no nontrivial character
of it; so the parts of nonzero weight, which the invariants
discard, would not have contributed to the trace in any case. The
result is Proposition~\ref{fl:prop:puncture-exact-trace}.

\subsection{Why the comparison is made for all coefficients}

We have computed a trace on the side of local systems, and we need
it on the side of automorphic sheaves, in characteristic \(p\).
The equivalence of Gaitsgory and Raskin is an equivalence over an
algebraically closed field. It identifies the two vector spaces,
but it says nothing about the action of Frobenius on them, and an
isomorphism of vector spaces that does not respect Frobenius is of
no use for traces. If we transported only the object
\(P_{\mathrm{reg}}\), the two actions of Frobenius could differ by
an arbitrary automorphism.

For this reason we transport the functor and not one object. On
the side of local systems the functor is
\[
 \Gamma_\rho:
 \operatorname{Perf}(\mathfrak F_\rho)\longrightarrow
 \operatorname{Vect}_k,\qquad
 P\longmapsto\Gamma(\mathfrak F_\rho,P),
\]
and on the automorphic side it is \(P\mapsto\) the Whittaker
coefficient of \(\mathcal F_P\). The two Frobenius actions then
differ by an automorphism of the functor \(\Gamma_\rho\), and such
automorphisms are very few: by the Yoneda lemma they are given by
the invertible functions of degree zero on \(\mathfrak F_\rho\),
which are the nonzero constants. So the two actions differ by one
scalar \(c\in k^\times\), the same for all \(P\) and in all
degrees (Lemma~\ref{fl:lem:scalar-coefficient-covariance}). A
scalar multiplies the alternating trace of \(P_{\mathrm{reg}}\) by
a nonzero number and cannot make it vanish.

\subsection{From characteristic zero to characteristic \texorpdfstring{$p$}{p}}

The price is that the whole family \(P\mapsto\mathcal F_P\), with
all the maps between its members and all its Hecke identities, has
to be carried from the smooth curve \(C\) in characteristic zero to
the curve with two components in characteristic \(p\). There are
two degenerations, the formation of the nodes and the reduction
modulo \(p\), and we treat them together over a valuation ring of
rank two (Section~\ref{fl:sec:hecke-extension}).

The family is extended by relative nearby cycles. To compare its
Whittaker coefficient before and after specialization, we replace
this coefficient by a local
invariant, the vanishing cycles of \(\mathcal F_P\) for a suitable
function \(f\) on the stack of bundles at a suitable point, and
we must show that this invariant is the same before and after
specialization. It could change only at points where the
differential of \(f\) lies in the singular support of the
sheaves, in a suitable relative sense. For Hecke eigensheaves over
a field the singular support is contained in the nilpotent cone;
Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison} is a form
of this statement over a valuation ring: the restriction of the
family to the hypersurface \(f=0\) still specializes well at
every point where the differential of \(f\) is not nilpotent.
The proof moves the point of a Hecke modification until the
direction in question becomes visible there. The Hecke identity
controls only the direct image of the sheaf along a proper map from
the Hecke correspondence, and the theorem is a statement about one
stalk before the direct image is taken. So one argument isolates
the stalk inside a fibre of the correspondence
(Lemma~\ref{rw:lem:isolated-hecke-contribution}), and another
removes the auxiliary variables introduced on the way
(Lemmas~\ref{rw:lem:exact-hyperbolic-coordinates}
and~\ref{fl:lem:quadric-detection}). One nilpotent
direction remains, the regular one. There \(f\) is chosen
homogeneous of weight two for an action of the multiplicative
group, and the part of the vanishing cycles on which \(-1\) acts
by \(-1\) is shown to be the same at the three points of the base
(Section~\ref{fl:sec:conservation}).

\subsection{Returning to the original curve and field}

At this stage we know that a vanishing cycle of the sheaf in
characteristic \(p\) has nonzero Frobenius trace. This is still
not a value of the function. Because \(f\) is homogeneous, the
trace on its vanishing cycles can be written as a sum of traces
on stalks of the sheaf, at points defined over \(\mathbb F_q\),
some of them twisted by the action of \(-1\). The twisted terms
are ordinary traces at other rational points: if \(x\) satisfies
\(-\operatorname{Fr}_q(x)=x\) and \(a^{q-1}=-1\), then \(ax\) is
fixed by \(\operatorname{Fr}_q\), and the equivariance of the sheaf
identifies the twisted trace at \(x\) with the ordinary trace at
\(ax\). So if the function vanished at every rational point, the
trace on the vanishing cycles would vanish too. Hence the function
is not zero at some bundle defined over \(\mathbb F_q\); no
extension of the finite field is made.

That bundle lives on the curve with two components. We restrict
it to the auxiliary component, keep this restriction fixed, and
let the bundle on \(X\) vary. The result is a nonzero function on
bundles on \(X\) with a level structure along the points where the
components meet (Section~\ref{fl:sec:exceptional-assembly}). The
order of the two steps matters: the auxiliary bundle is the one
found by the trace argument, and an arbitrary choice made
beforehand would not be known to give a nonzero function.

\subsection{The parameter}

It remains to see that this function has parameter \(\sigma\), in
the sense of \eqref{fl:eq:main-full-label}. Its Hecke eigenvalues
at the unramified places are those of \(\sigma\), because it comes
from a Hecke family attached to \(\sigma\). But for a general group
the Hecke
eigenvalues do not determine the parameter, and
\eqref{fl:eq:main-full-label} asks for more: the eigenvalues of
all excursion operators. An excursion operator is built from the
cohomology of spaces of shtukas with several legs, and its three
steps, creation, action of Galois elements, and annihilation, have
counterparts for the family of sheaves: Hecke functors with
several legs and their compatibilities when legs collide. Taking
traces of Frobenius of these compatibilities gives the excursion
equations (Theorem~\ref{fl:thm:arithmetic-family-trace}). They
come out for the Chevalley dual of the parameter of the sheaf, so
the construction is applied to the Chevalley dual of $\sigma$.
This is
why the Hecke identities of the family, with all legs and all
collisions, were carried through every step above.

Two further points complete the argument. The trace argument
gives the excursion equations for tuples of elements of the Weil
group. The function is cuspidal. Otherwise one of its constant
terms along a proper parabolic subgroup would have a parameter
with values in a proper Levi subgroup of the dual group, and an
elliptic parameter is not of this form
(Section~\xref{I}{fl:sec:arithmetic-cuspidality}). On the space of
cusp forms the equations extend to tuples in the Galois group by
continuity
(Corollary~\xref{I}{fl:cor:weil-to-galois-nonzero}).

\subsection{The statements and their dependencies}
\label{rw:sec:dependencies}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners=2pt,align=center,text width=5.9cm,
             inner sep=6pt,font=\small},
 >=Stealth]
 \node[box] (coeff) {Coefficient and Frobenius trace\\
   Proposition~\ref{fl:prop:puncture-exact-trace}};
 \node[box,right=11mm of coeff] (curve) {Lift and smooth curve\\
   Theorem~\ref{fl:thm:marked-lifting};
   Proposition~\ref{fl:prop:geometrized-parameter}};
 \node[box,below=12mm of curve] (family) {The entire Hecke family over \(S\)\\
   Theorem~\ref{fl:thm:compact-automorphic-family}};
 \node[box,below=12mm of coeff] (phase) {Transverse test function\\ and microstalk\\
   Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison};
   Proposition~\ref{fl:lem:vacuum-microstalk-comparison}};
 \node[box,below=12mm of phase] (trace) {Conserved trace and rational bundle\\
   Theorems~\ref{fl:thm:scaling-character-conservation},
   \ref{fl:thm:homogeneous-detector}};
 \node[box,below=12mm of family] (excursion) {Excursion equations\\
   Theorem~\ref{fl:thm:arithmetic-family-trace}};
 \node[box,below=14mm of trace,xshift=3.55cm] (original)
   {Restriction to \(X\) and cuspidality\\
   Theorem~\ref{fl:thm:weyl-prime-realization}};
 \draw[->] (curve)--(family);
 \draw[->] (coeff)--(phase);
 \draw[->] (family)--(phase);
 \draw[->] (phase)--(trace);
 \draw[->] (family)--(excursion);
 \draw[->] (trace)--(original);
 \draw[->] (excursion)--(original);
\end{tikzpicture}
\caption{The two inputs to geometric realization: a nonzero rational
trace and the excursion equations. The final restriction uses
both.}
\label{rw:fig:geometry-dependencies}
\end{figure}

The nonzero number of the first subsections is followed through
three statements.
\begin{enumerate}
\item Proposition~\ref{fl:prop:puncture-exact-trace}: on the side of
local systems, the Frobenius supertrace on the global sections of
a certain perfect complex is a determinant, and it is nonzero by
purity.
\item Proposition~\ref{fl:prop:composite-trace-nonzero}: the
corresponding automorphic sheaf, specialized to characteristic
\(p\), has nonzero trace at some bundle defined over
\(\mathbb F_q\) on the curve with two components.
\item Proposition~\ref{fl:prop:passive-bundle-restriction}: the
trace remains nonzero after the bundle on the auxiliary component
is fixed, which gives a function on bundles on \(X\).
\end{enumerate}
Each passage must be compatible with Frobenius, and most of the
work lies in the passage from (1) to (2).
Figure~\ref{rw:fig:geometry-dependencies} shows how these and the
other main results depend on one another; an arrow means that the
result at its tail is used in the result at its head. The
calculation of the trace on the side of local systems and the
construction of the curve can be read separately, up to the
comparison under specialization. The proof of
Theorem~\ref{fl:thm:weyl-prime-realization}, in
Section~\ref{fl:sec:exceptional-assembly}, assembles these results.

\section{Results used}
\label{rw:sec:inputs}

We collect the theorems on which the construction rests, in the
form in which they are used. Precise references to the individual
statements are repeated at each point of use.

\subsection{From the literature}

\begin{extinput}[Restricted geometric Langlands in characteristic zero]
\label{rw:in:gr}
Let \(C\) be a smooth proper curve over an algebraically closed
field of characteristic zero. Gaitsgory and Raskin construct a
functor \(\mathbb L^r_G\) from the category of sheaves with
nilpotent singular support on \(\operatorname{Bun}_G(C)\) to the
category of ind-coherent sheaves with nilpotent singular support on
the stack \(\operatorname{LS}^r_{\widehat G}(C)\) of local systems
with restricted variation, and prove that in characteristic zero it
is an equivalence \cite[Theorem~1.3.9(i)--(ii)]{GR2025}. (Over a
ground field of positive characteristic their theorem gives an
equivalence onto the sheaves supported on a union of connected
components; the hypotheses on the characteristic are those of
\cite[\S0.1.9]{GR2025}.) We use three of its properties:
it intertwines the Hecke action with the spectral action of
\cite[Theorems~8.1.4 and~14.3.2]{AGKRRV2022}; on the image of
quasi-coherent sheaves its inverse is given by the spectral action
on the nilpotent projection of the Poincar\'e object
\cite[\S\S1.1.3--1.1.8]{GR2025}; and the Whittaker coefficient of
the automorphic sheaf which corresponds to a quasi-coherent sheaf
is the complex of \(!\)-global sections of the latter on the
spectral side
\cite[Proposition~1.2.5]{GR2025}.
\end{extinput}

\begin{extinput}[Universal local acyclicity over a valuation ring]
\label{rw:in:hs}
Let \(S\) be the spectrum of an absolutely integrally closed
valuation ring with generic point \(\eta\), and let \(Y/S\) be
separated and of finite presentation. Restriction to the generic
fibre is an equivalence between complexes on \(Y\) that are
universally locally acyclic over \(S\) and constructible complexes
on \(Y_\eta\), with inverse \(Rj_*\)
\cite[Theorem~4.1]{HS}. Universal local acyclicity can be tested on
rank-one valuation rings \cite[Corollary~3.10]{HS}.
\end{extinput}

\begin{extinput}[Vanishing cycles over a two-dimensional base]
\label{rw:in:saito}
We use Saito's results on nearby cycles for a bounded
constructible complex and a morphism of finite type. If the
morphism is locally acyclic relative to the complex outside a
closed subscheme which is quasi-finite over the base, the nearby
cycles and the vanishing cycles are constructible and commute with
finite base change; if it is universally locally acyclic outside
this subscheme, they commute with every base change
\cite[Proposition~1.8 and Corollary~1.10]{SaitoCC}.
\end{extinput}

\begin{extinput}[The Whittaker functional as a microstalk]
\label{rw:in:microstalk}
For a smooth projective curve \(C\) over \(\mathbb C\) and sheaves
in the classical topology with nilpotent singular support on
\(\operatorname{Bun}_G(C)\), Nadler and Taylor define a Whittaker
functional as the vanishing cycles, at the canonical bundle, of the
sum of the simple root coordinates on the stack of twisted
\(N\)-bundles, applied to the \(!\)-pullback of a sheaf. They
prove that, after a shift, this functional computes the microstalk
at the regular nilpotent Higgs field on the canonical bundle
\cite[(3.8) and Theorem~3.3.4]{NT2026}. Two further steps are
needed here and are carried out in
Proposition~\ref{fl:lem:vacuum-microstalk-comparison}: the comparison of
this functional with the Whittaker coefficient of
Input~\ref{rw:in:gr}, and the transfer to \(\ell\)-adic sheaves
over an arbitrary algebraically closed field of characteristic
zero.
\end{extinput}

Some of these sources are recent preprints, among them
\cite{GR2025}, \cite{NT2026} and \cite{BBMY2026}. The first two
enter the proof of Theorem~\ref{fl:thm:weyl-prime-realization}
exactly as stated in Inputs~\ref{rw:in:gr}
and~\ref{rw:in:microstalk}; from the third we take a method and no
statement (Section~\ref{fl:sec:conservation}). The results of
L.~Lafforgue, V.~Lafforgue and Xue on which the arithmetic part
rests are listed in \cite[Section~\xnum{I}{rw:sec:inputs}]{HuI}.

\subsection{From the first paper}
\label{rw:sec:from-I}

The arithmetic part of the argument is contained in \cite{HuI}. We
use the following definitions and statements; a reader who accepts
them does not need the rest of that paper.
\begin{enumerate}
\item \emph{Excursion operators on functions.} For a level $N$ the
excursion operators $S_e$, for excursion data
$e=(I,f,\boldsymbol\gamma)$ with $\boldsymbol\gamma\in W_F^I$, act
on the functions with compact support on
$Y_N=G(F)\backslash G(\mathbb A_F)/K_N$, and
$S_e^{\mathrm{fun}}$ is defined on all functions on $Y_N$ by
transposition
(Definition~\xref{I}{fl:def:function-excursion-action}). On cusp
forms it is the operator of V.~Lafforgue. The operators $S_e$ are
defined through the cohomology of the stacks of shtukas with
integral coefficients
(Section~\xref{I}{fl:sec:compact-foundations}), and the partial
Frobenius maps on this cohomology have the properties stated in
Lemma~\xref{I}{fl:lem:unperiodized-specialization}.
\item \emph{Purity.} A semisimple elliptic parameter is strongly
pure (Theorem~\xref{I}{fl:thm:arithmetic-strong-purity}). We also
use Lemma~\xref{I}{fl:lem:arithmetic-finite-coefficients} on
compact subgroups of $\mathrm{GL}_n(k)$, and
Lemma~\xref{I}{fl:lem:arithmetic-monodromy-quotient}, by which the
quotient of the arithmetic monodromy group of such a parameter by
the geometric one is finite and cyclic.
\item \emph{From a functional to a cusp form.} Let $\varphi\ne0$ be
a function on $Y_N$ and $\sigma_{\mathrm{coeff}}$ a semisimple
elliptic parameter unramified outside $N$. If the linear form
$c\mapsto[c,\varphi]$ on functions with compact support has the
excursion eigenvalues of $\sigma_{\mathrm{coeff}}$ for all tuples
in the Weil group, then $\varphi$ is a cusp form with parameter
$\vartheta_G\sigma_{\mathrm{coeff}}$, for all tuples in $\Gamma_F$
(Proposition~\xref{I}{fl:prop:cuspidal-excursion-character}; see
also Lemma~\xref{I}{rw:lem:chevalley-dual-summand}).
\end{enumerate}
Those conventions of
\cite[Section~\xnum{I}{fl:sec:parameters-parameters}]{HuI} which are
used in this paper are repeated in
Section~\ref{fl:sec:parameters-parameters}.

\section{Conventions}
\label{fl:sec:parameters-parameters}
\label{fl:app:conventions}

We fix the normalizations of Frobenius and of trace functions used
in the whole paper, define the excursion summand attached to a
parameter, and recall the Chevalley involution. The spaces of
functions on which excursion operators act are constructed in
Sections~\xref{I}{fl:sec:compact-foundations}
and~\xref{I}{rw:sec:function-spaces-section}. The conventions of
\cite[Section~\xnum{I}{fl:sec:parameters-parameters}]{HuI} on the
centre and on class field theory are not needed here, because $G$
is semisimple and simply connected.

\subsection{Frobenius and trace functions}

Let $\deg_F:\Gamma_F\to\widehat{\mathbb Z}$ be the homomorphism
given by the action on the constant field, normalized so that an
arithmetic Frobenius element has degree $1$. The Weil group $W_F$
is the inverse image of $\mathbb Z$; it is dense in $\Gamma_F$. A
geometric Frobenius element at a place $v$ of degree $d_v$ has
degree $-d_v$. We write $\operatorname{Fr}_q$ for the Frobenius
endomorphism of a scheme over $\mathbb F_q$, and $\Frob_q$ for the
action of geometric Frobenius on cohomology.

For a bounded complex $\mathcal K$ with a Weil structure and a
rational point $x$, the trace function is
\[
 t_{\mathcal K}(x)=\sum_i(-1)^i
       \operatorname{Tr}(\Frob_q;H^i(\mathcal K_x)),
\]
and we write $\operatorname{Str}$ for an alternating trace of this
kind. A shift by one changes the sign of the trace function.
Tate twists and shifts are always kept when trace functions are
compared. The Satake equivalence, for $G$ and for all its Levi
subgroups, is normalized by one square root $q^{1/2}\in k$ chosen
once and for all. When $q$ is the square of an integer we take
the positive root; then in all cases there is an isomorphism of
$k$ with $\mathbb C$ which maps $q^{1/2}$ to the positive square
root of $q$.

\subsection{Excursion summands}

\begin{definition}\label{fl:def:full-excursion-summand}
Let $V$ be a finite-dimensional vector space on which the
excursion operators $S_e$ act, for all finite sets $I$, all
functions $f$ and all tuples in $\Gamma_F^I$; they generate a
commutative algebra $\mathcal B$ of endomorphisms. Let
$\mathfrak m_\sigma\subset\mathcal B$ be the ideal generated by
the operators $S_e-\nu_\sigma(e)$. The \emph{excursion summand}
of $\sigma$ in $V$ is the generalized eigenspace
\[
 V_{\nu_\sigma}=\bigcup_{n\ge1}
     \{v\in V:\mathfrak m_\sigma^nv=0\}.
\]
For a space which is a union of subspaces $V$ of this kind, the
excursion summand is the union of the $V_{\nu_\sigma}$.
\end{definition}

The definition involves the excursion operators for all tuples
in the Galois group; the Hecke operators at the unramified places
are among them. A nonzero excursion summand in a space of
finite dimension contains a joint eigenvector of the excursion
operators, with eigenvalues $\nu_\sigma(e)$: the commuting
operators $S_e-\nu_\sigma(e)$ are nilpotent on it. So the
existence of a nonzero summand and the existence of an
eigenfunction are equivalent.

\subsection{The Chevalley involution}

Let $\vartheta_G$ be the Chevalley involution of $\widehat G$ which
preserves the pinning. On the maximal torus of the pinning it is
$t\mapsto w_0(t^{-1})$, where $w_0$ is the longest element of the
Weyl group \cite[Definition~3.1.1]{Li19}. We put
\[
 \sigma^\dagger=\vartheta_G\circ\sigma .
\]
The parameter $\sigma^\dagger$ appears because the pairing
between functions with compact support and arbitrary functions
is bilinear: transposition of an excursion operator replaces
$\sigma$ by $\sigma^\dagger$, see
\xeqref{I}{fl:eq:chevalley-functional}. The letter $\sigma$ always
denotes the parameter of the main theorems.

\section{Geometric setup}
\label{rw:sec:geometric-route}

This section fixes the geometric objects which are used from
Section~\ref{fl:sec:punctured-spectral-fibre} on: the curves, the
base over which they vary, the Hecke correspondences, and the
notion of a Hecke family. It contains no proofs.

\subsection{Curves and specializations}

The curve of the closed fibre is the union \(C_0=X\cup_D C_2\) of
the original curve and of an \emph{auxiliary component} \(C_2\).
It is Gorenstein and geometrically reduced, but it is not nodal
when \(D\) is not reduced. Its construction
is expressed by the pushout square
\begin{equation}\label{rw:eq:curve-pushout-guide}
\begin{tikzcd}[column sep=large,row sep=large]
 D \arrow[r,hook] \arrow[d,hook]
   & C_2 \arrow[d,hook] \\
 X \arrow[r,hook] & C_0 .
\end{tikzcd}
\end{equation}
The original parameter and the Hecke legs remain on \(X\).
The component \(C_2\) carries the extra puncture that produces the
exterior algebra of
Section~\ref{fl:sec:punctured-spectral-fibre}. On the intermediate fibre, in
characteristic zero, the two local systems have opposite inertia
along \(D\); this is the condition under which the glued local
system extends to the smoothing. The divisor \(D\) may have multiplicities; its scheme
structure records the level retained at the end of the construction.

Two specializations are involved: the smooth curve degenerates to
a nodal one, and the nodal curve in characteristic zero reduces to
characteristic \(p\). Section~\ref{fl:sec:valued-nodal-family} constructs
a rank-two valuation base \(S\) with geometric points
\(\eta,\xi,s\) in this order. The fibres have the following roles:
\begin{equation}\label{rw:eq:valuation-flag-guide}
\begin{tikzcd}[column sep=8.5em,row sep=large]
 \mathcal C_\eta
   \arrow[r,rightsquigarrow,"\text{the nodes form}"]
   \arrow[d]
 & \mathcal C_\xi
   \arrow[r,rightsquigarrow,"\text{reduction mod }p"]
   \arrow[d]
 & C_0\otimes\overline{\mathbb F}_q \arrow[d] \\
 \eta \arrow[r,rightsquigarrow] & \xi \arrow[r,rightsquigarrow] & s .
\end{tikzcd}
\end{equation}
The first fibre is smooth and proper in characteristic zero; the
middle fibre has the two components of
\eqref{rw:eq:curve-pushout-guide} in characteristic zero; the last
is the curve \(C_0\) in characteristic \(p\), which is
geometrically reduced and Gorenstein. In general only the middle
fibre is nodal.
The wavy arrows indicate specialization. All comparisons are made along this ordered
flag.

For a finite set of legs \(I\) in the smooth open \(U\), the
Hecke functor is defined by the correspondence
\begin{equation}\label{rw:eq:hecke-correspondence-guide}
\begin{tikzcd}[column sep=small,row sep=large]
 \Bun_G(\mathcal C)\times U^I \arrow[dr]
 & \operatorname{Hk}_{G,I}\arrow[l,"h_0"']
       \arrow[r,"h_1"]\arrow[d]
 & \Bun_G(\mathcal C)\times U^I\arrow[dl] \\
 & U^I . &
\end{tikzcd}
\end{equation}
After bounding the modifications by a Satake representation, the
appropriate projection is proper.

\subsection{The object which is transported: Hecke families}

One kind of object is constructed in characteristic zero
(Section~\ref{fl:sec:punctured-spectral-fibre}), extended over the
base $S$ (Section~\ref{fl:sec:hecke-extension}), restricted to the
curve $X$ (Section~\ref{fl:sec:exceptional-assembly}), and finally
used to produce a function
(Section~\ref{fl:sec:arithmetic-trace}). We define it here once,
in the generality needed for all four steps.

Let $\mathcal Y$ be a stack of $G$-bundles on a curve, with or
without level structure, over a field or over $S$, and let $U'$ be
an open subset of the smooth locus of the curve, disjoint from the
level. For a finite set $I$ and a representation $V$ of
$\widehat G^I$, modifications of bundles at $I$ points of $U'$,
with the Satake kernel of $V$, define the Hecke functor
$\mathsf H_{I,V}$ from complexes on $\mathcal Y$ to complexes on
$\mathcal Y\times U'^I$; when $I$ has one element we write
$\mathsf H_V$. Let $\rho$ be a $\widehat G$-local system
on $U'$, and $Z$ a reductive group over $k$ which acts on $\rho$ by
automorphisms. For $V$ as above let $V_\rho$ be the local system
on $U'^I$ attached to $\rho$ and $V$; the group $Z$ acts on it.
For a local system $\mathcal W$ with an action of $Z$ on a scheme
$B$, and a functor $W\mapsto\mathcal F_W$ on representations of
$Z$, put
\[
 \mathcal F(\mathcal W)=\bigoplus_W\mathcal F_W\boxtimes
 \underline{\operatorname{Hom}}_Z(W,\mathcal W)
 \qquad\text{on }\mathcal Y\times B,
\]
the sum being over the irreducible representations of $Z$.

\begin{definition}[Hecke families]
\label{rw:def:hecke-family}
\begin{enumerate}
\item A \emph{Hecke family} on $\mathcal Y$, with legs in $U'$ and
eigenvalue $\rho$, is a $k$-linear functor $W\mapsto\mathcal F_W$
from the finite-dimensional representations of $Z$ to complexes
on $\mathcal Y$, together with isomorphisms
\[
 \mathsf H_{I,V}(\mathcal F_W)\simeq\mathcal F(W\otimes V_\rho)
 \qquad\text{on }\mathcal Y\times U'^I
\]
for all $I$, $V$ and $W$. They are required to be natural in $W$
and in $V$, to be the identity for the trivial representation
$V$, and to be compatible with the restriction to the diagonals
of $U'^I$ and with convolution, that is, with the composition of
Hecke functors.
\item Let $\phi$ be an automorphism of the curve which preserves
$U'$ and the level structure, so that it acts on $\mathcal Y$,
let $\alpha$ be an automorphism of $Z$, and let
$\theta:\alpha^*\phi^*V_\rho\simeq V_\rho$ be isomorphisms
commuting with $Z$ and compatible with the operations on $V$. A
\emph{structure of compatibility with $\phi$} on a Hecke family
is a system of isomorphisms
\[
 c_W:\phi^*\mathcal F_W\simeq\mathcal F_{\alpha^*W},
\]
natural in $W$, such that for all $I$, $V$ and $W$ the two
isomorphisms from $\phi^*\mathsf H_{I,V}(\mathcal F_W)$ to
$\mathcal F(\alpha^*W\otimes V_\rho)$ are equal: the Hecke
isomorphism for $W$ followed by $c$ and $\theta$, and
$\mathsf H_{I,V}(c_W)$ followed by the Hecke isomorphism for
$\alpha^*W$.
\item When $\mathcal Y$ is defined over $\mathbb F_q$, the
pullbacks by the Frobenius endomorphisms of $\mathcal Y$ and of
$U'^I$ are equivalences of the \'etale categories. A \emph{Hecke
family with Frobenius} is a Hecke family together with a
comparison of the Hecke functors under these pullbacks, given by
the Frobenius structure of the Satake kernels as in (F3) of
Setup~\ref{rw:setup:trace}.
\end{enumerate}
\end{definition}

In this paper the word \emph{coefficient}, used alone, refers to
the argument of such a family: a representation $W$ of $Z$, a
local system $\mathcal W$ with an action of $Z$, or more generally
a perfect complex $P$ on the stack $\mathfrak F_\rho$ of
Section~\ref{fl:sec:punctured-spectral-fibre}. Whittaker
coefficients, Fourier coefficients and fields of coefficients are
always named in full.

The conditions (1) and (2), for
$\mathcal Y=\Bun_{G,D}(X)$ and the Frobenius endomorphism, are
written out with all normalizations as (F1)--(F3) in
Setup~\ref{rw:setup:trace}. In these terms the steps of the
construction are the following.
\begin{itemize}
\item Lemma~\ref{fl:lem:coarse-covariance}: the functor
$W\mapsto\mathcal F_{P_W}$ is a Hecke family on the stack of
bundles of the smooth curve in characteristic zero, with legs
outside $D_{\rm aux}$, and it has a structure of compatibility
with the semilinear Frobenius automorphism. (The lemma is stated
for the larger family $P\mapsto\mathcal F_P$ indexed by perfect
complexes; this is needed in
Section~\ref{fl:sec:conservation}.)
\item Theorem~\ref{fl:thm:compact-automorphic-family}: the family,
with this structure, extends over $S$.
\item Proposition~\ref{fl:prop:passive-bundle-restriction}: the
restriction of the fibre over $s$ to $\Bun_{G,D}(X)$ is a Hecke
family with Frobenius.
\item Theorem~\ref{fl:thm:arithmetic-family-trace}: the trace
function of a Hecke family with Frobenius satisfies the excursion
equations of its eigenvalue.
\end{itemize}

\section{A perfect complex whose trace cannot cancel}
\label{fl:sec:punctured-spectral-fibre}

As explained in Section~\ref{fl:sec:strategy}, the first step of
the geometric construction is to find a perfect complex whose Frobenius
trace cannot vanish by cancellation. It is constructed in this
section, in characteristic zero and before any sheaf is
specialized. Its cohomology is an exterior algebra, so the
alternating trace of Frobenius on it is a determinant, and purity
shows that no factor of this determinant is zero.

The section is organized as follows. After fixing the data
(Setup~\ref{rw:setup:auxiliary-curve}), we describe the stack on which the perfect
complexes live, a derived fibre
(Lemma~\ref{fl:lem:puncture-fibre-model}), define the corresponding
family of automorphic sheaves and compute its Whittaker coefficient
\eqref{fl:eq:puncture-vacuum}, show that the family is compatible
with Hecke functors and with Frobenius
(Lemma~\ref{fl:lem:coarse-covariance}), and finally compute the
supertrace (Proposition~\ref{fl:prop:puncture-exact-trace}).

\begin{setup}\label{rw:setup:auxiliary-curve}
Let $C$ be a smooth proper curve over an algebraically closed field
$K_{\rm geom}$ of characteristic zero, and let $\rho$ be a
semisimple $\widehat G$-local system on $C$ with coefficients in
$k=\overline{\mathbb Q}_\ell$. The curve and the local system carry
a semilinear automorphism lifting the arithmetic $q$-Frobenius;
let $g\in\widehat G(k)$ be its action on a marked fibre of $\rho$.
Let $\mathsf{Mon}_{\rho}$ be the Zariski closure of the geometric
monodromy. We assume that
\begin{enumerate}
\item $\mathsf{Mon}_{\rho}$ is reductive;
\item $\overline{\langle\mathsf{Mon}_{\rho},g\rangle}/\mathsf{Mon}_{\rho}$
is finite;
\item $C_{\widehat G}(\mathsf{Mon}_{\rho},g)$ is finite.
\end{enumerate}
\end{setup}

Such data are constructed from the given elliptic parameter in
Section~\ref{fl:sec:geometrization}. The curve lives over
$K_{\rm geom}$, and $k$ is the field of coefficients of the
sheaves.

Put $Z_\rho=C_{\widehat G}(\mathsf{Mon}_{\rho})$,
$\alpha=\operatorname{Ad}(g)|_{Z_\rho}$ and
$\Pi_\rho=\pi_0(Z_\rho)$. Thus $Z_\rho$ is the centralizer of the
geometric monodromy. Ellipticity makes the centralizer of the
arithmetic monodromy finite, while $Z_\rho$ can contain a torus.

\begin{lemma}[The centralizer of the geometric monodromy]
\label{fl:lem:geometric-centralizer-torus}
The group $Z_\rho$ is reductive, $Z_\rho^\circ$ is a torus, and
$1-\alpha:Z_\rho^\circ\to Z_\rho^\circ$ is an isogeny.
\end{lemma}

\begin{proof}
The centralizer of a reductive subgroup of a reductive group in
characteristic zero is reductive. By assumption (2) some power
$g^n$ lies in $\mathsf{Mon}_\rho$; it commutes with $Z_\rho$, so
$\alpha^n=1$. The group of fixed points of $\alpha$ is
$C_{\widehat G}(\mathsf{Mon}_\rho,g)$, which is finite by
assumption (3).

Suppose that the derived group of $Z_\rho^\circ$ is not trivial.
An automorphism of finite order of a connected reductive group
stabilizes a Borel subgroup and a maximal torus of it
\cite[\S3.3, Proposition~3(b)--(c)]{Serre2007}. Then $\alpha$
permutes the corresponding simple coroots, and the sum of the
coroots in one orbit is a nonzero cocharacter fixed by $\alpha$.
Its image is a torus of dimension one fixed by $\alpha$, which
contradicts the finiteness of the group of fixed points. So
$Z_\rho^\circ$ is a torus. The kernel of $1-\alpha$ on it is the
group of fixed points, which is finite; so $1-\alpha$ is an
isogeny.
\end{proof}

\subsection{Filling punctures as a derived intersection}

Choose a nonempty divisor $D_{\rm aux}$ on $C$, stable under the
Frobenius automorphism and consisting of distinct points, and
write $C^\circ=C-D_{\rm aux}$. For the stacks of local systems
with restricted variation of \cite{AGKRRV2022,GR2025}, consider
\[
 Z_C=\operatorname{LS}_{\widehat G}^{r}(C),\qquad
 Z_{C^\circ}=\operatorname{LS}_{\widehat G}^{r}(C^\circ),\qquad
 \mathfrak F_\rho=BZ_\rho\mathbin{\times^R}_{Z_{C^\circ}}Z_C.
\]
Here $BZ_\rho\to Z_{C^\circ}$ is the residual gerbe of the point
$\rho|_{C^\circ}$, and we write $j:\mathfrak F_\rho\to Z_C$ for
the projection. The underlying classical stack of
$\mathfrak F_\rho$ is $BZ_\rho$. The derived structure records the
equations which express that the monodromy at the punctures is
trivial; they are satisfied at $\rho$, but not transversally.

The stacks $Z_C$ and $Z_{C^\circ}$ are defined by means of lisse
$\ell$-adic sheaves. To compute with them we compare them with
stacks of representations of topological fundamental groups. The
comparison has three parts: a change of the base field, the
passage from $\ell$-adic sheaves to sheaves for the classical
topology, and the passage from local systems with restricted
variation to all local systems. We make them explicit, because the
second and the third are used for the curve $C^\circ$, which is
not proper.

\emph{The base field.} The curve $C$ and the divisor
$D_{\rm aux}$ are defined over an algebraically closed subfield
$K_0\subset K_{\rm geom}$ of finite transcendence degree over
$\mathbb Q$, and such a field can be embedded in $\mathbb C$. For
an extension of algebraically closed fields of characteristic zero
and a scheme $Y$ of finite type over the smaller field, pullback is
an equivalence between the categories $\operatorname{QLisse}$ of
$Y$ and of its base change
\cite[\S9.5.2, with its footnote, and Remark~9.5.3]{AGKRRV2022}. It
is compatible with tensor products and with restriction to open
subschemes. The stack of local systems with restricted variation is
defined in terms of the symmetric monoidal category
$\operatorname{QLisse}$ with its $t$-structure. Therefore $Z_C$,
$Z_{C^\circ}$, the map between them and the point $\rho$ do not
change when the pair $(C,D_{\rm aux})$ is replaced by its model
over $K_0$, and then by the base change of this model to
$\mathbb C$. Lemmas~\ref{fl:lem:puncture-fibre-model}
and~\ref{fl:lem:puncture-compactness} concern only these objects;
the semilinear automorphism of Setup~\ref{rw:setup:auxiliary-curve}
does not occur in them. In their proofs we may therefore assume
that $K_{\rm geom}=\mathbb C$.

\begin{lemma}[Comparison with the Betti stacks]
\label{rw:lem:betti-comparison}
Suppose that $K_{\rm geom}=\mathbb C$. For $Y=C$ or $Y=C^\circ$ let
$\operatorname{LS}^{\rm B}(Y)$ be the stack of $\widehat G$-local
systems with coefficients in $k$ on the topological space
$Y(\mathbb C)$, that is, the stack of maps from its homotopy type
to $B\widehat G$ \cite[\S4.5.1]{AGKRRV2022}.
\begin{enumerate}
\item There are monomorphisms of prestacks
$\iota_Y:Z_Y\to\operatorname{LS}^{\rm B}(Y)$, compatible with
restriction from $C$ to $C^\circ$.
\item Put
\[
 T=BZ_\rho\mathbin{\times^R}_{\operatorname{LS}^{\rm B}(C^\circ)}
   \operatorname{LS}^{\rm B}(C),
\]
the fibre product being formed with the residual gerbe of
$\rho|_{C^\circ}$ and the restriction map. The projection
$T\to\operatorname{LS}^{\rm B}(C)$ factors through $\iota_C$, and
the resulting map $T\to\mathfrak F_\rho$ is an isomorphism, under
which the projection becomes $\iota_C\circ j$.
\item Let $\widehat X_\rho$ be the formal completion of
$\operatorname{LS}^{\rm B}(C)$ along the fibre through $\rho$ of
the map to its coarse moduli space \cite[\S4.6.2]{AGKRRV2022}. The
intersection $Z_{C,\rho}$ of $Z_C$ and $\widehat X_\rho$ in
$\operatorname{LS}^{\rm B}(C)$ is open and closed in each of them,
and $j$ factors through $Z_{C,\rho}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\operatorname{LS}^{{\rm B},r}(Y)$ for the stack of local
systems with restricted variation in the classical topology
\cite[\S4.7]{AGKRRV2022}; the results quoted from there apply to
$C$ and to $C^\circ$, which are smooth connected varieties over
$\mathbb C$.

\step{1}{the monomorphisms} The comparison functor from
$\ell$-adic sheaves to ind-constructible sheaves of $k$-vector
spaces for the classical topology is fully faithful and commutes
with inverse images \cite[\S2.2.1]{GR2025}; on lisse sheaves it is
symmetric monoidal \cite[\S2.2.4]{GR2025}. It preserves the usual
$t$-structure, filtered colimits and lisse sheaves, so it maps the
full subcategory $\operatorname{QLisse}(Y)$ of the first kind
\cite[Definition~1.2.6]{AGKRRV2022} to that of the second kind, and
the functor so obtained is fully faithful and symmetric monoidal,
being the restriction of a fully faithful functor to full
subcategories.
The functor from the second category $\operatorname{QLisse}$ to
all locally constant sheaves is fully faithful as well
\cite[Proposition~4.7.2]{AGKRRV2022}. A fully faithful symmetric
monoidal functor remains fully faithful after tensoring with
$\operatorname{QCoh}(S)$, which is dualizable, and therefore
induces a monomorphism between the prestacks of symmetric monoidal
functors from $\operatorname{Rep}(\widehat G)$; this is the
argument of \cite[Lemma~4.1.4]{AGKRRV2022}, used in
\cite[\S4.7.4]{AGKRRV2022} for the second functor. So we have
monomorphisms
\[
 Z_Y\longrightarrow\operatorname{LS}^{{\rm B},r}(Y)
 \longrightarrow\operatorname{LS}^{\rm B}(Y),
\]
and $\iota_Y$ is their composite. Both functors commute with
restriction to $C^\circ$. This proves (1).

\step{2}{the projection factors through local systems with
restricted variation} The monomorphism
$\operatorname{LS}^{{\rm B},r}(C)\to\operatorname{LS}^{\rm B}(C)$ is
a formal isomorphism \cite[Proposition~4.7.8]{AGKRRV2022}. By the
definition \cite[\S4.1.6]{AGKRRV2022} this means that a point of
$\operatorname{LS}^{\rm B}(C)$ with values in an affine scheme $S$
lies in $\operatorname{LS}^{{\rm B},r}(C)$ as soon as its
restriction to the reduced classical scheme underlying $S$ does.
So let $S$ be reduced and classical. On classical schemes the
Betti stack classifies families of homomorphisms from the
fundamental group to $\widehat G$, up to conjugation
\cite[\S4.5]{AGKRRV2022}. A point of $T$ with values in $S$ is
therefore given by a $Z_\rho$-torsor on $S$, a family of local
systems on $C$ parametrized by $S$, and an isomorphism between the
restriction of this family to $C^\circ$ and the twist by the torsor
of the constant family with fibre $\rho|_{C^\circ}$. Since
$\pi_1(C^\circ)\to\pi_1(C)$ is surjective, the family on $C$ is the
twist by the torsor of the constant family with fibre $\rho$.
Locally on $S$ for the \'etale topology the torsor is trivial, and
the family is the image of the point $\rho$ of
$\operatorname{LS}^{{\rm B},r}(C)$ under $S\to\mathrm{pt}$. The
prestack $\operatorname{LS}^{{\rm B},r}(C)$ is a stack for the
\'etale topology \cite[Main Theorem~1.4.5]{AGKRRV2022}, so the
point lies in it.

\step{3}{the projection factors through $Z_C$} The map
$Z_C\to\operatorname{LS}^{{\rm B},r}(C)$ is an isomorphism onto a
union of connected components \cite[Lemma~2.2.5]{GR2025}, that is,
onto an open and closed substack. Its complement is open and
closed as well. By step~2 every point of $T$ with values in a field
maps to the point $\rho$, after an extension of the field, and
$\rho$ is a point of $Z_C$. So the inverse image in $T$ of the
complement has no points and is empty, and the projection factors
through $Z_C$.

\step{4}{the isomorphism} If a map $A\to Y$ factors through a
monomorphism $Y'\to Y$, then $A\times_YY'\simeq A$; and if two maps
$A\to Y$ and $B\to Y$ factor through $Y'$, then
$A\times_{Y'}B\simeq A\times_YB$. Both follow from
$Y'\times_YY'\simeq Y'$. Applying the second to the monomorphism
$\iota_{C^\circ}$ and the first to $\iota_C$ and the projection of
$T$, which factors through it by step~3, we get
\[
 \mathfrak F_\rho
 =BZ_\rho\times_{Z_{C^\circ}}Z_C
 \simeq BZ_\rho\times_{\operatorname{LS}^{\rm B}(C^\circ)}Z_C
 \simeq T\times_{\operatorname{LS}^{\rm B}(C)}Z_C
 \simeq T ,
\]
all fibre products being derived. The composite is inverse to the
map of (2), and it is compatible with the projections to
$\operatorname{LS}^{\rm B}(C)$. This proves (2).

\step{5}{the formal completion} The substack
$\operatorname{LS}^{{\rm B},r}(C)$ of $\operatorname{LS}^{\rm B}(C)$
is the disjoint union of the formal completions of the fibres of
the map to the coarse moduli space
\cite[Corollary~4.8.5]{AGKRRV2022}. So $\widehat X_\rho$ is open
and closed in $\operatorname{LS}^{{\rm B},r}(C)$, and so is $Z_C$
by step~3; hence their intersection is open and closed in each.
The map $j$ factors through $Z_C$ by construction, and through
$\widehat X_\rho$ because every point of $\mathfrak F_\rho$ with
values in a reduced classical scheme maps into the fibre through
$\rho$, by step~2. This proves (3).
\end{proof}

\begin{lemma}[The derived fibre]
\label{fl:lem:puncture-fibre-model}
There is an isomorphism
\begin{equation}\label{fl:eq:puncture-fibre}
 \mathfrak F_\rho\simeq
 [\operatorname{Spec}\Lambda(\mathsf B_\rho[1])/Z_\rho],\qquad
 \mathsf B_\rho=\bigoplus_{x\in D_{\rm aux}}\widehat{\mathfrak g}_x^*,
\end{equation}
where $\Lambda(\mathsf B_\rho[1])$ is the exterior algebra of
$\mathsf B_\rho$, placed in degrees $\le0$ with zero differential,
and $Z_\rho$ acts through the coadjoint representation at each
point. In particular $H^0\Gamma(\mathfrak F_\rho,\mathcal O)=k$.
The objects $\mathcal O\otimes W$, for $W$ a representation of
finite dimension of $Z_\rho$, generate
$\operatorname{Perf}(\mathfrak F_\rho)$ under finite cones and
retracts.
\end{lemma}

\begin{proof}
We may assume that $K_{\rm geom}=\mathbb C$. By
Lemma~\ref{rw:lem:betti-comparison}(2) the stack $\mathfrak F_\rho$
is then the fibre $T$ of the restriction map between the Betti
stacks, which we now compute.

Let $h$ be the genus of $C$ and $n=|D_{\rm aux}|$. The fundamental
group of the punctured surface has generators
$a_1,b_1,\dots,a_h,b_h,c_1,\dots,c_n$ and the relation
$\prod_i[a_i,b_i]\prod_jc_j=1$. We eliminate $c_n$: the
punctured surface retracts onto a graph with $2h+n-1$ loops, so
its Betti stack is $[\widehat G^{2h+n-1}/\widehat G]$. The closed
surface is obtained from it by attaching a disc along each
boundary loop, and this is a homotopy pushout. The stack of maps
to $B\widehat G$ turns it into a derived fibre product: the Betti
stack of the closed surface is the fibre product of that of the
punctured surface and of $B\widehat G$ over
$[\widehat G^n/\widehat G]$, for the map which records the images
of $c_1,\dots,c_n$ and the inclusion of the identity. Since
$\rho$ has trivial monodromy at the punctures, the fibre over the
residual gerbe of $\rho|_{C^\circ}$ is the quotient by $Z_\rho$
of the spectrum of
\[
 k\otimes^L_{\mathcal O(\widehat G^n)}k ,
\]
both copies of $k$ being the residue field at the identity. The
identity is a smooth point with cotangent space
$\mathsf B_\rho$, and the Koszul resolution shows that the
cohomology of this ring is the exterior algebra of
$\mathsf B_\rho$, with $\mathsf B_\rho$ in degree $-1$.

To obtain an isomorphism of algebras with an action of $Z_\rho$,
and not only of their cohomology, we use formal coordinates at the
identity which are compatible with the action. They exist: since
$Z_\rho$ is reductive, the surjections
$\mathfrak m/\mathfrak m^{a+1}\to\mathfrak m/\mathfrak m^2$ of
representations of $Z_\rho$ are split, compatibly in $a$, and the
image of a splitting is a space of coordinates. In such
coordinates the Koszul complex is a resolution of $k$ by modules
with an action of $Z_\rho$, and after tensoring with $k$ its
differential is zero. This gives \eqref{fl:eq:puncture-fibre} for
$T$, hence for $\mathfrak F_\rho$.

The identification of the cohomology in degree $-1$ with the
cotangent space, and of the graded algebra of cohomology with its
exterior algebra, is canonical. So an automorphism which preserves
the fibre acts on the graded algebra of cohomology by the exterior
powers of its action in degree $-1$. The splitting which was used
to produce a model with zero differential is a choice, and it need
not be compatible with Frobenius; it is not used for the action.

The functions of degree zero on $\mathfrak F_\rho$ are the
invariants of $Z_\rho$ in the part of degree zero of the exterior
algebra, which is $k$. For a complex $Q$ of modules over the
exterior algebra with a compatible action of $Z_\rho$, the
complex of maps from $\mathcal O\otimes W$ to $Q$ is
$(W^*\otimes Q)^{Z_\rho}$. This functor of $Q$ commutes with
filtered colimits, because taking invariants under a reductive
group does. If $Q$ has a nonzero cohomology class, the class lies
in a finite-dimensional subrepresentation $W$ of a cohomology
group, and gives a nonzero map from a shift of
$\mathcal O\otimes W$. So the objects $\mathcal O\otimes W$ are
compact generators, and the perfect complexes, which are the
compact objects, are obtained from them by finite cones and
retracts.
\end{proof}

\begin{lemma}[Compactness]
\label{fl:lem:puncture-compactness}
For every $P\in\operatorname{Perf}(\mathfrak F_\rho)$, the object
$j_*P$ is compact in $\operatorname{QCoh}(Z_C)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{fl:lem:puncture-fibre-model} it is enough to
consider $P=\mathcal O\otimes W$. We may assume that
$K_{\rm geom}=\mathbb C$, and we use the notation of
Lemma~\ref{rw:lem:betti-comparison} and of the preceding proof.
Write $X=\operatorname{LS}^{\rm B}(C)$ and
$j^{\rm B}=\iota_C\circ j:\mathfrak F_\rho\to X$.

\step{1}{the direct image on the Betti stack is perfect} The
variety $\widehat G^{2h+n-1}$ is smooth, and the orbit of the
semisimple representation $\rho|_{C^\circ}$ in it is closed and
smooth; so the inclusion of this orbit is a regular immersion. The
sheaf on
$[\widehat G^{2h+n-1}/\widehat G]=\operatorname{LS}^{\rm B}(C^\circ)$
supported on the orbit and defined by the representation $W$ of
the stabilizer $Z_\rho$ is therefore perfect. It is the direct
image of $W$ from the residual gerbe. The inclusion of the residual
gerbe is a closed immersion, because the orbit is closed; so its
base change $j^{\rm B}$ is an affine morphism, and direct images
along these two maps commute with base change. By base change in
the square which defines $T$, and by
Lemma~\ref{rw:lem:betti-comparison}(2), the pullback of this sheaf
to $X$ is $j^{\rm B}_*(\mathcal O\otimes W)$. Hence
$j^{\rm B}_*(\mathcal O\otimes W)$ is perfect. The stack $X$ is the
quotient of an affine derived scheme $\operatorname{Spec}R$ by
$\widehat G$ \cite[\S\S4.5--4.6.1]{AGKRRV2022}. Since $\widehat G$
is reductive, the functor of global sections on $X$ commutes with
colimits, and perfect complexes on $X$ are compact in
$\operatorname{QCoh}(X)$.

\step{2}{sheaves on the formal completion} Let
$\hat\iota:\widehat X_\rho\to X$ be the inclusion of the formal
completion of Lemma~\ref{rw:lem:betti-comparison}(3). The coarse
moduli space of $X$ is the spectrum of the invariants
$R^{\widehat G}$, and its underlying classical scheme is of finite
type \cite[\S\S4.6.1--4.6.2]{AGKRRV2022}; let
$f_1,\ldots,f_m\in H^0(R)^{\widehat G}$ generate the maximal ideal
of the image of $\rho$ in it. Then $\widehat X_\rho$ is the quotient by
$\widehat G$ of the formal completion of $\operatorname{Spec}R$
along the locus $f_1=\cdots=f_m=0$, which is a formal affine
scheme in the sense of \cite[\S7.1]{AGKRRV2022}. Let
$\operatorname{QCoh}(X)_\rho\subset\operatorname{QCoh}(X)$ be the
full subcategory of the objects whose restriction to the
complement of the fibre is zero; it is closed under colimits. We
claim that $\hat\iota^*$ restricts to an equivalence
\[
 \operatorname{QCoh}(X)_\rho\xrightarrow{\ \sim\ }
 \operatorname{QCoh}(\widehat X_\rho).
\]
For the affine scheme $\operatorname{Spec}R$ in place of $X$ this
is \cite[Proposition~7.1.5]{AGKRRV2022}, and the same holds for
the schemes $\widehat G^a\times\operatorname{Spec}R$ with the
pullbacks of the functions $f_i$. These schemes form the \v Cech
nerve of $\operatorname{Spec}R\to X$, and their formal completions
form the \v Cech nerve of the corresponding cover of
$\widehat X_\rho$. The equivalences are given by pullback, so they
are compatible with the maps of the two nerves, and the condition
on the support is compatible with these maps, because pullback
commutes with restriction to the open complement of the fibre. The
claim follows by descent for quasi-coherent sheaves.

\step{3}{conclusion} The complex
$j^{\rm B}_*(\mathcal O\otimes W)$ is supported at the point
$\rho$, so it lies in $\operatorname{QCoh}(X)_\rho$. It is compact
in $\operatorname{QCoh}(X)$ by step~1. Hence it is compact in the
full subcategory $\operatorname{QCoh}(X)_\rho$: the inclusion
commutes with colimits, so maps from the complex into a filtered
colimit formed in the subcategory are computed in
$\operatorname{QCoh}(X)$. By step~2 the complex
$\hat\iota^*j^{\rm B}_*(\mathcal O\otimes W)$ is compact in
$\operatorname{QCoh}(\widehat X_\rho)$. The map $j^{\rm B}$ factors
through the monomorphism $\hat\iota$, so
$\mathfrak F_\rho\times_X\widehat X_\rho=\mathfrak F_\rho$, and by
base change $\hat\iota^*j^{\rm B}_*(\mathcal O\otimes W)$ is the
direct image of $\mathcal O\otimes W$ under
$\mathfrak F_\rho\to\widehat X_\rho$.

By Lemma~\ref{rw:lem:betti-comparison}(3) this map factors through
$Z_{C,\rho}$, which is open and closed in $\widehat X_\rho$ and in
$Z_C$. So $\operatorname{QCoh}(Z_{C,\rho})$ is a direct factor of
$\operatorname{QCoh}(\widehat X_\rho)$ and of
$\operatorname{QCoh}(Z_C)$, and the direct images of
$\mathcal O\otimes W$ to $\widehat X_\rho$ and to $Z_C$ both come
from its direct image to $Z_{C,\rho}$. An object of a direct factor
which is compact in the whole category is compact in the factor,
and an object which is compact in a direct factor is compact in the
whole category. Therefore $j_*(\mathcal O\otimes W)$ is compact in
$\operatorname{QCoh}(Z_C)$.
\end{proof}

\subsection{The automorphic family and its Whittaker coefficient}

We use the equivalence of categories of the geometric Langlands
correspondence with restricted variation in characteristic zero
\cite[Theorem~1.3.9(ii)]{GR2025}, which we denote by
$\mathbb L_G^r$. Let $\mathsf e$ be the fully faithful embedding
of the category of quasi-coherent complexes into the spectral
category with nilpotent singular support, normalized as in
\cite[\S\S1.3.1--1.3.4]{GR2025}; the normalization includes the
graded line of the dualizing complex. Define
\[
 \mathcal F_P=(\mathbb L_G^r)^{-1}\mathsf e(j_*P),
 \qquad P\in\operatorname{Perf}(\mathfrak F_\rho).
\]
The functor $P\mapsto\mathcal F_P$ is exact and $k$-linear. Since
$j_*P$ is compact, \cite[Theorem~1.1.7 and \S1.3.4]{GR2025} shows
that $\mathcal F_P$ is compact in the category of all automorphic
sheaves; its restriction to every smooth chart of finite type is
a bounded constructible complex.

\subsubsection*{The Whittaker coefficient}
Let $\operatorname{Poinc}^{\rm Vac}_!$ be the Poincar\'e object
defined by $!$-pushforward from the Whittaker stack, with the
regular representation of the finite centre as coefficient (it is
recalled in the proof of
Lemma~\ref{fl:lem:coarse-covariance}). The Whittaker coefficient
is the functor $\operatorname{Wh}$ which it corepresents. The
projection of $\operatorname{Poinc}^{\rm Vac}_!$ to the category
of sheaves with nilpotent singular support corepresents the
functor to $\operatorname{QCoh}(Z_C)$ followed by global sections.
The two objects are different, but on our family the two functors
agree:
\begin{equation}\label{fl:eq:puncture-vacuum}
 \operatorname{Wh}(\mathcal F_P)
 \simeq\Gamma_!(Z_C,j_*P)
 \simeq\Gamma(\mathfrak F_\rho,P).
\end{equation}
The first isomorphism is \cite[Proposition~1.2.5]{GR2025}. For the
second, $\Gamma_!$ agrees with $\Gamma$ on compact objects
\cite[Remark~7.6.2]{AGKRRV2022}, and
$\Gamma(Z_C,j_*P)=\Gamma(\mathfrak F_\rho,P)$. In terms of the
projected object, the adjunction for the functor
$\mathbb L^r_{G,\rm coarse}$ to $\operatorname{QCoh}(Z_C)$ gives
\begin{equation}\label{fl:eq:projected-vacuum-coefficient}
 \operatorname{RHom}
 (\operatorname{Poinc}^{\rm Vac}_{!,\operatorname{Nilp}},\mathcal F_P)
 \simeq\Gamma(Z_C,j_*P),
\end{equation}
since $\mathbb L^r_{G,\rm coarse}\mathcal F_P=j_*P$: the right
adjoint of the fully faithful functor $\mathsf e$ maps
$\mathsf e(j_*P)$ to $j_*P$
\cite[Corollary~1.3.6(ii)]{GR2025}.

\subsubsection*{Theta pairs}
The curves in this paper carry a \emph{theta pair}: a line bundle
$L$ with an isomorphism $L^2\simeq\Omega_C$. Let
$\lambda_{\rm pr}$ be the sum of the positive coroots of $G$, a
cocharacter of the maximal torus $T$, and
$\mathcal P_T=\lambda_{\rm pr}(L)$ the $T$-bundle induced from
$L$. The theta pair enters the definition of the Whittaker stack
through $\mathcal P_T$, and that of the canonical bundle in
Section~\ref{fl:sec:boundary-whittaker-geometry-section}.

\paragraph{Pullback and transport.}
A semilinear automorphism $u_C$ of the curve acts on the moduli
stacks in two ways which are inverse to each other: an object can
be pulled back by $u_C$, or transported by it. The direction of
Frobenius in the rest of the paper depends on keeping the two
apart, so we give them different names:
\[
 u_B(\mathcal E)=u_C^*\mathcal E,
 \qquad u_L(\tau)=u_C^*\tau,
 \qquad
 u_{\rm aut}=u_B^{-1},\quad u_{\rm spec}=u_L^{-1}.
\]
Thus $u_{\rm aut}$ and $u_{\rm spec}$ are transport by $u_C$, that
is, pullback of bundles and of local systems by $u_C^{-1}$. When
$u_C$ is the arithmetic Frobenius acting on the coefficients,
$u_{\rm aut}$ is the arithmetic Frobenius of the stack of bundles.
The same convention must be used on the two stacks. Indeed the
pullback of a modification at $x$ is a modification at
$u_C^{-1}x$, and for the universal local system $V_{\rm univ}$
evaluation gives a canonical isomorphism
\[
 (u_L\times u_C^{-1})^*V_{\rm univ}\simeq V_{\rm univ}.
\]
The corresponding statements for the inverse maps $u_{\rm aut}$
and $u_{\rm spec}$ follow. The directions of all the Frobenius
maps which occur in the paper are collected in the table of
Remark~\ref{rw:rem:trace-conventions}.

Let $c:u_C^*\rho\xrightarrow{\sim}\rho$ be the chosen descent
isomorphism. The point $\rho$ is fixed by $u_L$, and on the
residual gerbe $BZ_\rho$ of this point $u_L$ acts by the
automorphism
\[
 \delta:Z_\rho\longrightarrow Z_\rho,
 \qquad z\longmapsto c\,u_C^*(z)\,c^{-1}.
\]
So $u_{\rm spec}=u_L^{-1}$, and its lift $u_{\mathfrak F}$ to the
derived fibre, act on the gerbe through $\delta^{-1}$. The
pullback of a vector bundle on $BZ_\rho$ along the map induced by
an automorphism $\gamma$ of $Z_\rho$ is the restriction of the
representation along $\gamma$. Hence
\begin{equation}\label{rw:eq:arithmetic-coefficient-pullback}
 u_{\mathfrak F}^*P_W\simeq P_{(\delta^{-1})^*W}.
\end{equation}

We compute $\delta$ for the arithmetic Frobenius of
Setup~\ref{rw:setup:auxiliary-curve}. The
semilinear map $u_C$ is the one with $u_C^\#(a)=a^q$ on the
residue field. Let $a$ be the chosen arithmetic lift of Frobenius
in the fundamental group, used to base it, and $g$ its image. Then
$u_C$ acts on the geometric fundamental group by
$\gamma\mapsto a^{-1}\gamma a$, so that
\[
 (u_C^*\rho)(\gamma)=g^{-1}\rho(\gamma)g,
 \qquad c=g,
\]
in the marked fibre, and $\delta=\operatorname{Ad}(g)=\alpha$. The
orientation can be seen on a finite \'etale torsor: pulling back a
section with coordinates $b$ along $u_C$ replaces them by $b^q$,
so the canonical descent map on the fibre is the arithmetic
Frobenius; the local system is a limit of such torsors. Therefore
\eqref{rw:eq:arithmetic-coefficient-pullback} reads
\[
 u_{\mathfrak F}^*P_W=P_{(\alpha^{-1})^*W}.
\]

\begin{lemma}[Hecke action and semilinear covariance]
\label{fl:lem:coarse-covariance}
\begin{enumerate}
\item Let $V$ be a representation of $\widehat G$, and let
$V_\rho|_{C^\circ}=\bigoplus_aW_a\boxtimes L_a$ be a decomposition
of the associated local system, with $W_a$ a representation of
$Z_\rho$ and $L_a$ a local system on $C^\circ$. Then
\begin{equation}\label{fl:eq:puncture-family-hecke}
 \mathsf H_{V}(\mathcal F_P)
 \simeq\bigoplus_a\mathcal F_{P\otimes W_a}\boxtimes L_a
\end{equation}
over $C^\circ$. The isomorphism does not depend on the
decomposition. The same holds for every finite set $I$ of legs
and every representation of $\widehat G^I$, over $(C^\circ)^I$,
and these isomorphisms are compatible with tensor products,
composition, permutations of the legs and fusion. We refer to
them as the \emph{Hecke identities} of the family; for $P=P_W=\mathcal O_{\mathfrak F_\rho}\otimes W$
they make $W\mapsto\mathcal F_{P_W}$ a Hecke family in the sense
of Definition~\ref{rw:def:hecke-family}(1).
\item Let $u_C=u$ be a semilinear isomorphism of the curve $C$ which
preserves the pinning, the theta pair and the divisor
$D_{\rm aux}$, together with an isomorphism $u^*\rho\simeq\rho$.
It induces an autoequivalence $u_{\mathfrak F}^*$ of
$\operatorname{Perf}(\mathfrak F_\rho)$ and a natural isomorphism
\[
 u_{\rm aut}^*\mathcal F_P
 \simeq\mathcal F_{u_{\mathfrak F}^*P},
\]
compatible with the Hecke identities. For a composite of two
semilinear isomorphisms the isomorphism is the composite of the
two. In particular the chosen lift of Frobenius and all its
powers act on the family compatibly.
\end{enumerate}
\end{lemma}

\begin{proof}
The Hecke identities concern the spectral action. The covariance
concerns the object to which the spectral action is applied, and
it is this part which determines the Frobenius structure of the
family.

\step{1}{the Hecke identities} On
$\mathfrak F_\rho\times C^\circ$ the universal local system is
pulled back from $BZ_\rho\times C^\circ$, where the local system
attached to $V$ is $\bigoplus_aW_a\boxtimes L_a$ with $W_a$
regarded as a vector bundle on $BZ_\rho$. The Hecke functor
$\mathsf H_V$ corresponds under $\mathbb L^r_G$ to the tensor
product with the local system attached to $V$, and by the
projection formula for $j$
\[
 j_*P\otimes V_{\rm univ}|_{Z_C\times C^\circ}
   \simeq\bigoplus_a j_*(P\otimes W_a)\boxtimes L_a .
\]
The left-hand side does not involve the decomposition. The
compatibilities for all finite sets of legs are part of the
equivalence between the spectral action and the action of Hecke
functors on sheaves with nilpotent singular support
\cite[Theorems~8.1.4, 14.3.2 and \S14.3.3]{AGKRRV2022}.

\step{2}{a formula for the family} Let $\mathcal P_C$ be the
projection of $\operatorname{Poinc}^{\rm Vac}_!$ to the category
of sheaves with nilpotent singular support. For
$A\in\operatorname{QCoh}(Z_C)$ and an automorphic sheaf
$\mathcal K$,
\[
 \operatorname{RHom}((\mathbb L_G^r)^{-1}\mathsf e A,\mathcal K)
 \simeq\operatorname{RHom}
 (A,\mathsf e^R\mathbb L_G^r\mathcal K)
 \simeq\operatorname{RHom}(A,\mathbb L_{G,\rm coarse}^r\mathcal K),
\]
where $\mathsf e^R$ is the right adjoint of $\mathsf e$. So
$(\mathbb L_G^r)^{-1}\mathsf e$ is the left adjoint of
$\mathbb L^r_{G,\rm coarse}$. By the construction of the latter
\cite[\S\S1.1.3--1.1.8]{GR2025} this left adjoint is
$A\mapsto A\star\mathcal P_C$, where $\star$ denotes the spectral
action. Hence
\begin{equation}\label{rw:eq:family-by-spectral-action}
 \mathcal F_P\simeq(j_*P)\star\mathcal P_C.
\end{equation}
This formula does not involve the choice of an inverse of
$\mathbb L_G^r$, and it fixes the normalization of $\mathsf e$.

\step{3}{covariance of the Poincar\'e object} Let
$\mathscr W_C=\operatorname{Bun}_{N,\mathcal P_T}/T$ be the
Whittaker stack and $r$ the rank of $G$. The Poincar\'e object is
defined by the diagram
\[
 \operatorname{Bun}_G(C)\xleftarrow{\ p_C\ }
 \mathscr W_C\xrightarrow{\ \chi_C\ }
 [\mathbb A^r/T]\xleftarrow{\ j_{\rm reg}\ }BZ(G)
\]
as $p_{C,!}\chi_C^*$ of the sheaf
$j_{{\rm reg},*}\operatorname{Reg}_{Z(G)}[-r]$, where
$\operatorname{Reg}_{Z(G)}=(\operatorname{pt}\to BZ(G))_!k$, with
the shifts of \cite[\S\S3.3.3--3.3.7]{GLCI2024}. The component of
$\chi_C$ attached to a simple root sends an $N$-torsor to the
class of the extension it defines, an element of
$H^1(C,\Omega_C)$, followed by the trace
$H^1(C,\Omega_C)\to K_{\rm geom}$ of Serre duality.

With the convention of transport fixed above, $u$ acts on the
$N$-torsors, on their quotients
attached to the simple roots and on the theta pair, and the trace
of Serre duality commutes with semilinear pullback. So $u$
carries the whole diagram to the diagram of the curve obtained by
base change. Here $\chi_C$ is a morphism of stacks over
$K_{\rm geom}$, along which the sheaves, with coefficients in $k$,
are pulled back. Pullback by an isomorphism
commutes with $p_!$, $\chi^*$ and $j_*$ and preserves
$\operatorname{Reg}_{Z(G)}$. These base change isomorphisms give
$u_{\rm aut}^*\operatorname{Poinc}^{\rm Vac}_!
\simeq\operatorname{Poinc}^{\rm Vac}_!$.

\step{4}{covariance of the projection} The projection to sheaves
with nilpotent singular support is given by the universal Hecke
projector of \cite[\S13.4.1, Corollary~13.4.6 and
\S15.4.7]{AGKRRV2022}. It is a colimit of Hecke functors, indexed
by diagrams formed from finite sets of points of the curve, their
collisions, representations of $\widehat G$ and the fibres of the
universal local system. The pullbacks by $u_{\rm aut}$, on the
automorphic side, and by $u_{\rm spec}$, on the spectral side, send
each of these diagrams to the corresponding diagram for the curve
obtained by base change, and they commute with tensor products,
with colimits and with $\Gamma_!$ on the spectral side. So they
commute with the projector. The comparison is canonical. By
\cite[Theorem~1.1.7]{GR2025} and
\cite[Proposition~17.2.3]{AGKRRV2022} the projector is the right
adjoint of the inclusion of the sheaves with nilpotent singular
support; the equivalence $u_{\rm aut}^*$ preserves this
subcategory, and an equivalence which commutes with a fully
faithful functor commutes with its right adjoint, compatibly with
the counits. Applied to the Poincar\'e
object this gives $u_{\rm aut}^*\mathcal P_C\simeq\mathcal P_C$.

\step{5}{covariance of the family} For the same reason
\[
 u_{\rm aut}^*(A\star\mathcal K)
 \simeq(u_{\rm spec}^*A)\star(u_{\rm aut}^*\mathcal K).
\]
The Cartesian square which defines $\mathfrak F_\rho$ is
preserved by $u$, so
$u_{\rm spec}^*j_*P\simeq j_*u_{\mathfrak F}^*P$. Substituting in
\eqref{rw:eq:family-by-spectral-action} we obtain the asserted
isomorphism, that is, a natural isomorphism which makes the
square
\[
\begin{tikzcd}[column sep=large]
 \operatorname{Perf}(\mathfrak F_\rho)
   \arrow[r,"P\mapsto\mathcal F_P"]\arrow[d,"u_{\mathfrak F}^*"'] &
 \operatorname{Shv}_{\rm Nilp}(\operatorname{Bun}_G(C))
   \arrow[d,"u_{\rm aut}^*"]\\
 \operatorname{Perf}(\mathfrak F_\rho)
   \arrow[r,"P\mapsto\mathcal F_P"'] &
 \operatorname{Shv}_{\rm Nilp}(\operatorname{Bun}_G(C))
\end{tikzcd}
\]
commute. For two semilinear isomorphisms $u$ and $v$, the
isomorphism attached to $uv$ and the composite of those attached
to $u$ and $v$ are both base change maps for the same diagrams,
and base change maps are compatible with composition. The same
argument applies to the maps of creation, fusion and annihilation
in the Hecke action, so the isomorphisms are compatible with the
Hecke identities.
\end{proof}

\subsection{Why the whole family is needed}

The comparison with a microstalk in
Section~\ref{fl:sec:boundary-whittaker-geometry-section} is at
first a comparison over an algebraically closed field, without
Frobenius. For a single complex this would give no control of the
trace of Frobenius. The control comes from the following property
of the functor of global sections on the whole category
$\operatorname{Perf}(\mathfrak F_\rho)$.

\begin{lemma}[Rigidity of the functor of global sections]
\label{fl:lem:scalar-coefficient-covariance}
Let $\Gamma_\rho(P)=\Gamma(\mathfrak F_\rho,P)$ on
$\operatorname{Perf}(\mathfrak F_\rho)$. Every natural
endomorphism of degree zero of the functor $\Gamma_\rho$ acts on
the cohomology groups $H^i\Gamma_\rho(P)$ by one scalar, the same
for all $P$ and all $i$. For this it suffices that the
endomorphism be natural for the morphisms of the homotopy category
and commute with the shift. Consequently, if a functor $\mu$ is
isomorphic to $\Gamma_\rho\otimes L$ for a graded line $L$, and
both functors are compatible with Frobenius, the two actions of
Frobenius on cohomology differ, under the isomorphism, by a nonzero
scalar which does not depend on $P$ or on the degree.
\end{lemma}

\begin{proof}
In the homotopy category of $\operatorname{Perf}(\mathfrak F_\rho)$
the functor $P\mapsto H^0\Gamma_\rho(P)$ is
$\operatorname{Hom}(\mathcal O,P)$: it is corepresented by the
structure sheaf, which is a perfect complex. By the Yoneda lemma
for this ordinary category, its endomorphisms are the compositions
with the elements of
\[
 \operatorname{End}(\mathcal O_{\mathfrak F_\rho})
 =H^0\Gamma(\mathfrak F_\rho,\mathcal O)=k,
\]
the last equality by Lemma~\ref{fl:lem:puncture-fibre-model}.
Concretely, a natural endomorphism is determined by its value on
the identity of $\mathcal O$, an endomorphism of $\mathcal O$, and
its value on a section $v:\mathcal O\to P$ is the composite of $v$
with this endomorphism. So the given endomorphism acts on
$H^0\Gamma_\rho(P)$ by a scalar $c$ which does not depend on $P$.
Since $H^i\Gamma_\rho(P)=H^0\Gamma_\rho(P[i])$ and the endomorphism
commutes with the shift, it acts by $c$ on $H^i\Gamma_\rho(P)$.

For the second assertion, transport the action of Frobenius on
$\mu$ to $\Gamma_\rho\otimes L$ by the isomorphism, and compose it
with the inverse of the action of Frobenius on
$\Gamma_\rho\otimes L$. The result is a natural automorphism of
the functor $\Gamma_\rho\otimes L$, of degree zero, and the first
part applies to it after the choice of a generator of $L$; the
scalar is not zero because the automorphism is invertible.
\end{proof}

\begin{remark}[Which naturality is used]
\label{rw:rem:homotopy-naturality}
Only the Yoneda lemma of an ordinary category enters. So the
isomorphisms of functors to which the lemma is applied below, in
particular the comparison with the microstalk of
Proposition~\ref{fl:lem:vacuum-microstalk-comparison}, are needed only
as isomorphisms of functors on homotopy categories which commute
with the shift. This is enough, because the functors take values
in complexes of vector spaces over a field and all conclusions
concern supertraces.
\end{remark}

\begin{remark}
The lemma would be of no use for the single object
$P_{\rm reg}$. Its cohomology
$\Gamma(\mathfrak F_\rho,P_{\rm reg})$ lives in several degrees, and
an automorphism acting by different scalars in different degrees
can turn a nonzero alternating trace into zero. Naturality on all
of $\operatorname{Perf}(\mathfrak F_\rho)$ forces the same scalar in
every degree.
\end{remark}

\begin{proposition}[The supertrace is a nonzero determinant]
\label{fl:prop:puncture-exact-trace}
Suppose that every orbit of Frobenius in $D_{\rm aux}$ consists of
the points which lift a closed point of degree $d_{\rm aux}$ of a
fibre in characteristic $p$, and that the adjoint action of the
Frobenius element $g_D\in\widehat G(k)$ of that point is pure of
weight zero. Let
\[
 P_{\rm reg}=\mathcal O_{\mathfrak F_\rho}\otimes k[\Pi_\rho]
\]
with the action of Frobenius induced by $\alpha$, which permutes
the basis by $e_\gamma\mapsto e_{\alpha(\gamma)}$. Then Frobenius
and its inverse have nonzero supertrace on
$\Gamma(\mathfrak F_\rho,P_{\rm reg})$.
\end{proposition}

\begin{proof}
Write $\phi$ for the action of Frobenius. We compute in the
graded algebra of cohomology
$\Lambda=\Lambda(\mathsf B_\rho[1])$, on which Frobenius acts by
the exterior powers of its action in degree $-1$.
The group $Z_\rho$ is linearly reductive, so
$H^*\Gamma(\mathfrak F_\rho,P_{\rm reg})
=(k[\Pi_\rho]\otimes\Lambda)^{Z_\rho}$.

\step{1}{removing the group of components} For a complex
$\mathcal K$ of representations of $Z_\rho$ the map
\[
 \mathcal K^{Z_\rho^\circ}\longrightarrow(k[\Pi_\rho]\otimes \mathcal K)^{Z_\rho},
 \qquad v\longmapsto\sum_{\gamma\in\Pi_\rho}
 e_\gamma\otimes\widetilde\gamma v ,
\]
where $\widetilde\gamma\in Z_\rho$ is a representative of
$\gamma$, is an isomorphism: it does not depend on the
representatives because $v$ is invariant under $Z_\rho^\circ$,
and its inverse is the coefficient of $e_1$. For
$\mathcal K=\Lambda$ it commutes with $\phi$, since
$\phi(\widetilde\gamma v)=\alpha(\widetilde\gamma)\phi(v)$. So
the supertrace to be computed is that of $\phi$ on
$\Lambda^{Z_\rho^\circ}$.

\step{2}{removing the torus} Decompose $\Lambda$ according to the
characters of the torus $Z_\rho^\circ$. The map $\phi$ sends the
part of weight $\chi$ to the part of weight
$\chi\circ\alpha^{-1}$. If $\chi\circ\alpha^{-1}=\chi$, then
$\chi$ is trivial on the image of $1-\alpha$, which is
$Z_\rho^\circ$ by
Lemma~\ref{fl:lem:geometric-centralizer-torus}; so $\chi=0$. The
parts of nonzero weight are therefore permuted without fixed
points and do not contribute to the trace, in any degree. Hence
$\phi$ has the same supertrace on $\Lambda^{Z_\rho^\circ}$ and on
$\Lambda$, and since $\Lambda^i\mathsf B_\rho$ is in degree $-i$,
\begin{equation}\label{fl:eq:puncture-exact-trace}
 \operatorname{Str}\bigl(\phi;
 \Gamma(\mathfrak F_\rho,P_{\rm reg})\bigr)
 =\sum_i(-1)^i\operatorname{tr}(\phi;\Lambda^i\mathsf B_\rho)
 =\det(1-\phi;\mathsf B_\rho).
\end{equation}

\step{3}{the determinant} Take an orbit of punctures; its length
is $d=d_{\rm aux}$. At one of its points choose a local
arithmetic lift $a_D$ of Frobenius and a generator $\tau$ of the
tame inertia. On the $\ell$-primary tame quotient
\[
 a_D\tau a_D^{-1}=\tau^{q^d}.
\]
Write $g_D=\rho(a_D)$, and let
$\operatorname{Ad}(g_D)^\vee(\xi)
=\xi\circ\operatorname{Ad}(g_D^{-1})$ be the coadjoint action on
$\widehat{\mathfrak g}^{\,*}$. The arithmetic map on the spectral
side is the transport $u_{\rm spec}$. Let $M$ be the monodromy at
the puncture of a local system near $\rho$, a formal variable near
the identity. After $d$ steps, and after identifying the base
local system by $g_D^{-1}$, the transport is
\[
 M\longmapsto g_D^{-1}M^{q^d}g_D ,
\]
whose linearization on the Lie algebra is
$q^d\operatorname{Ad}(g_D^{-1})$. So the pullback of the equation
$M=1$ acts on its conormal space by
$q^d\operatorname{Ad}(g_D)^\vee$. This is the action on $H^{-1}$
of the Koszul complex of the derived intersection, and its
exterior powers give the action on all the cohomology groups; the
complex itself need not be given an action of Frobenius. Hence the
arithmetic operator $\phi$ on $\mathsf B_\rho$ permutes the
summands of the orbit cyclically, and
\[
 \phi^d|_{\widehat{\mathfrak g}_x^*}
   =q^d\operatorname{Ad}(g_D)^\vee.
\]
The determinant of $1-\phi$ on the cyclic sum is
$\det(1-\phi^d;\widehat{\mathfrak g}_x^*)$. Its factors are
$1-q^d\lambda$, with $\lambda$ an eigenvalue of
$\operatorname{Ad}(g_D)^\vee$, and $|\lambda|=1$ for every complex
embedding by purity. So no factor vanishes. The geometric operator
is the inverse of the arithmetic one, on the conormal space and on
the representation of the group of components together; its
factors are $1-q^{-d}\lambda^{-1}$, which do not vanish either.
What is essential is purity: compactness of the image of the
parameter gives only $\ell$-adic information, and by itself would
not exclude an eigenvalue of complex absolute value $q^{\pm d}$.
\end{proof}

\begin{remark}
The hypothesis on weights cannot be dropped: the determinant
$\det(1-\phi;\mathsf B_\rho)$ vanishes as soon as $\phi$ has the
eigenvalue $1$. In the application the puncture is chosen over a
closed point of the original curve
(Lemma~\ref{fl:lem:closed-return-puncture}), so that
Theorem~\xref{I}{fl:thm:arithmetic-strong-purity} applies to $g_D$.
\end{remark}

\subsection{An \(S_3\)-parameter and the determinant \(-64\)}
\label{fl:sec:low-rank-example}

In the following example the parameter, the group $Z_\rho$ and the
supertrace of Proposition~\ref{fl:prop:puncture-exact-trace} are
computed by hand. The rest of the construction is not explicit: the
automorphic function is obtained from these data by the results of
Sections~\ref{fl:sec:geometrization}--\ref{fl:sec:exceptional-assembly}.

Take \(F=\mathbb F_5(t)\), \(G=\mathrm{SL}_2\), and
\(\widehat G=\mathrm{PGL}_2(k)\), with \(\ell\ne5\).
The splitting field of \(z^3-z-t\) has geometric and arithmetic
Galois group \(S_3\). To see this directly, the map
\(t=x^3-x\) of projective lines has separable degree three, so
the cubic is geometrically irreducible. Its discriminant
\(4-27t^2=4-2t^2\) has two simple zeros and is not a square.
The geometric Galois group is therefore \(S_3\). The arithmetic
group lies between it and \(S_3\), so it is \(S_3\) as well, and
the splitting field has constant field \(\mathbb F_5\).

Use the projective images of
\[
 r=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},
 \qquad s=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
They satisfy \(r^3=s^2=1\) and \(srs=r^{-1}\), and give the
parameter
\(\sigma:\Gamma_F\twoheadrightarrow S_3\hookrightarrow
\mathrm{PGL}_2(k)\).
Its ramification has order two at \(t^2=2\) and order three at
infinity, hence is tame at five. Its centralizer is
\begin{equation}\label{fl:eq:rank-one-centralizer}
 Z_\sigma=\{1,c\},\qquad
 c=\left[\begin{pmatrix}1&-2\\2&-1\end{pmatrix}\right].
\end{equation}
Indeed, \(c^2=[-3I]=1\); it commutes with \(r\) and commutes
projectively with \(s\). Conversely, diagonalizing \(r\) gives
its torus centralizer, on which \(s\) acts by inversion. The
fixed subgroup is \(\mu_2\). Thus \(\sigma\) is elliptic,
although its centralizer is not trivial.

The point \(t=0\) has identity Frobenius, since the cubic splits
there as \(z(z-1)(z+1)\). In Section~\ref{rw:sec:example-curve} the
divisor $D_{\rm aux}$ is taken to be one rational point of the
auxiliary component above \(t=0\). So $d_{\rm aux}=1$, and the
Frobenius element at the puncture is $g_D=1$. It is also shown
there that the geometric monodromy group of the local system $\rho$
on the smooth curve is \(S_3\); hence
\(Z_\rho=\Pi_\rho=\mu_2\), by \eqref{fl:eq:rank-one-centralizer}.
For any representation \(V\) of this group, the mutually inverse
maps
\[
 V\longrightarrow (k[\mu_2]\otimes V)^{\mu_2},
 \quad v\longmapsto e_1\otimes v+e_c\otimes cv,
 \qquad
 e_1\otimes v_1+e_c\otimes v_c\longmapsto v_1
\]
commute with Frobenius; this is step~1 of the proof of
Proposition~\ref{fl:prop:puncture-exact-trace}. Therefore the
cohomology of \(\Gamma(\mathfrak F_\rho,P_{\mathrm{reg}})\) is the
exterior algebra $\Lambda$ of that proof, with its grading. Here
$\mathsf B_\rho$ is the conormal space \(\mathfrak{pgl}_2^*\) at
the one puncture, which has dimension three. The arithmetic
operator of step~3 of that proof, which is defined by transport,
acts by \(5\,\id\) on $\mathsf B_\rho$, in degree \(-1\), because
\(q=5\), $d_{\rm aux}=1$ and \(g_D=1\). Its supertrace is
\begin{equation}\label{fl:eq:rank-one-nonzero-trace}
 1-3\cdot5+3\cdot25-125=(1-5)^3=-64.
\end{equation}
The geometric operator is its inverse, with supertrace
\((1-5^{-1})^3=64/125\). Both numbers are nonzero in the
coefficient field.

In the later sections this number is transported to the automorphic
side. By Proposition~\ref{fl:lem:vacuum-microstalk-comparison} and
Lemma~\ref{fl:lem:scalar-coefficient-covariance}, the supertrace of
geometric Frobenius on the vanishing cycles studied in
Section~\ref{fl:sec:conservation} is \(64c/125\), where the scalar
\(c\in k^\times\) accounts for the comparison of the two Frobenius
structures and for the graded line in that lemma. The scalar is not
determined, and it need not be: the supertrace is not zero.
Proposition~\ref{fl:prop:composite-trace-nonzero} then gives a
bundle on the special fibre of $C_0$, defined over $\mathbb F_5$,
at which the Frobenius supertrace of the sheaf is not zero.

There is also an elementary check on the \emph{parameter}.
At \(t=0,1,2\) the cubic has respectively three, one and no
roots in \(\mathbb F_5\). Its Frobenius classes have orders
one, two and three. The adjoint traces are respectively
\(3,-1,0\). These are predicted Hecke eigenvalues of any
realization of \(\sigma\), not computed values of
\(\varphi_\sigma\).

For this parameter automorphy can also be proved directly. The
matrices $r$ and $s$ define a linear representation of $S_3$ of
dimension two, which is irreducible: $r$ has two distinct
eigenspaces, and $s$ exchanges them. Its determinant has finite
order, so by the theorem of L.~Lafforgue it is the parameter of a
cuspidal representation of $\mathrm{GL}_2$. Take a cusp form in
the corresponding summand and translate it on the right so that
its value at the identity is not zero. Its restriction to
$\mathrm{SL}_2(\mathbb A_F)$ is a nonzero cusp form, and it lies
in the summand of $\sigma$ by
\cite[Proposition~12.5 and Remark~12.13]{VLa18}. This summand, at
a finite level, contains a joint eigenvector of the excursion
operators.

\section{A smooth proper curve in characteristic zero carrying the parameter}
\label{fl:sec:geometrization}

This section constructs the data of
Setup~\ref{rw:setup:auxiliary-curve} from the given parameter
$\sigma$: a smooth proper curve in characteristic zero with an
unramified local system $\rho$, related to $(X,\sigma)$ by
specialization. The parameter $\sigma$ lives on an open subset of
$X$ in characteristic $p$ and may be wildly ramified there. The
construction has four steps.
\begin{enumerate}
\item \emph{Lifting} (Theorem~\ref{fl:thm:marked-lifting}). Lift
$X$ to a curve $\mathcal X$ over a ring of Witt vectors, and lift
$\sigma$, with its whole compact image, to a representation of the
fundamental group of the complement of a divisor
$D\subset\mathcal X$. The divisor must not depend on the finite
quotient of the image under consideration, and this is where
$p\nmid|W_G|$ is used: it makes the images of wild inertia finite
abelian with a tame action on them.
\item \emph{A second component}
(Lemma~\ref{fl:lem:weillocal-reversal} and
Proposition~\ref{fl:prop:geometrization-theta}). Construct a cyclic
cover $C_2\to\mathcal X$ of degree $d$ branched along $D$, and
glue it to $\mathcal X$ along $D$. The degree is chosen so that the
pullback of the local system to $C_2$ has inertia inverse to that
of the original one, up to conjugation by elements commuting with
Frobenius.
\item \emph{Smoothing}
(Proposition~\ref{fl:prop:geometrization-theta}). The
curve $C_0=\mathcal X\cup_DC_2$, which has two components, is
Gorenstein and is nodal on the fibre of characteristic zero,
deforms to a smooth proper curve over
$R_0[[\varepsilon]]$, with a square root of its dualizing line.
\item \emph{Extending the local system}
(Proposition~\ref{fl:lem:balanced-parameter-tower} and
Proposition~\ref{fl:prop:geometrized-parameter}). Because the
inertia on the two branches at each node of the intermediate fibre,
in characteristic zero, is inverse, the local
system extends over the smoothing, and on the smooth fibre it is
unramified. The ramification of $\sigma$ has been traded for
genus; the parameter itself is still present on the component
$\mathcal X$ of the special fibre.
\end{enumerate}

Throughout this section $p\nmid|W_G|$; recall that the Weyl groups
of $G$ and $\widehat G$ have the same order. We put
$Q=\operatorname{im}(\sigma)$, a compact group, and choose a
finite extension $E$ of $\mathbb Q_\ell$ and a lattice stable
under $Q$ as in
Lemma~\xref{I}{fl:lem:arithmetic-finite-coefficients}.

\subsection{Lifting the compact representation on one open}
\label{fl:sec:marked-parameter-lifting}

\begin{theorem}[Lifting a parameter with its ramification]
\label{fl:thm:marked-lifting}
Let $X/\mathbb F_q$ be smooth, projective and geometrically connected,
let $U=X-\Sigma$ for a finite set $\Sigma$, and let
$\sigma:\pi_1(U)\to H(k)$ be continuous, where $H$ is connected
semisimple and $p\nmid|W_H|$. Fix a smooth projective lift
$\mathcal X$ of $X$ over $W(\mathbb F_q)$. After a finite totally
ramified extension $R_0/W(\mathbb F_q)$ there is a divisor
$D\subset\mathcal X_{R_0}$, finite and flat over $R_0$, whose
special fibre has support $\Sigma$, and a continuous
representation
\[
 \sigma^{\rm lift}:\pi_1(\mathcal X_{R_0}-D)\longrightarrow Q
\]
restricting to $\sigma$ on the special fibre. Its image is $Q$, and
the image of the geometric fundamental group of the generic fibre
contains the image under $\sigma$ of the geometric fundamental
group of $U$. The same divisor $D$ serves for all finite quotients
of $Q$: the lift is constructed as a compatible system of torsors
under these quotients on $\mathcal X_{R_0}-D$, with base points
compatible with those of $\sigma$ and with the action of
Frobenius.
\end{theorem}

The point of the theorem is that $D$ does not depend on the finite
quotient. If each finite quotient were lifted separately, the
branch loci could grow without bound. In the proof one first lifts
the tame quotient of the representation, with ramification only
along the lift of $\Sigma$, and then corrects the lift by a cocycle
with values in
a fixed finite group, which accounts for all further ramification.

\begin{lemma}[Pro-$p$ subgroups of the image]
\label{fl:lem:compact-finite-coefficients}
Every pro-$p$ subgroup of $Q$ is finite and abelian. If $P$ is a
normal pro-$p$ subgroup of a closed subgroup $Q_0$ of $Q$, the
image of the homomorphism $Q_0\to\operatorname{Aut}(P)$ given by
conjugation has order prime to $p$.
\end{lemma}

\begin{proof}
The group $Q$ has an open normal subgroup which is pro-$\ell$, a
congruence subgroup for the chosen lattice. A pro-$p$ subgroup
meets it trivially, so it embeds into the finite quotient and is a
finite $p$-group. A finite nilpotent subgroup of $H(k)$ normalizes
a maximal torus \cite[\S3.3, Theorem~3$''$]{Serre2007}. The image
of our $p$-group in the Weyl group of this torus is a $p$-group,
hence trivial since $p\nmid|W_H|$; so the group is contained in
the torus and is abelian.

For the second assertion let $S$ be a Sylow pro-$p$ subgroup of
$Q_0$. It contains the normal subgroup $P$, and it is abelian by
the first part, so it acts trivially on $P$. The image of $S$ in
the finite group $\operatorname{im}(Q_0\to\operatorname{Aut}(P))$
is a Sylow $p$-subgroup of this group, and it is trivial.
\end{proof}

The correction mentioned above is a cohomology class, and the
next lemma will be used to lift it from the special fibre. For a
complete discrete valuation ring $R$ with uniformizer $\pi$ and
residue field $\kappa_R$, write
\[
 A_R=R[[z]],\qquad K_R=\operatorname{Frac}(A_R),\qquad
 K_R^{\rm vert}=\operatorname{Frac}
 \widehat{(A_R)_{(\pi)}}.
\]
The field $K_R^{\rm vert}$ is the completion of $K_R$ along the
special fibre $\pi=0$ of $\operatorname{Spec}A_R$. It is a
complete discretely valued field with residue field
$\kappa_R((t))$, where $t$ is the image of $z$.

\begin{lemma}[Approximation of cohomology classes]
\label{fl:lem:local-cocycle-approximation}
Let $P$ be a finite abelian group killed by $p^n$, on which the
Galois group of $K_R$ acts through a finite quotient $\Delta$ of
order prime to $p$. Let $K'/K_R$ be the extension with group
$\Delta$. Suppose that $K'\otimes_{K_R}K_R^{\rm vert}$ is a field
and that $\mu_{p^n}\subset K_R$. Then the restriction map
\[
 H^1(K_R,P)\longrightarrow H^1(K_R^{\rm vert},P)
\]
is surjective.
\end{lemma}

\begin{proof}
Let $K'^{\rm vert}=K'\otimes_{K_R}K_R^{\rm vert}$. It is a complete
discretely valued field in which $K'$ is dense.

We first prove the surjectivity for $K'$ in place of $K_R$. Over
$K'$ the module $P$ is a sum of groups $\mathbb Z/p^h$ with
trivial action, and $\mu_{p^h}\subset K'$. By Kummer theory it is
enough to show that every $x\in(K'^{\rm vert})^\times$ is the
product of an element of $K'^\times$ and a $p^h$-th power. Choose
$y\in K'^\times$ with $v(x/y-1)>2v(p^h)$. By Hensel's lemma,
applied to the polynomial $X^{p^h}-x/y$ and its approximate root
$1$, the element $x/y$ is a $p^h$-th power.

Now let $\xi\in H^1(K_R^{\rm vert},P)$, and let
$\beta\in H^1(K',P)$ be a class whose restriction to
$K'^{\rm vert}$ is the restriction of $\xi$. Put $m=[K':K_R]$ and
choose an integer $m'$ with $mm'\equiv1\pmod{p^n}$. Since
$K'^{\rm vert}$ is a field, restriction to $K_R^{\rm vert}$
commutes with corestriction from $K'$, and the corestriction of
the restriction of $\xi$ is $m\xi$. So the class
$m'\operatorname{Cor}_{K'/K_R}\beta$ restricts to $m'm\xi=\xi$.
\end{proof}

\begin{lemma}[The local lift]
\label{fl:lem:finite-local-lift}
Let $\kappa$ be a finite field of characteristic $p$, let $Q_0$
be a closed subgroup of $Q$, and let
$\sigma_0:G_{\kappa((t))}\twoheadrightarrow Q_0$ be a continuous
surjection. Let $P$ be the image of the wild inertia group; it is
finite abelian, and the conjugation action of $Q_0$ on it factors
through a group of order prime to $p$, by
Lemma~\ref{fl:lem:compact-finite-coefficients}. Let $p^nP=0$ and
$R=W(\kappa)[\zeta_{p^n}]$. Then there are a divisor
$D^{\rm hor}\subset\operatorname{Spec}R[[z]]$, finite and flat
over $R$ and containing $z=0$, and a continuous homomorphism
\[
 \widetilde\sigma_0:
 \pi_1\bigl(\operatorname{Spec}R[[z]]-D^{\rm hor}\bigr)
 \longrightarrow Q_0
\]
whose composite with
$G_{K_R^{\rm vert}}\to
\pi_1(\operatorname{Spec}R[[z]]-D^{\rm hor})$ is the composite of
$\sigma_0$ with $G_{K_R^{\rm vert}}\to G_{\kappa((t))}$. The
equality is one of homomorphisms for compatible base points, and
not only up to conjugation. The divisor $D^{\rm hor}$ serves for
every finite quotient of $Q_0$.
\end{lemma}

\begin{proof}
In step~1 we choose a splitting over the tame quotient, and in
step~2 we lift the homomorphism so obtained to characteristic
zero, by means of the standard tame coverings. Its difference with
$\sigma_0$ is a cocycle with values in the finite group $P$, which
is lifted by Lemma~\ref{fl:lem:local-cocycle-approximation}.
Step~3 is bookkeeping: it shows that the ramification of the
result is contained in one divisor.

\step{1}{splitting off the tame part} Let
$\mathbb T=\widehat{\mathbb Z}^{(p')}(1)\rtimes G_\kappa$ be the
tame quotient of $G_{\kappa((t))}$. Since $P$ is the image of
wild inertia, $\sigma_0$ induces
$\bar\sigma_0:\mathbb T\to Q_0/P$. Consider the pullback by
$\bar\sigma_0$ of the extension
\[
 1\to P\to Q_0\to Q_0/P\to1 .
\]
It is an extension of $\mathbb T$ by the finite abelian $p$-group
$P$, and we claim that it splits. Extensions of profinite groups
with finite kernel have continuous sections, so they are
classified by continuous cohomology, and it suffices to show that
$H^2(\mathbb T,P)=0$. The tame inertia group
$\widehat{\mathbb Z}^{(p')}(1)$ has order prime to $p$, so it has
no cohomology in positive degrees with coefficients in $P$. By
the Hochschild--Serre spectral sequence $H^2(\mathbb T,P)$ is
then $H^2$ of $G_\kappa$ with coefficients in a finite module,
which is zero because $G_\kappa\simeq\widehat{\mathbb Z}$. A
splitting is a continuous homomorphism
\[
 \eta:\mathbb T\longrightarrow Q_0
\]
whose composite with $Q_0\to Q_0/P$ is $\bar\sigma_0$.

\step{2}{the correction} The unramified extensions of $R$ and the
coverings obtained by adjoining $z^{1/m}$, for $m$ prime to $p$,
define a homomorphism
\[
 \tau:\pi_1(\operatorname{Spec}R[[z]][1/z])\longrightarrow
       \mathbb T .
\]
The reductions of these coverings are the unramified and the
tamely ramified coverings of $\kappa((t))$, so the restriction of
$\tau$ to $G_{K_R^{\rm vert}}$ is the composite of
$G_{K_R^{\rm vert}}\to G_{\kappa((t))}$ with the tame quotient
map. We regard $\sigma_0$ as a homomorphism on
$G_{K_R^{\rm vert}}$ in the same way. Then $\sigma_0$ and
$\eta\tau$ have the same image in $Q_0/P$, and
\[
 \mathsf c_{\rm vert}(\gamma)=
 \sigma_0(\gamma)\,(\eta\tau(\gamma))^{-1}\in P
\]
is a continuous $1$-cocycle on $G_{K_R^{\rm vert}}$ for the
action of this group on $P$ by conjugation through $\eta\tau$.
This action is defined on $G_{K_R}$, and it factors through a
finite quotient $\Delta$ of order prime to $p$. The corresponding
extension of $K_R$ remains a field after tensoring with
$K_R^{\rm vert}$, because the restriction of $\tau$ to
$G_{K_R^{\rm vert}}$ is still surjective. So
Lemma~\ref{fl:lem:local-cocycle-approximation} applies: the class
of $\mathsf c_{\rm vert}$ is the restriction of a class in
$H^1(K_R,P)$. Let $\mathsf c$ be a cocycle in this class. Its
restriction differs from $\mathsf c_{\rm vert}$ by the coboundary
of an element of $P$, and after changing $\mathsf c$ by the same
coboundary the restriction of $\mathsf c$ is equal to
$\mathsf c_{\rm vert}$. The cocycle relation says that
\[
 \widetilde\sigma_0(\gamma)
   =\mathsf c(\gamma)\,\eta\tau(\gamma)
\]
is a homomorphism on $G_{K_R}$, and its restriction to
$G_{K_R^{\rm vert}}$ is $\sigma_0$.

\step{3}{the divisor} The homomorphism $\widetilde\sigma_0$ is
determined by $\tau$, which is unramified outside $z=0$, and by
the homomorphism
\[
 G_{K_R}\longrightarrow P\rtimes\Delta
\]
with components $\mathsf c$ and the action on $P$, which has
finite image. Let $B$ be the normalization of $R[[z]]$ in the
finite \'etale algebra over $K_R$ defined by the latter. It is a
finite $R[[z]]$-module since $R[[z]]$ is excellent, and it is
free: a normal ring of dimension two is Cohen--Macaulay, and a
finite Cohen--Macaulay module of maximal dimension over a regular
local ring is free by the formula of Auslander and Buchsbaum. Let
$\delta$ be the discriminant of a basis of $B$. After completion
along $\pi=0$ the algebra is the one defined by
$\mathsf c_{\rm vert}$ and the action, which come from
$G_{\kappa((t))}$; so $B$ is unramified at the prime $(\pi)$ and
$\delta\notin(\pi)$. By the Weierstrass preparation theorem
$z\delta$ is the product of a unit and a distinguished polynomial
in $z$. Hence
\[
 D^{\rm hor}=V(z\delta)
\]
is finite and flat over $R$, and its special fibre is supported
at $t=0$.

The algebra $B$ is \'etale outside $V(\delta)$, and the coverings
which define $\tau$ are \'etale outside $z=0$. So
$\widetilde\sigma_0$ factors through
$\pi_1(\operatorname{Spec}R[[z]]-D^{\rm hor})$. For a finite
quotient of $Q_0$ we compose $\widetilde\sigma_0$ with the
quotient map. No new discriminant and no new branch point occurs,
and this is the uniformity asserted in the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:marked-lifting}]
Step~1 lifts the curve. Steps~2 to~4 glue the local lifts of
Lemma~\ref{fl:lem:finite-local-lift} to the unique lift over the
part of the curve where $\sigma$ is unramified; this is an
application of formal patching, and the only point to watch is
that the divisor is constructed before a finite quotient of $Q$
is chosen. Step~5 proves the statement on the geometric
fundamental group, which is used in
Proposition~\ref{fl:prop:geometrized-parameter}.

\step{1}{the curve} The obstruction to lifting a smooth curve to
the next infinitesimal thickening lies in $H^2(X,T_X)$, and the
obstruction to lifting an ample line bundle lies in
$H^2(X,\mathcal O_X)$; both groups vanish. So there is a formal
lift with an ample line bundle, and it is algebraic by
\cite[III$_1$, Theorem~5.4.5]{EGAIII}. The locus where the lift
is not smooth is closed and proper over the base and does not
meet the special fibre, so it is empty.

\step{2}{the divisor} Let $p^n$ kill the images of the wild
inertia groups at the points of $\Sigma$, and let
$R_0=W(\mathbb F_q)[\zeta_{p^n}]$. At each point of $\Sigma$ the
completed local ring of $\mathcal X_{R_0}$ is of the form
$R[[z]]$ as in Lemma~\ref{fl:lem:finite-local-lift}, and that
lemma gives a divisor $V(z\delta)$ and a lift of the restriction
of $\sigma$. On the formal completion of $\mathcal X_{R_0}$ along
$U$, finite \'etale coverings of $U$ lift uniquely. On the
completed punctured discs around the points of $\Sigma$ the two
constructions agree, with their base points: finite \'etale
coverings of such a punctured disc correspond to those of its
special fibre $\operatorname{Spec}\kappa((t))$, and both
constructions restrict to the given covering there.

The patching theorem for formal schemes
\cite[Theorem~3.4]{Pries2000} is an equivalence between coherent
modules on $\mathcal X_{R_0}$ and compatible systems of modules
on the formal completion along $U$ and on the discs. We apply it
first to the ideals $(z\delta)$ on the discs and the unit ideal
on the formal completion along $U$. The result is an invertible
ideal of $\mathcal X_{R_0}$ whose quotient is flat over $R_0$ and
has finite support in the special fibre. The divisor $D$ which it
defines is proper and quasi-finite over $R_0$, hence finite.

\step{3}{the torsors} Let $\Delta$ be a finite quotient of $Q$.
Patching the normalizations $B$ on the discs with the \'etale
algebra on the formal completion along $U$ we obtain a finite
flat algebra $\mathcal B_\Delta$ on $\mathcal X_{R_0}$ with an
action of $\Delta$. We claim that it is a $\Delta$-torsor outside
$D$. Let $\mathcal I_D$ be the ideal of $D$. On each disc some
power of $\mathcal I_D$ annihilates the module of relative
differentials of $\mathcal B_\Delta$ and the kernel and cokernel
of the map
\[
 \mathcal B_\Delta\otimes\mathcal B_\Delta
 \longrightarrow\prod_{a\in\Delta}\mathcal B_\Delta,
 \qquad b\otimes b'\longmapsto(b\cdot a(b'))_a ,
\]
since the algebra is a torsor outside $V(z\delta)$. On the formal
completion along $U$ these modules are zero. There are finitely
many discs, so one power of $\mathcal I_D$ annihilates the three
modules on all the pieces, and since patching is faithful the
same holds on $\mathcal X_{R_0}$. So the modules vanish outside
$D$, which is the claim.

\step{4}{compatibility} The divisor $D$ was constructed before
$\Delta$ was chosen. For a surjection $\Delta'\to\Delta$ of
finite quotients of $Q$, the maps between the algebras on the
discs and on the formal completion along $U$ agree on the
punctured discs, by the uniqueness of the lift of an \'etale
covering with base point. Since patching is fully faithful they
define a map $\mathcal B_\Delta\to\mathcal B_{\Delta'}$, and the
maps for three quotients are compatible. The same argument
applies to the actions of the groups, to the base points and to
the descent data for Frobenius. The compatible system of torsors
is a continuous homomorphism
\[
 \pi_1(\mathcal X_{R_0}-D)\longrightarrow
     \varprojlim_\Delta\Delta=Q .
\]
Its restriction to the special fibre is $\sigma$, which is
surjective; so its image is $Q$. If $\Sigma=\varnothing$ there
are no discs, $D=\varnothing$, and the argument reduces to the
lifting of \'etale coverings of a proper scheme.

\step{5}{the geometric image} It suffices to prove the assertion
in each finite quotient $\Delta$. Let $\mathcal Y$ be the
$\Delta$-torsor over $\mathcal X_{R_0}-D$. It is connected: a
connected component is finite \'etale over the connected base,
hence surjective, so it meets the special fibre of $\mathcal Y$,
which is connected because $\sigma$ maps onto $\Delta$. Let
$L=\operatorname{Frac}R_0$ and let $L'$ be the algebraic closure
of $L$ in the function field of $\mathcal Y$. The Galois group of
$L'/L$ is the quotient of $\Delta$ by the image of the geometric
fundamental group of the generic fibre.

We claim that $L'/L$ is unramified. A closed point of the special
fibre of $\mathcal Y$ lifts, since $\mathcal Y$ is smooth over
$R_0$, to a point with values in a finite unramified extension
$R_1$ of $R_0$. The elements of $L'$ integral over $R_0$ are
regular functions on the normal scheme $\mathcal Y$, and
evaluation at this point embeds $L'$ into
$\operatorname{Frac}R_1$.

Let $R'$ be the ring of integers of $L'$. The corresponding
quotient cover is
$(\mathcal X_{R_0}-D)\times_{R_0}\operatorname{Spec}R'$:
the evaluation argument gives the map to $\operatorname{Spec}R'$,
and the two finite \'etale covers agree on the generic fibre.
On the special fibre this is a constant-field cover, so the
geometric fundamental group of $U$ acts trivially on it. So the
image of this group in $\Delta$ is contained in the image of the
geometric fundamental group of the generic fibre.
\end{proof}

The divisor $D$ is flat over $R_0$, so it is the closure of its
generic fibre. In the sequel we replace $D$ by the closure of the
reduced generic fibre; this does not change the complement, and
the generic fibre of $D$ is now reduced. We are also free to
enlarge $D$ by divisors, finite and flat over $R_0$, along which
$\sigma^{\rm lift}$ is unramified.

\paragraph{Fibres at tangential base points.}
Let $x$ be a point of $D(\overline L)$ and $z$ a local coordinate
of $\mathcal X_{\overline L}$ at $x$. A finite \'etale covering of
$\mathcal X_{\overline L}-D$ whose inertia at $x$ has order
dividing $n$ becomes unramified at $x$ after the substitution
$z=\zeta^n$: the normalization of its pullback is finite \'etale
over the disc with coordinate $\zeta$. Its fibre at $\zeta=0$ does
not depend on $n$, up to canonical isomorphism, and is called the
fibre at the tangential base point defined by $z$. The group
$\mu_n$ of the substitutions $\zeta\mapsto\theta\zeta$ acts on it,
and this is the action of inertia. If $z'=za$ with $a(x)=1$, the
series $a^{1/n}$ with constant term one identify the fibres for
$z$ and for $z'$, compatibly with $n$; so the fibre depends only
on the tangent vector dual to $z$. If $a(x)=c\ne1$ an
identification requires a compatible system of roots of $c$.

Suppose that the tangent vector is defined over the residue field
of $x$; this field is fixed by $\phi^r$ if the orbit of $x$ under
$\phi$ has length $r$. Then $\phi^r$ acts on the fibre at the
tangential base point, and for a torsor under $Q$ this action is
given, in a frame of the fibre, by an element $g_x\in Q$. It
depends on the tangent vector: replacing $z$ by $cz$, with $c$ in
the residue field, multiplies $g_x$ by the image under the inertia
homomorphism of the Kummer class
$(\phi^r(c^{1/n})/c^{1/n})_n$ of $c$.

\begin{corollary}[Inertia and Frobenius at the boundary]
\label{fl:cor:boundary-return-relations}
Fix an algebraic closure $\overline L$ of $L$ and a lift $\phi$
of the arithmetic Frobenius to $\overline L$. Let $x$ be a point
of $D(\overline L)$ whose orbit under $\phi$ has length $r$. The
image under $\sigma^{\rm lift}$ of the inertia group at $x$ is
quasi-unipotent: it is of the form
\[
 \rho_x(\gamma)=s_x^{a(\gamma)}\exp(t_\ell(\gamma)N_x),
\]
with $s_x$ of finite order, $N_x$ nilpotent and commuting with
$s_x$, $t_\ell$ the $\ell$-adic tame character and $a$ a
character with values in $\mathbb Z/\operatorname{ord}(s_x)$. Every
element $g_x\in Q$ by which $\phi^r$ acts on the fibre at a
tangential base point at $x$ satisfies
\[
 g_xs_x g_x^{-1}=s_x^c,\quad(c,\operatorname{ord}s_x)=1,
 \qquad \operatorname{Ad}(g_x)N_x=q^rN_x.
\]
\end{corollary}

\begin{proof}
The inertia group at a point of a curve in characteristic zero
is $\widehat{\mathbb Z}(1)$, and $\phi^r$ acts on it through the
cyclotomic character. On the $\ell$-part this character has the
value $q^r$, because the roots of unity of order a power of
$\ell$ are unramified over $L$.

An open subgroup of the inertia group is mapped into a pro-$\ell$
congruence subgroup of $Q$, hence factors through
$\mathbb Z_\ell(1)$. Let $A$ be the image of a generator. Then
$g_xAg_x^{-1}=A^{q^r}$. So the map $\lambda\mapsto\lambda^{q^r}$
permutes the eigenvalues of $A$, in a faithful representation,
and every eigenvalue satisfies $\lambda^{q^{rm}}=\lambda$ for
some $m>0$. The eigenvalues are therefore roots of unity, a power
of $A$ is unipotent, and the image of inertia is quasi-unipotent.
The relation for $N_x$ is the logarithm of
$g_xAg_x^{-1}=A^{q^r}$ for this power, and the relation for $s_x$
follows from the action of $\phi^r$ on the finite quotient of the
inertia group, where the cyclotomic character has a value $c$
prime to the order. All the coverings are defined over $R_0$, so
these relations are compatible with the descent data for
Frobenius.
\end{proof}

\subsection{Reversing inertia without changing Frobenius}

Two punctured curves with local systems can be glued at a node
only if the inertia at the two branches is inverse to each other.
The pullback to a cyclic covering of degree $d$ branched at the
point raises the inertia to the power $d$. The next lemma chooses
$d$, together with the elements which will identify the fibres at
the nodes.

\begin{lemma}[Reversing inertia]
\label{fl:lem:weillocal-reversal}
Let $\rho_x$, $s_x$ and $N_x$ be as in
Corollary~\ref{fl:cor:boundary-return-relations}, for the
finitely many points $x$ of $D(\overline L)$, and let $r_x$ be the
length of the orbit of $x$ under $\phi$. There are an odd integer
$d>1$ prime to $p$, an integer $n\ge1$ and elements
$u_x\in\mathbb Z_\ell$, which depend only on $Q$, on the orders of
the $s_x$ and on the integers $r_x$, with the following property.
For every $x$ and every element $g_x\in Q$ by which $\phi^{r_x}$
acts on the fibre at a tangential base point at $x$, the element
\[
 P_x=(g_x^n)^{u_x}\quad\text{if }N_x\ne0,\qquad
 P_x=1\quad\text{if }N_x=0,
\]
of $Q$ is defined and satisfies
\[
 P_xg_x=g_xP_x,\qquad
 P_x\rho_x(\gamma)^{-d}P_x^{-1}=\rho_x(\gamma).
\]
If the tangential base points are permuted by $\phi$ on every
orbit, so are the elements $P_x$.
\end{lemma}

The point of this formulation is that $d$ is chosen before the
tangent vectors: the curve of the next subsection depends on $d$,
and the tangent vectors at its nodes are defined by its equation.

\begin{proof}
Let $Q_1$ be an open normal subgroup of $Q$ contained in a
congruence subgroup on which the $\ell$-adic logarithm and
exponential are defined and inverse to each other (level $\ell$
for odd $\ell$, level $4$ for $\ell=2$). Choose $n\ge1$ divisible
by the index of $Q_1$ in $Q$ and by the orders of the groups
$(\mathbb Z/\operatorname{ord}(s_x))^\times$. Let $g_x$ be as in
the statement and write $r=r_x$. Then $g_x^n\in Q_1$, so
$(g_x^n)^u$ is defined for $u\in\mathbb Z_\ell$; and $g_x^n$
commutes with $s_x$, because $g_xs_xg_x^{-1}=s_x^c$ and
$c^n\equiv1$ modulo the order of $s_x$. If $N_x\ne0$, the relation
$\operatorname{Ad}(g_x^n)N_x=q^{rn}N_x$ shows that $q^{rn}$ is
congruent to one modulo the level, and $\log(q^{rn})\ne0$ because
$q$ is not a root of unity.

Choose $d>1$ odd with $d\equiv-1$ modulo the orders of all the
$s_x$, modulo $p$, and modulo $\ell^m$, where $m\ge2$ is at least the
valuation of $\log(q^{r_xn})$ for every $x$ with $N_x\ne0$. Then
$d$ is prime to $p$, and
\[
 u_x=\frac{\log(-1/d)}{\log(q^{rn})}\in\mathbb Z_\ell .
\]
These choices involve only $Q$, the orders of the $s_x$ and the
integers $r_x$. The element $P_x=(g_x^n)^{u_x}$ commutes with
$g_x$ and with $s_x$, and
\[
 \operatorname{Ad}(P_x)N_x=(q^{rn})^{u_x}N_x=-\tfrac1dN_x .
\]
Therefore
\[
 P_x\rho_x(\gamma)^{-d}P_x^{-1}
 =s_x^{-da(\gamma)}\exp\bigl(-d\,t_\ell(\gamma)
        \cdot(-\tfrac1d)N_x\bigr)=\rho_x(\gamma),
\]
since $d\equiv-1$ modulo the order of $s_x$. If $N_x=0$ the same
congruence gives $\rho_x^{-d}=\rho_x$. Finally, if the tangential
base points are permuted by $\phi$, the elements $g_x$ at the
points of an orbit are transported by $\phi$, and so are the
$P_x$. After $r$ steps one returns to $g_xP_xg_x^{-1}=P_x$, so
this is consistent.
\end{proof}

\subsection{The curve and its square root of the dualizing line}

Let $\Omega_{\mathcal X}$ be the relative dualizing sheaf of
$\mathcal X$ over $R_0$, and let $d$ be the integer of
Lemma~\ref{fl:lem:weillocal-reversal}. Choose a sufficiently
ample line bundle $\mathcal A$ on $\mathcal X$ and put
\[
 \mathcal L=\Omega_{\mathcal X}\otimes \mathcal A^2,
 \qquad \kappa_1=\Omega_{\mathcal X}^{(d+1)/2}\otimes \mathcal A^d,
\]
so that $\kappa_1^2=\Omega_{\mathcal X}\otimes\mathcal L^d$. Let
$D_{\rm ur}$ be a nonempty divisor, finite \'etale over $R_0$ and
disjoint from the divisor of Theorem~\ref{fl:thm:marked-lifting}.
Such a divisor exists: take a closed point of the special fibre
outside that divisor; over the corresponding finite unramified
extension of $R_0$ it lifts to a section, by smoothness and
Hensel's lemma; the conjugates of this section have disjoint
special fibres, hence are disjoint, and their union is defined
over $R_0$. We
choose a section $s\in H^0(\mathcal X,\mathcal L^d)$ whose
divisor contains the divisor of the theorem and $D_{\rm ur}$, has
a simple zero along $D_{\rm ur}$ in every geometric fibre, and
has reduced generic fibre. From now on $D$ denotes the divisor of
$s$; the local system $\sigma^{\rm lift}$ is unramified at the
points which have been added.

Such a section exists if $\mathcal A$ is ample enough. Sections
of $\mathcal L^d$ vanishing on the old divisor correspond to
sections of a twist of $\mathcal L^d$, and by the vanishing
theorem of Serre one can prescribe the value of the latter along
$D_{\rm ur}$ and on the first infinitesimal neighbourhood of any
point. The sections over $R_0$ with a prescribed reduction are
Zariski dense in the space of sections over $L$, and those whose
divisor on the generic fibre is not reduced form a proper closed
subset, because the linear system separates tangent vectors. So
a section with the required properties exists over $R_0$ itself.

\begin{proposition}[The curve with two components and its smoothing]
\label{fl:prop:geometrization-theta}
In the total space of $\mathcal L$, with tautological coordinate $w$, set
\begin{equation}\label{fl:eq:integral-composite}
 C_2:\ w^d=s,
 \qquad C_0:\ w(w^d-s)=0.
\end{equation}
Let $\pi_0:C_0\to\mathcal X$ be the projection.
\begin{enumerate}
\item The curve $C_0$ is the union of the zero section
$\mathcal X$ and of $C_2$, glued along $D$. It is flat, projective
and Gorenstein over $R_0$, with geometrically reduced and
connected fibres, and its dualizing sheaf is
$\pi_0^*\kappa_1^2$. So $\pi_0^*\kappa_1$ is a theta
characteristic.
\item There is a flat projective family over
$R_0[[\varepsilon]]$ with fibre $C_0$ at $\varepsilon=0$, to which
the theta characteristic extends, and whose fibre over the
fraction field is smooth. Its dualizing sheaf has positive degree
on every component of every fibre.
\end{enumerate}
\end{proposition}

Over the generic fibre of $R_0$ the divisor $D$ is reduced and
its points are ordinary double points of $C_0$. Over the closed
fibre $D$ may be nonreduced, and then that fibre of $C_0$ is not
nodal: the local equation $w(w^3-z^2)=0$, in characteristic
greater than three, defines a reduced Gorenstein curve whose
singular point is not an ordinary double point. Nothing below uses
that the closed fibre is nodal; the properties used are those
of~(1). The calculations in the proof are made for the whole
family over $R_0$.

\begin{proof}
\step{1}{the curve $C_0$} The two equations are monic in $w$, so
$C_2$ and $C_0$ are finite and free over $\mathcal X$, of degrees
$d$ and $d+1$. They are Cartier divisors in the total space of
$\mathcal L$, which is smooth over $R_0$; so they are Gorenstein.
Let $h:C_2\to\mathcal X$ be the projection. The curve $C_2$ meets
the zero section in the divisor $D_2=(w=0)$ of $C_2$, which $h$
maps isomorphically onto $D$, and $h^*D=dD_2$. The equality of
ideals $(w)\cap(w^d-s)=(w(w^d-s))$ shows that $C_0$ is the
pushout of $\mathcal X$ and $C_2$ along $D$, and this remains
true after any base change. At a point of $D_{\rm ur}$ the
section $s$ is a uniformizer in every geometric fibre, so
$w^d-s$ is an Eisenstein polynomial and the geometric fibres of
$C_2$ are irreducible; they are reduced because $d$ is
invertible. Hence the fibres of $C_0$ are geometrically reduced
and connected.

\step{2}{the dualizing sheaf} The canonical bundle of the total
space of $\mathcal L$ is the pullback of
$\Omega_{\mathcal X}\otimes\mathcal L^{-1}$, and $C_0$ is the
divisor of a section of the pullback of $\mathcal L^{d+1}$. The
adjunction formula gives
\begin{equation}\label{fl:eq:composite-theta}
 \Omega_{C_0/R_0}\simeq
 \pi_0^*(\Omega_{\mathcal X}\otimes \mathcal L^d)
 =\pi_0^*\kappa_1^2.
\end{equation}
On the component $\mathcal X$ this is
$\Omega_{\mathcal X}(D)$. The derivative of $w(w^d-s)$ with
respect to $w$ is $-s$ on the component $w=0$ and $ds$ on the
component $w^d=s$. Write $\theta_1$ and $\theta_2$ for the resulting local
trivializations of the dualizing line, corresponding to the same
local frame of $\kappa_1^2$ on the two components. Then
\begin{equation}\label{fl:eq:theta-sign}
 \theta_2=(-1/d)\,c_h(h^*\theta_1),
\end{equation}
where $c_h$ is the isomorphism of the logarithmic
Riemann--Hurwitz formula. This is the condition that the residues
of the dualizing sheaf at the two branches of a node are
opposite. If the degree of $\mathcal A$ is large,
$\pi_0^*\kappa_1^2$ has positive degree on both components, and
the generic fibre has at least three nodes.

\step{3}{the smoothing} Since $\mathcal L^d\simeq\mathcal O(D)$
and $H^1(\mathcal X,\mathcal L)=0$, the restriction
$H^0(\mathcal X,\mathcal L^{d+1})\to
H^0(D,\mathcal L^{d+1}|_D)$ is surjective. The scheme $D$ is finite
over the local ring $R_0$, hence semilocal, so $\mathcal L|_D$ has
a frame $b_D$. We choose a section $t$ of $\mathcal L^{d+1}$ with
\begin{equation}\label{rw:eq:t-normalized}
 t|_D=-b_D^{\,d+1}.
\end{equation}
In particular $t$ is invertible on $D$. The normalization
\eqref{rw:eq:t-normalized} is used in
Section~\ref{rw:sec:extending-parameter}: it makes the tangent
vectors of the two branches at a node correspond to each other.
For
an integer $e>0$ let $\mathcal C$ be the curve over
$R_0[[\varepsilon]]$ with equation
\begin{equation}\label{fl:eq:explicit-smoothing}
 w(w^d-s)=\varepsilon^e t
\end{equation}
in the total space of $\mathcal L$, and $\pi:\mathcal C\to
\mathcal X$ the projection. As before it is finite and free over
$\mathcal X$, projective and Gorenstein, with
$\pi_*\mathcal O_{\mathcal C}=\bigoplus_{i=0}^d\mathcal L^{-i}$
and dualizing sheaf $(\pi^*\kappa_1)^2$. The first formula shows
that the fibres are connected, and the second that the dualizing
sheaf is positive on every component and that $\pi^*\kappa_1$
extends the theta characteristic. The locus of the base over
which the fibre is geometrically reduced is open
\cite[Tag~0C0E]{StacksProject}; it contains the closed point of
the local base, so it is the whole base.

It remains to see that the fibre over the fraction field of
$R_0[[\varepsilon]]$ is smooth. Let $Z\subset\mathcal C$ be the
closed subset where $\mathcal C$ is not smooth over
$R_0[[\varepsilon]]$. Consider the fibre of $\mathcal C$ over the
generic point of the divisor $\varepsilon=0$ of the base, which
is $C_0\otimes L$. Outside the nodes it is smooth. At a node, $w$
and $w^d-s$ are part of a system of local coordinates of the
total space of $\mathcal L$, because $s$ has a simple zero there,
and $t$ is a unit; so, in a local frame of $\mathcal L$, with
$x=w$ and $y=(w^d-s)/t$ the curve
$\mathcal C$ is given near the node by $xy=\varepsilon^e$, and
$Z$ is contained in $\varepsilon=0$ in a neighbourhood of the
node. Now suppose that $Z$ contains a point $z$ of the fibre over
the fraction field. The closure of $z$ is proper over the base
and maps onto it, so $z$ specializes to a point of $Z$ in
$C_0\otimes L$, necessarily a node. Every neighbourhood of this
node then contains the point $z$ of $Z$, at which
$\varepsilon\ne0$; this is a contradiction.
\end{proof}

\begin{remark}
The line bundle $\mathcal A$ is taken very positive for three
reasons: there must be a section $s$ with the prescribed divisor,
there must be a direction of smoothing, and the dualizing line of
$C_0$ must be positive on both components. The degree of
$\mathcal A$ plays no role afterwards.
\end{remark}

\subsection{Extending the parameter across the smoothing}
\label{rw:sec:extending-parameter}

On the component $\mathcal X$ of $C_0$ we have the local system
$\sigma^{\rm lift}$, and on $C_2-D_2$ we take its pullback by
$h$. We work over $\overline L$ and use, near each point of $D$, a
local frame $b$ of $\mathcal L$ which extends the frame $b_D$ of
\eqref{rw:eq:t-normalized}. In this frame $w$, $s$ and $t$ are
functions, $t=-1$ on $D$, and
\[
 x=w,\qquad y=(w^d-s)/t
\]
are the coordinates in which $\mathcal C$ is $xy=\varepsilon^e$
near the node. On the branch $\mathcal X$, where $w=0$, the
function $y=-s/t$ is a local coordinate; it is $s$ times a
function with value one at the node. On the branch $C_2$ the
function $x=w$ is a local coordinate, and
\begin{equation}\label{rw:eq:branch-coordinates}
 h^*(y|_{\mathcal X})=-w^d/t=x^d\,a(x),\qquad a(0)=1 .
\end{equation}
Another frame extending $b_D$ changes $x$ and $y$ by functions
with value one at the node. So the tangent vectors defined by $y$
on $\mathcal X$ and by $x$ on $C_2$ are well defined, and they are
permuted by $\phi$, since $b_D$ is defined over $R_0$. By
\eqref{rw:eq:branch-coordinates} the fibre of
$h^*\sigma^{\rm lift}$ at the tangential base point $x$ of $C_2$
is identified with the fibre of $\sigma^{\rm lift}$ at the
tangential base point $y$ of $\mathcal X$: one substitutes
$y^{1/n}=x^{d/n}a^{1/n}$, with the root of $a$ whose constant term
is one. This identification commutes with the action of
$\phi^{r}$, which is therefore given on both fibres by the same
element $g_x$ of $Q$; and it transforms the action of
$\theta\in\mu_n$ on the fibre for $C_2$ into that of $\theta^d$ on
the fibre for $\mathcal X$. So the inertia on the branch in $C_2$
is $\rho_x^d$. With a section $t$ whose value on $D$ is not
normalized, $a(0)$ would be a unit $c$ of the residue field, and
the two actions of $\phi^r$ would differ by the image under
$\rho_x$ of the Kummer class of $c$; this is the reason for
\eqref{rw:eq:t-normalized}.

From now on $g_x$ denotes the action of $\phi^r$ at these
tangential base points, and $P_x$ the element of
Lemma~\ref{fl:lem:weillocal-reversal} for this $g_x$. At a node
over a point $x$ of the old divisor we identify the fibres on the
two branches by $P_x$, and at a node over an added point by the
identity. The two branches of a node have opposite orientations,
so the condition for gluing is that $\rho_x$ on the first branch
corresponds to the inverse of $\rho_x^d$ on the second, and this
is the relation $P_x\rho_x^{-d}P_x^{-1}=\rho_x$. The relation
$P_xg_x=g_xP_x$ says that the identifications are compatible with
Frobenius.

Fix a compatible system of roots $\varepsilon^{1/m}$ of
$\varepsilon$, put
\[
 R_{\rm P}=\bigcup_m\overline L[[\varepsilon^{1/m}]],
\]
and extend $\phi$ to $R_{\rm P}$ by its action on the
coefficients, so that it fixes all the $\varepsilon^{1/m}$. The
fraction field of $R_{\rm P}$ is algebraically closed.

\begin{proposition}[Extension of the coverings to the smoothing]
\label{fl:lem:balanced-parameter-tower}
Let $\mathcal C$ be the family \eqref{fl:eq:explicit-smoothing},
considered over $\overline L[[\varepsilon]]$, and let $Q$ be a
profinite group with a countable basis of neighbourhoods of the
identity. Suppose given
\begin{itemize}
\item a continuous homomorphism to $Q$ of the fundamental group
of $\mathcal X_{\overline L}-D$, and on $C_2-D_2$ its pullback by
$h$;
\item for each node an element of $Q$ identifying the fibres of
the two branches at the tangential base points defined by $y$ and
by $x$, such that the inertia homomorphisms of the two branches
become inverse to each other;
\item an action of $\phi$ on these data, such that the
identification at each node is carried by $\phi$ to the
identification at its image.
\end{itemize}
Then these data define a continuous homomorphism to $Q$ of the
fundamental group of the smooth locus of
$\mathcal C\otimes R_{\rm P}$ over $R_{\rm P}$, and in particular
of its geometric generic fibre, which is smooth and proper. Its
image is contained in the closed subgroup generated by the image
of the given homomorphism and by the elements attached to the
nodes, and it contains the image of the given homomorphism. The
automorphism $\phi$ acts on the result, compatibly with all finite
quotients of $Q$ and with composition.
\end{proposition}

\begin{proof}
The construction is made for one finite quotient $\Delta$ of $Q$
at a time, and the coverings are then shown to be compatible. The
essential point is in step~2: the condition that the inertia on
the two branches of a node is inverse is what is needed for the
two coverings to glue to a finite \'etale covering of a stack
whose coarse space is the nodal curve. Choose a decreasing
sequence of open normal subgroups of $Q$ which is a basis of
neighbourhoods of the identity. (The group $Q$ to which the proposition
is applied has such a sequence because it is a compact subgroup of
$\operatorname{GL}_n(E)$.)

\step{1}{a stack of roots} Let $n$ be an integer divisible by $e$
and by the orders of the images in $\Delta$ of the inertia groups
at the points of $D$. Put
\[
 \tau_n=\varepsilon^{e/n},\qquad A_n=\overline L[[\tau_n]],
\]
so that $\tau_n^n=\varepsilon^e$. On the open subset $t\ne0$ of
$\mathcal C_{A_n}=\mathcal C\otimes A_n$, which contains the
nodes, $w$ is a section of the pullback of $\mathcal L$, the
quotient $y=(w^d-s)/t$ is a section of the pullback of
$\mathcal L^{-1}$, and $wy=\tau_n^n$. Let $\mathscr C_n$ be the
stack over this open subset whose objects are
\[
 \bigl(\mathcal M,\ \mathcal M^{\otimes n}\simeq\pi^*\mathcal L,\
   u\in\Gamma(\mathcal M),\ v\in\Gamma(\mathcal M^{-1})\bigr),
 \qquad u^n=w,\quad v^n=y,\quad uv=\tau_n,
\]
with $\mathcal M$ a line bundle. Where $w$ is invertible, $u$
trivializes $\mathcal M$, and the object is unique and has no
automorphisms; the same holds where $y$ is invertible. So
$\mathscr C_n$ is isomorphic to $\mathcal C_{A_n}$ outside the
nodes of the closed fibre, and we glue it with the complement of
these nodes in $\mathcal C_{A_n}$ to obtain a stack over
$\mathcal C_{A_n}$, still denoted $\mathscr C_n$. In a local frame
of $\mathcal L$ near a node it is the quotient
\begin{equation}\label{rw:eq:node-chart}
 [\{uv=\tau_n\}/\mu_n],\qquad x=u^n,\quad y=v^n,
 \quad \theta(u,v)=(\theta u,\theta^{-1}v).
\end{equation}
Thus $\mathscr C_n$ is a Deligne--Mumford stack, proper over
$A_n$, with coarse space $\mathcal C_{A_n}$. It is regular, since
the chart $uv=\tau_n$ is and $\mathcal C_{A_n}$ is smooth over
$A_n$ outside the nodes. It coincides with $\mathcal C_{A_n}$ over
the locus where $\mathcal C_{A_n}$ is smooth over $A_n$, in
particular over the generic fibre. The closed
fibre $\mathscr C_{n,0}$ has the chart $[\{uv=0\}/\mu_n]$ at each
node. Its normalization is the union of the stack of $n$-th roots
of $\mathcal X_{\overline L}$ along $D$, with $v^n=y$, and of that
of $C_{2,\overline L}$ along $D_2$, with $u^n=x$; and
$\mathscr C_{n,0}$ is obtained by gluing them along the residual
gerbes $B\mu_n$ of the nodes.

If $n'=mn$, then $\tau_n=\tau_{n'}^m$, and
$(\mathcal M',u',v')\mapsto(\mathcal M'^{\otimes m},u'^m,v'^m)$
defines a morphism
$\mathscr C_{n'}\to\mathscr C_n\otimes_{A_n}A_{n'}$, which is the
identity over the smooth locus. The automorphism $\phi$ acts on
all these stacks and morphisms, because it fixes the $\tau_n$ and
$\mathcal L$, $s$ and $t$ are defined over $R_0$.

\step{2}{a covering of the closed fibre} The given torsor under
$\Delta$ on $\mathcal X_{\overline L}-D$ extends uniquely to a
finite \'etale torsor on the stack of $n$-th roots of
$\mathcal X_{\overline L}$ along $D$: in the chart with coordinate
$v$ the normalization of its pullback is finite \'etale, because
$n$ is divisible by the order of inertia, and the group $\mu_n$
acts on it. Its restriction to the residual gerbe at a node is the
fibre at the tangential base point defined by $y$, with the action
of $\mu_n$; by \eqref{rw:eq:node-chart} an element $\theta$ acts
by $\rho_x(\theta)^{-1}$. In the same way the pullback by $h$
extends to the stack of roots of $C_{2,\overline L}$, and its
restriction to the gerbe is the fibre at the tangential base point
defined by $x$, which has been identified with the previous one;
on it $\theta$ acts by $\rho_x(\theta)^d$. The element of $Q$
attached to the node, taken in $\Delta$, is an isomorphism between
these two fibres, and the hypothesis that it makes the inertia
homomorphisms inverse to each other says that it commutes with
the two actions of $\mu_n$. So it is an isomorphism between the
restrictions of the two torsors to the gerbe $B\mu_n$.

Locally for the \'etale topology, a finite \'etale covering of the
chart $[\{uv=0\}/\mu_n]$ is the same as finite \'etale coverings
of the two branches, with actions of $\mu_n$, and an equivariant
isomorphism between their fibres at the origin. Indeed the ring of
$uv=0$ is the fibre product of the rings of the two branches over
the residue field of the origin; finite projective modules over a
fibre product of rings along a surjection are obtained by patching
(\cite[\S2]{Milnor1971}, \cite[Tag~0D2J]{StacksProject}); and a
finite locally free algebra over
this ring is \'etale if it is \'etale over both branches. Hence
the two torsors and the isomorphisms at the nodes define a finite
\'etale torsor $\mathcal Y_{\Delta,0}$ under $\Delta$ on
$\mathscr C_{n,0}$, whose restrictions to the two components are
the given ones. The element attached to the node is part of the
construction, so the torsor comes with its identification of
fibres, and not only up to isomorphism.

\step{3}{extension to the family} The stack $\mathscr C_n$ is
proper over the complete local ring $A_n$. Therefore restriction
to the closed fibre is an equivalence between the categories of
finite \'etale coverings of $\mathscr C_n$ and of
$\mathscr C_{n,0}$. Indeed, a finite \'etale covering extends
uniquely over each infinitesimal neighbourhood of the closed
fibre, with its morphisms. The resulting compatible system of
coherent sheaves is algebraic by the existence theorem of
Grothendieck for proper stacks \cite[Theorem~1.4]{Olsson2005}. The
theorem gives an equivalence of categories of coherent sheaves
which is compatible with tensor products, so the multiplication of
the algebras, the action of the group and the morphisms between
coverings are algebraic as well. The algebra obtained is \'etale
over a neighbourhood of the closed fibre, and the closed subset
where it is not \'etale has a closed image in
$\operatorname{Spec}A_n$ which does not contain the closed point;
so it is empty. Let $\mathcal Y_\Delta$ be the torsor on
$\mathscr C_n$ which extends $\mathcal Y_{\Delta,0}$. Over the
smooth locus of $\mathcal C_{A_n}$ it is a finite \'etale torsor
on a scheme.

\step{4}{the maps between the coverings} Let $\Delta'\to\Delta$ be
two quotients of the sequence, with integers $n'=mn$. On the
closed fibre of $\mathscr C_{n'}$ the torsor under $\Delta$
induced from $\mathcal Y_{\Delta',0}$ and the pullback of
$\mathcal Y_{\Delta,0}$ are the same: they agree on the two
components, the fibres at the tangential base points formed with
$n$ and with $n'$ are identified canonically, and at each node
both torsors are glued by the image of the same element of $Q$.
Since restriction to the closed fibre is fully faithful, this
isomorphism extends uniquely to $\mathscr C_{n'}$. For three
quotients, the composite of two of these isomorphisms and the
third have the same restriction to the closed fibre, so they are
equal. On the smooth locus the morphisms
$\mathscr C_{n'}\to\mathscr C_n$ are the identity. So the torsors
$\mathcal Y_\Delta$, pulled back to $R_{\rm P}$, form an inverse
system of finite \'etale torsors on the smooth locus of
$\mathcal C\otimes R_{\rm P}$. This is the continuous homomorphism
to $Q$.

\step{5}{the action of $\phi$} On the closed fibre the action of
$\phi$ on the data is a system of isomorphisms
$\Phi_\Delta:\phi^*\mathcal Y_{\Delta,0}\simeq
\mathcal Y_{\Delta,0}$ compatible with the maps of step~4. On the
two components they are the given ones, and they are compatible
with the gluing because the identification at each node is carried
by $\phi$ to the identification at its image. By the equivalence
of step~3, $\Phi_\Delta$ and its inverse extend to $\mathscr C_n$,
the extensions are inverse to each other and compatible with the
maps of step~4, and the extensions of the powers of $\phi$ are the
powers of the extension. The action of $\phi$ itself is
extended, and not only that of the power which fixes a given node.
This is possible because $\phi$ fixes $\tau_n$.

\step{6}{the image} All the data have values in the closed
subgroup of $Q$ generated by the image of the given homomorphism
and the elements attached to the nodes, so the homomorphism
constructed has values in it.

For the lower bound, fix $\Delta$ and let $\mathcal Y'$ be a
connected component of $\mathcal Y_\Delta$. Since $\mathcal Y'$ is
proper over $A_n$, its closed fibre is connected: the idempotents
of the closed fibre lift. The stack $\mathcal Y'$ is regular and
connected, hence integral. Its closed fibre is a finite \'etale
covering of the connected stack $\mathscr C_{n,0}$, so it has a
point over the smooth locus of $\mathcal C_{A_n}$; as
$\mathcal Y'$ is smooth over $A_n$ at this point, the point lifts
to a section of $\mathcal Y'$ over $A_n$. The ring of global
functions of $\mathcal Y'$ is a domain, finite over $A_n$, and the
section defines a homomorphism from it to $A_n$ which is the
identity on $A_n$. The kernel of this homomorphism is a prime
ideal which meets $A_n$ in zero, hence is zero. So the ring of
global functions of $\mathcal Y'$ is $A_n$, and the generic fibre
of $\mathcal Y'$ is geometrically connected. The same holds after
replacing $n$ by a multiple. So the connected components of the
torsor on the geometric generic fibre correspond to those of
$\mathcal Y_{\Delta,0}$.

Now the restriction of $\mathcal Y_{\Delta,0}$ to
$\mathcal X_{\overline L}-D$ is the torsor of the given
homomorphism, and a connected component of this restriction lies
in one connected component of $\mathcal Y_{\Delta,0}$. So the
image of the fundamental group of the geometric generic fibre in
$\Delta$ contains the image of the given homomorphism. The image
in $Q$ is compact, hence closed, and a closed subgroup of $Q$
which has this property in every quotient of the chosen sequence
contains the image in $Q$ of the given homomorphism.

The elements attached to the nodes themselves need not lie in the
image. Only the products of these elements around the cycles of
the dual graph, conjugated along paths, contribute to it.
\end{proof}

\begin{proposition}[The unramified parameter on the smooth curve]
\label{fl:prop:geometrized-parameter}
Let $\mathsf{Mon}_{\sigma}^{\rm ar}$ and
$\mathsf{Mon}_{\sigma}^{\rm geom}$ be the arithmetic and the
geometric monodromy group of the given elliptic parameter
$\sigma$, and $g=\sigma(\operatorname{Frob})$ the image of the
chosen Frobenius element. The geometric generic fibre of the
smoothing of Proposition~\ref{fl:prop:geometrization-theta}
carries an unramified $\widehat G$-local system $\rho$ whose
geometric monodromy group $\mathsf{Mon}_{\rho}$ satisfies
\[
 \mathsf{Mon}_{\sigma}^{\rm geom}\subset \mathsf{Mon}_{\rho}\subset \mathsf{Mon}_{\sigma}^{\rm ar},\qquad
 \overline{\langle \mathsf{Mon}_{\rho},g\rangle}=\mathsf{Mon}_{\sigma}^{\rm ar}.
\]
The group $\mathsf{Mon}_\rho$ is reductive and normalized by $g$.
The local system $\rho$ extends to the smooth locus of the family
over $R_{\rm P}$, and the restriction of the extension to the closed
fibre is $\sigma^{\rm lift}$ on $\mathcal X_{\overline L}-D$ and the
pullback of $\sigma^{\rm lift}$ by $h$ on $C_{2,\overline L}-D_2$,
compatibly with the action of Frobenius.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{fl:lem:balanced-parameter-tower} to the local
systems on the two components and to the elements $P_x$. All
these data have values in $Q$, so the image of $\rho$ is
contained in $Q$ and $\mathsf{Mon}_\rho\subset
\mathsf{Mon}_\sigma^{\rm ar}$. Take the base point on the
component which carries $\sigma^{\rm lift}$. By the proposition the image
contains the image of the geometric fundamental group of the
generic fibre of $\mathcal X_{R_0}-D$ under $\sigma^{\rm lift}$,
which
contains the image of the geometric fundamental group of $U$
under $\sigma$ by Theorem~\ref{fl:thm:marked-lifting}. This gives
the first inclusion.

The quotient
$\mathsf{Mon}_{\sigma}^{\rm ar}/\mathsf{Mon}_{\sigma}^{\rm geom}$
is finite and cyclic by
Lemma~\xref{I}{fl:lem:arithmetic-monodromy-quotient}. So every group
between the two is normal in $\mathsf{Mon}_\sigma^{\rm ar}$, in
particular normalized by $g$, and has the same identity
component, which is reductive. Finally
$\mathsf{Mon}_\sigma^{\rm geom}$ and $g$ generate a dense
subgroup of $\mathsf{Mon}_\sigma^{\rm ar}$, which gives the last
equality.
\end{proof}

\subsection{The curves in the \(S_3\) example}
\label{rw:sec:example-curve}

We carry out the construction of this section for the parameter of
Section~\ref{fl:sec:low-rank-example}, in the notation of
Lemma~\ref{fl:lem:weillocal-reversal} and
Proposition~\ref{fl:prop:geometrization-theta}, and we find the
rational point which was used there as the auxiliary puncture. The
numbers are chosen for simple arithmetic, not to minimize the
genus.

Work over \(R_0=\mathbb Z_5\), with
\(\mathcal X=\mathbb P^1_{R_0}\) and coordinate $t$.
The scheme of ordered roots of \(z^3-z-t\) is an \'etale
\(S_3\)-torsor off \(4-27t^2=0\) and infinity; it is the lift
$\sigma^{\rm lift}$ of the parameter. Take
$\mathcal A=\mathcal O(2)$, so that
\[
 \mathcal L=\Omega_{\mathcal X}\otimes\mathcal A^2=\mathcal O(2),
 \qquad
 \kappa_1=\Omega_{\mathcal X}^{(d+1)/2}\otimes\mathcal A^d
         =\mathcal O(d-1).
\]
For the degree $d$ of the cyclic cover we choose a positive integer
satisfying
\[
 d\equiv-1\pmod6,\qquad d\equiv1\pmod4,\qquad
 d\equiv4\pmod5.
\]
The first congruence gives the property of
Lemma~\ref{fl:lem:weillocal-reversal} with $P_x=1$: the inertia
groups of $\sigma^{\rm lift}$ have orders two and three, and
$N_x=0$ because the image is finite, so that
$\rho_x(\gamma)^{-d}=\rho_x(\gamma)$. The second makes the $d$-th
power map the identity on \(\mathbb F_5^\times\), which makes a
rational point easy to find. The third makes \(2d-3\) divisible by
five, which gives the separable polynomial below. The least
positive solution is \(d=29\).

Set \(c_0=4/27\) and take the section $s$ of
\(\mathcal L^{29}=\mathcal O(58)\) with affine polynomial
\begin{equation}\label{fl:eq:rank-one-section}
 s(t)=(t^2-c_0)(t^{55}+t+1).
\end{equation}
Its affine degree is \(57\), so its divisor \(D\) includes
infinity with multiplicity one. Modulo five the derivative of
\(t^{55}+t+1\) is \(1\); its remainder modulo \(t^2-2\) is
\(4t+1\), coprime to \(t^2-2\). Thus \(D\) is finite \'etale
of degree \(58\), contains all the branch points, and avoids
\(t=0\). The factor \(t^2-c_0\) contains the branch points of the
lift, not only their reductions; the zeros of the other factor
form the divisor $D_{\rm ur}$.

In the total space of \(\mathcal L\), the curves
\eqref{fl:eq:integral-composite} are
\[
 C_2:\ w^{29}=s,\qquad
 C_0:\ w(w^{29}-s)=0.
\]
The latter has components \(\mathcal X\) and \(C_2\),
meeting along \(D\). At each simple zero of \(s\) the
cyclic equation is Eisenstein, so $C_2$ is
geometrically irreducible; since \(29\) is a unit in \(R_0\),
it is smooth. The local system on it is the pullback of
$\sigma^{\rm lift}$. At a point of $D$ the pullback raises the
inertia to the power $29$, and
$\rho_x(\gamma)^{29}=\rho_x(\gamma)^{-1}$: the inertia on the two
branches is inverse to each other, as is needed for gluing.
Riemann--Hurwitz gives
\[
 2g(C_2)-2=29(-2)+58(28)=1566,
 \qquad g(C_2)=784.
\]
There are \(58\) nodes, so the arithmetic genus of the nodal
curve \(C_0\) is \(0+784+58-1=841\).

The theta characteristic is determined by the same degrees. By
\eqref{fl:eq:composite-theta} the dualizing sheaf of $C_0$ is the
pullback of
\(\Omega_{\mathcal X}\otimes\mathcal L^{29}
=\mathcal O(-2)\otimes\mathcal O(2)^{29}=\mathcal O(56)\).
Its square root $\pi_0^*\kappa_1$, the theta characteristic,
is the pullback of \(\mathcal O(28)\); no additional choice is
involved.

For the section of $\mathcal L^{30}=\mathcal O(60)$ in
\eqref{fl:eq:explicit-smoothing}, which is called $t$ there, we
take \(1+t^3s\), where $t$ is the coordinate. It is nonzero
everywhere on \(D\), including infinity, where its leading
coefficient is \(1\). It satisfies the normalization
\eqref{rw:eq:t-normalized}: in the standard frames of $\mathcal L$
along $D$ its restriction to $D$ is $1$, and $1=-b^{30}$ for a
primitive fourth root of unity $b\in\mathbb Z_5$. With $e=6$ the
family \eqref{fl:eq:explicit-smoothing} is
\begin{equation}\label{fl:eq:rank-one-smoothing}
 w(w^{29}-s)=\varepsilon^6(1+t^3s),
\end{equation}
and it smooths every node. The exponent \(6\) is a common
multiple of the two inertia orders; locally the equation is
\(xy=\varepsilon^6\) up to a unit.
Propositions~\ref{fl:lem:balanced-parameter-tower}
and~\ref{fl:prop:geometrized-parameter} give the unramified local
system $\rho$ on the smooth proper generic fibre, and
Proposition~\ref{fl:prop:geometrization-theta} extends the theta
characteristic. The arithmetic and the geometric monodromy group
of $\sigma$ are both \(S_3\), so
Proposition~\ref{fl:prop:geometrized-parameter} gives
$\mathsf{Mon}_\rho=S_3$.

At \(t=0\) the equation \(w^{29}=s(0)=-4/27\) has the solution
\(w=3\) modulo five, and Hensel's lemma gives its unique lift
\(w_0\) in \(\mathbb Z_5\). The derivative of the left side of
\eqref{fl:eq:rank-one-smoothing} with respect to $w$ at this point
is \(29w_0^{29}\), a unit, so the point extends to a section of
the smoothing; this is the divisor $D_{\rm aux}$ of
Lemma~\ref{fl:lem:closed-return-puncture}, with $d_{\rm aux}=1$.
It lies on the auxiliary component, away from \(D\). The torsor of
ordered roots is split at \(t=0\), so the Frobenius element at
this puncture is $g_D=1$, which gives the determinant in
\eqref{fl:eq:rank-one-nonzero-trace}. The legs of the Hecke
modifications on the original component still range over
\(\mathcal X-D\).

The genus \(841\) is the cost of satisfying the three elementary
congruences with the same cyclic cover. The example makes
the inverse inertia, the theta characteristic and the rational
puncture explicit;
only their existence enters the realization theorem.

\section{Specializing the whole Hecke family}
\label{fl:sec:hecke-extension}

Section~\ref{fl:sec:punctured-spectral-fibre} constructed a family
of automorphic sheaves $P\mapsto\mathcal F_P$ on the smooth curve in
characteristic zero, and Section~\ref{fl:sec:geometrization} showed
that this curve degenerates, first to the nodal curve
$\mathcal X\cup_DC_2$ in characteristic zero and then to
characteristic $p$. The goal of this section is
Theorem~\ref{fl:thm:compact-automorphic-family}: the family extends
over a base $S$ that contains both degenerations, as a family of
complexes which are universally locally acyclic (ULA) over $S$,
together with its Hecke identities and its compatibility with
Frobenius. The whole family is extended, with all maps between its
members, because the argument of
Lemma~\ref{fl:lem:scalar-coefficient-covariance} needs naturality
in $P$.

The tool is the theorem of Hansen and Scholze
(Input~\ref{rw:in:hs}): over an absolutely integrally closed
valuation ring, ULA complexes are the same as constructible
complexes on the generic fibre. So objects extend automatically and
uniquely, and maps between ULA complexes extend uniquely. What has
to be proved is that everything appearing in a Hecke identity is
ULA. For the sheaf this holds by construction, for the local
systems on the curve it requires that they extend over $S$
(Lemma~\ref{fl:lem:composed-parameter-gluing}), and for the Satake
kernels it is a theorem of Gaitsgory and Raskin over a Witt ring,
which we transfer to $S$
(Lemma~\ref{fl:lem:relative-satake-kernels}).

\subsection{The base and the total local system}
\label{fl:sec:valued-nodal-family}

Let $\overline L$ be the algebraic closure of
$\operatorname{Frac}R_0$ chosen above, and $R_{\rm m}$ its valuation
ring. Introduce
\[
 R_{\rm P}=\bigcup_{n\ge1}\overline L[[\varepsilon^{1/n}]],
 \qquad R=R_{\rm P}\times_{\overline L}R_{\rm m},
 \qquad S=\operatorname{Spec}R,
\]
so that $R$ consists of the series in $R_{\rm P}$ whose constant
term lies in $R_{\rm m}$. It is a valuation ring of rank two. Its
spectrum $S$ has three points $\eta$, $\xi$, $s$, with residue
fields the field of Puiseux series over $\overline L$, the field
$\overline L$, and $\overline{\mathbb F}_q$. Over $\xi$ the curve
$\mathcal C_S$ is the nodal curve $C_0$ in characteristic zero,
and over $s$ it is its reduction. The semilinear automorphism
$\phi$ acts on the coefficients of the series and fixes the chosen
roots of $\varepsilon$.

\begin{lemma}[The valuation ring]
\label{fl:lem:puiseux-algebraic-closure}
The field $\bigcup_n\overline L((\varepsilon^{1/n}))$ is
algebraically closed. The ring $R$ is a valuation ring of this
field, and it is absolutely integrally closed.
\end{lemma}

\begin{proof}
A polynomial over the union has its coefficients in a field
$\overline L((u))$ with $u=\varepsilon^{1/n}$. A finite extension
of this complete discretely valued field has residue field
$\overline L$, and it is of the form $\overline L((v))$ for a
uniformizer $v$. Write $u=v^ea(v)$ with $a$ a unit. Since the
residue characteristic is zero, $a$ has an $e$-th root, and after
replacing $v$ by $va(v)^{1/e}$ we have $u=v^e$. So the extension
is contained in the union.

Let $f$ be a nonzero element of the field. If its leading
exponent is positive, it lies in $R_{\rm P}$ with constant term
zero, hence in $R$; if the exponent is negative, $f^{-1}$ lies in
$R$. If the exponent is zero, $f$ is a unit of $R_{\rm P}$ whose
constant term is a nonzero element of $\overline L$, and either
this constant term or its inverse lies in $R_{\rm m}$. So $R$ is
a valuation ring. A valuation ring with algebraically closed
fraction field is absolutely integrally closed.
\end{proof}

Let $\mathcal C_S$ be the base change to $S$ of the family of
Proposition~\ref{fl:prop:geometrization-theta}, and
$U=\mathcal C_S^{\rm sm}$ its smooth locus over $S$. Over $R_{\rm m}$
the family is the Gorenstein curve $C_0$ with its two components,
nodal on its generic fibre, whose smooth locus carries
$\sigma^{\rm lift}$ and its pullback by $h$; over $R_{\rm P}$ it
carries the homomorphism of
Proposition~\ref{fl:lem:balanced-parameter-tower}.

\begin{lemma}[The local system over the base]
\label{fl:lem:composed-parameter-gluing}
These homomorphisms glue to a continuous homomorphism from the
fundamental group of $U$ to $Q$, and so define, for every
representation of $\widehat G$, a local system on $U$, compatibly
with tensor products. We denote this system by $\mathcal E$. The
gluing is compatible with base points, with the finite quotients
of $Q$ and with the action of $\phi$.
\end{lemma}

\begin{proof}
By construction the two homomorphisms agree on the fibre over
$\overline L$, which is the smooth locus of $C_0\otimes\overline L$.
The equality $R=R_{\rm P}\times_{\overline L}R_{\rm m}$ says that
$S$ is the pushout of $\operatorname{Spec}R_{\rm P}$ and
$\operatorname{Spec}R_{\rm m}$ along
$\operatorname{Spec}\overline L$, which is closed in the first.
Such pushouts have the expected universal property for maps to
algebraic stacks with suitable diagonal, and they are compatible
with flat base change
\cite[Theorem~4.2 and Lemma~4.3(2)]{AHHLR2024}; so $U$ is the
pushout of its restrictions to the two rings.

A torsor under a finite quotient $Q/K$ of $Q$ is a map to the
classifying stack $B(Q/K)$, whose diagonal is finite. By the
universal property the torsors on the two pieces, with their
identification over $\overline L$, define a torsor on $U$, and
maps of torsors glue in the same way. Since a map out of the
pushout is determined by its restrictions, the glued maps satisfy
the same identities; this applies to the transition maps, to the
action of the groups and to the action of $\phi$. The inverse
limit over $K$ is the required continuous homomorphism.
\end{proof}

\begin{lemma}[The auxiliary puncture]
\label{fl:lem:closed-return-puncture}
Let $y$ be a closed point, of degree $d_{\rm aux}$, of the special
fibre of $C_2$ over $\mathbb F_q$ which does not lie on $D_2$.
There is a divisor $D_{\rm aux}$ of the family $\mathcal C$,
finite \'etale over $R_0[[\varepsilon]]$, whose closed fibre is
$y$. On the generic fibre $\phi$ permutes its points cyclically,
and $\phi^{d_{\rm aux}}$ acts on the fibre of $\mathcal E$ at such
a point as the Frobenius element of $y$ acts on the fibre of
$h^*\sigma$. In particular its adjoint action is pure of weight
zero.
\end{lemma}

\begin{proof}
The family $\mathcal C$ is smooth over $R_0[[\varepsilon]]$ at
$y$. Let $R_1/R_0$ be the unramified extension of degree
$d_{\rm aux}$. By Hensel's lemma $y$ lifts to a section over
$R_1[[\varepsilon]]$. Its $d_{\rm aux}$ conjugates are pairwise
disjoint: the locus where two of them coincide is a closed
subscheme of the local scheme
$\operatorname{Spec}R_1[[\varepsilon]]$ which does not contain the
closed point. Their union descends to a divisor $D_{\rm aux}$
finite \'etale over $R_0[[\varepsilon]]$.

After base change to $S$ each of the sections is a section over
$S$. An absolutely integrally closed valuation ring is strictly
henselian, so the restriction of $\mathcal E$ to a section is
constant, and its fibres over $\eta$ and over $s$ are identified.
The identification commutes with $\phi^{d_{\rm aux}}$, which maps
the section to itself. Over $s$ this automorphism is the Frobenius
element of $y$. The last assertion follows from
Theorem~\xref{I}{fl:thm:arithmetic-strong-purity}, applied to the
image of $y$ in $X$.
\end{proof}

Put $U^\circ=U-D_{\rm aux}$; this is where the legs of Hecke
modifications are allowed. It is dense in every component of every
geometric fibre. Since the puncture $D_{\rm aux}$ lies on the
auxiliary component, $U^\circ$ contains all of
$X-\operatorname{supp}D$ on the original component.

\subsection{ULA extension and relative Satake}

For a map $Y\to S$, a complex is universally locally acyclic
(ULA) if every local specialization map is an isomorphism after
every base change. By Input~\ref{rw:in:hs}, for $Y/S$ separated and
of finite presentation, restriction to the generic fibre is an
equivalence
\begin{equation}\label{rw:eq:ula-restriction}
 D^{\rm ULA}(Y/S,k)\xrightarrow{\sim}D_c(Y_\eta,k),
 \qquad\text{with inverse }Rj_*.
\end{equation}
This includes rational and algebraic $\ell$-adic coefficients
\cite[Theorem~4.1]{HS}. It commutes with external products
\cite[Corollary~4.2(iv)]{HS}, and with smooth pullback, because
smooth pullback preserves universal local acyclicity. We use it
in the following form: \emph{a map between the generic fibres of
two ULA complexes extends uniquely}, and an identity between such
maps holds over $S$ if it holds over $\eta$.

On a stack with a smooth atlas, a complex is called
\emph{locally ULA} if its pullbacks to the schemes of a smooth
atlas are ULA over $S$.

\begin{lemma}[ULA extension on the stack of bundles]
\label{fl:lem:ula-stack-descent}
Let $\mathcal B=\operatorname{Bun}_G(\mathcal C_S/S)$. Restriction
to the generic fibre is an equivalence between the locally ULA
complexes on $\mathcal B$ which are bounded and constructible on
every quasi-compact open substack, and the complexes on
$\mathcal B_\eta$ which are bounded and constructible on every
quasi-compact open substack.
\end{lemma}

\begin{proof}
The stack $\mathcal B$ is locally of finite presentation over $S$
with affine diagonal. Choose a smooth atlas by affine schemes of
finite presentation over $S$; the fibre products of its members
over $\mathcal B$ are then separated and of finite presentation,
and \eqref{rw:eq:ula-restriction} applies to all of them. A
complex on $\mathcal B$, or on $\mathcal B_\eta$, is a compatible
system of complexes on the schemes $Y_n$ of the \v Cech nerve of
the atlas $Y_0$. Let a complex on $\mathcal B_\eta$ be given. Let
$E_0$ be the ULA extension to $Y_0$ of its restriction to the
generic fibre of the atlas, and let $E_n$ be the pullback of $E_0$
to $Y_n$ by the first projection. Smooth pullback preserves ULA
complexes and commutes with restriction to the generic fibre, so
$E_n$ is the ULA extension of the $n$-th member of the given
system. Let $f:Y_n\to Y_m$ be a map of the nerve. The composite of
$f$ with the first projection of $Y_m$ is one of the projections
of $Y_n$ to $Y_0$, which are smooth. So $f^*E_m$ is ULA; this
includes the degeneracy maps, which are not smooth. By the full
faithfulness in \eqref{rw:eq:ula-restriction} the isomorphisms
$f^*E_m\simeq E_n$ of the given system extend, together with the
identities and the higher compatibilities between them. The
$E_n$ therefore form a complex on $\mathcal B$ which extends the
given one, and the same argument applies to maps between
complexes. On a quasi-compact open substack one can take a finite
atlas, which gives the boundedness; constructibility on each
member of the atlas is part of the theorem of Hansen and Scholze.
\end{proof}

To extend a Hecke identity, both of its sides must be ULA. For the
side that is a Hecke transform this requires a Satake kernel over
$S$ that is ULA over the space of legs, including the loci where
legs collide. The results available in the literature are over
other bases. Zhu's fusion theorem is over a field
\cite[\S5.4, Proposition~5.4.2, Remark~5.4.12,
Theorem~5.5.17 and Corollary~5.5.19]{Zhu2017}. Gaitsgory and
Raskin construct the kernel in mixed characteristic over a ring
of Witt vectors and prove that it is ULA for both projections
\cite[Theorem~4.2.2, \S4.2.3 and (4.14)]{GR2025}. The following
lemma transfers these kernels to $S$.

\begin{lemma}[Satake kernels over the base $S$]
\label{fl:lem:relative-satake-kernels}
Let $V$ be a representation of $\widehat G^I$. On the Hecke
correspondence over $S$ with legs in $U^\circ$, bounded by the
weights of $V$, there is a complex
$\mathcal S^{\rm val}_{I,V}$ with the following properties.
\begin{enumerate}
\item Its restrictions to the fibres over $\eta$, $\xi$ and $s$ are
the Satake kernels of $V$ over those fields.
\item It is ULA over the product of the stack of bundles and the
space of legs, for the projection to either end.
\item The isomorphisms expressing compatibility of Satake kernels
with maps of representations, with convolution, with changes of
local coordinate and with fusion along the diagonals extend from
the generic fibre.
\end{enumerate}
\end{lemma}

\begin{proof}
Steps~1 and~2 define the kernel, by extending the Satake sheaf of
the generic fibre. The content of the lemma is in step~3: over a larger base, which contains a
ring of Witt vectors, the kernel so defined coincides with the one
constructed by Gaitsgory and Raskin, whose properties are known.
Steps~4 and~5 descend these properties to $S$ and extend the
compatibilities.

\step{1}{local models} The question is local on the space of
legs. Fix a geometric point of $(U^\circ)^I$, and divide the legs
into groups: two legs are in the same group if they coincide at
this point. For each group choose an \'etale coordinate on the
smooth curve $U^\circ$ near the common image of its legs. We work
on the locus where legs of different groups do not meet. By
completion along the graphs of the legs, the space of
modifications at the legs of one group is identified with the
Beilinson--Drinfeld Grassmannian of the affine line, pulled back
by the coordinates; for several groups one obtains the product.
On the part bounded by the weights of $V$, the action of the
group of arcs and the changes of coordinates factor through jets
of finite order. Adding a trivialization of the jets of that
order is a smooth covering, because the group of jets is smooth.
In this way the construction is reduced to the bounded Schubert
varieties in the Grassmannians, which are separated and of finite
presentation over $S$, with the diagonals included.

\step{2}{definition of the kernel} On each of these Schubert
varieties we apply \eqref{rw:eq:ula-restriction} to the Satake
sheaf of the generic fibre, and call the extension
$\mathcal S^{\rm val}_{I,V}$. It is ULA over $S$ by construction.
Properties (1) and (2) do not follow from this, and are proved in
the next two steps by comparison with the kernel of Gaitsgory and
Raskin.

\step{3}{comparison over a larger base} Let $C_{\rm mix}$ be the
completion of $\overline L$ and $\mathcal O_{\rm mix}$ its
valuation ring, which contains $W(\overline{\mathbb F}_q)$. The
field $C_{\rm mix}$ is algebraically closed
\cite[\S3.4.1, Proposition~3]{BGR1984}. Define
\[
 R^{\rm W}=
 \left(\bigcup_n C_{\rm mix}[[\varepsilon^{1/n}]]\right)
 \times_{C_{\rm mix}}\mathcal O_{\rm mix},
 \qquad S^{\rm W}=\operatorname{Spec}R^{\rm W}.
\]
By the proof of Lemma~\ref{fl:lem:puiseux-algebraic-closure} this
is again an absolutely integrally closed valuation ring. The
inclusion $R\to R^{\rm W}$ is local and injective, so
$R^{\rm W}$ is torsion free over the valuation ring $R$, hence
flat, and faithfully flat
\cite[Tags~0539 and 00HQ]{StacksProject}.

We take the kernels from the projective line. By
\cite[Theorem~4.2.2 and \S4.2.3]{GR2025}, applied to
$\mathbb P^1$ over $W(\overline{\mathbb F}_q)$, with the legs
restricted to $\mathbb A^1$ and after pullback along the section
of either end given by the trivial bundle, there is a kernel on
the Beilinson--Drinfeld Grassmannian of the affine line which is
ULA over the space of legs and restricts to the Satake kernels
over the fields. Pull it back to $R^{\rm W}$. With the
trivializations of jets of step~1, the kernel for either end is
the pullback of this one; it does not depend on the
trivializations, because the kernel on the model is equivariant
for the changes of trivialization. The
ULA property is preserved by base change, so the pullback is ULA
over the same product for our local model. It is therefore also
ULA over $S^{\rm W}$: the space of legs is smooth over
$S^{\rm W}$, and so are the charts of the stack of bundles,
because the obstruction to deforming a bundle on a curve lies in
the $H^2$ of the adjoint bundle, which is zero.

We now have two complexes on the local model over $S^{\rm W}$:
the pullback of $\mathcal S^{\rm val}_{I,V}$ and the pullback of
the kernel of Gaitsgory and Raskin. Both are ULA over
$S^{\rm W}$, and on the generic fibre both are the Satake sheaf
of $V$, with the same shifts and twists. By
\eqref{rw:eq:ula-restriction} over $S^{\rm W}$ they are
isomorphic, by a unique isomorphism extending the identification
on the generic fibre. Hence the pullback of
$\mathcal S^{\rm val}_{I,V}$ has properties (1) and (2).

\step{4}{descent} The map $S^{\rm W}\to S$ is faithfully flat and
quasi-compact, hence a covering for the topology in which the
ULA property descends
\cite[Tag~0ETC]{StacksProject}, \cite[Proposition~3.7]{HS}; the
same holds after base change to the charts of the product of the
stack of bundles and the space of legs. So
$\mathcal S^{\rm val}_{I,V}$ has property (2) over $S$. Property
(1) over $S$ follows from step~3: each of the three algebraically
closed fields over which $S$ has a fibre embeds in the
corresponding field for $S^{\rm W}$, and groups of morphisms
between constructible complexes do not change under an extension
of algebraically closed fields.
The isomorphisms which express
the invariance of the kernel under changes of coordinates and
under the action of jets are maps between complexes which are ULA
over $S$, and are given on the generic fibre; so they extend
uniquely, and the extensions agree on overlaps of charts. This
defines $\mathcal S^{\rm val}_{I,V}$ on the Hecke correspondence
of the curve $\mathcal C_S$.

\step{5}{compatibilities} A map of representations induces a map
of kernels on the generic fibre, which extends uniquely. For
convolution the complex to be pushed forward is ULA, by the
argument with local products of
Lemma~\ref{fl:lem:hecke-legwise-ula}, and the proper direct image
from the bounded convolution space preserves this property. For a
diagonal, the restriction of the kernel is again ULA over $S$ by
(2); so the fusion isomorphism of the generic fibre extends
uniquely, and by the comparison of step~3 the extension is the
fusion isomorphism on the special fibre. Associativity and the
other identities between these isomorphisms hold because they
hold on the generic fibre. Finally, the construction involves
only the formal neighbourhoods of the legs, which lie in the
smooth locus; the nodes of the fibres play no role.
\end{proof}

\begin{lemma}[Hecke transforms are ULA over the legs]
\label{fl:lem:hecke-legwise-ula}
Let $\mathcal K$ be a locally ULA complex on $\mathcal B$, $I$ a
finite set and $V$ a representation of $\widehat G^I$. The Hecke
transform of $\mathcal K$ with kernel $\mathcal S^{\rm val}_{I,V}$
is locally ULA over $(U^\circ)^I_S$, the diagonals included. The
same holds for a composite of such transforms.
\end{lemma}

\begin{proof}
Let $a$ be large enough for the bound defined by $V$. We
trivialize the bundles along the divisor $a\sum_i\Gamma_i$, where
$\Gamma_i$ is the graph of the $i$-th leg. In an \'etale
coordinate $t$ this divisor has the equation
$\prod_{i\in I}(t-t_i)^a=0$, which is monic of degree $a|I|$; so
the divisor is finite and locally free over the space of legs,
also where legs coincide. By the infinitesimal lifting criterion, the Weil restriction of
$G$ along it is smooth. Let $T=(U^\circ)^I_S$. When a
trivialization at the first end is added to the data, we get
a smooth covering $B'\to\mathcal B\times_ST$, over which the
bounded Hecke correspondence becomes the product
$B'\times_T\operatorname{Gr}_{I,\le V}$ with the local model
$\operatorname{Gr}_{I,\le V}$ of the Grassmannian over $T$. On
this product the complex to be pushed forward is the exterior
product over $T$ of the pullback of $\mathcal K$ to $B'$ and of
the Satake complex of the local model. The first factor is ULA
over $T$, by base change and smooth pullback; the second is, by
Lemma~\ref{fl:lem:relative-satake-kernels}(2); and an exterior
product over the common base of two ULA complexes is ULA
\cite[Corollary~4.2(iv) and Corollary~3.10]{HS}. The property
descends along the smooth covering and is preserved by the proper
direct image. For a composite of several transforms, give the
legs of the successive transforms different labels, apply the
statement for one transform repeatedly, each time over the space
of the legs already introduced, and finally pull back along the
map which identifies the labels that are to coincide. On a
diagonal,
the fusion isomorphism of
Lemma~\ref{fl:lem:relative-satake-kernels}(3) and proper base
change identify the restriction of the transform with the
transform for the representation obtained by fusion.
\end{proof}

The next statement concerns Hecke families in the sense of
Definition~\ref{rw:def:hecke-family}, on $\mathcal B_\eta$ and
with legs in $U^\circ_\eta$. It applies in the same way when the
family is indexed by a small stable category, as the family
$P\mapsto\mathcal F_P$ of
Lemma~\ref{fl:lem:coarse-covariance} is, and not only by the
representations of $Z$: the proof uses only that the Hecke
identities are isomorphisms between complexes which are ULA.

\begin{proposition}[Extension of a Hecke family]
\label{fl:prop:hecke-equivariant-extension}
Consider a Hecke family on $\mathcal B_\eta$ whose members are
bounded and constructible on every quasi-compact open substack,
and suppose that the local systems in its Hecke identities extend
to local systems on powers of $U^\circ$. Then the family has a
unique locally ULA extension to $\mathcal B$, and the Hecke
identities extend to it. If the family carries an action of a
semilinear automorphism, or of a smooth group, compatible with
the Hecke identities, the action extends as well.
\end{proposition}

\begin{proof}
The members of the family extend by
Lemma~\ref{fl:lem:ula-stack-descent}. In a Hecke identity the
source is a Hecke transform of an extended member, which is ULA
by Lemma~\ref{fl:lem:hecke-legwise-ula}, and the target is the
exterior product of an extended member with a local system, which
is ULA. Both restrict on the generic fibre to the two sides of
the given identity, by
Lemma~\ref{fl:lem:relative-satake-kernels}(1). So the isomorphism
and its inverse extend uniquely, and every identity between such
isomorphisms holds for the extensions.

The same reasoning applies to all the data at once. A family
with its Hecke identities and their compatibilities is an object
of a limit of categories, indexed by the finite sets of legs, the
maps of representations and the diagrams of convolution and
fusion; an action of a group, or of an automorphism, adds the
terms of its nerve to the index. Restriction to the generic fibre
is an equivalence on each term of the limit, hence on the limit.
Each finite part of these data is defined over a finite extension
of $\mathbb Q_\ell$, so the passage to coefficients in $k$ causes
no difficulty. The extension is functorial in the member of the
family, so it applies to an exact functor on a small stable
category.
\end{proof}

\begin{theorem}[The family over the valuation base]
\label{fl:thm:compact-automorphic-family}
The family $P\mapsto\mathcal F_P$ of
Section~\ref{fl:sec:punctured-spectral-fibre} extends uniquely to
a family of locally ULA complexes on
$\operatorname{Bun}_G(\mathcal C_S)$, bounded and constructible on
every quasi-compact open substack, together with the maps induced
by maps in $\operatorname{Perf}(\mathfrak F_\rho)$, the Hecke
identities for all finite sets of legs in $U^\circ$, and the
action of Frobenius.
\end{theorem}

\begin{proof}
We apply Proposition~\ref{fl:prop:hecke-equivariant-extension} to
the functor $P\mapsto\mathcal F_P$ on
$\operatorname{Perf}(\mathfrak F_\rho)$. Its Hecke identities
\eqref{fl:eq:puncture-family-hecke} involve the local systems
$L_a=\operatorname{Hom}_{Z_\rho}(W_a,\mathcal E(V)_\eta)$, and we
have to show that they extend to local systems on $U^\circ$. The
local system $\mathcal E(V)$ is defined on $U$ by
Lemma~\ref{fl:lem:composed-parameter-gluing}. The action of
$Z_\rho$ on $\mathcal E(V)_\eta$ has its matrix coefficients in a
subcoalgebra $C_V\subset\mathcal O(Z_\rho)$ of finite dimension,
and is given by a coaction
\[
 \mathcal E(V)_\eta\longrightarrow
 \mathcal E(V)_\eta\otimes C_V.
\]
Both sides are restrictions of local systems on $U$, which are
ULA. So the coaction extends, with the identities which express
that it is counital and coassociative and its compatibility with
maps of representations. Since $Z_\rho$ is reductive, the
extension of $L_a$ is then defined as a direct summand of a local
system, and is a local system. The action of Frobenius on the
family (Lemma~\ref{fl:lem:coarse-covariance}(2)) extends by the
proposition.
\end{proof}

\begin{remark}
The theorem gives a family on the special fibre, but it gives no
control over its trace function. Restriction from $S$ to the closed
fibre is not conservative, and nothing proved so far excludes that
the trace function of $\mathcal F_{P,s}$ vanishes identically.
Sections~\ref{fl:sec:noncharacteristic}
and~\ref{fl:sec:conservation} address this.
\end{remark}

\section{Hecke symmetry and transverse test functions}
\label{fl:sec:noncharacteristic}

Theorem~\ref{fl:thm:compact-automorphic-family} extended the family
$P\mapsto\mathcal F_P$ over the valuation base $S$ as a family of
universally locally acyclic (ULA) complexes. To reach a trace we
shall take vanishing cycles of these complexes along a function $f$
on a chart of $\Bun_G$, and for that we must know how they behave
on the hypersurfaces $f=t$. Restriction to a hypersurface does not
preserve the ULA property in general. The main result of this
section, Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison},
says that for the members of a Hecke family it does, at every
point where $df$ lies outside the global nilpotent
cone. This is a relative form, over a valuation ring and in mixed
characteristic, of the theorem that Hecke eigensheaves have
nilpotent singular support
\cite[Main Theorems~14.4.3 and~14.4.4]{AGKRRV2022}; this theorem
is the converse of the theorem of Nadler and Yun \cite{NY2019}
that the Hecke transforms of a sheaf with nilpotent singular
support are lisse along the curve. Its proof follows the same
mechanism: a non-nilpotent covector can be moved by a Hecke
modification into the direction of the moving point, where the
local systems attached to the family are lisse.

The rest of the section applies the theorem. We show that near the
canonical bundle the nilpotent cone has a single smooth branch
(Proposition~\ref{fl:prop:regular-nilpotent-branch}), construct a
function $f$, homogeneous of weight two and defined over
$\mathbb F_q$, whose differential meets the nilpotent cone only at
that point and transversally there
(Lemma~\ref{fl:lem:graded-morse-chart}), and identify the resulting
vanishing cycles on the generic fibre with the Whittaker
coefficient (Proposition~\ref{fl:lem:vacuum-microstalk-comparison}).

A \emph{test function} is a regular function $f$ on a smooth
chart of a stack of bundles. Its differential is the covector
against which the singular support of a complex is tested.

\subsection{The comparison theorem}

\begin{setup}\label{rw:setup:rank-one}
Let $S_1$ be the spectrum of an absolutely integrally closed
valuation ring of rank one, with generic point $\eta$ and closed
point $s$. Let $\mathcal C/S_1$ be a projective Gorenstein curve
with geometrically reduced fibres, and let $U\subset\mathcal C$ be
an open subscheme, smooth over $S_1$, that is dense in every
component of every fibre. Let $G$ be split semisimple, and assume
that the residue characteristic of $S_1$ is zero or does not divide
$|W_G|$. Put $\mathcal B=\Bun_G(\mathcal C/S_1)$.
\end{setup}

The cotangent space of $\mathcal B$ at a bundle $E$ on a fibre $C$
is the space $H^0(C,\operatorname{ad}(E)^*\otimes\Omega_C)$ of Higgs
fields, where $\Omega_C$ is the dualizing line bundle. The
\emph{global nilpotent cone} $\Nilp$ consists of the pairs
$(E,\theta)$ with $\theta$ nilpotent at every point. For a smooth
chart $\pi:Y\to\mathcal B$ we write $\pi^\circ\Nilp\subset T^*Y$
for the set of covectors $d\pi^*\theta$ with $\theta$ nilpotent;
these covectors vanish on the tangent spaces of the fibres of
$\pi$.

Let $\mathcal K$ be a complex on a separated space $Z$ of finite
presentation over $S_1$, and let $i_Z:Z_s\to Z$ and
$j_Z:Z_\eta\to Z$ be the inclusions of the fibres. The
\emph{specialization cone}, which is computed on an \'etale chart
when $Z$ is not a scheme, is
\[
 \Delta_Z(\mathcal K)=\operatorname{Cone}
 \bigl(i_Z^*\mathcal K\longrightarrow
       i_Z^*Rj_{Z,*}j_Z^*\mathcal K\bigr),
\]
a complex on $Z_s$. By Input~\ref{rw:in:hs}, a complex
$\mathcal K$ with constructible generic fibre is ULA over $S_1$ if
and only if $\mathcal K\simeq Rj_{Z,*}j_Z^*\mathcal K$, that is, if
and only if $\Delta_Z(\mathcal K)=0$. On an open subscheme of
$Z$, the complex is ULA over $S_1$ if and only if all the stalks of
$\Delta_Z(\mathcal K)$ vanish there. Three properties
follow from the base-change
theorems and \cite[Theorem~4.1]{HS}: the formation of $\Delta$
commutes with proper pushforward and with smooth pullback, and
$\Delta_Z(\mathcal K\otimes\mathcal L)=\Delta_Z(\mathcal K)\otimes
\mathcal L|_{Z_s}$ when $\mathcal L$ is lisse on $Z$.

For a dominant coweight $\lambda$ let $V_\lambda$ be the irreducible
representation of $\widehat G$ of highest weight $\lambda$, and let
$\mathsf H_{V_\lambda}$ be the corresponding Hecke functor with
one leg in $U$, that is, the functor $\mathsf H_{I,V}$ of
Section~\ref{rw:sec:geometric-route} for a set $I$ with one
element; it sends complexes on $\mathcal B$ to complexes on
$\mathcal B\times_{S_1}U$.

\begin{theorem}[Transverse Hecke comparison]
\label{fl:thm:noncharacteristic-hecke-comparison}
In Setup~\ref{rw:setup:rank-one}, let $\mathcal K$ be a locally
bounded constructible complex on $\mathcal B$ that is ULA over
$S_1$. Put $\lambda_j=|W_G|\varpi_j^\vee$, where the
$\varpi_j^\vee$ are the fundamental coweights, and suppose that for
every $j$ there is an isomorphism
\begin{equation}\label{fl:eq:total-hecke-input}
 \mathsf H_{V_{\lambda_j}}(\mathcal K)
 \simeq\bigoplus_a \mathcal K_{j,a}\boxtimes \mathcal E_{j,a},
\end{equation}
in which each $\mathcal K_{j,a}$ is a complex on $\mathcal B$ that
is ULA over $S_1$ and each $\mathcal E_{j,a}$ is lisse on $U$.

Let $\pi:Y\to\mathcal B$ be a smooth chart, separated and of finite
presentation over $S_1$, let $f\in\Gamma(Y,\mathcal O_Y)$, and let
$y$ be a point of $V(f)_s$ such that
$df_y\notin\pi^\circ\Nilp$. Then
\[
 \Delta_{V(f)}(\pi^*\mathcal K|_{V(f)})_y=0.
\]
\end{theorem}

\begin{remark}[Naturality]\label{rw:rem:transverse-naturality}
The conclusion says that the canonical map
$i^*\mathcal K'\to i^*Rj_*j^*\mathcal K'$, for
$\mathcal K'=\pi^*\mathcal K|_{V(f)}$, is an isomorphism at $y$.
Since this map is canonical, it commutes with every isomorphism
induced by an automorphism of the data
$(\mathcal C,Y,f,\mathcal K)$. In particular, when these data are
defined over a finite field and $\mathcal K$ carries a Weil
structure, the isomorphism at $y$ commutes with Frobenius.
\end{remark}

\medskip\noindent\textit{Outline of the proof.}\ If $df_y$ does not vanish on the fibre of $\pi$ through $y$, then
$V(f)$ is smooth over $\mathcal B$ near $y$ and there is nothing to
prove. Otherwise $df_y=d\pi^*\theta$ for a Higgs field $\theta$ that
is not nilpotent, and the argument has four steps, carried out in
Sections~\ref{rw:sec:detectors}--\ref{rw:sec:stabilization}.
\begin{enumerate}
\item \emph{Linear algebra}
(Lemma~\ref{fl:lem:fixed-maximal-detectors}). At a point $u\in U$
where $\theta$ is not nilpotent, $\theta$ can be conjugated into a
maximal Levi subalgebra $\mathfrak m_j$ in such a way that it acts
invertibly on $\mathfrak g/\mathfrak m_j$ and pairs nontrivially
with $\lambda_j$.
\item \emph{Geometry of the Hecke correspondence}
(Lemma~\ref{rw:lem:hecke-cotangent-projections}). Modify the bundle
at $u$ by $\lambda_j$ inside this Levi subgroup. Then $\theta$
extends to the modified bundle. Near this modification the
conormal variety of the Hecke correspondence is \'etale over the
cotangent bundles of both ends, and its covector in the direction
of the moving point $u$ is not zero.
\item \emph{Isolation}
(Lemma~\ref{rw:lem:isolated-hecke-contribution}). The Hecke
transform of $\mathcal K$ is ULA in the direction of $u$ by
\eqref{fl:eq:total-hecke-input}. Since the Hecke transform is a
proper pushforward, this gives the vanishing of the cohomology of a
specialization cone over a whole fibre of the correspondence. Step
(2) shows that near the chosen modification this cone is supported
at one point, so its stalk there is a direct summand of zero.
\item \emph{Stabilization}
(Lemmas~\ref{rw:lem:exact-hyperbolic-coordinates}
and~\ref{fl:lem:quadric-detection}). The hypersurface on which the
stalk of step (3) lives is, in suitable coordinates, the
hypersurface $f+\sum r_is_i=0$. Adding the nondegenerate quadratic
form $\sum r_is_i$ in new variables does not change the
specialization cone, up to a shift and twist.
\end{enumerate}
The steps are combined at the end of
Section~\ref{rw:sec:stabilization}.

\medskip

A vanishing theorem for a proper pushforward does not by itself
give information about the complex being pushed forward, because a
nonzero complex on a proper variety can have zero cohomology. Step
(3) is where this is addressed, and it is the reason the proof
needs the geometric information of step (2) and not only the
identity \eqref{fl:eq:total-hecke-input}.

\subsection{Placing a non-nilpotent Higgs field in a Levi subalgebra}
\label{rw:sec:detectors}

Let $\kappa$ be the normalized invariant bilinear form on
$\mathfrak g$, defined over $\mathbb Z$ on the Chevalley form of the
Lie algebra.

\begin{lemma}[Detecting non-nilpotence]
\label{fl:lem:fixed-maximal-detectors}
Work over an algebraically closed ground field $\Bbbk$, of
characteristic zero or of characteristic $p\nmid|W_G|$.
\begin{enumerate}
\item Each $\lambda_j=|W_G|\varpi_j^\vee$ is a dominant cocharacter
in the coroot lattice.
\item The form $\kappa$ is nondegenerate on $\mathfrak g$, on every
Levi subalgebra, and on the centre of every Levi subalgebra.
\item Let $a(t)\,dt\in\mathfrak g[[t]]\,dt$ with $a(0)$ not
nilpotent. After conjugation by an element of $G[[t]]$ there is an
index $j$ such that $a(t)\in\mathfrak m_j[[t]]$, where $M_j$ is the
standard maximal Levi subgroup obtained by omitting the simple root
$\alpha_j$, and
\begin{equation}\label{fl:eq:central-detector}
 \operatorname{ad}(a(0))\ \text{is invertible on }
 \mathfrak g/\mathfrak m_j,\qquad
 \kappa(a(0),d\lambda_j)\ne0.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For a coweight $\nu$ and $w\in W_G$ the difference $\nu-w\nu$
lies in the coroot lattice $Q^\vee$, and $\sum_ww\nu=0$ because
$G$ is semisimple. Hence $|W_G|\nu=\sum_w(\nu-w\nu)\in Q^\vee$.

(2) In a basis of simple coroots, the matrix of $\kappa$ on the
Cartan subalgebra is the symmetrized Cartan matrix of $G$. Its
determinant is a product of determinants of Cartan matrices of
the simple factors of $G$ and of ratios of squared lengths of
roots. For a standard Levi subgroup, the matrix of $\kappa$ on the
span of its simple coroots is obtained in the same way from the
Cartan matrix of its subdiagram, with the lengths of the roots
inherited from $G$. All the primes which divide these determinants
divide $|W_G|$. Away from these primes the pairing between two
opposite root spaces is perfect as well. A Levi subalgebra is the
sum of the whole Cartan subalgebra and of pairs of opposite root
spaces, so $\kappa$ is nondegenerate on it. The same argument,
with the span of its coroots in place of the Cartan subalgebra,
shows that $\kappa$ is nondegenerate on its derived subalgebra.
The orthogonal complement of the derived subalgebra in the Levi
subalgebra is the centre: an element orthogonal to all brackets
commutes with the Levi subalgebra, by invariance and
nondegeneracy. So $\kappa$ is nondegenerate on the centre. A
change of the lattice of cocharacters within the isogeny class
changes the indices by divisors of the Cartan determinants, which
are invertible in the characteristic considered.

(3) We first treat the constant term. Conjugate $a(0)$ into a Borel
subalgebra and write it as $h+n'$ with $h$ in the Cartan subalgebra
$\mathfrak t$ and $n'$ in the nilpotent radical. Conjugating by
root subgroups in order of increasing height removes the components
of $n'$ in the root spaces $\mathfrak g_\beta$ with $\beta(h)\ne0$.
We obtain $a(0)=h+n$ with $n$ nilpotent and $[h,n]=0$, and $h\ne0$
because $a(0)$ is not nilpotent.

Next we show that, after conjugation by an element of the Weyl
group, the roots vanishing on $h$ are exactly those of a standard
Levi subgroup $M_I$. This is automatic in characteristic zero; in
characteristic $p$ we argue as follows. Let
$W_h\subset W_G$ be the stabilizer of $h$. Its order is prime to
$p$, so averaging over $W_h$ is a projector on
$X_*(T)\otimes\mathbb Z_{(p)}$. Let $\Lambda_h$ be its image, the
lattice of $W_h$-invariants; then $h$, being $W_h$-invariant, lies
in $\Lambda_h\otimes\Bbbk\subset\mathfrak t$. If
$\beta(h)=0$, the reflection $s_\beta$ fixes $h$, so it belongs to
$W_h$ and $\beta$ vanishes on $\Lambda_h$. If $\beta(h)\ne0$, then
$\beta$ does not vanish on $\Lambda_h$, since otherwise it would
vanish on $\Lambda_h\otimes\Bbbk$. Choose a rational vector in
$\Lambda_h\otimes\mathbb Q$ outside the hyperplanes of the roots of
the second kind, and move it into the closed dominant chamber by
an element of $W_G$. The roots vanishing on it are those of a
standard Levi subgroup $M_I$, and after the corresponding
conjugation they are the roots vanishing on $h$.

Now $h+n\in\mathfrak m_I$, and $h$ lies in the centre of
$\mathfrak m_I$. The vectors $d\lambda_j$ with $j\notin I$ form a
basis of that centre, because $|W_G|$ is invertible. By (2) there
is $j\notin I$ with $\kappa(h,d\lambda_j)\ne0$, and
$\kappa(n,d\lambda_j)=0$ because root spaces are orthogonal to
$\mathfrak t$. Since $j\notin I$ we have
$\mathfrak m_I\subset\mathfrak m_j$, and every root $\beta$ outside
$\mathfrak m_j$ satisfies $\beta(h)\ne0$. Thus $\operatorname{ad}(h)$
is invertible on $\mathfrak g/\mathfrak m_j$, and so is
$\operatorname{ad}(h+n)$, because $\operatorname{ad}(n)$ is
nilpotent and commutes with $\operatorname{ad}(h)$. This
proves \eqref{fl:eq:central-detector} for the constant term.

Finally we treat the whole series. The conjugation map
$G\times^{M_j}\mathfrak m_j\to\mathfrak g$ has differential
$(v,m)\mapsto[v,a(0)]+m$ at the point $(1,a(0))$, which is an
isomorphism from
$\mathfrak g/\mathfrak m_j\oplus\mathfrak m_j$ to $\mathfrak g$ by
the invertibility just proved. The map is therefore \'etale there,
and Hensel's lemma lifts $a(t)$ uniquely to a $\Bbbk[[t]]$-point of
$G\times^{M_j}\mathfrak m_j$ with the given reduction. Its first
coordinate is a $\Bbbk[[t]]$-point of $G/M_j$; since $M_j$ is smooth it
lifts to $G[[t]]$, and conjugating by this element puts $a(t)$ in
$\mathfrak m_j[[t]]$.
\end{proof}

\subsection{The Hecke correspondence near the chosen modification}
\label{rw:sec:hecke-geometry}

Fix a geometric point of $U$ in a fibre $C$ of $\mathcal C$, with
local coordinate $t$, a $G$-bundle $E_0$ on $C$ with a Higgs field
$\theta$, and a trivialization of $E_0$ near the point in which
$\theta=a(t)\,dt$ satisfies \eqref{fl:eq:central-detector} for some
$j$. Let $E_1$ be the modification of $E_0$ at the point defined by
$t^{\lambda_j}$ in this trivialization. Since $\lambda_j$ is central
in $M_j$ and $a(t)\in\mathfrak m_j[[t]]$, conjugation by
$t^{\lambda_j}$ fixes $a(t)$, so $\theta$ is also a Higgs field
$\theta'$ on $E_1$. We call $h_*=(E_0,E_1)$, with its leg, the
\emph{chosen modification}. It lies in the open stratum of the
Hecke correspondence bounded by $\lambda_j$, whose fibres over
either end have dimension $a=\langle2\rho_G,\lambda_j\rangle$, where
$2\rho_G$ is the sum of the positive roots.

The Hecke correspondence is a correspondence between stacks. We
describe it near $h_*$ by schemes, in the following form.

\begin{definition}[Hecke charts]
\label{rw:def:hecke-chart}
A \emph{Hecke chart} at the chosen modification consists of
\begin{itemize}
\item two schemes $Y_0$ and $Y_1$ with smooth maps to
$\mathcal B$, both smooth of relative dimension $n$ over $S_1$;
\item an \'etale map $M\to Y_0\times Y_1\times U$ and a closed
subscheme $\Gamma\subset M$, with projections $h_0$, $h_1$ and
$\operatorname{leg}$ to $Y_0$, $Y_1$ and $U$;
\item an \'etale map over $Y_1\times U$ from $\Gamma$ to the open
stratum of the pullback to $Y_1\times U$ of the Hecke
correspondence bounded by $\lambda_j$, under which the first end
of the modification attached to a point $h$ of $\Gamma$ is the
bundle of $h_0(h)$;
\item a point of $\Gamma$ over the chosen modification, again
denoted by $h_*$.
\end{itemize}
The Higgs fields $\theta$ and $\theta'$ define covectors on $Y_0$
at $h_0(h_*)$ and on $Y_1$ at $h_1(h_*)$, by pullback from
$\mathcal B$. The following properties are required.
\begin{enumerate}
\item The scheme $\Gamma$ is smooth over $S_1$, of codimension
$c=n-a$ in $M$, and its projections to $Y_0\times U$ and to
$Y_1\times U$ are smooth of relative dimension $a$.
\item There is a covector $\xi$ at the leg such that
$(\theta,-\theta',-\xi)$ is conormal to $\Gamma$ at $h_*$. The two
projections from the conormal bundle $N^*\Gamma$ to
$T^*Y_0\times U$ and to $T^*Y_1\times U$, which forget the covector
at the other end and the covector at the leg, are \'etale at this
point.
\item The covector $\xi$ is not zero.
\end{enumerate}
\end{definition}

\begin{lemma}[Hecke charts of framed bundles]
\label{rw:lem:hecke-cotangent-projections}
There are a divisor $Q$ on $\mathcal C$, disjoint from the leg, and
a Hecke chart $(Y_0,Y_1,M,\Gamma)$ at the chosen modification in
which $Y_0$ and $Y_1$ are \'etale charts of the stack of
$G$-bundles with a trivialization along $Q$. Its covector at the
leg is
\begin{equation}\label{fl:eq:leg-derivative}
 \xi=\pm\kappa(a(0),d\lambda_j)\,dx,
\end{equation}
where $x$ is the coordinate of the leg. The charts and the divisor
$Q$ can be chosen so that properties (1)--(3) hold in a
neighbourhood of $h_*$ in the family over $S_1$.
\end{lemma}
\begin{proof}
Steps~1 and~2 construct the charts and describe their tangent
spaces at the chosen modification. The content is in step~3: the
condition that the Higgs field remains regular when the
modification moves is expressed by the pairing
\eqref{fl:eq:root-hessian}, and this pairing is nondegenerate
because of \eqref{fl:eq:central-detector}.
Steps~4 and~5 deduce the properties (2) and (3) of a Hecke chart.

\step{1}{charts} A bound on the relative position bounds the poles
of a modification, in a faithful representation $V$, by a multiple
$mx$ of the leg. Choose $Q$ disjoint from the leg and so large that
\[
 H^0\bigl(\operatorname{Hom}(V(E_0),V(E_1))(mx-Q)\bigr)=0,\qquad
 H^0\bigl(\operatorname{End}(V(E_i))(-Q)\bigr)=0\quad(i=0,1).
\]
The second vanishing says that a bundle with a trivialization along
$Q$ has no nontrivial automorphisms, so the framed bundles near
$E_i$ form an algebraic space, of which we take \'etale charts
$Y_i$. The modifications considered identify the two framings
along $Q$, so each framing determines the other. When the two
framed ends and the leg are fixed, an infinitesimal variation of
the modification is, in the faithful representation, a section of
the first vector bundle of the display. This bundle has no
sections, so the map from the Hecke correspondence to
$Y_0\times Y_1\times U$ is unramified at $h_*$. An unramified
morphism becomes a closed immersion after an \'etale base change
of its target near the point \cite[Tag~0G1D]{StacksProject}:
there are an \'etale map $M\to Y_0\times Y_1\times U$ and a closed
immersion into $M$ of a neighbourhood $\Gamma$ of $h_*$ which
lifts the given map. By semicontinuity the two vanishings hold in
a neighbourhood. The
projections of the open stratum to either end and the leg are
smooth with fibres the open orbit of dimension $a$ in the affine
Grassmannian. So $\Gamma$ is smooth of dimension $n+1+a$ and of
codimension $(2n+1)-(n+1+a)=n-a$. Finally, a framing of the second
end of a modification determines a framing of the first. So the
pullback to $Y_1\times U$ of the Hecke correspondence is the
pullback of the correspondence between framed bundles, and the
scheme of which $\Gamma$ is an \'etale neighbourhood is its base
change along the \'etale chart $Y_0$. Hence $\Gamma$ is \'etale
over this pullback, with first end the bundle of $h_0$. These are
the data of a Hecke chart, with property (1).

\step{2}{the local model} All tangent spaces are taken over the
residue field of the leg. Put
$\mathfrak g_{\rm in}=\mathfrak g[[t]]$,
$\mathfrak g_{\rm out}=\operatorname{Ad}(t^{\lambda_j})\mathfrak g_{\rm in}$
and
$\mathfrak i=\mathfrak g_{\rm in}\cap\mathfrak g_{\rm out}$,
and let $\mathfrak g_b$ be the subspace of $\mathfrak g$ on which
$\lambda_j$ has weight $b$. Then
\[
 \mathfrak g_{\rm in}/\mathfrak i
   =\bigoplus_{b>0}\mathfrak g_b[t]/t^b\mathfrak g_b[t],
 \qquad
 \mathfrak g_{\rm out}/\mathfrak i
   =\bigoplus_{b<0}t^b\mathfrak g_b[t]/\mathfrak g_b[t].
\]
The first space is the tangent space at $h_*$ to the modifications
of $E_0$ at the fixed leg, and the second is the tangent space to
the modifications of $E_1$. Both have dimension $a$, and the
pairing $(v_+,v_-)\mapsto\operatorname{Res}\kappa(v_+,v_-)\,dt$
between them is perfect.

\step{3}{the Hessian} Fix the end $E_0$, its Higgs field $\theta$
and the leg, and move the modification by $v_+$. To first order the
modified bundle is changed by conjugation by $1+v_+$, and $\theta$
remains regular on it if and only if $[v_+,a(t)]\,dt$ has no polar
part with respect to $\mathfrak g_{\rm out}$. By the duality of step
2 this is the vanishing, for all $v_-$, of
\begin{equation}\label{fl:eq:root-hessian}
 (v_+,v_-)\longmapsto
 \operatorname{Res}\kappa(a(t),[v_+,v_-])\,dt
 =\operatorname{Res}\kappa(\operatorname{ad}(a(t))v_+,v_-)\,dt.
\end{equation}
We claim that this pairing is nondegenerate. Since
$a(t)\in\mathfrak m_j[[t]]$ has weight zero,
$\operatorname{ad}(a(t))$ preserves each $\mathfrak g_b[t]/t^b$. It
is triangular for the filtration by powers of $t$, with diagonal
blocks $\operatorname{ad}(a(0))|_{\mathfrak g_b}$, and these are
invertible for $b\ne0$ by \eqref{fl:eq:central-detector}. Hence
$\operatorname{ad}(a(t))$ is an automorphism of
$\mathfrak g_{\rm in}/\mathfrak i$, and the claim follows from the
perfect pairing of step 2. The same holds with the two ends
exchanged.

To relate this to the global geometry, let $\mathcal A$ be the
sheaf of infinitesimal automorphisms of the modification $h_*$; it
is the adjoint bundle away from the leg and has stalk
$\mathfrak i$ there. At $h_*$, the framed Hecke correspondence
with fixed leg has tangent complex
$R\Gamma(\mathcal C,\mathcal A(-Q))[1]$, and under Serre duality on
the Gorenstein curve the maps induced on cotangent spaces by the
two projections are given by the local spaces of step 2.

\step{4}{the projections are \'etale} Consider the projection
$N^*\Gamma\to T^*Y_0\times U$. Its source and target are smooth of
the same dimension $2n+1$, so it is enough to show that its tangent
map at the chosen point is injective. A tangent vector in the
kernel fixes $E_0$, the covector $\theta$ and the leg. What remains
are the $a$ tangent directions of the modification and the $c$
directions in the fibre of the conormal bundle. Because the
projection $\Gamma\to Y_1\times U$ is smooth, the differentials in
the directions of $Y_0$ of the $c$ equations of $\Gamma$ are
linearly independent; equivalently, the map from a fibre of the
conormal bundle to the covectors at the first end is injective. Now
let a tangent vector in the kernel move the modification by $v_+$.
Along it the covector $\theta$ at $E_0$ stays in the image of the
conormal bundle, which means that $\theta$ continues to extend to
the moved second end, to first order. By step 3 this forces
$v_+=0$. The vector then lies in a fibre of the conormal bundle and
has zero image in the covectors at the first end, so it is zero by
the injectivity just noted. The argument for the other projection is the same with
the ends exchanged. This proves (2), given that
$(\theta,-\theta')$ extends to a conormal vector, which is the
statement that $\theta$ and $\theta'$ agree away from the leg.

\step{5}{the covector at the leg} Moving the leg from $0$ to $x$
replaces $t^{\lambda_j}$ by $(t-x)^{\lambda_j}$, whose logarithmic
derivative in $x$ at $x=0$ is $-d\lambda_j/t$. Pairing with
$\theta=a(t)\,dt$ gives
$\mp\operatorname{Res}\kappa(a(t),d\lambda_j)\,dt/t
=\mp\kappa(a(0),d\lambda_j)$, which is not zero by
\eqref{fl:eq:central-detector}. This proves (3) and
\eqref{fl:eq:leg-derivative}.
\end{proof}

Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison} concerns an
arbitrary smooth chart of $\mathcal B$. After pullback to the stack
of framed bundles such a chart is not \'etale but smooth, of some
relative dimension $d$. A smooth morphism need not be a product in
any \'etale neighbourhood, but it admits, locally, an \'etale map
to the product of its target with $\mathbb A^d$. The next lemma
shows that this is enough: a Hecke chart can carry $d$ additional
parameters, which a modification leaves unchanged.

\begin{lemma}[Hecke charts with parameters]
\label{rw:lem:hecke-chart-parameters}
Let $(Y_0,Y_1,M,\Gamma)$ be a Hecke chart at the chosen
modification, and let
$(\varpi,w):Y_0^+\to Y_0\times\mathbb A^d$ be an \'etale map with a
point $y_0^+$ over $h_0(h_*)$. Put $Y_1^+=Y_1\times\mathbb A^d$,
let $M^+$ be the pullback of $M$ to $Y_0^+\times Y_1^+\times U$,
and let $\Gamma^+\subset M^+$ be the part of the inverse image of
$\Gamma$ on which the coordinate $w'$ of the factor $\mathbb A^d$
of $Y_1^+$ is equal to $w(y)$, where $y$ is the first end. Then
$(Y_0^+,Y_1^+,M^+,\Gamma^+)$, with the point $h_*^+=(h_*,y_0^+)$,
is a Hecke chart at the chosen modification, of relative dimension
$n+d$ and with the same covector at the leg.
\end{lemma}
\begin{proof}
The maps $Y_0^+\to Y_0\to\mathcal B$ and
$Y_1^+\to Y_1\to\mathcal B$ are smooth. The map
$M^+\to M\times\mathbb A^d\times\mathbb A^d$ defined by $w$ and
$w'$ is \'etale, because $(\varpi,w)$ is, and $\Gamma^+$ is the
pullback along it of the product of $\Gamma$ with the diagonal of
$\mathbb A^d$. Hence $\Gamma^+$ is closed in $M^+$ and \'etale over
$\Gamma\times\mathbb A^d$, which is \'etale over the pullback to
$Y_1^+\times U$ of the Hecke correspondence; the first end of a
modification is the bundle of $\varpi(y)$, as required. The points
of $\Gamma^+$ are the pairs of a point $h$ of $\Gamma$ and a point
of $Y_0^+$ over $h_0(h)$, and $h_*^+$ is one of them.

Consequently $\Gamma^+$ is smooth of codimension
$c+d=(n+d)-a$ in $M^+$. Its projection to $Y_0^+\times U$ is a base
change of the projection of $\Gamma$ to $Y_0\times U$, and its
projection to $Y_1^+\times U$ is the composite of the \'etale map
to $\Gamma\times\mathbb A^d$ with the product of the projection of
$\Gamma$ to $Y_1\times U$ and the identity of $\mathbb A^d$. Both
are smooth of relative dimension $a$. This is (1).

The conormal bundle of $\Gamma^+$ is the pullback of the product of
$N^*\Gamma$ with the conormal bundle of the diagonal, and the
latter maps isomorphically to the cotangent bundle of either factor
$\mathbb A^d$. The pullbacks of $\theta$ and $\theta'$ to $Y_0^+$
and $Y_1^+$ vanish on the directions of $\mathbb A^d$, so
$(\theta,-\theta',-\xi)$ is conormal to $\Gamma^+$ at $h_*^+$, with
the same $\xi$. The two projections from $N^*\Gamma^+$ to
$T^*Y_0^+\times U$ and to $T^*Y_1^+\times U$ are \'etale at every
point lying over a point at which the projections from $N^*\Gamma$
are \'etale. This gives (2) and (3).
\end{proof}

\subsection{Isolating one stalk in a Hecke fibre}
\label{rw:sec:isolation}

The hypothesis \eqref{fl:eq:total-hecke-input} is about the Hecke
transform of $\mathcal K$, that is, about an integral of
$\mathcal K$ over all modifications with a given second end. The
theorem is about $\mathcal K$ itself, near one point and in the
codirection of one test function $f$. This subsection passes from
the integral to one of its terms. We introduce a function $F$ of
the two ends of a modification and of $c$ auxiliary variables. On
$\Gamma$ it is $f$ of the first end, and at the base point its
differential in the direction of the second end and the leg is
$(\theta',\xi)$. Because $\xi\ne0$, the integral over the
modifications which end at the base point has zero specialization
cone. Among these modifications the chosen one is isolated in the
locus where the integrand can have a nonzero cone, because the
projection from the conormal bundle of $\Gamma$ to
$T^*Y_1\times U$ is \'etale there. So the term of the chosen
modification has zero cone by itself
(Lemma~\ref{rw:lem:isolated-hecke-contribution}). The next
subsection identifies this term with the specialization cone of
$\mathcal K$ on the hypersurface $f=0$.

In this subsection and the next, $(Y_0,Y_1,M,\Gamma)$ is a Hecke
chart at the chosen modification, of relative dimension $n$, and
$c=n-a$. Let $f$ be a function on $Y_0$, and let $y_0=h_0(h_*)$,
a point of the special fibre of $Y_0$ lying over $E_0$. Assume that
\[
 f(y_0)=0,\qquad df(y_0)=\theta ,
\]
where $\theta$ is the covector on $Y_0$ defined by the Higgs
field. Write $B=Y_1\times U$, and let
$x:M\to Y_0$ and $b:M\to B$ be the two components of the \'etale
map $M\to Y_0\times B$. Choose equations $g_1,\ldots,g_c$ for
$\Gamma$ in $M$ near $h_*$. On $M\times\mathbb A^c$ put
\[
 F(m,\zeta)=f(x(m))-\sum_{j=1}^c\zeta_jg_j(m).
\]
Here $x(m)$ is the image of $m$ in $Y_0$. It is the first end of
a modification ending at $b(m)$ exactly when $m$ lies in $\Gamma$.
Since $M$ is
\'etale over $Y_0\times B$, a tangent vector at $m$ is a pair of
tangent vectors at $x(m)$ and at $b(m)$. By
Definition~\ref{rw:def:hecke-chart}(2) the covector
$(\theta,-\theta',-\xi)$ is conormal to $\Gamma$ at $h_*$, so there
is a unique $\zeta_*$ with
$\sum_j\zeta_{*,j}\,dg_j=(\theta,-\theta',-\xi)$ at $h_*$. We write
$m_*$ for the image of $h_*$ in $M$, $b_*$ for $b(m_*)$ and $b'$
for $(m_*,\zeta_*)$. Then
$F(b')=0$ and
\begin{equation}\label{rw:eq:dF-at-base-point}
 d_xF=0,\qquad d_\zeta F=0,\qquad
 d_bF=(\theta',\xi)\qquad\text{at }b'.
\end{equation}

Let $q:\overline{\mathsf H}\to B$ be the pullback to $B$ of the
Hecke correspondence bounded by $\lambda_j$, with its proper
projection to the second end and the leg: a point of
$\overline{\mathsf H}$ over $(y_1,u)$ is a modification at $u$,
bounded by $\lambda_j$, whose second end is the bundle of $y_1$.
Let $\bar h_0:\overline{\mathsf H}\to\mathcal B$ be the first end,
and let $A$ be the Satake kernel of $V_{\lambda_j}$ on
$\overline{\mathsf H}$. The first end of a modification is a point
of the stack $\mathcal B$ and not of the chart $Y_0$; but $\Gamma$
is an \'etale neighbourhood of $h_*$ in $\overline{\mathsf H}$, and
on it $\bar h_0$ is the composite of $h_0:\Gamma\to Y_0$ with the
chart $Y_0\to\mathcal B$. Pulling back along $V(F)\to B$ gives a
proper map
\[
 q':\overline{\mathsf H}\times_BV(F)\longrightarrow V(F),
\]
and we call the pullback of $\bar h_0^*\mathcal K\otimes A$ to its
source the \emph{integrand}. The pushforward of the integrand along
$q'$ is the pullback of $\mathsf H_{V_{\lambda_j}}(\mathcal K)$
to $V(F)$.

\begin{lemma}[The isolated contribution]
\label{rw:lem:isolated-hecke-contribution}
Assume \eqref{fl:eq:total-hecke-input}, with $\mathcal K$ and all
$\mathcal K_{j,a}$ ULA over $S_1$. Then the specialization cone of
the integrand has zero stalk at the point $(h_*,b')$.
\end{lemma}
\begin{proof}
Let $\mathcal D$ be the specialization cone of the integrand.

\step{1}{the cohomology of $\mathcal D$ on the fibre of $q'$ over
$b'$ vanishes} By \eqref{rw:eq:dF-at-base-point} and
$\xi\ne0$, the differential of $F$ at $b'$ is not zero in the
direction of the leg. Hence the projection $V(F)\to Y_1$ is smooth
near $b'$. The pullback of $\mathcal K_{j,a}$ along a smooth map is
ULA over $S_1$, and it stays so after tensoring with the pullback
of the lisse sheaf $\mathcal E_{j,a}$. By \eqref{fl:eq:total-hecke-input},
the pullback of the Hecke transform to $V(F)$ therefore has zero
specialization cone at $b'$. Since $\Delta$ commutes with the
proper pushforward $q'_*$,
\begin{equation}\label{rw:eq:fibre-cohomology-vanishes}
 R\Gamma\bigl(q'^{-1}(b'),\mathcal D\bigr)=0.
\end{equation}
This statement concerns the whole fibre, which is the closed
Schubert variety of modifications ending at $b_*$; it has no
analogue for an open part of the fibre.

\step{2}{near $h_*$, the restriction of $\mathcal D$ to the fibre
is supported at $h_*$} Since $\Delta$ commutes with \'etale
pullback, we may compute near $h_*$ on the \'etale neighbourhood
$\Gamma$ of $h_*$ in $\overline{\mathsf H}$. The kernel $A$ is
lisse of rank one there. Up to this factor the integrand is the
pullback of $\mathcal K$ along
\[
 \Gamma\times_BV(F)\longrightarrow Y_0,\qquad
 (h,m,\zeta)\longmapsto h_0(h).
\]
Since the pullback of $\mathcal K$ to the smooth chart $Y_0$ is
ULA, the cone $\mathcal D$ vanishes at every point where this map
is smooth. Its source is the hypersurface $F(m,\zeta)=0$ in
$(\Gamma\times_B M)\times\mathbb A^c$, a scheme which is \'etale over
$\Gamma\times Y_0\times\mathbb A^c$; so the map is smooth at a
point unless $dF$ vanishes there on all tangent vectors with
$dh_0=0$. At a point $(h,b')$ of the fibre over $b'$, the
derivatives of $F$ in $x$ and $\zeta$ are those of
\eqref{rw:eq:dF-at-base-point} and vanish. The remaining tangent
vectors are those of $\Gamma$ at $h$ with $dh_0=0$, on which $dF$
is the covector $(\theta',\xi)$. Hence, if the cone is not
zero at $(h,b')$, then $(\theta',\xi)$ vanishes on
$\ker(dh_0)\subset T_h\Gamma$; in other words,
$(\theta_0,-\theta',-\xi)$ is conormal to $\Gamma$ at $h$ for some
covector $\theta_0$ at $h_0(h)$.

Let $\mathcal Z$ be the set of these points $h$; it is closed in
the fibre. Since the projection of $\Gamma$ to $Y_0\times U$ is
smooth, $dh_0$ is surjective, so $\theta_0$ is determined by $h$,
and it depends continuously on $h\in\mathcal Z$. Thus
$h\mapsto(h;\theta_0,-\theta',-\xi)$ is a continuous section of
$N^*\Gamma$ over $\mathcal Z$. Its values lie in the fibre of the
projection $N^*\Gamma\to T^*Y_1\times U$ over the fixed point
defined by $(b_*,\theta')$ and the leg, and its value at $h_*$ is
the point $(h_*;\theta,-\theta',-\xi)$. By
Definition~\ref{rw:def:hecke-chart}(2) this projection
is \'etale at that point, which is therefore isolated in its
fibre. Hence $h_*$ is isolated in $\mathcal Z$. As
$\Gamma\to\overline{\mathsf H}$
is \'etale, hence open, there is a neighbourhood
$\mathcal N$ of $h_*$ in $q'^{-1}(b')$ such that
$\mathcal D|_{\mathcal N}$ is supported at $h_*$.

\step{3}{conclusion} Put $F_*=q'^{-1}(b')$. By step~2 the complex
$\mathcal D|_{F_*}$ vanishes on $\mathcal N-\{h_*\}$. So it is the
direct image of its restriction to the union of the two disjoint
closed subsets $\{h_*\}$ and $F_*-\mathcal N$, and it is the
direct sum of a complex supported at $h_*$, with stalk
$\mathcal D_{(h_*,b')}$, and of a complex supported away from
$h_*$. Thus $\mathcal D_{(h_*,b')}$ is a
direct summand of \eqref{rw:eq:fibre-cohomology-vanishes} and
vanishes.
\end{proof}

\subsection{Removing the auxiliary variables}
\label{rw:sec:stabilization}

Lemma~\ref{rw:lem:isolated-hecke-contribution} is a statement about
the hypersurface $F=0$ in
$(\Gamma\times_B M)\times\mathbb A^c$. We now show that this
hypersurface differs from $V(f)$ by a nondegenerate quadratic form
in additional variables, and that such a form does not affect the
specialization cone.

\begin{lemma}[Hyperbolic coordinates]
\label{rw:lem:exact-hyperbolic-coordinates}
Near $(h_*,b')$ there are functions $r_1,\ldots,r_n$ and
$s_1,\ldots,s_n$ on $(\Gamma\times_B M)\times\mathbb A^c$, vanishing
at $(h_*,b')$, such that the map
\[
 (\Gamma\times_B M)\times\mathbb A^c\longrightarrow
 (Y_0\times U)\times\mathbb A^{2n},\qquad
 (h,m,\zeta)\longmapsto
 \bigl(h_0(h),\operatorname{leg}(h),r,s\bigr),
\]
is \'etale at $(h_*,b')$ and
\begin{equation}\label{fl:eq:exact-quadratic}
 F=f(h_0(h))+\sum_{i=1}^nr_is_i.
\end{equation}
\end{lemma}
\begin{proof}
Choose \'etale coordinates $x_1,\ldots,x_n$ on $Y_0$ near $y_0$ and
put $s_i=x_i(x(m))-x_i(h_0(h))$. Because the $x_i$ are \'etale
coordinates, the locus $s=0$ coincides near the point with the
locus $x(m)=h_0(h)$, which inside $\Gamma\times_BM$ is
$\Gamma\times_{Y_0\times B}M$. This scheme is \'etale over
$\Gamma$, and the closed immersion $\iota:\Gamma\to M$ defines a
section of it, which is an open immersion. So near $(h_*,b')$ the
functions $s_i$ generate the ideal of the graph $m=\iota(h)$, the
variable $\zeta$ being free. A function that vanishes on the graph is therefore a
combination of the $s_i$: there are functions $F_i$ and $G_{ji}$
with
\[
 f(x(m))-f(h_0(h))=\sum_is_iF_i,\qquad
 g_j(m)=\sum_is_iG_{ji};
\]
the second function vanishes on the graph because
$g_j(\iota(h))=0$ for $h\in\Gamma$. With
$r_i=F_i-\sum_j\zeta_jG_{ji}$, substitution into the definition of
$F$ gives \eqref{fl:eq:exact-quadratic} as an identity of
functions. We differentiate \eqref{fl:eq:exact-quadratic} with
respect to the \'etale coordinate $x_i$, with $h$ fixed: on the
locus $s=0$ the function $r_i$ is the partial
derivative of $F$ in $x_i$; in particular $r$ vanishes at
$(h_*,b')$ by \eqref{rw:eq:dF-at-base-point}.

It remains to show that the map is \'etale. Its source and target
are smooth over $S_1$, of relative dimensions
\[
 \dim\bigl((\Gamma\times_B M)\times\mathbb A^c\bigr)
 =(n+1+a)+n+(n-a)\qquad\text{and}\qquad (n+1)+2n,
\]
which are equal, so it suffices to show that a tangent vector at
$(h_*,b')$ killed by the differential of the map is zero. Such a
vector has $dh_0=0$ and $d\operatorname{leg}=0$, and then $ds=0$
gives $dx=0$. What remains are the $a$ directions of $\Gamma$ in
the fibre of $(h_0,\operatorname{leg})$ and the $c$ directions of
$\zeta$. On the locus $s=0$, to which the vector is tangent, $r_i$
is the partial derivative of $F$ in $x_i$, that is, the $i$-th
component of the covector $df-\sum_j\zeta_jd_xg_j$ at the point
$h_0(h)$ of $Y_0$. The first term does not change along the
remaining directions, since they fix $h_0(h)$. The derivative of
$r$ along them is therefore, up to sign, the tangent map of the
projection from $N^*\Gamma$ to the covector at the first end, with
the first end and the leg fixed. That map is injective by
Definition~\ref{rw:def:hecke-chart}(2), so the vector is
zero.
\end{proof}

\begin{lemma}[Quadratic stabilization]
\label{fl:lem:quadric-detection}
Let $Z$ be a scheme smooth over $S_1$, let $f$ be a function on
$Z$, and let $\mathcal K$ be a complex on $Z$ that is ULA over
$S_1$. Let $\mathcal K_m$ be the pullback of $\mathcal K$ to the
hypersurface
\[
 \mathcal Q_m=\Bigl\{f+\sum_{i=1}^mr_is_i=0\Bigr\}
 \subset Z\times\mathbb A^{2m},
\]
and identify $V(f)$ with the locus $r=s=0$ in $\mathcal Q_m$. Then
\[
 \Delta_{Q_m}(\mathcal K_m)|_{V(f)_s}
 \simeq\Delta_{V(f)}(\mathcal K|_{V(f)})(-m)[-2m].
\]
In particular, if $\Delta_{Q_m}(\mathcal K_m)$ has zero stalk at a
point $z\in V(f)_s$, then so does
$\Delta_{V(f)}(\mathcal K|_{V(f)})$.
\end{lemma}
\begin{proof}
By induction it is enough to treat $m=1$: the function
$f+\sum_{i<m}r_is_i$ on $Z\times\mathbb A^{2m-2}$ and the pullback
of $\mathcal K$, which is again ULA, reduce the case of $m$ to that
of $m-1$.

For $m=1$, compactify the fibres of $\mathcal Q_1\to Z$ to the family of
conics
\[
 \bar q:\overline{\mathcal Q}=\{rs+fw^2=0\}\subset\mathbb P^2_Z
 \longrightarrow Z,
\]
so that $\mathcal Q_1$ is the open subscheme $w=1$. This family is the
pullback along $f:Z\to\mathbb A^1$ of the universal family
$\{rs+tw^2=0\}\subset\mathbb P^2\times\mathbb A^1$. The total space
of the universal family is smooth, and the map
$[r:s:w]\mapsto[r:w]=[-tw:s]$ identifies it with the blowup of
$\mathbb P^1\times\mathbb A^1$ at the point $([0:1],0)$. The
formulas for the cohomology of a blowup and of a projective bundle
\cite[Theorem~1.2 and Proposition~2.2.2.1]{Riou2014}, proper base
change along $f$ and the projection formula give
\[
 R\bar q_*\bar q^*\mathcal K
 \simeq\mathcal K\oplus\mathcal K(-1)[-2]
       \oplus i_*(\mathcal K|_{V(f)})(-1)[-2],
\]
where $i:V(f)\to Z$ is the inclusion. The decomposition is
constructed on the universal family, so it requires no regularity
of $V(f)$.

Apply $\Delta_Z$, which commutes with $R\bar q_*$ and with $i_*$.
On the right the first two summands vanish because $\mathcal K$ is
ULA, and the third becomes
$i_*\Delta_{V(f)}(\mathcal K|_{V(f)})(-1)[-2]$. On the left we get
$R\bar q_*\Delta_{\overline{\mathcal Q}}(\bar q^*\mathcal K)$. The map
$\bar q$ is smooth outside the locus $r=s=0$ over $V(f)$, which
lies in the chart $w=1$ and is the copy of $V(f)$ in the statement.
So $\Delta_{\overline{\mathcal Q}}(\bar q^*\mathcal K)$ is supported on that
locus, on which $\bar q$ restricts to the isomorphism onto $V(f)$.
Comparing the two sides gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison}]
\step{1}{the smooth case} If $df_y$ does not vanish on the tangent
space of the fibre of $\pi$ through $y$, then $V(f)\to\mathcal B$ is
smooth near $y$, and $\pi^*\mathcal K|_{V(f)}$ is ULA near $y$ as a
smooth pullback of $\mathcal K$.

\step{2}{reduction to a chart with parameters} Otherwise
$df_y=d\pi^*\theta$ for a Higgs field $\theta$ on the bundle
$E_0=\pi(y)$, and $\theta$ is not nilpotent by hypothesis. Some
invariant polynomial of $\theta$ is then a nonzero section of a
line bundle on the reduced curve, so it is nonzero at a point $u$
of the dense open $U$. Apply
Lemma~\ref{fl:lem:fixed-maximal-detectors}(3) to the germ of
$\theta$ at $u$; this gives $j$ and the chosen modification $h_*$,
and Lemma~\ref{rw:lem:hecke-cotangent-projections} gives $Q$ and
a Hecke chart $(Y_0',Y_1',M',\Gamma')$ of framed bundles.

Let $\mathcal B_Q\to\mathcal B$ be the stack of bundles with a
trivialization along $Q$; it is smooth over $\mathcal B$, and
$Y_0'\to\mathcal B_Q$ is \'etale. The fibre product
$Y\times_{\mathcal B}Y_0'$ is therefore smooth over $Y$, and it is
smooth over $Y_0'$, of some relative dimension $d$, because $\pi$
is smooth. Choose a point $z$ of it over $y$ and over the first end
of the chosen point of $\Gamma'$. By the local structure of smooth
morphisms, a neighbourhood $Y_0$ of $z$ admits an \'etale map to
$Y_0'\times\mathbb A^d$ over $Y_0'$. By
Lemma~\ref{rw:lem:hecke-chart-parameters}, $Y_0$ is the first
scheme of a Hecke chart $(Y_0,Y_1,M,\Gamma)$ at the chosen
modification, in which $h_0(h_*)=z$. Since
$\Delta$ commutes with smooth pullback, it suffices to prove the
theorem for the chart $Y_0$, the pullback of $f$ and the point
$y_0=z$. At that point the pullback of $f$ vanishes, and its
differential is the pullback of $\theta$ from $\mathcal B$, because
$df_y$ is. These are the hypotheses of
Section~\ref{rw:sec:isolation} for this Hecke chart.

\step{3}{conclusion} By
Lemma~\ref{rw:lem:isolated-hecke-contribution}, the specialization
cone of the integrand vanishes at $(h_*,b')$. Near that point the
integrand is, up to a lisse factor of rank one, the pullback of
$\mathcal K$ along $h_0$ to the hypersurface $F=0$ in
$(\Gamma\times_B M)\times\mathbb A^c$. By
Lemma~\ref{rw:lem:exact-hyperbolic-coordinates} this hypersurface
is \'etale, near $(h_*,b')$, over the hypersurface
$\{f+\sum r_is_i=0\}\subset(Y_0\times U)\times\mathbb A^{2n}$, and
on the latter the complex is pulled back along the projection to
$Y_0$. The point $(h_*,b')$ maps to the point with $r=s=0$ over
$(y_0,u)$, where $u$ is the leg of $h_*$. Since $\Delta$ commutes
with \'etale pullback, Lemma~\ref{fl:lem:quadric-detection},
applied with $Z=Y_0\times U$ and the pullback of $\mathcal K$,
which is ULA, shows that the specialization cone of the pullback of
$\mathcal K$ to $V(f)\times U$ vanishes at $(y_0,u)$. As
$V(f)\times U\to V(f)$ is smooth, the same holds on $V(f)$ at
$y_0$.
\end{proof}

\begin{corollary}[Local acyclicity along a transverse test function]
\label{fl:cor:phase-universal-local-acyclicity}
For the family of Theorem~\ref{fl:thm:compact-automorphic-family}
over the base $S$, let $Y\to\Bun_G(\mathcal C_S)$ be a smooth chart
and let $f:Y\to\mathbb A^1_S$ be a smooth function whose
differential lies outside the pullback of the nilpotent cone
except along a section $x_*$. Then, for every perfect coefficient
$P$, the pullback of $\mathcal F_P$ to $Y$ is ULA over
$\mathbb A^1_S$ away from $x_*$.
\end{corollary}
\begin{proof}
By the valuative criterion \cite[Corollary~3.10]{HS} it suffices to
test universal local acyclicity after base change along maps
$\operatorname{Spec}V\to\mathbb A^1_S$ from absolutely integrally
closed valuation rings of rank one. If the coordinate of
$\mathbb A^1$ pulls back to $t\in V$, the base change of $Y$ is the
hypersurface $f-t=0$ in $Y_V$. The Hecke identities
\eqref{fl:eq:total-hecke-input} hold for $\mathcal F_P$ over $S$
with the ULA complexes $\mathcal F_{P\otimes W_a}$ and lisse
factors on $U^\circ$ (Lemma~\ref{fl:lem:coarse-covariance} and
Theorem~\ref{fl:thm:compact-automorphic-family}), and they survive
base change to $V$, as does the density of the open set of legs in
every component. Theorem~\ref{fl:thm:noncharacteristic-hecke-comparison},
applied to the function $f-t$ on $Y_V$, gives the vanishing of the
specialization cone at every point outside $x_*$. The maps
$\operatorname{Spec}V\to\mathbb A^1_S$ include those that change
$t$ and the characteristic at once, and those that lie in a single
fibre of $S$.
\end{proof}

\subsection{The nilpotent cone at the canonical bundle}
\label{fl:sec:boundary-whittaker-geometry-section}

Let $C$ be a fibre of our family of curves, with dualizing line
bundle $\Omega_C$, and let $(L,L^2\simeq\Omega_C)$ be the theta
pair that is part of the data of the family
(Section~\ref{fl:sec:punctured-spectral-fibre}). Fix a pinning of $G$ and put
\[
 E_*=\lambda_{\rm pr}(L)\times^TG ,
\]
where $\lambda_{\rm pr}$ is the sum of the positive coroots.
A root of height $h$ contributes the line bundle $\Omega_C^h$ to
$\operatorname{ad}E_*$, so the pinned generators of the negative
simple root spaces define sections of
$\operatorname{ad}E_*\otimes\Omega_C$ that vanish nowhere. Their sum
is a Higgs field $\theta_*$ on $E_*$ that is regular nilpotent at
every point. We call $(E_*,\theta_*)$ the \emph{canonical point} of
the nilpotent cone.

\begin{proposition}[The nilpotent cone at the canonical point]
\label{fl:prop:regular-nilpotent-branch}
Suppose that $\Omega_C$ has positive degree on every component of
$C$. Near $(E_*,\theta_*)$ the global nilpotent cone is smooth and
Lagrangian, relative to the base. If $m_1,\ldots,m_r$ are the
exponents of $G$, its tangent space at $(E_*,\theta_*)$ is
\[
 \bigoplus_iH^1(C,\Omega_C^{-m_i}),
 \qquad\text{of rank}\quad
 \sum_i\operatorname{rk}H^1(C,\Omega_C^{-m_i})
 =\dim G\,(g(C)-1).
\]
The pair $(E_*,\theta_*)$ has no infinitesimal automorphisms, and
these statements commute with base change.
\end{proposition}
\begin{proof}
\step{1}{deformations} The centralizer of a regular nilpotent
element is a smooth commutative group scheme
\cite[Proposition~4.4.1]{Riche}, and the principal grading acts on
its Lie algebra with weights $-2m_i$. In characteristic zero the
second assertion is classical: for the element $f$ of a principal
$\mathfrak{sl}_2$-triple, the Lie algebra is a sum of irreducible
representations with highest weights $2m_i$, and the centralizer of
$f$ is spanned by their lowest weight vectors. In characteristic
$p$ we deduce it as follows. Let $A=\mathbb Z[1/|W_G|]$; the primes
which are not very good divide $|W_G|$, so the results of
\cite[\S4]{Riche} hold over $A$. Let $f$ be the sum of the root
vectors of the pinning for the negative simple roots. Its
centralizer is smooth over $A$, by
\cite[Proposition~4.4.1]{Riche} applied with the opposite Borel
subgroup, so the Lie algebra of the centralizer is a finite
locally free $A$-module. The principal
cocharacter acts on $f$ by $t^{-2}$, hence normalizes the
centralizer and acts on this module. The weight spaces are direct
summands, and their ranks are constant because
$\operatorname{Spec}A$ is connected. So the weights are the same in
characteristic $p$ as in characteristic zero. If the group
is semisimple but not simply connected, these results are applied
to its simply connected cover: under our hypothesis on the
characteristic the cover is a central \'etale isogeny, it induces
an isomorphism of Lie algebras, and the inverse image of the
centralizer of an element of the Lie algebra is the centralizer of
the same element. Twisting by
$E_*$ gives a smooth commutative group scheme $J$ over $C$ with
$\operatorname{Lie}J=\bigoplus_i\Omega_C^{-m_i}$. Because the orbit
map of the regular nilpotent orbit is smooth, every regular
nilpotent Higgs field near $\theta_*$ is locally conjugate to
$\theta_*$, and the pairs $(E,\theta)$ with $\theta$ regular
nilpotent near $(E_*,\theta_*)$ are the $J$-torsors near the
trivial one. Their automorphisms, deformations and obstructions are
$H^0$, $H^1$ and $H^2$ of $\operatorname{Lie}J$. Here $H^0=0$ by
the positivity of $\Omega_C$ and $H^2=0$ because $C$ is a curve.
Hence $H^1$ is locally free and commutes with base change, and the
space of such pairs is smooth with the stated tangent space. Since
being regular is an open condition and $C$ is proper, every
nilpotent Higgs field near $\theta_*$ is regular nilpotent, so this
space is a neighbourhood of $(E_*,\theta_*)$ in the nilpotent cone.
The rank is computed by Riemann--Roch and $\sum_i(2m_i+1)=\dim G$.

\step{2}{the Lagrangian property} Let $(E,\theta)$ be a point of
the germ. By step 1 it is locally isomorphic to $(E_*,\theta_*)$,
and a tangent vector to the germ at this point is represented by a
cocycle $\gamma$ with values in the centralizer of $\theta$, which
is locally $\operatorname{Lie}J$. The Liouville form, evaluated on
this tangent vector, is the Serre duality pairing of $\gamma$ with
$\theta$, that is, the class of the cocycle $\kappa(\theta,\gamma)$
with values in $\Omega_C$. Locally $\theta$ has principal weight
$-2$ and $\gamma$ has weights $-2m_i<0$, while $\kappa$ pairs only
opposite weights; so $\kappa(\theta,\gamma)=0$. Thus the Liouville
form vanishes at every point of the germ, and therefore so does the
symplectic form.

The rank computed in step~1 is $\dim G\,(g-1)$, the dimension of
the stack of bundles. Now let $h:Y\to\Bun_G$ be a smooth chart of
relative dimension $r$, for instance a chart of framed bundles. The
pullback of the germ to $T^*Y$ consists of the covectors
$dh^*\theta$ at the points of $Y$ over the germ. It is smooth of
dimension $\dim G\,(g-1)+r=\dim Y$, half the dimension of $T^*Y$,
the $r$ directions of the fibres of $h$ being included. The
Liouville form of $T^*Y$ vanishes on it: evaluated on a tangent
vector it is the pairing of $\theta$ with the image of that vector
in the tangent space of $\Bun_G$, which is the Liouville form of
$T^*\Bun_G$ on a vector tangent to the germ, and that is zero by
what was just shown. So the pullback of the germ to every smooth
chart is Lagrangian; this is the form in which the statement is
used.
\end{proof}

\subsection{A homogeneous test function defined over $\mathbb F_q$}
\label{fl:sec:graded-morse-chart}

We now construct a chart at the canonical point and a test
function on it. Two requirements shape the construction. The
function must be homogeneous for a $\mathbb G_m$-action, because
Section~\ref{fl:sec:conservation} uses the action to compare
vanishing cycles at different points of $S$. And the chart, its
distinguished point and the function must be defined over
$\mathbb F_q$, because the final trace is taken over that field.

Work first over the complete local base
$S_0=\operatorname{Spec}R_0[[\varepsilon]]$, whose closed point
$s_0$ has residue field $\mathbb F_q$; the objects over $S$ are
obtained by pullback. Choose a divisor $Q$ in the smooth locus of
the curve over $S_0$, so large that
$H^0(C,\operatorname{End}(V(E_*))(-Q))=0$ for a faithful
representation $V$; by the theorem on cohomology and base change
this holds on every fibre. Bundles near $E_*$ with a trivialization
along $Q$ then have no nontrivial automorphisms, and since
deformations of bundles on a curve are unobstructed they form a
smooth algebraic space $\mathscr X_{\rm fr}$ over $S_0$, which is
quasi-separated with affine diagonal. The divisor $Q$ is finite
over the local base $S_0$, so $L$ is trivial along $Q$; a
trivialization of $L$ along $Q$ gives one of $E_*$, through its
torus reduction, and hence a section
$c:S_0\to\mathscr X_{\rm fr}$.

Changing the trivialization of a bundle along $Q$ by the constant
element $\lambda_{\rm pr}(t)$ defines an action of $\mathbb G_m$ on
$\mathscr X_{\rm fr}$. It does not change the underlying bundle,
and it fixes $c$, because $\lambda_{\rm pr}(t)$ is an automorphism of
$E_*$. This automorphism multiplies $\theta_*$ by $t^{-2}$. So
$\theta_*$, as a covector at $c$, is an eigenvector of the action,
of weight $2$ or $-2$ according to the conventions for induced
actions. We fix the direction of the action, replacing $t$ by
$t^{-1}$ if necessary, so that the weight is two in the following
sense: on a chart with an action, the differential at a fixed point
of a function of weight two has the same weight as $\theta_*$.
Finally, let $\mathbb G_m$ act on the cotangent bundle by the
induced action composed with that scaling of the fibres, by $t^2$
or $t^{-2}$, which fixes $\theta_*$. This action preserves the
graph of the differential of every function of weight two. It
preserves the pullback of the nilpotent cone, which is stable under
the induced action, since that action does not change the
underlying bundle, and under scaling. The symplectic form is
homogeneous for it, and we normalize the grading it induces on
tangent spaces at fixed points so that the symplectic form has
weight two.

\begin{lemma}[An equivariant chart through the canonical point]
\label{rw:lem:equivariant-chart-section}
There are a $\mathbb G_m$-equivariant \'etale morphism
$u:Y\to\mathscr X_{\rm fr}$ with $Y$ affine over $S_0$, and a
$\mathbb G_m$-fixed section $x_*:S_0\to Y$ with $u\circ x_*=c$,
such that $x_*(s_0)$ is an $\mathbb F_q$-rational point. After
replacing $Y$ by a $\mathbb G_m$-stable affine open subscheme
containing $x_*$, there are homogeneous \'etale coordinates on $Y$
that vanish along $x_*$.
\end{lemma}
\begin{proof}
\step{1}{the chart} By \cite[Corollary~10.2]{AHR}, applied to the
fixed point $c(s_0)$ of the action of the group $\mathbb G_m$ of
multiplicative type on $\mathscr X_{\rm fr}$, which is locally of
finite presentation, there is a $\mathbb G_m$-equivariant \'etale
map $u:(Y,y_0)\to(\mathscr X_{\rm fr},c(s_0))$ with $Y$ affine,
inducing an isomorphism of residue fields and of stabilizers at
$y_0$. So $y_0$ is an $\mathbb F_q$-rational fixed point.

\step{2}{the section} Form the fibre product
\[
\begin{tikzcd}[column sep=large,row sep=large]
 V=S_0\times_{\mathscr X_{\rm fr}}Y
   \arrow[r,"v"]\arrow[d,"p"'] & Y\arrow[d,"u"]\\
 S_0\arrow[r,"c"'] &\mathscr X_{\rm fr}.
\end{tikzcd}
\]
The map $p$ is \'etale, $V$ is affine because the diagonal of
$\mathscr X_{\rm fr}$ is affine, and $y_0$ defines a rational point
of the closed fibre of $p$. Since $S_0$ is henselian, there is a
unique section $h$ of $p$ through this point
\cite[Tag~04GR]{StacksProject}. Put $x_*=v\circ h$.

\step{3}{the section is fixed} Let $\mathbb G_m$ act trivially on
$S_0$. Then $V$ inherits an action over $S_0$. The geometric fibres
of $p$ are discrete and $\mathbb G_m$ is connected, so the action
is trivial on every geometric fibre. The locus in
$\mathbb G_m\times_{S_0}V$ where the action map agrees with the
projection is open, because $V/S_0$ is \'etale, and it contains
every geometric point. So the action on $V$ is trivial, and $h$,
hence $x_*$, is fixed.

\step{4}{homogeneous coordinates} Let $\mathcal I$ be the ideal of
$x_*(S_0)$ in $Y$. The conormal module $\mathcal I/\mathcal I^2$ is
free of finite rank over the local ring of $S_0$ and is graded by
the weights of $\mathbb G_m$. Lift a homogeneous basis to
homogeneous elements of $\mathcal I$; this is possible because
taking a homogeneous component commutes with the surjection
$\mathcal I\to\mathcal I/\mathcal I^2$. These functions define an
equivariant map from $Y$ to an affine space with a linear action,
which is \'etale along $x_*$. The locus where it is not \'etale is
closed and $\mathbb G_m$-stable. Take a function vanishing on that
locus and nonzero at $y_0$; its component of weight zero has the
same value at $y_0$ and still vanishes on the locus, since the
ideal of a stable closed subscheme is graded. Inverting it gives a
stable affine open subscheme containing $x_*$ on which the map is
\'etale.
\end{proof}

The symplectic vector space in the next proof is the tangent space
$\mathsf E$ of the cotangent bundle of $Y$ at $(x_*,\theta_*)$,
with its grading by the weights of $\mathbb G_m$. It contains two
graded Lagrangian subspaces: the tangent space
$\Lambda_{\rm vert}$ of the cotangent fibre, and the tangent space
$\Lambda_{\rm nilp}$ of the nilpotent cone, which is Lagrangian by
Proposition~\ref{fl:prop:regular-nilpotent-branch}. The graph of
the differential of a function $f$ with $df(x_*)=\theta_*$ is a
Lagrangian complement of $\Lambda_{\rm vert}$, and it is graded if
$f$ is homogeneous of weight two. We need it to be a complement of
$\Lambda_{\rm nilp}$ as well.

\begin{lemma}[A transverse homogeneous test function]
\label{fl:lem:graded-morse-chart}
After replacing $Y$ by its product with a graded vector space and
by a $\mathbb G_m$-stable affine open neighbourhood of $x_*$, there
is a function $f$ on $Y$, homogeneous of weight two and smooth over
the base, such that the graph of $df$ meets the pullback of the
nilpotent cone exactly along $x_*$, and transversally:
\begin{equation}\label{fl:eq:homogeneous-morse-graph}
 \operatorname{graph}(df)\cap\Nilp_Y=x_*(S_0).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{linear algebra} Put
$I=\Lambda_{\rm vert}\cap\Lambda_{\rm nilp}$ and choose a graded
decomposition
\[
 \mathsf E=(I\oplus I^\vee(2))\oplus(U_+\oplus U_-),
 \qquad \Lambda_{\rm nilp}=I\oplus U_+,
 \qquad \Lambda_{\rm vert}=I\oplus U_-,
\]
in which the two summands in parentheses are orthogonal, $U_+$ and
$U_-$ are Lagrangian in the second, and $I^\vee(2)$ is an isotropic
graded complement of $I$ in the first. Such a decomposition exists:
graded complements of $I$ in $\Lambda_{\rm nilp}$ and
$\Lambda_{\rm vert}$ pair perfectly, and a graded complement of $I$
in the orthogonal of $U_+\oplus U_-$ is made isotropic by
subtracting half of its alternating self-pairing.

A common graded Lagrangian complement of $U_+$ and $U_-$ need not
exist; see Remark~\ref{rw:rem:grading-obstruction}. We therefore
enlarge the chart. Replace $Y$ by $Y\times U_-^{\rm new}$, where
$U_-^{\rm new}$ is a copy of $U_-$ as a graded vector space. This
adds to $\mathsf E$ the symplectic space
$U_-^{\rm new}\oplus U_+^{\rm new}$, where $U_+^{\rm new}$ consists
of the new cotangent directions; we identify it with a copy of
$U_+$ in such a way that the new symplectic form is the negative
of the old one under the two identifications. The vertical subspace
becomes $\Lambda_{\rm vert}\oplus U_+^{\rm new}$, and the tangent
space of the pulled-back nilpotent cone becomes
$\Lambda_{\rm nilp}\oplus U_-^{\rm new}$. Consider
\[
 \Lambda=I^\vee(2)\oplus
 \{u_++u_+^{\rm new}\}\oplus
 \{u_-+u_-^{\rm new}\},
\]
where $u_\pm$ runs through $U_\pm$ and $u_\pm^{\rm new}$ is its
copy. It is graded, and it is isotropic because the two symplectic
forms cancel on the last two summands; it has half the dimension,
so it is Lagrangian. Comparing components shows that it meets both
$\Lambda_{\rm nilp}\oplus U_-^{\rm new}$ and
$\Lambda_{\rm vert}\oplus U_+^{\rm new}$ in zero.

\step{2}{the function} As a Lagrangian complement of the vertical
subspace, $\Lambda$ is the graph of a symmetric bilinear form on
the tangent space of the enlarged chart at $x_*$, homogeneous of
weight two. This holds on the closed fibre; lift the form to a
homogeneous symmetric form in the homogeneous coordinates of
Lemma~\ref{rw:lem:equivariant-chart-section} over $S_0$, and let
$q$ be half the associated quadratic form. Let $e_0$ be the linear
function of weight two in these coordinates with
$de_0=\theta_*$ along $x_*$, and put $f=e_0+q$. Then
$df=\theta_*$ along $x_*$ and the tangent space of
$\operatorname{graph}(df)$ at $x_*(s_0)$ is $\Lambda$. The
determinant expressing transversality to the nilpotent cone is a
unit at $s_0$, hence a unit over the local base $S_0$.

\step{3}{shrinking} Let $Z_f\subset Y$ be the closed subscheme
where $\operatorname{graph}(df)$ meets $\Nilp_Y$. By
transversality it is \'etale over $S_0$ along $x_*$, and $f$ is
smooth there because $\theta_*\ne0$. We shrink $Y$ twice. First we
remove the closed subset where $Z_f$ is not \'etale over $S_0$ or
$f$ is not smooth; it is stable under the action and does not
meet $x_*(S_0)$. After this $Z_f$ is \'etale and separated over
$S_0$, so the section $x_*$ is open and closed in it, and we
remove $Z_f-x_*(S_0)$, which is again closed and stable. Each
time the result is an affine open subset, stable under the action,
which contains the whole section: if $J$ is the homogeneous ideal
of the subset to be removed and $\mathcal I$ the ideal of the
section, then $J+\mathcal I=\mathcal O_Y$, so $J$ contains an
element equal to $1$ along the section; its component of degree
zero has the same property, and we invert it.
\end{proof}

\begin{remark}[Why the chart is enlarged]
\label{rw:rem:grading-obstruction}
In a symplectic plane with weights $0$ and $2$, the two weight
lines are the only graded Lagrangian subspaces, so they have no
common graded complement. After one coordinate is added, the
quadratic form $xy$ of weight two has Hessian determinant $-1$ and
supplies one. The enlargement in
Lemma~\ref{fl:lem:graded-morse-chart} does this for all weights at
once. It depends only on the chart, so the same function $f$
serves for every coefficient $P$.
\end{remark}

Pulling back along $S\to S_0$ gives the chart, the section $x_*$
and the test function $f$ used in
Section~\ref{fl:sec:conservation}. By construction their special
fibres and the point $x_*(s_0)$ are defined over $\mathbb F_q$.

\subsection{The microstalk on the generic fibre}
\label{rw:sec:generic-microstalk}

On the generic fibre the curve is smooth and proper over a field of
characteristic zero, and the vanishing cycles of $f$ at $x_*$ can
be computed.

\begin{proposition}[The microstalk is the Whittaker coefficient]
\label{fl:lem:vacuum-microstalk-comparison}
On the geometric generic fibre there is an isomorphism of functors
on $\operatorname{Perf}(\mathfrak F_\rho)$,
\begin{equation}\label{fl:eq:generic-microstalk}
 (R\Phi_f\mathcal F_P)_{x_*}[-1]
 \simeq\Gamma(\mathfrak F_\rho,P)\otimes L_{\rm shift},
\end{equation}
where $L_{\rm shift}$ is a graded line that does not depend on $P$.
\end{proposition}

The proof is given at the end of the section. It has four
ingredients, of different kinds, which we state as separate lemmas:
a passage from \'etale sheaves to sheaves in the classical topology
(Lemma~\ref{rw:lem:microstalk-classical-reduction}); the theorem of
Nadler and Taylor (Input~\ref{rw:in:microstalk}); a computation of
vanishing cycles of a homogeneous function
(Lemmas~\ref{rw:lem:weight-two-vanishing-cycles},
\ref{rw:lem:twisted-unipotent-chart}
and~\ref{rw:lem:homogeneous-vanishing-cycles}); and the comparison
of two kernels by a calculation with $D$-modules
(Lemma~\ref{rw:lem:poincare-kernel}).

Both sides of \eqref{fl:eq:generic-microstalk} are composites of
$P\mapsto\mathcal F_P$ with a functor on constructible sheaves with
nilpotent singular support on $\Bun_G(C)$, where $C$ is the generic
fibre, a smooth proper curve over the algebraically closed field
$K_{\rm geom}$ of characteristic zero: on the left the functor
$\mu=(R\Phi_f(-))_{x_*}[-1]$, on the right, by
\eqref{fl:eq:puncture-vacuum}, the functor
$\operatorname{Wh}=\operatorname{RHom}(\operatorname{Poinc}^{\rm Vac}_!,-)$.
So the proposition says that
$\mu\simeq\operatorname{Wh}\otimes L_{\rm shift}$. Vanishing cycles
are normalized by the triangle $i^*\to R\Psi\to R\Phi$.

The functors $\mu$ and $\operatorname{Wh}$ make sense in three
settings: for \'etale sheaves over $K_{\rm geom}$, for \'etale
sheaves over $\mathbb C$, and for sheaves of $k$-vector spaces in
the classical topology. We write $\mu^{\rm cl}$ and
$\operatorname{Wh}^{\rm cl}$ for the functors in the third setting.

\begin{lemma}[Reduction to the classical topology]
\label{rw:lem:microstalk-classical-reduction}
Choose an embedding of $K_{\rm geom}$ in $\mathbb C$. If there is
an isomorphism
$\mu^{\rm cl}\simeq\operatorname{Wh}^{\rm cl}\otimes L_{\rm shift}$
of functors on sheaves of $k$-vector spaces with nilpotent singular
support, in the classical topology, on the stack of bundles of the
complex curve $C\otimes_{K_{\rm geom}}\mathbb C$, then there is an
isomorphism $\mu\simeq\operatorname{Wh}\otimes L_{\rm shift}$ of
functors on \'etale sheaves with nilpotent singular support on
$\Bun_G(C)$.
\end{lemma}
\begin{proof}
An embedding exists, because $K_{\rm geom}$ has the cardinality of
the continuum.

\emph{The form of the two functors.} Let $\pi:Y\to\Bun_G(C)$ be the
chart, a smooth map from a scheme of finite type. Then
$\mu(\mathcal F)$ is, up to a shift, the stalk at the rational
point $x_*$ of the vanishing cycles of $\pi^*\mathcal F$ for the
function $f$ on $Y$. The object $\operatorname{Poinc}^{\rm Vac}_!$
is the direct image with compact supports, along a map
$p_{\rm W}$ to $\Bun_G(C)$ from a stack of finite type, of a
complex $\mathcal K_{\rm W}$ obtained by the six operations from
constant sheaves \cite[\S1.1.1]{GR2025}\cite[\S3.3]{GLCI2024}; so
$\operatorname{Wh}(\mathcal F)=\operatorname{RHom}(\mathcal K_{\rm W},
p_{\rm W}^!\mathcal F)$. Thus each of the two functors is a
pullback to a stack of finite type, followed by operations on that
stack: the functor $\operatorname{RHom}$ out of a fixed complex in
one case, vanishing cycles at a point of a scheme in the other.

\emph{From $K_{\rm geom}$ to $\mathbb C$.} For stacks of finite
type over the field $K_{\rm geom}$, the six operations on
constructible complexes commute with the base change to
$\mathbb C$: for direct images this is the generic base change
theorem over the base $\operatorname{Spec}K_{\rm geom}$
\cite[Th.~finitude, Th\'eor\`eme~1.9]{SGA4half}; inverse images,
direct images with compact supports and tensor products commute
with every base change; and the extraordinary inverse image and the
internal $\operatorname{Hom}$ are reduced, by a decomposition into
strata on which the complexes are lisse, to direct images along
immersions and to smooth pullbacks. Moreover the pullback
functor is fully faithful on constructible complexes, the
cohomology of such a complex being unchanged by an extension of
algebraically closed fields. Vanishing cycles commute with the
change of trait from the henselization of
$\mathbb A^1_{K_{\rm geom}}$ at the origin to that of
$\mathbb A^1_{\mathbb C}$
\cite[Th.~finitude, Proposition~3.7]{SGA4half}. Singular supports
are compatible with extension of the base field: for torsion
coefficients this is \cite[Theorem~1.4(iii)]{Beilinson2016}, and for
coefficients in an algebraic extension of $\mathbb Q_\ell$ it is
\cite[Theorem~1.5(xi)]{Barrett2024}. We apply this on smooth charts
of finite type; the nilpotent cone is also compatible with the
extension of the base field, so nilpotence is preserved.

\emph{From \'etale sheaves to the classical topology.} Over
$\mathbb C$ there is a fully faithful functor from constructible
\'etale $k$-sheaves to constructible sheaves of $k$-vector spaces
in the classical topology, which commutes with the direct and
inverse images of both kinds
\cite[\S2.2.1]{GR2025}\cite[\S6.1.2]{BBD1982} and with vanishing
cycles \cite[Expos\'e~XIV, Th\'eor\`eme~2.8]{SGA7II}, and which
preserves nilpotence of the singular support on $\Bun_G(C)$
\cite[\S2.2.2]{GR2025}. Being fully faithful, it preserves
$\operatorname{RHom}$. It sends the complex $\mathcal K_{\rm W}$ to
the complex defined by the same recipe.

\emph{Conclusion.} Let $\operatorname{an}$ denote the composite of
the two functors of comparison, from nilpotent \'etale sheaves on
$\Bun_G(C)$ to nilpotent sheaves in the classical topology on the
stack of bundles of the complex curve. By the two paragraphs above
there are isomorphisms of functors
$\mu\simeq\mu^{\rm cl}\circ\operatorname{an}$ and
$\operatorname{Wh}\simeq\operatorname{Wh}^{\rm cl}\circ\operatorname{an}$.
They are isomorphisms of functors on the homotopy categories which
commute with the shift, and this is all we need (Remark
\ref{rw:rem:homotopy-naturality}). Composing the given isomorphism
with $\operatorname{an}$ gives the assertion.
\end{proof}

The comparison with the classical topology is used only to
produce this isomorphism of functors. The action of Frobenius is
brought in afterwards, on the \'etale side
(Proposition~\ref{fl:prop:composite-trace-nonzero}, step~3).

\emph{From here to the proof of
Proposition~\ref{fl:lem:vacuum-microstalk-comparison}, $C$ is a
smooth proper complex curve, and all sheaves are sheaves of
$k$-vector spaces in the classical topology.} Let
$i:\Bun_N^\omega\to\Bun_G$ be the stack of $N$-bundles twisted by
the torus bundle of $E_*$, and let
$f_N:\Bun_N^\omega\to\mathbb A^1$ be the sum of the coordinates on
the simple root spaces. The one-parameter group $\lambda_{\rm pr}$ acts
on $\Bun_N^\omega$, fixing $E_*$ and contracting to it, and $f_N$
has weight two. So $f_N$ descends to
\[
 \bar f:\Bun_N^\omega/\mathbb G_m\longrightarrow
 [\mathbb A^1/\mathbb G_m],
\]
where $\mathbb G_m$ acts on $\mathbb A^1$ with weight two. Let
$i_{\mathbb G_m}:\Bun_N^\omega/\mathbb G_m\to\Bun_G$ be the map
induced by $i$, let $j:B\mu_2\to[\mathbb A^1/\mathbb G_m]$ be the
open point, and let $k[\mu_2]$ be the regular representation.

Two steps below identify the cohomology of a space which an
action contracts to a point with the stalk at that point. We state
this once, in the form in which it is used.

\begin{lemma}[Contraction by an action with positive weights]
\label{rw:lem:positive-weight-contraction}
Let $\mathbb R_{>0}$ act on $E=\mathbb C^n$ by
\[
 r\cdot(z_1,\ldots,z_n)=(r^{w_1}z_1,\ldots,r^{w_n}z_n)
\]
with integers $w_i>0$, and let $\mathcal F$ be a bounded
constructible complex on $E$ whose cohomology sheaves are locally
constant along the orbits. Then the restriction map
\[
 R\Gamma(E,\mathcal F)\longrightarrow\mathcal F_0
\]
is an isomorphism. More generally, let $f:E\to\mathbb C$ be a
polynomial which is homogeneous of weight $d>0$ for this action,
let $\epsilon>0$, and let $U_\epsilon\subset E$ be the open subset
where $|f|<\epsilon$. Then the restriction map
$R\Gamma(U_\epsilon,\mathcal F)\to\mathcal F_0$ is an isomorphism.
\end{lemma}

These are restriction maps. So they are natural in $\mathcal F$,
and compatible with the restriction from $U_\epsilon$ to
$U_{\epsilon'}$ for $\epsilon'<\epsilon$.

\begin{proof}
Write $z_i=x_i+\sqrt{-1}\,y_i$, and let
$v=\sum_iw_i(x_i\partial_{x_i}+y_i\partial_{y_i})$ be the vector
field of the action. Away from the origin the action is free, and
locally $E$ is the product of an interval of an orbit and a
transversal. The cohomology sheaves of $\mathcal F$ are locally
constant along the orbits, so over $E\setminus\{0\}$ the
microsupport of $\mathcal F$ consists of covectors which vanish on
$v$ \cite[Proposition~4.1.2(ii)]{KS1985}. At the origin $v=0$.

Choose an integer $D>0$ divisible by all the $w_i$, and put
\[
 \rho(z)=\sum_i|z_i|^{2D/w_i}.
\]
This is a polynomial in the $x_i$ and $y_i$. It is proper, it
vanishes only at the origin, and $d\rho(v)=2D\rho$. So away from
the origin $d\rho$ does not vanish on $v$, and the conormal
directions of the level sets of $\rho$ do not meet the microsupport
of $\mathcal F$. The open sets $E_s=\{\rho<s\}$, $s>0$, are
relatively compact, increase with $s$ and exhaust $E$. By the
theorem on noncharacteristic deformations
\cite[Theorem~4.4.1(1)]{KS1985} the restriction maps
\[
 R\Gamma(E,\mathcal F)\longrightarrow R\Gamma(E_s,\mathcal F)
\]
are isomorphisms. The sets $E_s$ form a basis of neighbourhoods of
the origin, so the colimit of the right-hand side as $s\to0$ is
$\mathcal F_0$. This proves the first assertion.

For the second, replace $\rho$ by the function
\[
 \rho_\epsilon=\rho+\frac{|f|^2}{\epsilon^2-|f|^2}
\]
on $U_\epsilon$. It is smooth and vanishes only at the origin. The
set where $\rho_\epsilon\le s$ is compact: on it $\rho\le s$ and
$|f|^2\le s\epsilon^2/(1+s)<\epsilon^2$. Since $|f|^2$ is
homogeneous of weight $2d$,
\[
 d\rho_\epsilon(v)=2D\rho
   +\frac{2d\,\epsilon^2|f|^2}{(\epsilon^2-|f|^2)^2},
\]
which is positive away from the origin. The set $U_\epsilon$ is not
stable under the whole action, but the cohomology sheaves of
$\mathcal F$ are locally constant along the parts of the orbits
which lie in it, and the statement about the microsupport uses
nothing more. The argument then continues as before, with the sets
$\{\rho_\epsilon<s\}$.
\end{proof}

\begin{lemma}[Vanishing cycles on the line with the action of weight two]
\label{rw:lem:weight-two-vanishing-cycles}
For a constructible complex $\mathcal G$ on
$[\mathbb A^1/\mathbb G_m]$, with pullback $\mathcal G'$ to
$\mathbb A^1$, there is an isomorphism
\begin{equation}\label{rw:eq:kirillov-kernel}
 (R\Phi_t\mathcal G')_0[1]\simeq
 \operatorname{RHom}\bigl(j_*k[\mu_2][-1],\mathcal G\bigr),
\end{equation}
natural in $\mathcal G$.
\end{lemma}
\begin{proof}
Complexes on this stack split according to the two characters of
the central subgroup $\mu_2$.

For the trivial character we are on the quotient $\mathcal Q_1$ of
$\mathbb A^1$ by the action of weight one, with open point
$j_1:\operatorname{pt}\to\mathcal Q_1$, closed point
$i_1:B\mathbb G_m\to\mathcal Q_1$ and atlas
$a:\mathbb A^1\to\mathcal Q_1$, and we must show that
$(R\Phi_t\mathcal G')_0\simeq\operatorname{RHom}(j_{1,*}k,\mathcal G)$.
With our normalization, the stalk of the vanishing cycles is the
cone of the specialization map from the stalk $\mathcal G'_0$ to
the stalk $\mathcal G'_1$ at the point $1$; the latter is the stalk
of the nearby cycles, because $\mathcal G'$ is equivariant. Both
stalks are corepresentable functors of $\mathcal G$. Indeed
$\mathcal G'_1=\operatorname{RHom}(j_{1,!}k,\mathcal G)$; and
$\mathcal G'_0=R\Gamma(\mathbb A^1,\mathcal G')$ by
Lemma~\ref{rw:lem:positive-weight-contraction}, and this is
$\operatorname{RHom}(a_!k[2],\mathcal G)$ because $a$ is smooth of
relative dimension one. By the Yoneda lemma the specialization map
is induced by a morphism
$\operatorname{sp}:j_{1,!}k\to a_!k[2]$, and the stalk of the
vanishing cycles is $\operatorname{RHom}(\mathcal T,\mathcal G)$,
where $\mathcal T$ is the fibre of $\operatorname{sp}$. It remains
to see that $\mathcal T\simeq j_{1,*}k$. For
$\mathcal G=j_{1,*}k$ the vanishing cycles are a line in degree
zero, and
$\operatorname{RHom}(\mathcal T,j_{1,*}k)=
\operatorname{RHom}(j_1^*\mathcal T,k)$; so
$j_1^*\mathcal T\simeq k$. The restriction $i_1^*\mathcal T$ is
$i_1^*a_!k[1]=p_!k[1]$, where
$p:\operatorname{pt}\to B\mathbb G_m$, and $i_1^*j_{1,*}k=p_*k$.
These two objects are isomorphic: for a torsor under
$\mathbb G_m$, both are the cone of the Euler class $k[-2]\to k$.
The endomorphisms of degree zero of $p_*k$ are the scalars, since
$p^*p_*k=k\oplus k[-1]$. So the map
$i_1^*\mathcal T\to i_1^*j_{1,*}j_1^*\mathcal T$ that glues
$\mathcal T$ from its two restrictions is either an isomorphism, in
which case $\mathcal T\simeq j_{1,*}k$, or zero, in which case
$\mathcal T\simeq j_{1,!}k\oplus i_{1,*}i_1^*\mathcal T$. The
second case is excluded by taking $\mathcal G=j_{1,!}k$: its
vanishing cycles are a line, whereas $\operatorname{RHom}$ from the
direct sum to $j_{1,!}k$ has total dimension three.

For the nontrivial character, the stalk and the costalk at the
origin vanish, because the central $\mu_2$ acts trivially on every
complex on $B\mathbb G_m$; so $\mathcal G$ is the direct image of
its restriction $V$ to the open point, and both sides of
\eqref{rw:eq:kirillov-kernel} are $V[1]$.
\end{proof}

\begin{lemma}[A linear chart of the stack of twisted unipotent bundles]
\label{rw:lem:twisted-unipotent-chart}
There are an affine space with a linear action of $\mathbb G_m$,
all of whose weights are positive, and a map from it to
$\Bun_N^\omega$, equivariant for the action of $\lambda_{\rm pr}$, which
is a torsor under a unipotent group and maps the origin to $E_*$.
\end{lemma}
\begin{proof}
Let $N^\omega$ be the group scheme over the curve obtained by
twisting $N$ by the fixed torus bundle, so that $\Bun_N^\omega$
classifies its torsors. Filter $N$ by the height of the roots. The
successive quotients of $N^\omega$ are central, and they are the
direct sums of the line bundles $\mathcal L_\alpha$ attached to the
roots $\alpha$ of a given height. Choose an effective divisor $Q$
so large that $H^0(\mathcal L_\alpha(-Q))=0$ for all positive roots
$\alpha$, and let $\Bun_{N,Q}^\omega$ classify the torsors with a
trivialization along $Q$. Lifting a torsor with its trivialization
from one quotient of the filtration to the next meets no
obstruction, since $H^2$ vanishes on a curve; the lifts have no
automorphisms; and they form a torsor under the vector group
$\bigoplus_\alpha H^1(\mathcal L_\alpha(-Q))$, the sum being over
the roots of the given height. So $\Bun_{N,Q}^\omega$ is obtained
from a point by successive torsors under vector groups. The group
$\lambda_{\rm pr}$ acts on all these data, and on the vector group of
the roots of height $h$ with weight $2h$. A torsor under a vector
group over an affine scheme is trivial, and it has a
trivialization invariant under $\lambda_{\rm pr}$: its sections form an
affine space under a rational representation of $\mathbb G_m$, and
$\mathbb G_m$ is linearly reductive. By induction
$\Bun_{N,Q}^\omega$ is an affine space with a linear action of
positive weights, whose origin is the trivial torsor. The map
$\Bun_{N,Q}^\omega\to\Bun_N^\omega$ which forgets the
trivialization is a torsor under the group of sections of
$N^\omega$ over $Q$, a unipotent group. It commutes with the
action of $\lambda_{\rm pr}$, and it maps the origin to the point of
$\Bun_N^\omega$ defined by the trivial torsor, whose image in
$\Bun_G$ is $E_*$.
\end{proof}

\begin{lemma}[Vanishing cycles of the homogeneous function]
\label{rw:lem:homogeneous-vanishing-cycles}
For a constructible complex $\mathcal F$ on $\Bun_G$ there is an
isomorphism
\[
 (R\Phi_{f_N}i^!\mathcal F)_{E_*}[-1]\simeq
 \operatorname{RHom}(\mathcal P_1,\mathcal F),\qquad
 \mathcal P_1=i_{\mathbb G_m,!}\,\bar f^*\bigl(j_*k[\mu_2]\bigr)[-1],
\]
natural in $\mathcal F$.
\end{lemma}
\begin{proof}
Put $\mathcal J=i_{\mathbb G_m}^!\mathcal F$, a complex on the
quotient. Its pullback $\mathcal J'$ to $\Bun_N^\omega$ is
$i^!\mathcal F[-2]$, because the quotient map is smooth of relative
dimension one. By adjunction and
Lemma~\ref{rw:lem:weight-two-vanishing-cycles},
\[
 \operatorname{RHom}(\bar f^*j_*k[\mu_2][-1],\mathcal J)
 \simeq\bigl(R\Phi_t(f_{N,*}\mathcal J')\bigr)_0[1],
\]
the stalk at the origin of the vanishing cycles of the direct image
of $\mathcal J'$ under $f_N$; here smooth base change identifies
the pullback of $\bar f_*\mathcal J$ with $f_{N,*}\mathcal J'$.

The map $f_N$ is not proper, and vanishing cycles do not commute
with a direct image which is not proper. What makes the comparison
possible here is the contraction: we claim that
\[
 \bigl(R\Phi_t(f_{N,*}\mathcal J')\bigr)_0
 \simeq(R\Phi_{f_N}\mathcal J')_{E_*},
\]
naturally in $\mathcal J'$. Both sides are cones of specialization
maps. On the left the stalk of $f_{N,*}\mathcal J'$ at $0$ is the
cohomology of the inverse image of a small disc, which the action
contracts to $E_*$; so it is $\mathcal J'_{E_*}$, by
Lemma~\ref{rw:lem:positive-weight-contraction} applied on the chart
of Lemma~\ref{rw:lem:twisted-unipotent-chart}. The nearby stalk is the
cohomology of the whole fibre $f_N^{-1}(1)$, because over the
punctured line $f_N$ is a product, after a covering of degree two,
by homogeneity and equivariance. On the right the stalk is again
$\mathcal J'_{E_*}$, and the nearby stalk is the cohomology of a
Milnor fibre, which the action identifies with the part of
$f_N^{-1}(1)$ where a norm $\nu$ is less than a radius that tends
to infinity as the value of $f_N$ tends to $0$. So the claim
amounts to this: for $R$ large the restriction
\[
 R\Gamma(f_N^{-1}(1),\mathcal J')\longrightarrow
 R\Gamma(f_N^{-1}(1)\cap\{\nu<R\},\mathcal J')
\]
is an isomorphism.

We prove this on the chart of
Lemma~\ref{rw:lem:twisted-unipotent-chart}. The map from the chart
to $\Bun_N^\omega$ is smooth, so nearby cycles commute with
pullback along it, and its fibres are contractible, so for a
complex pulled back from $\Bun_N^\omega$ it preserves the
cohomology of the fibre of $f_N$ and of the inverse image of the
disc. On the affine space, $\nu$ is the maximum of the functions
$|x_i|^{1/w_i}$, where $w_i>0$ is the weight of the coordinate
$x_i$. It is a proper semialgebraic function, and $\mathcal J'$ is
constructible for a finite algebraic stratification. We claim that
the complex $R\nu_*\mathcal J'$ on the half-line is locally
constant on an interval $(R_0,\infty)$. Put $u=\nu/(1+\nu)$, a
function with values in $[0,1)$, and let $\Gamma$ be the graph of
$u$ on the fibre $f_N^{-1}(1)$, as a subset of
$\mathbb P\times\mathbb R$, where $\mathbb P$ is the projective
space which contains the affine space. It is a semialgebraic set
with compact closure. So the extension by zero of $\mathcal J'$
from $\Gamma$ to $\mathbb P\times\mathbb R$ is an
$\mathbb R$-constructible complex with compact support, and its
direct image on $\mathbb R$ is $\mathbb R$-constructible
\cite[Proposition~8.3.1]{KS1985}. In particular this direct image
is locally constant on an interval $(1-\delta,1)$. Since $\nu$ is
proper, the points of the closure of $\Gamma$ which do not belong
to $\Gamma$ lie over $u=1$; so over $[0,1)$ the direct image is
$Ru_*\mathcal J'$, and the claim follows. Covering the half-line by
$[0,R)$ and $(R_0,\infty)$ now shows that the restriction to
$\nu<R$ is an isomorphism for $R>R_0$.

The isomorphism so obtained is natural in $\mathcal J'$. For each
$R$ the restriction map displayed above is a natural transformation
between functors of $\mathcal J'$, and these transformations are
compatible when $R$ increases. The action identifies the nearby
stalk with the right-hand side for all large $R$, compatibly with
the restriction maps between different radii. So there is one
natural transformation from the cohomology of the fibre
$f_N^{-1}(1)$ to the nearby stalk; what depends on $\mathcal J'$ is
only the radius beyond which the individual restriction maps are
isomorphisms. Together, and with
$\mathcal J'=i^!\mathcal F[-2]$, this gives the statement. It says
that the Whittaker functional is corepresented by the Whittaker
sheaf \cite[Remark~1.1.1]{NT2026}.
\end{proof}

\begin{lemma}[The kernel of the Poincar\'e object]
\label{rw:lem:poincare-kernel}
The object $\mathcal P_1$ of
Lemma~\ref{rw:lem:homogeneous-vanishing-cycles} is isomorphic to
$\operatorname{Poinc}^{\rm Vac}_!$.
\end{lemma}
\begin{proof}
The object $\operatorname{Poinc}^{\rm Vac}_!$ is defined in the
same way as $\mathcal P_1$, with the torus $T$ in place of
$\lambda_{\rm pr}$, the map $\chi:\Bun_N^\omega\to\mathbb A^r$ to the
simple root spaces in place of
$f_N=\operatorname{sum}\circ\chi$, and the kernel
$\mathcal K_T=j_{{\rm reg},*}R_{Z(G)}[-r]$ on $[\mathbb A^r/T]$,
where $r$ is the rank of $G$,
$j_{\rm reg}:BZ(G)\to[\mathbb A^r/T]$ is the open point and
$R_{Z(G)}$ is the direct image with compact supports of $k$ under
$\operatorname{pt}\to BZ(G)$ \cite[\S\S3.3.3--3.3.7]{GLCI2024}. By
base change along $\chi$ it suffices to prove that
\begin{equation}\label{rw:eq:kernel-comparison}
 q_!\operatorname{sum}^*\bigl(j_*k[\mu_2][-1]\bigr)\simeq
 \mathcal K_T,\qquad
 q:[\mathbb A^r/\mathbb G_m]\to[\mathbb A^r/T].
\end{equation}
Both sides are obtained by the six operations from constant
sheaves, so they are defined with coefficients in $\mathbb Q$, on
the same analytic stack. For two bounded constructible complexes
with coefficients in $\mathbb Q$ on $[\mathbb A^r/T]$, which has
finitely many orbits, the space $\operatorname{Hom}^0$ has finite
dimension and commutes with the extension of the coefficients to
$\mathbb C$. The isomorphisms form a Zariski open subset of this
space, defined over $\mathbb Q$, because a morphism is an
isomorphism if it is one on the stalks at a point of each orbit;
and such an open subset has a rational point if it has a complex
point. So we may take $k=\mathbb C$ and use $D$-modules. Under the
Riemann--Hilbert correspondence $\mathcal K_T$ corresponds to the
direct image with compact supports, under
$\mathbb A^r\to[\mathbb A^r/T]$, of the pullback of the exponential
$D$-module under the sum \cite[Remark~3.3.4]{GLCI2024}. By base
change and transitivity of direct images,
\eqref{rw:eq:kernel-comparison} follows once we know that
$j_*k[\mu_2][-1]$ corresponds to the direct image $\mathcal E_2$
with compact supports of the exponential $D$-module under
$\mathbb A^1\to[\mathbb A^1/\mathbb G_m]$, for the action of weight
two. This direct image is regular holonomic: on the open orbit
its pullback by the orbit map $z\mapsto z^2$ is a trivial
connection, so it is a sum of regular Kummer connections, and the
only other stratum is the origin.
For the trivial character of $\mu_2$ we are in the case of
weight one, treated in \cite[Remark~3.3.2]{GLCI2024}. The part of
$\mathcal E_2$ with nontrivial character is the direct image of its
restriction to the open point, as in the proof of
Lemma~\ref{rw:lem:weight-two-vanishing-cycles}. That restriction is
the cohomology with compact supports of $\mathbb G_m$ with
coefficients in the product of the exponential $D$-module and the
local system of order two. It is dual to the cohomology of the
complex $h\mapsto h'-(1+1/(2x))h$ on Laurent polynomials. The
kernel of this operator is zero, as one sees from the term of
highest degree. Its cokernel is one-dimensional: the relations
$[x^n]=(n-\tfrac12)[x^{n-1}]$, for all integers $n$, show that it
is spanned by the class of $1$, and that class is not zero, because
the linear form $x^n\mapsto c_n$ with $c_0=1$ and
$c_n=(n-\tfrac12)c_{n-1}$ vanishes on the image. So
the restriction is the nontrivial character, in the same degree as
for the trivial character. This proves
\eqref{rw:eq:kernel-comparison}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fl:lem:vacuum-microstalk-comparison}]
By Lemma~\ref{rw:lem:microstalk-classical-reduction} it suffices
to construct an isomorphism
$\mu^{\rm cl}\simeq\operatorname{Wh}^{\rm cl}\otimes L_{\rm shift}$
for a complex curve; we drop the superscripts.

\step{1}{the theorem of Nadler and Taylor} By
Lemma~\ref{fl:lem:graded-morse-chart} the graph of $df$ meets the
nilpotent cone transversally at the smooth point
$(E_*,\theta_*)$. For such a function the functor of vanishing
cycles factors through the category of sheaves localized at this
point of the cotangent bundle, which is equivalent to the category
of complexes of vector spaces
\cite[Proposition~2.3.1 and its proof]{NT2026}; so $\mu$ is the
microstalk at $(E_*,\theta_*)$, up to a shift. We need the
comparison of the functors attached to two transverse functions as
an isomorphism of functors, natural in the sheaf, and not only for
each sheaf separately. It is. Choose once a contact transformation
near the point, with its kernel. The two functors defined by the
kernel are inverse to each other
\cite[Theorems~6.3.4 and~6.3.5]{KS1985}, and the kernel is
determined up to tensor product with an invertible complex of
coefficients \cite[Remark~6.3.6]{KS1985}, which over the field $k$
is a graded line; the coefficients in that section are a ring of
finite weak global dimension, so $k$ is allowed. After the
transformation the functor attached to a transverse function is the
tensor product with a graded line which depends only on the
function \cite[Lemmas~7.2.3 and~7.2.4]{KS1985}. The comparison of
two transverse functions is then the choice, made once, of an
isomorphism between two graded lines. By
Input~\ref{rw:in:microstalk}, which is
\cite[Theorem~3.3.4]{NT2026}, the microstalk at the same point is
also computed, up to a shift, by
$\mathcal F\mapsto(R\Phi_{f_N}i^!\mathcal F)_{E_*}$.

\step{2}{conclusion} By
Lemma~\ref{rw:lem:homogeneous-vanishing-cycles} the last functor
is, up to a shift, $\operatorname{RHom}(\mathcal P_1,-)$, and by
Lemma~\ref{rw:lem:poincare-kernel} this is $\operatorname{Wh}$. So
$\mu\simeq\operatorname{Wh}\otimes L_{\rm shift}$, where the graded
line $L_{\rm shift}$ collects the shifts. It does not depend on the
sheaf, and the isomorphism is one of functors: the isomorphism of
step~1 is one of functors, that of
Lemma~\ref{rw:lem:homogeneous-vanishing-cycles} is natural, and
Lemma~\ref{rw:lem:poincare-kernel} is an isomorphism between two
objects which corepresent functors, so it induces a natural
isomorphism between them whatever isomorphism is chosen. The
remaining ambiguity is a scalar, by
Lemma~\ref{fl:lem:scalar-coefficient-covariance}.
\end{proof}

\section{From a microstalk to a rational trace}
\label{fl:sec:conservation}

We now have a chart $Y$ at the canonical point, with a fixed
section $x_*$ and a test function $f$ of weight two
(Section~\ref{fl:sec:graded-morse-chart}); we know that the
automorphic family is ULA over $S$ and, away from $x_*$, along $f$
(Corollary~\ref{fl:cor:phase-universal-local-acyclicity}); and we
know the vanishing cycles of $f$ at $x_*$ on the generic fibre
(Proposition~\ref{fl:lem:vacuum-microstalk-comparison}). This section
turns that information into the statement we need,
Proposition~\ref{fl:prop:composite-trace-nonzero}: in
characteristic $p$, the member of the family with coefficient
$P_{\rm reg}$ has nonzero Frobenius trace at some bundle defined
over $\mathbb F_q$. There are three steps.
\begin{enumerate}
\item \emph{Comparing the two ends of $S$}
(Theorem~\ref{fl:thm:scaling-character-conservation}). Vanishing
cycles along $f$ and specialization over $S$ need not commute. We
show that the discrepancy carries the trivial action of the scaling
group, so that it disappears on the part of the vanishing cycles on
which $-1\in\mathbb G_m$ acts by $-1$.
\item \emph{Frobenius}
(proof of Proposition~\ref{fl:prop:composite-trace-nonzero}). The
comparison of step (1) is an isomorphism of functors of the
coefficient $P$. By
Lemma~\ref{fl:lem:scalar-coefficient-covariance} the two Frobenius
structures then differ by one scalar, and the nonzero supertrace of
Proposition~\ref{fl:prop:puncture-exact-trace} survives.
\item \emph{From vanishing cycles to a stalk}
(Theorem~\ref{fl:thm:homogeneous-detector}). A nonzero trace on
vanishing cycles at $x_*$ is not yet a nonzero value of the trace
function. A trace formula for homogeneous functions shows that it
forces a nonzero stalk trace at some $\mathbb F_q$-rational point
of the chart.
\end{enumerate}
The nonzero number which is being followed sits on a different
object at each stage:
\begin{center}
\small
\begin{tabular}{@{}p{0.6\textwidth}p{0.32\textwidth}@{}}
\toprule
the trace of Frobenius is known to be nonzero on & by\\
\midrule
$\Gamma(\mathfrak F_\rho,P_{\rm reg})$, on the spectral side &
Proposition~\ref{fl:prop:puncture-exact-trace}\\
the vanishing cycles of $f$ at $x_*$ on the generic fibre, up to
one scalar &
Proposition~\ref{fl:lem:vacuum-microstalk-comparison} and step (2)\\
their minus part on the special fibre &
Theorem~\ref{fl:thm:scaling-character-conservation}\\
the stalk at a rational point of the chart &
Theorem~\ref{fl:thm:homogeneous-detector}\\
the stalk at a bundle defined over $\mathbb F_q$ &
Proposition~\ref{fl:prop:composite-trace-nonzero}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Scaling actions and the minus part}

Let $a:\mathbb G_m\times Y\to Y$ be an action. A complex
$\mathcal K$ on $Y$ is \emph{strongly equivariant} if it is
equipped with an isomorphism
$a^*\mathcal K\simeq\operatorname{pr}_Y^*\mathcal K$ that restricts
to the identity along the unit section and satisfies the cocycle
condition on $\mathbb G_m\times\mathbb G_m\times Y$. At a fixed
point of the action, the group $\mathbb G_m$ then acts on the
stalk of $\mathcal K$.

\begin{setup}\label{rw:setup:scaling}
Let $S$ be the spectrum of an absolutely integrally closed
valuation ring in which $2$ and $\ell$ are invertible. Let $Y/S$ be
separated and of finite presentation, with an action of
$\mathbb G_m$, a fixed section $x_*:S\to Y$, and a function
$f:Y\to\mathbb A^1_S$ of weight two that vanishes along $x_*$. Put
$Z=f^{-1}(0)$. Let $P$ be a strongly equivariant complex on $Y$.
\end{setup}

Since $f$ has weight two, the element $\epsilon=-1$ of
$\mathbb G_m$ preserves $f$, and it therefore acts on the vanishing
cycles of $f$ at the fixed point. For a geometric point $b$ of $S$
define
\[
 \mu_b(P)=(R\Phi_{f_b}P_b)_{x_{*,b}}[-1],
 \qquad \mu_b^-(P)=\frac{1-\epsilon}{2}\,\mu_b(P).
\]
The coefficients are rational, so the projector makes sense also
when $\ell=2$. The action of $\epsilon$ comes from the geometry of
$Y$. The monodromy of the vanishing cycles, which comes from the
inertia group at $0\in\mathbb A^1$, is a different action.

\subsection{Vanishing cycles at the two ends of the base}

The comparison rests on a result of Saito on nearby cycles over a
base of dimension two (Input~\ref{rw:in:saito}), which is stated
for noetherian schemes and torsion coefficients. Our base is a
valuation ring and our coefficients are rational, so two reductions
are needed. The first lemma provides the integral structure, and
the second carries out both reductions.

\begin{lemma}[A lattice for both acyclicity conditions]
\label{rw:lem:simultaneous-ula-lattice}
Let $R$ be an absolutely integrally closed valuation ring in which
$\ell$ is invertible, and $S=\operatorname{Spec}R$. Let $Y$ be
separated and of finite presentation over $S$, let $x_*:S\to Y$ be
a closed section, and let $f:Y\to\mathbb A^1_S$. Put $U=Y-x_*(S)$. Let $P$ be a bounded
constructible complex with rational coefficients that is ULA over
$S$ and such that $P|_U$ is ULA over $\mathbb A^1_S$. Then, for a
suitable finite extension $E/\mathbb Q_\ell$, there is a
constructible complex $P^+$ of $\mathcal O_E$-modules with
$P^+[1/\ell]\simeq P$ that has the same two properties.
\end{lemma}
\begin{proof}
\step{1}{a lattice on $U$} The ring $R$ is integrally closed, hence
so are $R[t]$ and its localizations. Thus $\mathbb A^1_S$ is normal
and irreducible, in particular geometrically unibranch. By
\cite[Proposition~6.11]{HS}, $P|_U$ admits a lattice
$\mathcal L_U$ that is ULA over $\mathbb A^1_S$. Since
$\mathbb A^1_S\to S$ is smooth, $\mathcal L_U$ is also ULA over
$S$ \cite[\S3, discussion following Proposition~3.3]{HS}.

\step{2}{extension over the generic fibre} The generic fibre
$Y_\eta$ is a noetherian scheme of finite type over a field. Write
$j_\eta:U_\eta\to Y_\eta$ and $i_\eta:x_{*,\eta}\to Y_\eta$ for the
inclusions. The complex $P_\eta$ is determined by
$j_\eta^*P_\eta$, by $i_\eta^*P_\eta$, and by the gluing morphism
\[
 i_{\eta,*}i_\eta^*P_\eta
       \longrightarrow j_{\eta,!}j_\eta^*P_\eta[1].
\]
On the open part take the lattice $j_\eta^*\mathcal L_U$ of step 1,
and on the closed part take any lattice of $i_\eta^*P_\eta$, a
bounded complex of finite free modules. By
\cite[Corollary~2.4]{HS}, morphisms between the rational complexes
are the morphisms between the lattices with $\ell$ inverted. So
after multiplying the lattice on the closed part by a large power
of a uniformizer, the gluing morphism is defined integrally. Its
fibre is a lattice $\mathcal L_\eta$ in $P_\eta$ whose restriction
to $U_\eta$ is $j_\eta^*\mathcal L_U$.

\step{3}{extension over $S$} By \cite[Theorem~4.1]{HS} with
integral coefficients, $\mathcal L_\eta$ has a unique extension
$P^+$ to $Y$ that is ULA over $S$. On $U$, both $P^+|_U$ and
$\mathcal L_U$ are ULA over $S$ with the same generic fibre, so the
full faithfulness in that theorem gives
$P^+|_U\simeq\mathcal L_U$. Hence $P^+|_U$ is ULA over
$\mathbb A^1_S$. By the same uniqueness, with rational
coefficients, $P^+[1/\ell]\simeq P$. The reductions of $P^+$ modulo
powers of the uniformizer of $\mathcal O_E$ retain both properties,
by the criterion for change of coefficients in the proof of
\cite[Proposition~3.8]{HS}.
\end{proof}

\begin{lemma}[Successive specializations]
\label{rw:lem:valuation-successive-cycles}
In the situation of Lemma~\ref{rw:lem:simultaneous-ula-lattice},
assume $f\circ x_*=0$ and put $Z=f^{-1}(0)$. Choose a
specialization $s\leftarrow\eta$ of geometric points of $S$, and
compatible geometric generic points of the strict localizations of
$\mathbb A^1$ at $0$ over $s$ and over $\eta$. Let
\[
 \mathcal D_P=\operatorname{Cone}\left(
 P_{x_{*,s}}\longrightarrow
 (R\Psi_{Z/S}(P|_{Z_\eta}))_{x_{*,s}}\right).
\]
Then there is a distinguished triangle
\begin{equation}\label{fl:eq:sign-comparison-triangle}
 \mathcal D_P[-1]\longrightarrow\mu_s(P)
       \longrightarrow\mu_\eta(P)\longrightarrow\mathcal D_P.
\end{equation}
It is natural in $P$: the three terms are exact functors on the
stable $\infty$-category of complexes satisfying the hypotheses,
and the maps are natural transformations between them.
\end{lemma}
\begin{proof}
\step{1}{torsion coefficients on a noetherian model} In the strict
localization of $\mathbb A^1_S$ at $(0,s)$ consider the four points
\[
\begin{tikzcd}[column sep=large]
 (0,s) & (0,\eta)\arrow[l]\\
 (\bar t,s)\arrow[u] & (\bar t,\eta)\arrow[l]\arrow[u],
\end{tikzcd}
\]
where $\bar t$ denotes the chosen geometric generic points of the
line. The locus where $P$ is not ULA over $\mathbb A^1_S$ is
contained in $x_*(S)$, which is finite over its image, the zero
section of $\mathbb A^1_S$. On a noetherian model and with torsion
coefficients, \cite[Proposition~1.8(2), (1.17)]{SaitoCC}
applied along the top and right edges of the square gives a
distinguished triangle
\[
 A_0\longrightarrow A_1\longrightarrow\mu_\eta(P)[1],
 \qquad
 A_0=(R\Psi_{Z/S}P|_{Z_\eta})_{x_{*,s}}.
\]
Along the left and bottom edges, the generic point of the line
does not meet $x_*$, and the same proposition identifies $A_1$ with
$(R\Psi_{f_s}P_s)_{x_{*,s}}$. Both $A_0$ and $A_1$ receive the
canonical map from $P_{x_{*,s}}$, compatibly, and the cones of
these maps are $\mathcal D_P$ and $\mu_s(P)[1]$. The octahedral
axiom for the composite
$P_{x_{*,s}}\to A_0\to A_1$, shifted by $-1$, gives
\eqref{fl:eq:sign-comparison-triangle}.

\step{2}{descent to a noetherian model} Take the lattice $P^+$ of
Lemma~\ref{rw:lem:simultaneous-ula-lattice} and put
$P_m=P^+\otimes^L_{\mathcal O_E}\mathcal O_E/\varpi^m$. The schemes,
the section and $f$ are of finite presentation and descend to a
noetherian model; a finite affine cover with its presentations
gives a bound on the relative dimension that persists under every
further base change. For each fixed $m$, the complex $P_m$ descends
after refining the model, and so do the two ULA conditions, by
\cite[Proposition~3.7]{HS} applied to $Y/S$ and to
$U/\mathbb A^1_S$. This is done for one $m$ at a time, on a model
which depends on $m$.

\step{3}{return to $S$ and passage to the limit} Apply step 1 on
the model. By the compatibility of Saito's proposition with base
change, the resulting terms, pulled back to $R$, are the nearby and
vanishing cycles of $P_m$ over $R$. Let $d$ be a common bound for the relative dimensions of the
models of $Y\to\mathbb A^1_S$ and of $Z\to S$. By base change the
stalks of the nearby cycles in the triangle are the cohomology
complexes of Milnor fibres. If $P^+$ has Tor-amplitude in $[a,b]$,
these stalks have Tor-amplitude in $[a,b+d]$ and commute with
change of coefficients
\cite[Lemma~1.6(1) and Corollary~1.10(1)]{SaitoCC}. The cones and
shifts in the triangle change the bounds by integers which do not
depend on $m$. The same
formula identifies the reduction of each term for $m+1$ with the
term for $m$, compatibly with the maps, which are the canonical
adjunction, specialization and cone maps. Different models give
the same maps, by passing to a common refinement. We can therefore
take the derived limit over $m$ on the original base and invert
$\ell$. By the uniform bound the terms of the limit are the nearby
cycles of $P^+$ and, after inverting $\ell$, of $P$; compare
\cite[Corollary~1.10(1)]{SaitoCC}. This gives the
triangle for $P$.

\step{4}{naturality} The maps in
\eqref{fl:eq:sign-comparison-triangle} are composites of the
canonical transformations of the six operations, and these are
defined for rational coefficients without reference to a lattice.
The lattice was used only to prove that the cones are as stated.
The naturality in $P$ follows; in particular, no automorphism of
$P$ is required to preserve a lattice.
\end{proof}

\begin{theorem}[The minus part is the same at both ends]
\label{fl:thm:scaling-character-conservation}
In Setup~\ref{rw:setup:scaling}, suppose that $P$ is ULA over $S$
and that $P|_{Y-x_*(S)}$ is ULA over $\mathbb A^1_S$. Then for a
specialization $s\leftarrow\eta$ of geometric points of $S$, and
choices as in Lemma~\ref{rw:lem:valuation-successive-cycles}, the
map of \eqref{fl:eq:sign-comparison-triangle} restricts to an
isomorphism
\[
 \mu_s^-(P)\simeq\mu_\eta^-(P),
\]
natural in $P$ in the sense of that lemma.
\end{theorem}
\begin{proof}
The triangle \eqref{fl:eq:sign-comparison-triangle} is compatible
with the action of $\epsilon$ on its three terms, since $\epsilon$
is an automorphism of the data $(Y,f,x_*,P)$. It therefore suffices
to show that $\epsilon$ acts trivially on the cohomology of
$\mathcal D_P$: the image of the projector $(1-\epsilon)/2$ on
$\mathcal D_P$ is then a direct summand with zero cohomology, hence
zero, and applying the projector to the triangle gives the
isomorphism.

The subscheme $Z=f^{-1}(0)$ is stable under $\mathbb G_m$, and
$P|_{Z_\eta}$ is strongly equivariant. Its extension
$Rj_{Z,*}(P|_{Z_\eta})$ is ULA over $S$ by \cite[Theorem~4.1]{HS},
and the restriction of this extension to $Z_s$ is
$R\Psi_{Z/S}(P|_{Z_\eta})$. The action and projection maps
$\mathbb G_m\times Z\to Z$ are smooth, so the pullbacks of the
extension along them are ULA over $S$; they are identified on the
generic fibre by the equivariant structure, and the full
faithfulness of \cite[Theorem~4.1]{HS} extends the identification,
with its unit and cocycle conditions, over $S$. Hence
$R\Psi_{Z/S}(P|_{Z_\eta})$ is strongly equivariant, compatibly with
the map from $P|_{Z_s}$, and $\mathbb G_m$ acts on $\mathcal D_P$.

For a strongly equivariant complex and a fixed point, the action
of $\mathbb G_m$ on each cohomology group of the stalk is locally
constant on $\mathbb G_m$ and is the identity at the unit. As
$\mathbb G_m$ is connected, every element acts trivially; in
particular $\epsilon$ does.
\end{proof}

When the data carry a Weil structure that commutes with the
scaling action, Frobenius commutes with $\epsilon$ and preserves
$\mu_s^-(P)$.

The comparison is useful only if the generic microstalk is not
killed by the projector. The next lemma arranges this.

\begin{lemma}[Changing the sign]\label{fl:lem:sign-square}
Suppose that the generic fibre has characteristic zero and that
$\epsilon$ acts on the functor $\mu_\eta$ by the scalar $+1$.
Replace
\[
 (Y,f,P)\quad\text{by}\quad
 (Y\times\mathbb A^1_y,\ f+y^2,\ \operatorname{pr}_Y^*P[1]),
\]
where $\mathbb G_m$ acts on $y$ with weight one. Then the two ULA
conditions of Theorem~\ref{fl:thm:scaling-character-conservation}
still hold, $\mu_\eta$ is tensored with a fixed graded line, and
$\epsilon$ acts on it by $-1$. If $f$ is smooth, so is $f+y^2$.
\end{lemma}
\begin{proof}
The pullback of $P$ is ULA over $S$ as a smooth pullback. For the
condition along the new function, cover the complement of
$(x_*,0)$ by two open sets. Where $y\ne0$, the map
$(w,y)\mapsto(w,f(w)+y^2)$ to $Y\times\mathbb A^1$ is \'etale, as
$2$ is invertible, and the pullback of $P$ to $Y\times\mathbb A^1$
is ULA over the second factor. Where
$w\ne x_*$, the pullback of $P$ is ULA over $\mathbb A^2$ with
respect to $(f,y)$ by hypothesis, and the map
$(t,y)\mapsto t+y^2$ is smooth.

On the generic fibre, the Thom--Sebastiani theorem
\cite[Theorem~4.5 and Remark~4.11(a)]{IllusieTS2016}
identifies the vanishing cycles of $f+y^2$, with the normalization
given by the shift, with the local convolution of those of $f$ and
those of $y^2$. The generic fibre lies over an algebraically closed
field of characteristic zero. There the monodromy is tame, and
local convolution is isomorphic to the tensor product, as a functor
of the two complexes, once a compatible system of trivializations
of the convolution kernels has been chosen
\cite[Corollaries~5.25 and~5.26, Remark~5.27]{IllusieTS2016}. We
choose one. Both functors are defined by kernels, and the
isomorphism is an isomorphism between the kernels
\cite[Proposition~5.18 and Corollary~5.25]{IllusieTS2016}; so it
applies to complexes as well as to sheaves. The resulting
isomorphism is natural in $P$, which is
what the next steps use; its compatibility with Frobenius is not
needed, because Frobenius is brought in afterwards
(Proposition~\ref{fl:prop:composite-trace-nonzero}, step~3).
The nearby fibre of $y^2$ consists of two points,
its reduced cohomology is a line, and $y\mapsto-y$ exchanges the
points and acts on the line by $-1$. This changes the sign of the
action of $\epsilon$. Finally $df$ is a component of $d(f+y^2)$, so
smoothness is preserved.
\end{proof}

\subsection{From vanishing cycles to a rational point}
\label{fl:sec:trace-detector}

We now work over $\mathbb F_q$, and write $\operatorname{Fr}_q$ for
the $q$-power map on points and $\operatorname{Frob}_q$ for
geometric Frobenius on cohomology. The theorem of this subsection
must produce a point over $\mathbb F_q$ itself; a point over an
extension would give an automorphic function over the wrong field.

The proof uses hyperbolic restriction, and at one point exchanges
it with the cohomology of an inertia group. We isolate that
exchange. It is also the source of the factor $1-q$ in the trace
computation.

\begin{lemma}[Inertia and hyperbolic restriction]
\label{rw:lem:inertia-hyperbolic-exchange}
Let $I_{\rm in}$ be the inertia group of a trait of residue characteristic
$p\ne\ell$, and let $\mathcal A$ be a bounded constructible complex
with a continuous action of $I_{\rm in}$ on a scheme of finite type over
$\overline{\mathbb F}_q$. Suppose the scheme carries an action of
$\mathbb G_m$ commuting with that of $I_{\rm in}$ on $\mathcal A$, let $x$
be a rational fixed point, and let
$\operatorname{Hyp}\mathcal A$ be the cohomology with compact
supports of the attractor of $x$, the set of points $y$ with
$\lim_{t\to0}ty=x$, with coefficients in $\mathcal A$. Then
\[
 \operatorname{Hyp}R\Gamma(I_{\rm in},\mathcal A)
       \simeq R\Gamma(I_{\rm in},\operatorname{Hyp}\mathcal A),
\]
compatibly with geometric Frobenius and with any further symmetry
of finite order. If $I_{\rm in}$ acts trivially on the cohomology of
$\operatorname{Hyp}\mathcal A$, then
\begin{equation}\label{rw:eq:inertia-trace-factor}
 \operatorname{Str}\bigl(\operatorname{Frob}_q;
       R\Gamma(I_{\rm in},\operatorname{Hyp}\mathcal A)\bigr)
  =(1-q)\operatorname{Str}\bigl(\operatorname{Frob}_q;
       \operatorname{Hyp}\mathcal A\bigr).
\end{equation}
Both statements hold for the eigenspaces of such a symmetry.
\end{lemma}
\begin{proof}
\step{1}{the exchange} Work first with torsion coefficients. The
action of wild inertia factors, on a finite stratification, through
a finite $p$-group. Since $p$ is invertible in the coefficients,
its invariants are the image of the averaging idempotent, and there
is no higher cohomology. The part of tame inertia of order prime to
$\ell$ is treated in the same way. These idempotents commute with
pullback and with pushforward with compact supports. The remaining
quotient of $I_{\rm in}$ is $\mathbb Z_\ell(1)$. For a topological generator
$\tau$, its continuous cohomology is computed by the complex
\[
            [\,\mathcal B\xrightarrow{\tau-1}\mathcal B\,]
\]
in degrees $0$ and $1$, where $\mathcal B$ is the invariant part
just described. Hyperbolic restriction is a pullback followed by a
pushforward with compact supports, so it commutes with this cone.
This gives the comparison for torsion coefficients. For integral
and rational coefficients, use the compatible system of torsion
complexes: the two geometric operations have finite cohomological
dimension and the complex above has length one, so the bounds are
uniform and the derived limits give the comparison. A different
choice of $\tau$ changes the complex but not the functor it
computes, so the isomorphism is compatible with the action of
Frobenius on $I_{\rm in}$ by conjugation and with commuting symmetries.

\step{2}{the trace} There is a spectral sequence, equivariant for
Frobenius,
\[
 H^a\bigl(I_{\rm in},H^b(\operatorname{Hyp}\mathcal A)\bigr)
       \Longrightarrow H^{a+b}\bigl(R\Gamma(I_{\rm in},
                                  \operatorname{Hyp}\mathcal A)\bigr).
\]
If $I_{\rm in}$ acts trivially on $H^b(\operatorname{Hyp}\mathcal A)$, its
only nonzero columns are $H^b(\operatorname{Hyp}\mathcal A)$ for
$a=0$ and $H^b(\operatorname{Hyp}\mathcal A)(-1)$ for $a=1$.
Geometric Frobenius acts on $k(-1)$ by $q$, and the alternating
trace of the abutment equals that of the $E_2$ page, which is
$(1-q)$ times the alternating trace on
$\operatorname{Hyp}\mathcal A$. Passing to an eigenspace of a
commuting symmetry is another idempotent, to which the same
argument applies.
\end{proof}

\begin{theorem}[A nonzero microstalk trace gives a rational point]
\label{fl:thm:homogeneous-detector}
Let $p\ne2$. Let $Y/\mathbb F_q$ be smooth and affine with an
action of $\mathbb G_m$, let $f:Y\to\mathbb A^1$ be smooth of
weight two, and let $x_*\in Y(\mathbb F_q)$ be a fixed point. Let
$P$ be a bounded constructible Weil complex on $Y$, strongly
equivariant compatibly with its Weil structure, such that the
vanishing cycles of $f$ on $f^{-1}(0)$ are supported at $x_*$. If
\[
 \operatorname{Str}(\operatorname{Frob}_q;\mu^-(P))\ne0,
\]
then there is $x\in Y(\mathbb F_q)$ at which the stalk of $P$ has
nonzero Frobenius supertrace.
\end{theorem}

The action of Frobenius on vanishing cycles depends on a lift of
Frobenius to the Galois group of the generic point of the
henselization of $\mathbb A^1$ at the origin, and two lifts differ
by an element of the inertia group. In the theorem, and wherever
$\operatorname{Frob}_q$ acts on $\mu^-$, the lift is taken in the
subgroup of index two attached to the covering $t=u^2$. Step~3 of
the proof shows that the inertia group of that covering acts
trivially on the cohomology of $\mu^-(P)$; so the supertrace does
not depend on the lift within this subgroup.

The role of the scaling action can be seen on points. In the
argument below there appear points $x$ of $Y$ that are fixed not by
$\operatorname{Fr}_q$ but by $\epsilon\operatorname{Fr}_q$. Choose
$a\in\overline{\mathbb F}_q^\times$ with $a^{q-1}=-1$. Then
\[
 \operatorname{Fr}_q(ax)=a^q\operatorname{Fr}_q(x)
 =(-a)(\epsilon x)=ax,
\]
so $ax$ is a rational point, and the equivariant structure of $P$,
being compatible with the Weil structure, identifies the trace of
$\epsilon\operatorname{Frob}_q$ on the stalk at $x$ with the trace
of $\operatorname{Frob}_q$ on the stalk at $ax$. Twisted fixed
points thus contribute values of the trace function at rational
points, and no extension of $\mathbb F_q$ is needed.

\begin{proof}
Steps~1 to~4 compute one hyperbolic restriction in two ways. One
gives the vanishing cycles at $x_*$, the other the cohomology with
compact supports of the part of a fibre of $f$ which the action
contracts to $x_*$, and the outcome is the equality
of supertraces \eqref{fl:eq:detector-finite-trace}. This is the
content of the proof. Step~5 is then the trace formula for the
fibre.

\step{1}{a function of weight one} Make the base change $t=u^2$:
put $Y'=Y\times_{\mathbb A^1_t}\mathbb A^1_u$ and
$P'=\operatorname{pr}_Y^*P$. For the action $c(x,u)=(cx,cu)$, the
function $u$ on $Y'$ has weight one. The involution
$\epsilon'(x,u)=(\epsilon x,u)$ preserves $u$. Since $f$ is smooth,
$Y'$ is smooth. The nearby cycles of $u$ for $P'$, as a complex
with Weil structure, are those of $f$ for $P$; only the inertia
group is replaced by its subgroup of index two
\cite[\S1.1(b)]{Illusie}.

\step{2}{hyperbolic restriction} Let $Z=(u=0)$, with inclusion
$i:Z\to Y'$ and complement $j:Y'-Z\to Y'$, and let $\mathsf F$ be
the fixed locus of $\mathbb G_m$ in $Y'$. It lies in $Z$, because
$u$ has weight one. Hyperbolic restriction takes values in complexes on $\mathsf F$;
the point $x_*$ need not be isolated in $\mathsf F$, and stalks
at $x_*$ are taken at the end. For $X=Y'$ or $X=Z$, let $X^+$ and $X^-$ be the
attractor and the repeller, with their inclusions
$p^\pm:X^\pm\to X$ and the limit maps $q^\pm:X^\pm\to\mathsf F$,
and put
\[
 \operatorname{Hyp}^+_X=q^+_!(p^+)^*,\qquad
 \operatorname{Hyp}^-_X=q^-_*(p^-)^! .
\]
Braden's theorem gives an isomorphism
$\operatorname{Hyp}^+_XK\simeq\operatorname{Hyp}^-_XK$ of complexes
on $\mathsf F$ for every equivariant complex $K$ on $X$
\cite[Theorem~1]{Braden}\cite[Theorem~2.6]{Richarz}. Because $u$
has positive weight, the repeller of $Y'$ lies in $Z$, so that
$Z^-=(Y')^-$ and $p^-_{Y'}=i\circ p^-_Z$. For an equivariant
complex $Q$ on $Y'-Z$ we claim
\begin{equation}\label{fl:eq:braden-recollement}
 \operatorname{Hyp}^+_Z i^*Rj_*Q
 \simeq\operatorname{Hyp}^+_{Y'}j_!Q[1]
\end{equation}
as complexes on $\mathsf F$. Indeed
\[
 \operatorname{Hyp}^+_Zi^*Rj_*Q
 \simeq\operatorname{Hyp}^-_Zi^!j_!Q[1]
 =\operatorname{Hyp}^-_{Y'}j_!Q[1]
 \simeq\operatorname{Hyp}^+_{Y'}j_!Q[1] .
\]
The first isomorphism is Braden's theorem on $Z$ for the
equivariant complex $i^*Rj_*Q\simeq i^!j_!Q[1]$, the equality holds
because $(p^-_{Y'})^!=(p^-_Z)^!i^!$, and the last isomorphism is
Braden's theorem on $Y'$ for $j_!Q$. Both complexes are
equivariant.

We now take the stalk at $x_*$ of both sides of
\eqref{fl:eq:braden-recollement}. By base change for the direct
image with compact supports, the stalk
at $x_*$ of $\operatorname{Hyp}^+_XK$ is the cohomology with
compact supports, with coefficients in $K$, of the fibre of $q^+$
over $x_*$, which is the attractor of $x_*$ in $X$. We write
$\operatorname{Hyp}_X$ for this functor; it is the one of
Lemma~\ref{rw:lem:inertia-hyperbolic-exchange}. All maps commute with Frobenius
and with $\epsilon'$. We apply the resulting isomorphism
$\operatorname{Hyp}_Zi^*Rj_*Q\simeq\operatorname{Hyp}_{Y'}j_!Q[1]$ to
$Q=P'|_{Y'-Z}$, take the part on which $\epsilon'$ acts by $-1$,
and compute the Frobenius supertrace of both sides.

\step{3}{the left side} We have
$i^*Rj_*Q=R\Gamma(I_{\rm in},R\Psi_uP')$, where $I_{\rm in}$ is the inertia group of
$\mathbb A^1_u$ at $0$. By
Lemma~\ref{rw:lem:inertia-hyperbolic-exchange} the left side of
\eqref{fl:eq:braden-recollement} is
$R\Gamma(I_{\rm in},\operatorname{Hyp}_ZR\Psi_uP')$.

We first identify the minus part of
$\operatorname{Hyp}_ZR\Psi_uP'$. On $Z$ the involution $\epsilon'$
is the action of $-1\in\mathbb G_m$; hence it is trivial on the
cohomology of $\operatorname{Hyp}_Zi^*P'$. Indeed, the action by
scaling is a family of automorphisms of the attractor,
parametrized by $\mathbb G_m$, together with an isomorphism of the
complex of coefficients. The direct image with compact supports
along the projection to $\mathbb G_m$ is a constant complex with
an endomorphism, which is the identity at the unit element, and
therefore on the cohomology at every point of the connected group
$\mathbb G_m$. The triangle relating
$i^*P'$, nearby cycles and vanishing cycles therefore gives
\[
 (\operatorname{Hyp}_ZR\Psi_uP')^-
 \simeq(\operatorname{Hyp}_ZR\Phi_uP')^-=\mu^-(P)[1];
\]
the last equality holds because the vanishing cycles are supported
at $x_*$, and the attractor of $x_*$ meets this support in the
point $x_*$ alone; so here hyperbolic restriction is the stalk.

Next, $I_{\rm in}$ acts trivially on the cohomology of
$(R\Psi_uP')_{x_*}$. To see this, consider on
$Y'\times\mathbb G_m$ the function $\lambda u$ and the pullback
$P'^\lambda$ of $P'$ from $Y'$. Verdier
\cite[\S7, Proposition~7.1(a)]{Verdier1983} proves that the nearby
cycles $R\Psi_{\lambda u}(P'^\lambda)$ form a monodromic complex in
the direction of $\mathbb G_m$, that wild inertia acts trivially on
them, and that tame inertia acts by the inverse of the canonical
monodromy of this complex. On the other hand the automorphism
$\varphi(y,\lambda)=(\lambda y,\lambda)$ of
$Y'\times\mathbb G_m$ carries the function $u$, pulled back from
$Y'$, to $\lambda u$, and by strong equivariance it carries the
pullback of $P'$ to $P'^\lambda$. Hence
\[
 R\Psi_{\lambda u}(P'^\lambda)\simeq a^*R\Psi_u(P'),
\]
compatibly with the action of $I_{\rm in}$, where $a$ is the action map. In
particular wild inertia acts trivially on $R\Psi_u(P')$. Along
$\{x_*\}\times\mathbb G_m$ the right side is constant, because
$x_*$ is a fixed point, so its canonical monodromy is trivial there,
and tame inertia acts trivially on the cohomology of the stalk at
$x_*$. The isomorphisms of the
preceding paragraph are compatible with $I_{\rm in}$, and on the minus part
the stalk of the vanishing cycles at $x_*$ is identified with that
of the nearby cycles. So $I_{\rm in}$ acts trivially on the cohomology of
$(\operatorname{Hyp}_ZR\Psi_uP')^-$.

Formula~\eqref{rw:eq:inertia-trace-factor}, with the shift by one,
now shows that the supertrace of Frobenius on the minus part of the
left side of \eqref{fl:eq:braden-recollement} is
\[
 -(1-q)\operatorname{Str}(\operatorname{Frob}_q;\mu^-(P)).
\]

\step{4}{the right side} The attractor of $x_*$ in $Y'-Z$ is, by
homogeneity, the product of $\mathbb G_m$ and its fibre over
$u=1$. Let $C_1$ be the cohomology with compact supports of that
fibre with coefficients in $P'$. The involution $\epsilon'$ acts
trivially on the factor $\mathbb G_m$, whose cohomology with
compact supports has Frobenius supertrace $q-1$. With the shift,
the supertrace on the minus part of the right side is
$-(q-1)\operatorname{Str}(\operatorname{Frob}_q;C_1^-)$. Comparing
with step 3 and dividing by $1-q$,
\begin{equation}\label{fl:eq:detector-finite-trace}
 \operatorname{Str}(\operatorname{Frob}_q;\mu^-(P))
 =-\operatorname{Str}(\operatorname{Frob}_q;C_1^-).
\end{equation}

\step{5}{conclusion} Suppose that the stalk of $P$ has zero
supertrace at every point of $Y(\mathbb F_q)$. By the trace formula
for cohomology with compact supports,
$\operatorname{Str}(\operatorname{Frob}_q;C_1)$ is a sum of such
stalk traces and vanishes. The same formula applied to
$\epsilon'\operatorname{Frob}_q$, that is, to the quadratic twist
of the fibre over $u=1$, expresses
$\operatorname{Str}(\epsilon'\operatorname{Frob}_q;C_1)$ as a sum
over points fixed by $\epsilon\operatorname{Fr}_q$, and by the
remark preceding the proof each term is a stalk trace at a rational
point. So this vanishes too. Half the difference of the two is the
supertrace on $C_1^-$, which contradicts
\eqref{fl:eq:detector-finite-trace}.
\end{proof}

\begin{remark}[The two factors]
The factors $1-q$ in step 3 and $q-1$ in step 4 have different
origins: the first comes from the cohomology of inertia, the second
from the cohomology with compact supports of a scaling orbit. Their
quotient is the sign in \eqref{fl:eq:detector-finite-trace}. The
argument needs the part on which $\epsilon$ acts by $-1$: on the
invariant part the contribution of $i^*P'$ in step 3 does not drop
out.
\end{remark}

\subsection{Nonvanishing for the automorphic family}
\label{fl:sec:morse-geometry}

\begin{proposition}[A rational bundle with nonzero trace]
\label{fl:prop:composite-trace-nonzero}
Let $P\mapsto\mathcal F_P$ be the family over $S$ of
Theorem~\ref{fl:thm:compact-automorphic-family}. The complex
$\mathcal F_{P_{\rm reg},s}$ on the special fibre has nonzero
Frobenius supertrace at some bundle on the curve
$C_0=X\cup_DC_2$ defined over $\mathbb F_q$.
\end{proposition}
\begin{proof}
If $G$ is trivial, the stack of bundles of each fibre is a point,
and the complex attached to $P_{\rm reg}$ is a graded line, on
which Frobenius is invertible.
Otherwise $p\nmid|W_G|$ implies $p\ne2$.

\step{1}{the hypotheses of the comparison} Pull the family back to
the chart $Y$ of Lemma~\ref{fl:lem:graded-morse-chart}, with the
shift by the relative dimension. The pullbacks are strongly
equivariant for the scaling action, which is induced by a change of
trivialization and does not change the underlying bundle. They are
ULA over $S$, and by
Corollary~\ref{fl:cor:phase-universal-local-acyclicity} they are
ULA over $\mathbb A^1_S$ away from $x_*$. The chart and the test
function depend only on the nilpotent cone, so this holds for every
perfect coefficient $P$ on the same chart.

\step{2}{the sign} By
Proposition~\ref{fl:lem:vacuum-microstalk-comparison}, the functor
$\mu_\eta$ on $\operatorname{Perf}(\mathfrak F_\rho)$ is
$\Gamma(\mathfrak F_\rho,-)\otimes L_{\rm shift}$. The involution
$\epsilon$ is a natural automorphism of this functor, hence a
scalar by Lemma~\ref{fl:lem:scalar-coefficient-covariance}, and the
scalar is $1$ or $-1$. If it is $1$, apply
Lemma~\ref{fl:lem:sign-square} to the whole family. In either case
$\mu_\eta=\mu_\eta^-$, and
Theorem~\ref{fl:thm:scaling-character-conservation}, applied along
the flag of $S$, gives an isomorphism of functors
\begin{equation}\label{fl:eq:puncture-special-microfunctor}
 \mu_s^-\simeq\mu_\eta
 \simeq\Gamma(\mathfrak F_\rho,-)\otimes L_{\rm shift}.
\end{equation}

\step{3}{Frobenius} Both sides of
\eqref{fl:eq:puncture-special-microfunctor} carry a Frobenius
covariance with respect to the same autoequivalence of
$\operatorname{Perf}(\mathfrak F_\rho)$: the left side from the
Weil structure of the family on the special fibre, with Frobenius
acting on vanishing cycles through a lift chosen as explained after
Theorem~\ref{fl:thm:homogeneous-detector}, the right side
from the action of Frobenius on $\mathfrak F_\rho$
(Lemma~\ref{fl:lem:coarse-covariance}). By
Lemma~\ref{fl:lem:scalar-coefficient-covariance} they differ by one
nonzero scalar. Evaluated at $P_{\rm reg}$, this identifies
geometric Frobenius on $\mu_s^-(\mathcal F_{P_{\rm reg}})$, up to
that scalar and the action on the line $L_{\rm shift}$, with the
inverse of arithmetic Frobenius on
$\Gamma(\mathfrak F_\rho,P_{\rm reg})$, including the inverse of
the permutation of the basis of $k[\Pi_\rho]$. Its supertrace is
not zero, by Proposition~\ref{fl:prop:puncture-exact-trace}, which
covers the inverse of Frobenius.

\step{4}{a rational point} The finitely many objects and maps
involving $P_{\rm reg}$ are defined over a finite extension of
$\mathbb Q_\ell$. On the special fibre of the chart, which is
defined over $\mathbb F_q$, the vanishing cycles of $f$ are
supported on $x_*$ by step 1. So
Theorem~\ref{fl:thm:homogeneous-detector} applies and gives an
$\mathbb F_q$-rational point of the chart at which the stalk of the
pullback has nonzero supertrace. The pullback from the stack of
bundles to the chart is smooth, and it changes stalk traces by a
sign and a power of $q$. The image of the point is the required
bundle.
\end{proof}

\section{The arithmetic parameter of the trace}
\label{fl:sec:arithmetic-trace}

Section~\ref{fl:sec:conservation} produced a nonzero trace function
$\varphi$. This section shows that it has the right parameter:
Theorem~\ref{fl:thm:arithmetic-family-trace} says that the
functional $h\mapsto[h,\varphi]$ on functions with compact support
is an eigenvector of every excursion operator, with eigenvalue
given by $\rho$. By
Proposition~\xref{I}{fl:prop:cuspidal-excursion-character} this makes
$\varphi$ a cusp form with parameter $\vartheta_G\rho$
(Corollary~\ref{fl:cor:arithmetic-family-eigenfunction}). Here
$\vartheta_G$ is the Chevalley involution of $\widehat G$
(Section~\ref{fl:app:conventions}); it appears because the pairing
with functions of compact support exchanges a parameter with its
Chevalley dual. Accordingly, in
Section~\ref{fl:sec:exceptional-assembly} the construction is
applied to $\vartheta_G\sigma$ in place of $\sigma$.

For a single Hecke eigensheaf the argument is due to Braverman and
Varshavsky and to V.~Lafforgue: the eigensheaf defines, for every
finite set of legs, a map from the cohomology of shtukas to the
fibre of its eigenvalue, and these maps are compatible with
creation, annihilation and the action of the Weil groups; an
excursion operator is then computed on the eigenvalue. Two things
have to be added here. First, the compatibility of these maps with
partial Frobenius morphisms was left unwritten in
\cite[Proposition~15.1]{VLa18}; we prove it in
Proposition~\ref{fl:lem:closed-weil-transport}. Secondly, we have a
family $\mathcal F_W$ and not a single eigensheaf. Its Hecke
identities involve only the geometric local system, and a geometric
local system has several arithmetic structures: the image $g$ of
Frobenius can be multiplied by any $z$ in the centralizer $Z$ of
the geometric monodromy. The maps just described therefore take
values in functions of $z$, and an excursion operator acts on them
as multiplication by the function $z\mapsto \nu_{\rho_z}(e)$, where
$\rho_z$ is the parameter with Frobenius image modified by $z$
(Proposition~\ref{fl:lem:excursion-selector-contraction}). The
function of $z$ attached to the coefficient $R=k[\pi_0(Z)]$ is
supported on the twisted conjugacy class of $z=1$, on which
$\rho_z$ is conjugate to $\rho$
(Lemma~\ref{fl:lem:regular-component-selector}). This gives the
theorem.

\subsection{Setting and statement}

\begin{setup}\label{rw:setup:trace}
Let $G$ be split, simply connected and semisimple, let
$Y=\Bun_{G,D}$ for the original curve $X$ and a nonempty effective
divisor $D$, which may be nonreduced, and let
$U=X-\operatorname{supp}D$.
The coefficient field $k$ is an algebraic closure of
$\mathbb Q_\ell$, with a fixed square root of $q$. Sheaves are
considered on the base change of $Y$, $U$ and of the stacks below
to $\overline{\mathbb F}_q$, and $\operatorname{Fr}$ denotes the
$q$-Frobenius endomorphism of such a base change; it is linear over
$\overline{\mathbb F}_q$. For a finite set $I$ and
$J\subset I$, the partial Frobenius $\Frob_J$ of $U^I$ is
$\operatorname{Fr}$ on the coordinates in $J$ and the identity on
the others.

\smallskip\noindent\emph{The local system.}
Let $\rho$ be a $\widehat G$-local system on $U$. For a
representation $V$ of $\widehat G^I$ let $V_\rho$ be the associated
lisse sheaf on $U^I$; on $\overline{\mathbb F}_q$ it comes with
isomorphisms $\theta_J:\Frob_J^*V_\rho\simeq V_\rho$. Let
$Z\subset\widehat G$ be a reductive subgroup centralizing the image
of the geometric fundamental group. The group $Z^I$ then acts on
$V_\rho$ over $\overline{\mathbb F}_q$; for $z\in Z$ we write $z_J$
for its action through the legs in $J$, and $z=z_I$. Let $\phi$ be
a geometric Frobenius element of the Weil group of $U$ and put
$g=\rho(\phi)^{-1}$, the image of an arithmetic Frobenius element.
We assume that $g$ normalizes $Z$ and put $\alpha=\Ad(g)|_Z$. Since
$\theta$ induces on a fibre the action of $\phi$,
\begin{equation}\label{rw:eq:theta-alpha}
 \theta_J\circ\Frob_J^*(z_J)=\alpha^{-1}(z)_J\circ\theta_J .
\end{equation}
For $z\in Z$ let $\rho_z$ be the parameter of the Weil group with
the same restriction to the geometric fundamental group as $\rho$
and with $\rho_z(\phi)=zg^{-1}$; equivalently, $V_{\rho_z}$ is $V_\rho$ with
$\theta_J$ replaced by $z_J\theta_J$. This is a homomorphism because
$Z$ centralizes the geometric image. For an excursion datum
$e=(I,f,\boldsymbol\gamma)$ with $\boldsymbol\gamma=(\gamma_i)\in
W_F^I$, the value
$\nu_{\rho_z}(e)=f((\rho_z(\gamma_i))_{i\in I})$ is a regular
function of $z$.

\smallskip\noindent\emph{The family.}
We are given a $k$-linear functor $W\mapsto\mathcal F_W$ from
finite-dimensional representations of $Z$ to locally bounded
constructible complexes on $Y$. For a lisse sheaf $\mathcal W$ on a
scheme $B$ with an action of $Z$ we put
$\mathcal F(\mathcal W)=\bigoplus_W\mathcal F_W\boxtimes
\underline{\Hom}_Z(W,\mathcal W)$ on $Y\times B$, the sum being
over the irreducible representations. Let $\mathrm{Hecke}_I$ be the
stack over $U^I$ of modifications of $G$-bundles with level
structure along $D$, with its maps $a,b$ to $Y$ given by the source
and the target and its map $\ell$ to $U^I$, and let
$\mathcal S_{I,V}$ be the Satake kernel on it, in the normalization
of \cite[Definition~4.5 and (4.8)]{VLa18}. The Hecke functor is
$\mathsf H_{I,V}(K)=(b,\ell)_!(\mathcal S_{I,V}\otimes a^*K)$. The
family is a Hecke family with Frobenius in the sense of
Definition~\ref{rw:def:hecke-family}. With the normalizations just
fixed, this means the following.
\begin{enumerate}
\item[(F1)] \emph{Hecke isomorphisms.} For all $I$, $V$ and $W$
there are isomorphisms
$\mathsf H_{I,V}(\mathcal F_W)\simeq\mathcal F(W\otimes V_\rho)$ on
$Y\times U^I$, where $Z$ acts diagonally on $W\otimes V_\rho$. They
are natural in $W$ and in $V$, are the identity for the trivial
representation, and are compatible with restriction to diagonals of
$U^I$ and with convolution: for $I=J\sqcup J'$ and
$V=V_1\boxtimes V_2$ the isomorphism for $(I,V)$ is the composite
of those for $(J,V_1)$ and $(J',V_2)$ under the convolution
isomorphism of Satake kernels. Here naturality in $V$, restriction
to diagonals and convolution refer to the corresponding structures
of the kernels $\mathcal S_{I,V}$
\cite[Notation~4.9, Propositions~4.10 and~4.12]{VLa18}.
\item[(F2)] \emph{Frobenius covariance.} There are isomorphisms
$c_W:\operatorname{Fr}^*\mathcal F_W\simeq\mathcal F_{\alpha^*W}$,
natural in $W$, where $r_W:Z\to\mathrm{GL}(W)$ denotes the action
of $Z$ on a representation $W$, and $\alpha^*W$ is $W$ with the
action $z\mapsto r_W(\alpha(z))$.
\item[(F3)] \emph{Compatibility.} The Satake kernel has its
Frobenius structure
$\Phi_{\mathcal S}:\operatorname{Fr}^*\mathcal S_{I,V}\simeq
\mathcal S_{I,V}$ \cite[(3.5)]{VLa18}, which gives
$\operatorname{Fr}^*\mathsf H_{I,V}(K)\simeq
\mathsf H_{I,V}(\operatorname{Fr}^*K)$, where on the left
$\operatorname{Fr}$ is the Frobenius of $Y\times U^I$. Under this
identification the two isomorphisms
\[
 \operatorname{Fr}^*\mathsf H_{I,V}(\mathcal F_W)
 \longrightarrow\mathcal F(\alpha^*W\otimes V_\rho),
\]
namely the Hecke isomorphism for $W$ followed by $c$ and
$\theta_I$, and $\mathsf H_{I,V}(c_W)$ followed by the Hecke
isomorphism for $\alpha^*W$, are equal.
\end{enumerate}
In (F3) we used that
$\theta_I:\alpha^*\operatorname{Fr}^*V_\rho\to V_\rho$ commutes with
the action of $Z$, by \eqref{rw:eq:theta-alpha}. The family of
Theorem~\ref{fl:thm:compact-automorphic-family}, restricted as in
Proposition~\ref{fl:prop:passive-bundle-restriction}, has this
structure. For simply connected $G$ the Schubert dimensions are
even, so no sign occurs in the commutativity constraint
\cite[Remarks~1.19 and~1.21]{VLa18}.

\smallskip\noindent\emph{The trace function.}
A map $\lambda:\alpha^*W\to W$ of representations of $Z$ makes
$\mathcal F_W$ a Weil complex, with structure map
$\mathcal F_\lambda\circ c_W:\operatorname{Fr}^*\mathcal F_W\to
\mathcal F_W$. We call such a map $\lambda$ a \emph{closing map}.
Let
\[
 \Pi=\pi_0(Z),\qquad R=k[\Pi],\qquad
 \lambda_R:\alpha^*R\to R,\quad
 e_\gamma\mapsto e_{\alpha^{-1}(\gamma)},
\]
where $Z$ acts on $R$ by left translation, and let $\varphi$ be the
trace function of the Weil complex $(\mathcal F_R,\lambda_R)$.
\end{setup}

\begin{theorem}[Excursion equations for the trace]
\label{fl:thm:arithmetic-family-trace}
In Setup~\ref{rw:setup:trace}, assume that $Z^\circ$ is a torus and
that $1-\alpha:Z^\circ\to Z^\circ$ is an isogeny. For every
excursion datum $e=(I,f,\boldsymbol\gamma)$ with
$\boldsymbol\gamma\in W_F^I$, the pairing
\begin{equation}\label{fl:eq:trace-empty-map}
 L_\varphi(h)=
 \sum_{[y]\in Y(\mathbb F_q)}
 \frac{h(y)\varphi(y)}{|\operatorname{Aut}(y)(\mathbb F_q)|}
 \qquad\bigl(h\in C_c(Y(\mathbb F_q),k)\bigr)
\end{equation}
satisfies
\[
 L_\varphi S_e=\nu_\rho(e)L_\varphi,
 \qquad \nu_\rho(e)=f\bigl((\rho(\gamma_i))_{i\in I}\bigr).
\]
\end{theorem}

\begin{remark}[Conventions]
\label{rw:rem:trace-conventions}
Let $u_C$ be the arithmetic Frobenius of the curve, acting on the
coefficients. With the conventions which precede
Lemma~\ref{fl:lem:coarse-covariance}, the automorphisms of the
stack of bundles and of the spectral stack are the transports
$u_{\rm aut}(\mathcal E)=(u_C^{-1})^*\mathcal E$ and
$u_{\rm spec}(\tau)=(u_C^{-1})^*\tau$. The descent isomorphism
$c:u_C^*\rho\simeq\rho$ has matrix $g$ in the marked fibre, so
$u_{\rm spec}$ acts on the centralizer through $\alpha^{-1}$,
where $\alpha=\operatorname{Ad}(g)|_Z$, and the covariance of
Lemma~\ref{fl:lem:coarse-covariance} is
\[
 u_{\rm aut}^*\mathcal F_W
   \simeq\mathcal F_{(\alpha^{-1})^*W}.
\]
On the special fibre $u_{\rm aut}\circ\operatorname{Fr}_Y$ is the
absolute Frobenius, whose pullback is canonically the identity on
\'etale sheaves. Inverting the covariance gives
\[
 \operatorname{Fr}_Y^*\mathcal F_W
   \simeq\mathcal F_{\alpha^*W},
\]
which is (F2). On the legs the corresponding map is $u_C^{-1}$,
whose pullback is identified with $\operatorname{Fr}_U^*$ in the
same way, and the isomorphism of local systems is
\[
 \theta=(u_C^{-1})^*(c^{-1}):
 (u_C^{-1})^*\rho\longrightarrow\rho.
\]
Its matrix in the marked fibre is $g^{-1}$, and
$\theta\circ\operatorname{Fr}^*(z)=\alpha^{-1}(z)\circ\theta$;
equivalently
$\theta:\alpha^*\operatorname{Fr}^*V_\rho\to V_\rho$ is equivariant
under $Z$. By the identity for the universal local system and the
Hecke identities, the inverse of the arithmetic covariance is the
square (F3). So (F3) is a property of the family which has been
constructed, and the direction of $\alpha$ is determined by the
construction.

For the regular representation $R$ of the group of components the
map which plays the role of a closing map for the arithmetic
covariance is $(\alpha^{-1})^*R\to R$,
$e_\gamma\mapsto e_{\alpha(\gamma)}$; we call it the arithmetic
closing map. The closing map of the setup, the geometric one, is
its inverse $\lambda_R:\alpha^*R\to R$,
$e_\gamma\mapsto e_{\alpha^{-1}(\gamma)}$. The arithmetic and the
geometric operator on $\Gamma(\mathfrak F_\rho,P_{\rm reg})$ are
inverse to each other, on the exterior algebra $\Lambda$ and on
$R$ together, and
Proposition~\ref{fl:prop:puncture-exact-trace} shows that the
supertraces of both are nonzero. The trace function of a Weil
complex is the trace of the geometric operator.

The following table collects the two directions. The left column
is the arithmetic one, defined by transport by $u_C$; the right
column is the geometric one, defined by pullback by Frobenius,
and the maps on the right are the inverses of those on the
left.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
 & arithmetic & geometric\\
\midrule
map of the stack of bundles & $u_{\rm aut}:\mathcal E\mapsto(u_C^{-1})^*\mathcal E$ & $\operatorname{Fr}_Y$; the composite $u_{\rm aut}\circ\operatorname{Fr}_Y$ is the absolute Frobenius\\
covariance of the family & $u_{\rm aut}^*\mathcal F_W\simeq\mathcal F_{(\alpha^{-1})^*W}$ & $\operatorname{Fr}_Y^*\mathcal F_W\simeq\mathcal F_{\alpha^*W}$, which is (F2)\\
local system on the legs & $c:u_C^*\rho\to\rho$, with matrix $g$ & $\theta:(u_C^{-1})^*\rho\to\rho$, with matrix $g^{-1}$\\
closing map on $R=k[\Pi]$ & $e_\gamma\mapsto e_{\alpha(\gamma)}$ & $\lambda_R:e_\gamma\mapsto e_{\alpha^{-1}(\gamma)}$\\
operator on $\widehat{\mathfrak g}_x^*$, for an orbit of length $d$ & $q^d\operatorname{Ad}(g_D)^\vee$ & $q^{-d}(\operatorname{Ad}(g_D)^\vee)^{-1}$\\
factor of the supertrace, for an eigenvalue $\lambda$ of $\operatorname{Ad}(g_D)^\vee$ & $1-q^d\lambda$ & $1-q^{-d}\lambda^{-1}$\\
the example of Section~\ref{fl:sec:low-rank-example} & $-64$ & $64/125$\\
\bottomrule
\end{tabular}
\end{center}
\end{remark}

\subsection{Functions on the centralizer}

Twisted conjugation is the action
$h\star z=\alpha(h)zh^{-1}$ of $Z$ on itself. If $z$ is replaced by
$h\star z$ then $zg^{-1}$ is replaced by its conjugate under
$\alpha(h)$, so that $\rho_{h\star z}=\Ad(\alpha(h))\circ\rho_z$.

\begin{definition}[Trace data and matrix coefficients]
\label{rw:def:coefficient-functions}
Let $V$ be a finite-dimensional representation of $Z$. We write
$A(V)$ for the space of regular maps $a:Z\to V^*$ such that
\[
 a(h\star z)=a(z)\circ r_V(\alpha(h))^{-1}
 \qquad(h,z\in Z).
\]
A \emph{trace datum} for $V$ is a pair $(W,\lambda)$ of a
finite-dimensional representation $W$ of $Z$ and a map
$\lambda:\alpha^*(W\otimes V)\to W$ of representations. Its
\emph{matrix coefficient} is
\[
 a_{W,\lambda}(z)(v)
 =\Tr\bigl(r_W(z)\circ\lambda(-\otimes v)\bigm|W\bigr).
\]
\end{definition}

For the trivial representation, $A(\mathbf 1)$ is the space
$\mathcal O(Z)^\star$ of regular functions invariant under twisted
conjugation, and $a_{W,\lambda}(z)=\Tr(r_W(z)\lambda)$.

\begin{lemma}[Matrix coefficients]
\label{fl:lem:twisted-representation-trace}
\begin{enumerate}
\item The function $a_{W,\lambda}$ belongs to $A(V)$, and
$\lambda\mapsto a_{W,\lambda}$ induces an isomorphism
\[
 \bigoplus_W\Hom_Z\bigl(\alpha^*(W\otimes V),W\bigr)
 \xrightarrow{\ \sim\ }A(V),
\]
the sum being over the irreducible representations of $Z$.
\item If $W=\bigoplus_iW_i\otimes M_i$ with $W_i$ irreducible and
pairwise nonisomorphic, and $\lambda_i$ denotes the partial trace
over $M_i$ of the component of $\lambda$ from
$\alpha^*(W_i\otimes M_i\otimes V)$ to $W_i\otimes M_i$, then
$a_{W,\lambda}=\sum_ia_{W_i,\lambda_i}$.
\item Let $V=V_1\otimes V_2$, let $V_1'$ be another representation
and $\vartheta:V_1'\to V_1$ a linear map with
$\vartheta\circ r_{V_1'}(z)=r_{V_1}(\alpha^{-1}(z))\circ
\vartheta$. Put $W'=W\otimes V_1$ and
\[
 \lambda':\alpha^*(W\otimes V_1\otimes V_1'\otimes V_2)
 \longrightarrow W\otimes V_1,\qquad
 w\otimes v_1\otimes v_1'\otimes v_2\longmapsto
 \lambda(w\otimes v_1\otimes v_2)\otimes\vartheta(v_1').
\]
Then $(W',\lambda')$ is a trace datum for
$V_1'\otimes V_2$, and
\[
 a_{W',\lambda'}(z)=a_{W,\lambda}(z)\circ
 \bigl(r_{V_1}(z)\vartheta\otimes\id_{V_2}\bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Write $\lambda_v=\lambda(-\otimes v)\in\End(W)$. That $\lambda$
is a map of representations means
$\lambda_{\alpha(h)v}\,r_W(\alpha(h))=r_W(h)\lambda_v$. Hence
\[
 a(z)(v)=\Tr\bigl(r_W(z)r_W(h)^{-1}
 \lambda_{\alpha(h)v}r_W(\alpha(h))\bigr)
 =a(h\star z)(\alpha(h)v),
\]
which is the condition defining $A(V)$. Representations of the
reductive group $Z$ are semisimple, and by the algebraic
Peter--Weyl theorem the maps
$\End(W)\to\mathcal O(Z)$, $T\mapsto\Tr(r_W(z)T)$, for $W$
irreducible, are injective and $\mathcal O(Z)$ is the direct sum of
their images. Twisted conjugation acts on the image of $\End(W)$
through $T\mapsto r_W(h)T r_W(\alpha(h))^{-1}$, that is,
through the natural action on $\Hom(\alpha^*W,W)$. Tensoring with
$V^*$ and taking invariants gives the isomorphism.

(2) Only the components of $\lambda$ from the $i$th summand to
itself contribute to the trace, and the trace over
$W_i\otimes M_i$ is the trace over $W_i$ of the partial trace.

(3) That $\lambda'$ is a map of representations follows from the
property of $\vartheta$. For fixed $v_1'$ and $v_2$ the operator
$r_{W'}(z)\lambda'(-\otimes v_1'\otimes v_2)$ on $W\otimes V_1$
sends $w\otimes v_1$ to
$r_W(z)\lambda(w\otimes v_1\otimes v_2)\otimes
r_{V_1}(z)\vartheta(v_1')$. The trace of an operator of the form
$w\otimes v_1\mapsto T(w\otimes v_1)\otimes c$, with
$T:W\otimes V_1\to W$ and $c\in V_1$, is the trace of
$w\mapsto T(w\otimes c)$. This gives the formula.
\end{proof}

\begin{lemma}[The regular coefficient]
\label{fl:lem:regular-component-selector}
Assume that $Z^\circ$ is a torus and that $1-\alpha$ is an isogeny
of $Z^\circ$. Then
\begin{equation}\label{fl:eq:component-twisted-character}
 a_{R,\lambda_R}
 =|\Pi^\alpha|\,1_{\mathscr O},\qquad
 \mathscr O=\{\alpha(h)h^{-1}:h\in Z\}.
\end{equation}
The set $\mathscr O$ is a union of connected components of $Z$, and
for every excursion datum $e$,
\begin{equation}\label{fl:eq:family-excursion-selector}
 \nu_{\rho_z}(e)\,a_{R,\lambda_R}(z)=\nu_\rho(e)\,a_{R,\lambda_R}(z)
 \qquad(z\in Z).
\end{equation}
\end{lemma}
\begin{proof}
The operator $r_R(z)\lambda_R$ sends $e_\gamma$ to
$e_{\bar z\alpha^{-1}(\gamma)}$, where $\bar z$ is the image of $z$
in $\Pi$. Its trace is the number of $\gamma$ with
$\bar z=\gamma\alpha^{-1}(\gamma)^{-1}$. Writing
$\gamma=\alpha(\delta)$, these are the solutions of
$\bar z=\alpha(\delta)\delta^{-1}$; if there is one, the others are
its products on the right with elements of $\Pi^\alpha$.

Suppose $\bar z=\alpha(\delta)\delta^{-1}$ and let $h_0$ be a lift
of $\delta$. Then $z=\alpha(h_0)\,t\,h_0^{-1}$ with $t\in Z^\circ$.
The map $s\mapsto\alpha(s)s^{-1}$ is an endomorphism of the torus
$Z^\circ$, and it is surjective because $1-\alpha$ is an isogeny.
Writing $t=\alpha(s)s^{-1}$ gives
$z=\alpha(h_0s)(h_0s)^{-1}\in\mathscr O$. Conversely the image in
$\Pi$ of an element of $\mathscr O$ has the required form. This
proves \eqref{fl:eq:component-twisted-character} and shows that
$\mathscr O$ is the inverse image of a subset of $\Pi$.

For $z=\alpha(h)h^{-1}=h\star1$ we have
$\rho_z=\Ad(\alpha(h))\circ\rho$, and excursion functions are
invariant under simultaneous conjugation. This proves
\eqref{fl:eq:family-excursion-selector}.
\end{proof}

\begin{remark}
With the trivial coefficient in place of $R$, all the parameters
$\rho_z$ would contribute. The regular representation of
$\pi_0(Z)$ restricts the contributions to certain components of
$Z$, and the condition that $1-\alpha$ is an isogeny of $Z^\circ$
makes those components a single twisted conjugacy class. Both parts
of Lemma~\ref{fl:lem:geometric-centralizer-torus} are used here.
\end{remark}

\subsection{Traces of correspondences}

We recall the trace of a cohomological correspondence relative to
a base, in the form in which it will be used. Let $B$ be a scheme
of finite type over $\overline{\mathbb F}_q$ and $M$ a scheme
separated and of finite type over $B$. Complexes on $M$ are assumed
bounded, constructible and universally locally acyclic over $B$;
this holds for $K\boxtimes N$ when $M=Y_0\times B$, $K$ is a
complex on $Y_0$ and $N$ is lisse on $B$.

\begin{definition}[Correspondences with kernel and their traces]
\label{rw:def:correspondence-kernel}
Let $K$ be a complex on $M$ and $K'$ a complex on a second scheme
$M'$ of the same kind; in most of what follows $M'=M$, but in
step~5 of the proof of
Proposition~\ref{fl:lem:closed-weil-transport} the two are
different. A \emph{correspondence with kernel} from $K$ to $K'$
consists of a scheme $H$ separated and of finite type over $B$
with a map $(a,b):H\to M\times_BM'$, a complex $A$ on $H$, the
kernel, and a map
\[
 \eta:A\otimes a^*K\longrightarrow b^!K'.
\]
The composite with a correspondence $(H',A',\eta')$ from $K'$ to a
complex $K''$ on a third such scheme is supported on
$H\times_{b,M',a'}H'$, has kernel
$A\boxtimes_{M'}A'$, and the map of the composite is deduced from
$\eta$ and $\eta'$ by the base change map, as in
\cite[\S4.1]{VLa18}. A map
$f:K\to K'$ is a correspondence supported on $M$ with kernel $k$.
For an endomorphism $F$ of $M$ over $B$ and a map
$\phi:F^*K\to K'$, we write $\Psi_\phi$ for the correspondence from
$K$ to $K'$ supported on $M$, with $(a,b)=(F,\id)$ and kernel $k$.

Let $N$ be a lisse sheaf on $B$ and $\epsilon=(H,A,\eta)$ a
correspondence with kernel from $K$ to $K\otimes N$. Let $C$ be its
fixed locus, the inverse image of the diagonal of $M\times_BM$,
with maps $i:C\to H$, $\pi:C\to M$ and $p:C\to B$. Let
$p_H:H\to B$ be the structure map. The map $\eta$ is the same as a
map $A\to(a,b)^!(D_{M/B}K\boxtimes_BK)\otimes p_H^*N$, by the
duality
\begin{equation}\label{fl:eq:trace-relative-Hom}
 D_{M/B}K\boxtimes_BK'
 \simeq R\mathcal Hom
 \bigl(\operatorname{pr}_1^*K,\operatorname{pr}_2^!K'\bigr)
\end{equation}
of \cite[Proposition~2.5]{LZ22}. The \emph{trace} of $\epsilon$ is
the composite
\begin{equation}\label{fl:eq:trace-six-functor}
 \operatorname{tr}(\epsilon):\
 i^*A\longrightarrow
 i^*(a,b)^!(D_{M/B}K\boxtimes_BK)\otimes p^*N
 \longrightarrow
 \pi^!(D_{M/B}K\otimes K)\otimes p^*N
 \longrightarrow\omega_{C/B}\otimes p^*N,
\end{equation}
in which the middle arrow is the base change map
$i^*(a,b)^!\to\pi^!\Delta^*$ and the last is evaluation. The
\emph{pairing} of $\epsilon$ is the map
\[
 \Pi(\epsilon):\ p_!i^*A\xrightarrow{\ p_!\operatorname{tr}(\epsilon)\ }
 p_!p^!N\longrightarrow N.
\]
\end{definition}

In the language of \cite[Construction~2.6]{LZ22}, a correspondence
with kernel from $K$ to $K'$ is a morphism
$(H,A)\otimes(M,K)\to(M,K')$ in the symmetric monoidal $2$-category
of cohomological correspondences over $B$. The object $(M,K)$ is
dualizable because $K$ is universally locally acyclic
\cite[Theorem~2.16]{LZ22}, and $\operatorname{tr}(\epsilon)$ is the
trace of an endomorphism of a dualizable object
\cite[Construction~1.6]{LZ22}, formed with the kernel $(H,A)$ as a
parameter and with values in $(B,N)$. No condition on the kernel is
needed.

The statements of \cite{LZ22} are for torsion coefficients, and we
pass to the coefficients $k$ in the usual way. The complexes used
below are finite in number and defined over the ring of integers
$\mathcal O_E$ of a finite extension $E$ of $\mathbb Q_\ell$. Their
reductions modulo the powers of a uniformizer $\varpi$ are
universally locally acyclic where the complexes are, so the trace
and its properties are available modulo $\varpi^m$ for every $m$,
compatibly with reduction. To pass to the limit one needs the
cohomology with compact supports of the fixed loci, with
coefficients modulo $\varpi^m$, to be bounded independently of $m$.
The fixed loci which occur are stacks of shtukas of level $D$ with
bounded modifications, truncated by the Harder--Narasimhan polygon
(step~1 of the proof of
Theorem~\ref{fl:thm:arithmetic-family-trace}). Let $D'\ge D$ be a
divisor with the same support and large multiplicities. The stacks of level $D'$, with the same
bounds, are quasi-projective schemes, and those of level $D$ are
their quotients by the finite group
$\ker(G(\mathcal O_{D'})\to G(\mathcal O_D))$
\cite[Remarque~4.3]{VLa18}; here we use that $D$ is not empty and
that $G$ is semisimple. This group has a filtration with quotients
which are vector spaces over $\mathbb F_q$, so it is a $p$-group
and its order is invertible in the coefficients. Hence the
cohomology of the quotient is the invariant part of the cohomology
of the scheme, and the bounds for schemes of finite type apply.
Finally, the maps between the complexes are defined after $\ell$ is
inverted, and they need not preserve the integral structures.
Since the trace and the identities proved below are multilinear in
the maps, they can be checked after the maps have been multiplied
by a power of the uniformizer. In the application $D$ contains the
divisor $D_{\rm ur}$ of Section~\ref{fl:sec:geometrization}, which
is not empty.

\begin{lemma}[Properties of the trace]
\label{fl:lem:closed-relative-trace}
\begin{enumerate}
\item[(a)] \emph{Sums and products.} The trace is additive for decompositions of $K$ into
direct sums: the trace of an endomorphism of $K_1\oplus K_2$ is the
sum of the traces of its two diagonal components. If
$K=K_1\boxtimes\mathcal M$ with $\mathcal M$ lisse on $B$ and
$\epsilon=\epsilon_1\otimes m$ with
$m:\mathcal M\to\mathcal M\otimes N'$, then
$\operatorname{tr}(\epsilon)=\operatorname{tr}(\epsilon_1)\otimes
\Tr(m)$.
\item[(b)] \emph{Base change.} The trace and the pairing are compatible with base
change along a map $B'\to B$.
\item[(c)] \emph{Proper maps of kernels.} Let $\epsilon=(H,A,\eta)$ and
$\epsilon'=(H',A',\eta')$ be correspondences from $K$ to
$K\otimes N$, let $m:H\to H'$ be a proper map compatible with the
maps to $M\times_BM$, and let $\kappa:m^*A'\to A$. Suppose that
$\eta'$ is the pushforward of $\eta$, that is, the composite
\[
 A'\otimes a'^*K\to m_*\bigl(m^*A'\otimes a^*K\bigr)
 \xrightarrow{\kappa}m_*(A\otimes a^*K)
 \xrightarrow{\eta}m_*m^!b'^!(K\otimes N)\to b'^!(K\otimes N).
\]
Then $\Pi(\epsilon')$ is the composite of $\Pi(\epsilon)$ with the
map $p'_!i'^*A'\to p_!i^*A$ given by pullback along the map of
fixed loci $C\to C'$ and by $\kappa$.
\item[(d)] \emph{Cyclic symmetry.} Let $K_0$ and $K_1$ be complexes on schemes $M_0$ and
$M_1$ as above, possibly different, let $\epsilon_1$ be a
correspondence from $K_0$ to $K_1$ and $\epsilon_2$ one from $K_1$
to $K_0\otimes N$. The fixed loci of $\epsilon_2\circ\epsilon_1$,
an endomorphism of $K_0$, and of
$(\epsilon_1\otimes N)\circ\epsilon_2$, an endomorphism of $K_1$,
are the same, and
$\operatorname{tr}(\epsilon_2\circ\epsilon_1)
=\operatorname{tr}((\epsilon_1\otimes N)\circ\epsilon_2)$.
\item[(e)] \emph{Frobenius.} Let $B=\Spec\overline{\mathbb F}_q$, let $M$ be defined
over $\mathbb F_q$ with Frobenius $\operatorname{Fr}$, and let
$\phi:\operatorname{Fr}^*K\to K$. The fixed locus of $\Psi_\phi$ is
the finite set $M(\mathbb F_q)$, and
$\operatorname{tr}(\Psi_\phi)$ is the function
$y\mapsto\Tr(\phi_y\mid K_y)$.
\item[(f)] \emph{Open subschemes.} Let $M^\circ\subset M$ be an open subscheme, and let
$\epsilon^\circ$ be the restriction of a correspondence
$\epsilon=(H,A,\eta)$ from $K$ to $K\otimes N$ to the open subset
$H^\circ=a^{-1}(M^\circ)\cap b^{-1}(M^\circ)$ of $H$. Its fixed
locus is the open subset $C^\circ=\pi^{-1}(M^\circ)$ of $C$, the
trace of $\epsilon^\circ$ is the restriction of the trace of
$\epsilon$ to $C^\circ$, and $\Pi(\epsilon^\circ)$ is the composite
of $\Pi(\epsilon)$ with the map
$p^\circ_!i^{\circ*}A\to p_!i^*A$ of extension by zero.
\end{enumerate}
\end{lemma}
\begin{proof}
Statements (a), (b), (c) and (e) are formal or are in the
literature; (d) requires an argument, because it is stated there
without parameters, and (f) is a direct verification.

\smallskip\noindent(a), (b)\enspace
The symmetric monoidal $2$-category of
\cite[Construction~2.6]{LZ22} is additive in the sheaf, which gives
the first part of (a); the second holds because $(B,\mathcal M)$ is
dualizable and the trace of a tensor product of endomorphisms is
the product of the traces. Base change is a symmetric monoidal
functor \cite[Proposition~2.26]{LZ22}, and such functors preserve
traces; this is (b).

\smallskip\noindent(c)\enspace
The pair $(m,\kappa)$ is a morphism
$\mu:(H',A')\to(H,A)$ of that category, supported on $H$, and the
hypothesis says that $m$ is a $2$-morphism from
$\epsilon\circ(\mu\otimes\id)$ to $\epsilon'$. Composition with the
coevaluation and the evaluation of $(M,K)$ is functorial for
$2$-morphisms, so $m$ induces a $2$-morphism between the traces,
which is the assertion; this is the mechanism of the relative
Lefschetz--Verdier formula \cite[Theorem~2.21]{LZ22}, here in the
case where $M$ does not change.

\smallskip\noindent(d)\enspace
This is the symmetry of
the pairing $\langle u,v\rangle\simeq\langle v,u\rangle$ of
\cite[Construction~1.6]{LZ22}, in a form with parameters. Let
$X$ and $Y$ be dualizable objects of a symmetric monoidal
$2$-category, with evaluations $\mathrm{ev}_X,\mathrm{ev}_Y$ and
coevaluations $\mathrm{coev}_X,\mathrm{coev}_Y$, and let
\[
 u:P_1\otimes X\longrightarrow Y,\qquad
 v:P_2\otimes Y\longrightarrow X\otimes T
\]
be morphisms, where $P_1$, $P_2$ and $T$ are arbitrary objects.
Consider the morphism $\langle u,v\rangle:P_1\otimes P_2\to T$
obtained as follows: apply
$\mathrm{coev}_X\otimes\mathrm{coev}_Y$ to create
$X\otimes X^\vee\otimes Y\otimes Y^\vee$; apply $u$ to
$P_1\otimes X$ and $v$ to $P_2\otimes Y$; and apply
$\mathrm{ev}_Y$ to the result of $u$ with $Y^\vee$, and
$\mathrm{ev}_X$ to the factor $X$ of the result of $v$ with
$X^\vee$. The trace of $v\circ(P_2\otimes u)$, an endomorphism of
$X$ with parameters, is by definition obtained from
$\mathrm{coev}_X$, the composite, and $\mathrm{ev}_X$. Inserting
between $u$ and $v$ the identity of $Y$, written as the composite
$(Y\otimes\mathrm{ev}_Y)\circ(\mathrm{coev}_Y\otimes Y)$, we
obtain $\langle u,v\rangle$. In the same way the trace of
$(u\otimes T)\circ(P_1\otimes v)$, an endomorphism of $Y$ with
parameters, becomes $\langle u,v\rangle$ after insertion of the
identity of $X$ between $v$ and $u$. So the two traces are
isomorphic, by an isomorphism built from the triangle identities
of $X$ and $Y$ and the symmetry; the objects $P_1$, $P_2$ and $T$
are only carried along. We apply this to $X=(M_0,K_0)$,
$Y=(M_1,K_1)$, $T=(B,N)$ and the kernels of $\epsilon_1$ and
$\epsilon_2$ as $P_1$ and $P_2$; the supports of the two
composites are identified by exchanging the two factors of the
fibre product.

\smallskip\noindent(e), (f)\enspace
Statement (e) says that the local terms
of the Frobenius correspondence are the traces on the fibres
\cite[Corollary~0.9]{GV25}. For (f), each map in
\eqref{fl:eq:trace-six-functor} is compatible with restriction to
open subsets, since for an open immersion the two pullbacks
coincide and commute with all the functors involved; and
$p^\circ=p\circ e$ for the open immersion $e:C^\circ\to C$, so that
the integration map of $p^\circ$ is that of $p$ composed with the
counit $e_!e^*\to\mathrm{id}$. Property (f) concerns open
immersions and extension by zero, and property (c) concerns proper
maps $m$: an open immersion is not an admissible $2$-morphism in
(c).
\end{proof}

\subsection{The trace pairing}

For a finite set $I$ and a representation $V$ of $\widehat G^I$ let
$\mathcal H_{I,V}$ be the sheaf
$\mathcal H^0_{D,I,V}\otimes k$ of
Section~\xref{I}{fl:sec:compact-foundations}, on $U^I$ over
$\overline{\mathbb F}_q$: it is the direct limit over $\mu$ of
$R^0p_!$ of the Satake sheaf $\mathcal F_{I,V}$ on the stacks
$\mathrm{Cht}^{\le\mu}_I$ of shtukas with level $D$. The stack
$\mathrm{Cht}_I$ is the locus $b=\operatorname{Fr}\circ a$ in
$\mathrm{Hecke}_I$, and $\mathcal F_{I,V}$ is the restriction of
$\mathcal S_{I,V}$, where the condition $b=\operatorname{Fr}\circ a$ is understood as a
$2$-fibre product: an identification of the two bundles, with
their level structures, is part of the datum. The partial
Frobenius morphisms of
\cite[\S3]{VLa18} induce maps
$F_J:\Frob_J^*\mathcal H_{I,V}\to\mathcal H_{I,V}$
\cite[\S4.3]{VLa18}. For $I=\varnothing$ the sheaf
$\mathcal H_{\varnothing,\mathbf 1}$ is the space
$C_c(Y(\mathbb F_q),k)$.

Let $\mathcal A_{I,V}$ be the sheaf on $U^I$ over
$\overline{\mathbb F}_q$ whose sections are the regular maps $a$
from $Z$ to sections of $V_\rho^*$ satisfying the condition of
Definition~\ref{rw:def:coefficient-functions} for the diagonal
action of $Z$. By
Lemma~\ref{fl:lem:twisted-representation-trace}(1) it is the direct
sum, over the irreducible representations $W$, of the lisse sheaves
\[
 \mathcal Q_W=\underline{\Hom}_Z\bigl(\alpha^*(W\otimes V_\rho),W\bigr).
\]
It follows from \eqref{rw:eq:theta-alpha} that
\[
 \Theta_J:\mathcal A_{I,V}\longrightarrow\Frob_J^*\mathcal A_{I,V},
 \qquad(\Theta_Ja)(z)=a(z)\circ z_J\theta_J,
\]
is well defined; it is an isomorphism. Evaluation at a point $z$
is a map from $\mathcal A_{I,V}$ to the dual of $V_{\rho_z}$ which
carries $\Theta_J^{-1}$ to the partial Frobenius structure of that
dual.

A \emph{trace datum over a base} $\beta:B\to U^I$ is a
triple $(\mathcal W,N,\lambda)$ of a lisse sheaf $\mathcal W$ on
$B$ with an action of $Z$, a lisse sheaf $N$ on $B$ and a map
$\lambda:\alpha^*(\mathcal W\otimes\beta^*V_\rho)\to
\mathcal W\otimes N$ commuting with $Z$. Its matrix coefficient
$a_{\mathcal W,\lambda}$, defined fibrewise, is a section of
$\beta^*\mathcal A_{I,V}\otimes N$.

\begin{proposition}[The trace pairing]
\label{fl:lem:closed-weil-transport}
In Setup~\ref{rw:setup:trace}, for every finite set $I$ and every
representation $V$ of $\widehat G^I$ there is a map of sheaves on
$U^I$ over $\overline{\mathbb F}_q$,
\[
 \Pi_{I,V}:\mathcal A_{I,V}\otimes\mathcal H_{I,V}\longrightarrow k,
\]
with the following properties.
\begin{enumerate}
\item \emph{Functoriality.} For a map $u:V\to V'$ of
representations, $\Pi_{I,V'}(a',\mathcal H(u)h)=\Pi_{I,V}(a'\circ
u,h)$. For a map of finite sets $\zeta:I\to I'$, the restriction
of $\Pi_{I,V}$ to the corresponding diagonal is $\Pi_{I',V^\zeta}$
under the coalescence isomorphism.
\item \emph{No legs.} For a trace datum $(W,\lambda)$ for
the trivial representation, with trace function
$\varphi_{W,\lambda}$ of $(\mathcal F_W,\lambda)$,
\[
 \Pi_{\varnothing}(a_{W,\lambda},h)
 =\sum_{[y]\in Y(\mathbb F_q)}
 \frac{h(y)\varphi_{W,\lambda}(y)}
 {|\operatorname{Aut}(y)(\mathbb F_q)|}.
\]
\item \emph{Partial Frobenius.} For $J\subset I$, sections $a$ of
$\mathcal A_{I,V}$ and $h$ of $\Frob_J^*\mathcal H_{I,V}$,
\begin{equation}\label{fl:eq:trace-Weil-edge-square}
 \Pi_{I,V}\bigl(a,F_J(h)\bigr)
 =\Frob_J^*\Pi_{I,V}\bigl(\Theta_J(a),h\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

The proof occupies the rest of this subsection. We first define a
pairing for every trace datum.

\step{1}{construction} Let $(\mathcal W,N,\lambda)$ be a trace
datum over $\beta:B\to U^I$. Fix $\mu$ and let
$Y_0\subset Y$ be a quasi-compact open substack defined over
$\mathbb F_q$ which contains the bundles that occur in
$\mathrm{Cht}^{\le\mu}_I$, for instance one of the open substacks
of the Harder--Narasimhan filtration. Put
$M=Y_0\times B$ and $F=\operatorname{Fr}\times\id_B$. By adjunction
the Hecke isomorphism (F1) is a correspondence with kernel
$\epsilon_{\mathcal W}$ from $\mathcal F(\mathcal W)$ to
$\mathcal F(\mathcal W\otimes\beta^*V_\rho)$, supported on
$\mathrm{Hecke}_I\times_{U^I}B$ with kernel $\mathcal S_{I,V}$. Let
\[
 \phi_\lambda:\ F^*\mathcal F(\mathcal W\otimes\beta^*V_\rho)
 \xrightarrow{\ c\ }
 \mathcal F\bigl(\alpha^*(\mathcal W\otimes\beta^*V_\rho)\bigr)
 \xrightarrow{\ \mathcal F(\lambda)\ }
 \mathcal F(\mathcal W)\otimes N .
\]
The fixed locus of $\Psi_{\phi_\lambda}\circ\epsilon_{\mathcal W}$
is $\mathrm{Cht}_I\times_{U^I}B$, and its kernel there is
$\mathcal F_{I,V}$. We define
\[
 \Pi^{\mathcal W,\lambda}=
 \Pi\bigl(\Psi_{\phi_\lambda}\circ\epsilon_{\mathcal W}\bigr):
 \ \beta^*\mathcal H_{I,V}\longrightarrow N,
\]
after restriction to the truncation by $\mu$ and passage to the
cohomology sheaf of degree zero. By
Lemma~\ref{fl:lem:closed-relative-trace}(f) the result does not
depend on $Y_0$ and is compatible with the transition maps in
$\mu$, which are extensions by zero.

The relative trace is used here for Artin stacks; the
construction and the relative formula of Lefschetz and Verdier
hold in that generality, with proper morphisms replaced by proper
representable ones \cite[Remark~2.24]{LZ22}. The hypotheses are
satisfied. On each truncation the stacks which occur in
\eqref{fl:eq:trace-six-functor} are of finite type over $B$. The
complexes on the stacks of bundles at the source and at the target
are exterior products with lisse complexes on $B$, so they are ULA
over $B$. The maps of supports along which we push forward are
bounded convolution maps and relative Frobenius maps of bounded
Hecke projections, which are representable and proper. The trace,
its cyclicity and its restriction to open substacks are then
formed with the same duality and base change maps as for schemes.
This gives the pairing at level $D$ over the whole of $U^I$, the
diagonals included.

For an irreducible representation $W$, the tautological map
$\alpha^*(W\otimes V_\rho)\to W\otimes\mathcal Q_W^\vee$ is a trace
datum over $U^I$ and gives
$\Pi^W:\mathcal Q_W\otimes\mathcal H_{I,V}\to k$. We define
$\Pi_{I,V}$ as the sum of the maps $\Pi^W$.

\step{2}{general trace data} We claim that for every trace
datum over a base,
\begin{equation}\label{rw:eq:pairing-coefficient}
 \Pi^{\mathcal W,\lambda}
 =(\beta^*\Pi_{I,V}\otimes N)(a_{\mathcal W,\lambda}\otimes-).
\end{equation}
Decompose $\mathcal W=\bigoplus_WW\otimes\mathcal M_W$ with
$\mathcal M_W=\underline{\Hom}_Z(W,\mathcal W)$, so that
$\mathcal F(\mathcal W)=\bigoplus_W\mathcal F_W\boxtimes
\mathcal M_W$. The Hecke isomorphisms and $c$ are natural in the
coefficient, hence respect this decomposition and act trivially on
the sheaves $\mathcal M_W$. By
Lemma~\ref{fl:lem:closed-relative-trace}(a) the trace of
$\Psi_{\phi_\lambda}\circ\epsilon_{\mathcal W}$ is the sum over $W$
of the traces obtained from the partial trace over $\mathcal M_W$
of the diagonal component of $\lambda$. The same decomposition
holds for $a_{\mathcal W,\lambda}$, by
Lemma~\ref{fl:lem:twisted-representation-trace}(2).

\step{3}{functoriality and the case without legs} The Hecke
isomorphisms are natural in $V$ and compatible with restriction to
diagonals, and traces are compatible with base change
(Lemma~\ref{fl:lem:closed-relative-trace}(b)). This gives (1). For
$I=\varnothing$ the correspondence $\epsilon_W$ is the identity and
$\Psi_{\phi_\lambda}$ is the Frobenius correspondence of the Weil
complex $(\mathcal F_W,\lambda)$. The stack of its fixed points is the finite
groupoid of the bundles defined over $\mathbb F_q$ in the chosen
truncation, and the local term on the component of a bundle $y$ is
the trace on the stalk at $y$
\cite[Theorem~0.8(a) and Corollary~0.9]{GV25}. The integral over
this component carries the weight
$|\operatorname{Aut}(y)(\mathbb F_q)|^{-1}$: the point is an atlas
of $B\operatorname{Aut}(y)(\mathbb F_q)$, finite \'etale of degree
$|\operatorname{Aut}(y)(\mathbb F_q)|$, and the trace map of the
atlas followed by the integral over the component is the integral
over the point. This gives (2).

\step{4}{Frobenius covariance as an identity of correspondences}
Let $J$ be a finite set, $V_1$ a representation of $\widehat G^J$,
$\beta:B\to U^J$ a base and $\mathcal W$ a lisse sheaf on $B$ with
an action of $Z$. In the two fibre products which follow, the
Hecke stack is the bounded one which supports the kernel for $V_1$. Let
$H=\mathrm{Hecke}_J\times_{U^J,\beta}B$ and
$H^\circ=\mathrm{Hecke}_J\times_{U^J,\operatorname{Fr}\beta}B$, the
Hecke correspondences over $B$ with legs at $\beta$ and at
$\operatorname{Fr}\circ\beta$, and let $\epsilon$ and
$\epsilon^\circ$ be the correspondences with kernel given by (F1)
on them. Consider the two composites
\[
\begin{aligned}
 \epsilon_{\alpha^*\mathcal W}\circ\Psi_c&:\
 \mathcal F(\mathcal W)\rightsquigarrow
 \mathcal F(\alpha^*\mathcal W)\rightsquigarrow
 \mathcal F(\alpha^*\mathcal W\otimes\beta^*V_{1,\rho}),\\
 \Psi_{c,\theta}\circ\epsilon^\circ_{\mathcal W}&:\
 \mathcal F(\mathcal W)\rightsquigarrow
 \mathcal F(\mathcal W\otimes\beta^*\operatorname{Fr}^*V_{1,\rho})
 \rightsquigarrow
 \mathcal F(\alpha^*\mathcal W\otimes\beta^*V_{1,\rho}),
\end{aligned}
\]
where $\Psi_c$ is the Frobenius correspondence of the covariance
$c$, and $\Psi_{c,\theta}$ that of $c$ followed by
$\mathcal F(1\otimes\theta_J)$. The first is supported on $H$, with
source map $F\circ a$ and target map $b$. The second is supported
on $T=H^\circ\times_{b,M,F}M$. The relative Frobenius
\[
 r:H\longrightarrow T,\qquad
 u\longmapsto\bigl(\operatorname{Fr}(u),b(u)\bigr),
\]
is compatible with the source and target maps. It is a base change
of the relative Frobenius of the map
$(b,\ell):\mathrm{Hecke}_J\to Y\times U^J$, which is representable
and of finite type on bounded parts; so $r$ is a finite universal
homeomorphism. The kernel on $T$ is the pullback of
$\mathcal S_{J,V_1}$, and its pullback by $r$ is
$\operatorname{Fr}^*\mathcal S_{J,V_1}$, which $\Phi_{\mathcal S}$
identifies with the kernel on $H$.

\emph{Claim.} The correspondence
$\Psi_{c,\theta}\circ\epsilon^\circ_{\mathcal W}$ is the
pushforward of $\epsilon_{\alpha^*\mathcal W}\circ\Psi_c$ along
$(r,\Phi_{\mathcal S})$, in the sense of
Lemma~\ref{fl:lem:closed-relative-trace}(c).

Indeed, by adjunction a correspondence with kernel $A_T$ supported
on $T$, with source and target maps $s$ and $t$, is the same as a
map $t_!(A_T\otimes s^*K)\to K'$, and its being the pushforward of
a correspondence supported on $H$ means that this map is the
composite of the corresponding map for $H$ with the isomorphism
\[
 t_!(A_T\otimes s^*K)\xrightarrow{\ \sim\ }
 t_!r_*r^*(A_T\otimes s^*K)
 \xrightarrow{\ \Phi_{\mathcal S}\ }
 (tr)_!\bigl(A_H\otimes(sr)^*K\bigr),
\]
in which the first arrow is an isomorphism because $r$ is a
universal homeomorphism. For
$\Psi_{c,\theta}\circ\epsilon^\circ_{\mathcal W}$ we have, by base
change,
$t_!(A_T\otimes s^*K)=\operatorname{Fr}^*\mathsf H_{J,V_1}
(\mathcal F(\mathcal W))$, pulled back to $M$, and the displayed
isomorphism is the
identification
$\operatorname{Fr}^*\mathsf H_{J,V_1}(K)\simeq
\mathsf H_{J,V_1}(\operatorname{Fr}^*K)$ of (F3). The two maps to
be compared are therefore the two isomorphisms of (F3), for the
coefficient $\mathcal W$ in place of $W$; they are equal by (F3)
and additivity.

\step{5}{partial Frobenius} By (1) and additivity in $V$ we may
assume $V=V_1\boxtimes V_2$, with $V_1$ a representation of
$\widehat G^J$ and $V_2$ one of $\widehat G^{J'}$, $J'=I-J$. By
\eqref{rw:eq:pairing-coefficient} it suffices to consider
$a=a_{W,\lambda}$ for a trace datum $(W,N,\lambda)$ over
$B=U^I$ with $W$ a representation.

\emph{The open substacks.} The correspondences below relate bundles
which differ by bounded modifications, and an open substack of $Y$
of finite type is not stable under such modifications. If the
middle bundle of an iterated modification were required to lie in
the same open substack as its ends, the convolution maps would in
general not be proper, and
Lemma~\ref{fl:lem:closed-relative-trace}(c) could not be applied.
We therefore use three open substacks. Fix $\mu$. Bounded
modifications change the Harder--Narasimhan polygon of a bundle by
a bounded amount, so there are quasi-compact open substacks,
defined over $\mathbb F_q$,
\[
 Y_{\rm a}\subset Y_{\rm b}\subset Y_{\rm c}\subset Y
\]
with the following properties: $Y_{\rm a}$ contains the first
bundle of every shtuka in the truncation by $\mu$ of
$\mathrm{Cht}^{(J',J)}_I$; a bundle obtained from a bundle of
$Y_{\rm a}$ by a modification with legs in $J'$ bounded by $V_2$
lies in $Y_{\rm b}$; and a bundle obtained from a bundle of
$Y_{\rm b}$ by a modification with legs in $J$ bounded by $V_1$
lies in $Y_{\rm c}$. Being defined over $\mathbb F_q$, they are
stable under $\operatorname{Fr}$ and under its inverse on points.

Let $\epsilon_1$ be the Hecke correspondence with legs in $J$ from
$\mathcal F_W$ on $Y_{\rm b}\times B$ to
$\mathcal F(W\otimes V_{1,\rho})$ on $Y_{\rm c}\times B$, and
$\epsilon_2$ the one with legs in $J'$ from
$\mathcal F(W\otimes V_{1,\rho})$ on $Y_{\rm c}\times B$ to
$\mathcal F(W\otimes V_\rho)$ on $Y_{\rm b}\times B$. They are
composed below in two orders, which are shown in
Figure~\ref{rw:fig:two-orders}.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=tiny]
\mathcal E_0 \arrow[r,"\epsilon_1","J"'] &
\mathcal E_1 \arrow[r,"\epsilon_2","J'"'] &
\operatorname{Fr}\mathcal E_0 \\
Y_{\rm b} & Y_{\rm c} & Y_{\rm b}\\[3ex]
\mathcal E_1 \arrow[r,"\epsilon_2","J'"'] &
\operatorname{Fr}\mathcal E_0 \arrow[r,"\epsilon_1","J"'] &
\operatorname{Fr}\mathcal E_1 \\
Y_{\rm a} & Y_{\rm b} & Y_{\rm c}
\end{tikzcd}
\caption{The two orders of the modifications in step~5. Above: a
fixed point of $\Psi_{\phi_\lambda}\circ\epsilon_2\circ\epsilon_1$
is a shtuka in which the modification with legs in $J$ comes first;
its ends lie in $Y_{\rm b}$, and the middle bundle then lies in
$Y_{\rm c}$. Below: after the cyclic move the modification with
legs in $J'$ comes first; the first bundle is taken in
$Y_{\rm a}$, and then the middle bundle lies in $Y_{\rm b}$ and
the last one in $Y_{\rm c}$. Under each bundle is the open substack
which contains it.}
\label{rw:fig:two-orders}
\end{figure}

The composite
$\epsilon_2\circ\epsilon_1$ is supported on the part of the
iterated Hecke stack $\mathrm{Hecke}^{(J,J')}$ whose two ends lie
in $Y_{\rm b}$ and whose middle bundle lies in $Y_{\rm c}$. By the
choice of $Y_{\rm c}$ the condition on the middle bundle is
automatic. So this is the whole iterated Hecke stack over the ends
in $Y_{\rm b}$, its map $m$ to $\mathrm{Hecke}_I$ is proper, and by
(F1) the correspondence $\epsilon_W$, taken with $Y_0=Y_{\rm b}$
in step~1, is its pushforward along $m$. The map of kernels
required in Lemma~\ref{fl:lem:closed-relative-trace}(c) is the
counit: the convolution kernel is the proper direct image of the
iterated kernel, and the counit maps the pullback of this direct
image to the iterated kernel.
The fixed
locus of $\Psi_{\phi_\lambda}\circ\epsilon_2\circ\epsilon_1$ is the
stack $\mathrm{Cht}^{(J,J')}_I$ of shtukas with two modifications,
and, by proper base change of this direct image to the fixed
locus, the pullback on cohomology is the isomorphism through which
$\mathcal H_{I,V}$ does not depend on the partition
\cite[D\'efinition~4.1]{VLa18}. By
Lemma~\ref{fl:lem:closed-relative-trace}(c) and then (d),
\[
 \Pi^{W,\lambda}
 =\Pi\bigl(\Psi_{\phi_\lambda}\circ\epsilon_2\circ\epsilon_1\bigr)
 =\Pi\bigl((\epsilon_1\otimes N)\circ\Psi_{\phi_\lambda}\circ\epsilon_2\bigr),
\]
where the last correspondence is an endomorphism of
$\mathcal F(W\otimes V_{1,\rho})$ on $Y_{\rm c}\times B$ with
values in $N$; here (d) is applied to complexes on the two
different spaces $Y_{\rm b}\times B$ and $Y_{\rm c}\times B$. In
this last correspondence the middle bundle, which is
$\operatorname{Fr}\mathcal E_0$, is constrained to lie in
$Y_{\rm b}$, so its support is in general not the whole of the
iterated Hecke stack $\mathrm{Hecke}^{(J',J)}$ over ends in
$Y_{\rm c}$, and its convolution map need not be proper. We
therefore restrict it to $Y_{\rm a}$. By
Lemma~\ref{fl:lem:closed-relative-trace}(f) the pairing of the
restriction is the pairing itself on the classes supported over
$Y_{\rm a}$, extended by zero, and these include the classes of
the truncation by $\mu$. Over $Y_{\rm a}$ the constraint is
automatic: the middle bundle is obtained from a bundle of
$Y_{\rm a}$ by a modification with legs in $J'$, so it lies in
$Y_{\rm b}$. Hence the restricted correspondence is supported on
the whole iterated Hecke stack over ends in $Y_{\rm a}$, and its
convolution map is proper. Conversely, for a shtuka
$(\mathcal E_1\to\operatorname{Fr}\mathcal E_0\to
\operatorname{Fr}\mathcal E_1)$ with $\mathcal E_1\in Y_{\rm a}$,
the bundle $\mathcal E_0$ lies in $Y_{\rm b}$; so no part of a
class supported over $Y_{\rm a}$ is lost on the other side.

Now $\Psi_{\phi_\lambda}=\mathcal F(\lambda)\circ\Psi_c$. By
naturality of the Hecke isomorphisms in the coefficient,
$(\epsilon_1\otimes N)\circ\mathcal F(\lambda)=\mathcal F(\lambda\otimes1)
\circ\epsilon_1$, where on the right $\epsilon_1$ is taken with the
coefficient $\alpha^*(W\otimes V_\rho)$. By the claim of step~4,
applied to $\mathcal W=W\otimes V_\rho$, the correspondence
$\epsilon_1\circ\Psi_c$ has pushforward
$\Psi_{c,\theta}\circ\epsilon_1^\circ$ along $r$. Composition with
the other correspondences preserves this relation. Moreover
\[
 \mathcal F(\lambda\otimes1)\circ\Psi_{c,\theta}=\Psi_{\phi_{\lambda'}},
 \qquad
 \lambda'=(\lambda\otimes1)\circ(1\otimes\theta_J):
 \alpha^*\bigl(\mathcal W'\otimes\Frob_J^*V_\rho\bigr)
 \to\mathcal W'\otimes N,
\]
with $\mathcal W'=W\otimes V_{1,\rho}$. Thus
$(\mathcal W',N,\lambda')$ is a trace datum over the base
$\Frob_J:U^I\to U^I$, and
$\Psi_{\phi_{\lambda'}}\circ\epsilon_1^\circ\circ\epsilon_2$,
restricted to $Y_{\rm a}$, is the correspondence defining its
pairing, for the partition $(J',J)$ and with $Y_0=Y_{\rm a}$ in
step~1; its convolution map is proper, as we have just seen, so
Lemma~\ref{fl:lem:closed-relative-trace}(c) applies to it.
On fixed loci $r$ induces the map
\[
 \mathrm{Cht}^{(J,J')}_I\longrightarrow
 \mathrm{Cht}^{(J',J)}_I\times_{U^I,\Frob_J}U^I,
\]
which sends a shtuka
$(\mathcal E_0\to\mathcal E_1\to\operatorname{Fr}\mathcal E_0)$ to
$(\mathcal E_1\to\operatorname{Fr}\mathcal E_0\to
\operatorname{Fr}\mathcal E_1)$. This is the partial Frobenius
morphism of \cite[\S3]{VLa18}, and the identification of kernels,
which is $\Phi_{\mathcal S}$ on the factor with legs in $J$ and the
identity on the other, is the isomorphism of
\cite[Propositions~3.3, 3.4 and~4.10]{VLa18}. Hence the pullback on
cohomology is the map $F_J$ of \cite[\S4.3]{VLa18}; truncations are
treated as there, using \cite[Lemme~3.1]{VLa18}.
Lemma~\ref{fl:lem:closed-relative-trace}(c), applied to the finite
universal homeomorphism $r$, now gives
\[
 \Pi^{W,\lambda}\circ F_J=\Pi^{\mathcal W',\lambda'}
 \qquad\text{on }\Frob_J^*\mathcal H_{I,V},
\]
first on the classes which come from the truncation by $\mu$ of
the target of the partial Frobenius morphism. For the pullback of
such a class the first bundle lies in $Y_{\rm b}$: it is the
inverse image under Frobenius of the result of a bounded
modification at the legs $J'$ of a bundle in $Y_{\rm a}$. So the
two maps of the equality compute the same trace on these classes.
Every class comes from such a truncation, and both maps are
compatible with extension by zero; the equality follows on the
direct limit.
By \eqref{rw:eq:pairing-coefficient} the right side is
$\Frob_J^*\Pi_{I,V}(a_{\mathcal W',\lambda'},-)$, and by
Lemma~\ref{fl:lem:twisted-representation-trace}(3), applied
fibrewise with $\vartheta=\theta_J$ and using
\eqref{rw:eq:theta-alpha}, we have
$a_{\mathcal W',\lambda'}=\Theta_J(a_{W,\lambda})$. This proves
\eqref{fl:eq:trace-Weil-edge-square} and completes the proof of
Proposition~\ref{fl:lem:closed-weil-transport}. \qed

\begin{remark}[Relation to a statement of V.~Lafforgue]
\label{rw:rem:lafforgue-conditional}
In step~5 the closing map $\lambda$ stays in the path when the
first modification is moved past Frobenius, and the coefficient
changes from $W$ to $W\otimes V_{1,\rho}$. For a single eigensheaf,
when $Z$ is trivial, the matrix coefficients form the sheaf
$V_\rho^*$, and \eqref{fl:eq:trace-Weil-edge-square} says that the
adjoint maps $\mathcal H_{I,V}\to V_\rho$ commute with the partial
Frobenius maps. This is the statement left unwritten in the proof of
\cite[Proposition~15.1]{VLa18}; compare
\cite[\S4.5.5]{AGKRRVTrace} for sheaves with nilpotent singular
support in the absence of level structure. The only input specific
to the situation is (F3).
\end{remark}

\subsection{Evaluating an excursion}

Let $H_{I,V}$ be the fibre of $\mathcal H_{I,V}$ at the geometric
generic point $\bar\eta_I$ of $U^I$. By
Lemma~\xref{I}{fl:lem:unperiodized-specialization} the partial
Frobenius maps and the fundamental group act on it through
$W_F^I$. The fibre of $\mathcal A_{I,V}$ at $\bar\eta_I$ is the
space $A(V)$ for the fibre of $V_\rho$.

\begin{proposition}[Excursion operators on matrix coefficients]
\label{fl:lem:excursion-selector-contraction}
For every excursion datum $e$ with tuple in $W_F^I$, every
$a\in\mathcal O(Z)^\star$ and every $h\in C_c(Y(\mathbb F_q),k)$,
\[
 \Pi_\varnothing(a,S_eh)=\Pi_\varnothing\bigl(\nu_{\rho_\bullet}(e)\,a,h\bigr),
\]
where $\nu_{\rho_\bullet}(e)\,a$ is the function
$z\mapsto \nu_{\rho_z}(e)a(z)$.
\end{proposition}
\begin{proof}
The map $\Pi_{I,V}$ is a map of sheaves, so its fibre at
$\bar\eta_I$ is invariant under the geometric fundamental group
of $U^I$, and by
Proposition~\ref{fl:lem:closed-weil-transport}(3) it is invariant
under the partial Frobenius maps, acting on $\mathcal A_{I,V}$ by
$\Theta_J^{-1}$. The Frobenius--Weil group of
\cite[Remarque~8.18]{VLa18} is generated by the geometric
fundamental group and lifts of the partial Frobenius morphisms.
Evaluation at $z$ carries its action on $A(V)$ to the action on
the dual of the fibre of $V_{\rho_z}$, which factors through the
product of the Weil groups. The evaluations being jointly
injective, the action on $A(V)$ factors through $W_F^I$ and is
\[
 (\gamma\cdot a)(z)=a(z)\circ\rho_z(\gamma)^{-1}.
\]
Thus
$\Pi_{I,V}(a,\gamma h)=\Pi_{I,V}(\gamma^{-1}\cdot a,h)$ for
$\gamma\in W_F^I$, $a\in A(V)$ and $h\in H_{I,V}$.

Write $f((g_i))=\langle\xi,(g_i)x\rangle$ with $x\in V$ and
$\xi\in V^*$ invariant under the diagonal group. The operator
$S_e$ is the composite of the creation operator of $x$, the action
of $\gamma=(\gamma_i)$ on $H_{I,V}$ and the annihilation operator
of $\xi$. Creation is the map
$\mathcal H(x):\mathcal H_{\{0\},\mathbf 1}\to
\mathcal H_{\{0\},V^\Delta}$ followed by the coalescence
isomorphism and by specialization to $\bar\eta_I$; annihilation is
defined in the same way from $\xi$. The sheaf $\mathcal A_{I,V}$ is
a sum of lisse sheaves and $\Pi_{I,V}$ is a map of sheaves, so it
commutes with specialization. By
Proposition~\ref{fl:lem:closed-weil-transport}(1),
\[
 \Pi_{I,V}(a',\mathcal C^\sharp_xh)=\Pi_\varnothing(a'(\cdot)(x),h),
 \qquad
 \Pi_\varnothing(a,\mathcal C^\flat_\xi h')
 =\Pi_{I,V}(a\,\xi,h'),
\]
where $a\,\xi\in A(V)$ is the function $z\mapsto a(z)\xi$; it
satisfies the condition of
Definition~\ref{rw:def:coefficient-functions} because $\xi$ is
invariant under $Z$. Combining the three steps,
\[
 \Pi_\varnothing(a,S_eh)
 =\Pi_{I,V}\bigl(\gamma^{-1}\cdot(a\,\xi),\mathcal C^\sharp_xh\bigr)
 =\Pi_\varnothing\bigl(z\mapsto a(z)
 \langle\xi,\rho_z(\gamma)x\rangle,h\bigr),
\]
and $\langle\xi,\rho_z(\gamma)x\rangle=\nu_{\rho_z}(e)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:arithmetic-family-trace}]
By Proposition~\ref{fl:lem:closed-weil-transport}(2) and
\eqref{rw:eq:pairing-coefficient},
$L_\varphi=\Pi_\varnothing(a_{R,\lambda_R},-)$. By
Proposition~\ref{fl:lem:excursion-selector-contraction} and
\eqref{fl:eq:family-excursion-selector},
\[
 L_\varphi(S_eh)
 =\Pi_\varnothing\bigl(\nu_{\rho_\bullet}(e)\,a_{R,\lambda_R},h\bigr)
 =\nu_\rho(e)\,\Pi_\varnothing(a_{R,\lambda_R},h)
 =\nu_\rho(e)L_\varphi(h).\qedhere
\]
\end{proof}

\begin{corollary}[The parameter of a nonzero trace function]
\label{fl:cor:arithmetic-family-eigenfunction}
If $\rho$ is semisimple and elliptic and $\varphi\ne0$, then
$\varphi$ is a cusp form with compact support and a joint
eigenfunction of the excursion operators for all Galois tuples.
Its parameter is $\vartheta_G\rho$, where $\vartheta_G$ is the
Chevalley involution.
\end{corollary}
\begin{proof}
By Theorem~\ref{fl:thm:arithmetic-family-trace} the linear form
$L_\varphi$ satisfies \xeqref{I}{fl:eq:functional-excursion} with
$\sigma_{\mathrm{coeff}}=\rho$, for all tuples in the Weil group.
Proposition~\xref{I}{fl:prop:cuspidal-excursion-character} then gives
both assertions; the Chevalley involution comes from the
transposition in that proposition.
\end{proof}

\section{Returning to the original curve}
\label{fl:sec:exceptional-assembly}

At this point we have a family of Weil complexes on
$\Bun_G(C_0)$, for the curve $C_0=X\cup_DC_2$ over $\mathbb F_q$,
and a $G$-bundle $\mathcal G_0$ on $C_0$, defined over
$\mathbb F_q$, at which the member with coefficient $P_{\rm reg}$
has nonzero trace
(Proposition~\ref{fl:prop:composite-trace-nonzero}). We want a
function on bundles on $X$. A bundle on $C_0$ is a pair of bundles
on $X$ and on $C_2$ with an identification along $D$, so we fix the
bundle on $C_2$ and let the one on $X$ vary. The bundle on $C_2$
must be the restriction of $\mathcal G_0$: then $\mathcal G_0$
itself lies in the resulting family, and the function obtained is
not zero.
Theorem~\ref{fl:thm:weyl-prime-realization} is then assembled from
the results of Sections~\ref{fl:sec:punctured-spectral-fibre}--\ref{fl:sec:arithmetic-trace}.

\subsection{Fixing the bundle on the auxiliary component}

Recall from Definition~\ref{rw:def:hecke-family} the notion of a
Hecke family with Frobenius; for $\mathcal Y=\Bun_{G,D}(X)$ its
conditions are (F1)--(F3) of Setup~\ref{rw:setup:trace}.

\begin{proposition}[Restriction with a trivialization on the boundary]
\label{fl:prop:passive-bundle-restriction}
Let $C_0=X\cup_D C_2$ be the special fibre of the curve of
Proposition~\ref{fl:prop:geometrization-theta}; the divisor $D$,
identified with $D_2\subset C_2$, may be nonreduced. Let
$\Bun_{G,D}(X)$ be the stack of $G$-bundles on $X$ with a
trivialization along $D$. Suppose given a Hecke family with
Frobenius on $\Bun_G(C_0)$ whose legs lie in an open subset
containing $X-\operatorname{supp}D$, and a point
$\mathcal G_0\in\Bun_G(C_0)(\mathbb F_q)$ at which one member of
the family has nonzero trace. Then there is a morphism
\[
 \mathsf{gl}:\Bun_{G,D}(X)\longrightarrow\Bun_G(C_0)
\]
over $\mathbb F_q$ such that the pullback of the family by
$\mathsf{gl}$ is a family with the structure (F1)--(F3) for legs
in $X-\operatorname{supp}D$, and the pullback of that member has
nonzero trace at a point of $\Bun_{G,D}(X)(\mathbb F_q)$.
\end{proposition}

\begin{proof}
\step{1}{the morphism} Let $\mathcal G_2$ be the restriction of
$\mathcal G_0$ to $C_2$. Its restriction to $D_2$ is trivial:
$D_2$ is a finite scheme over $\mathbb F_q$, a $G$-torsor over a
finite field is trivial by the theorem of Lang, and a section
over the reduced subscheme lifts to $D_2$ because the torsor is
smooth. Choose a trivialization of $\mathcal G_2$ along $D_2$. A
bundle on $X$ with a trivialization along $D$ can then be glued
to $\mathcal G_2$ along $D\simeq D_2$, and this defines
$\mathsf{gl}$.

Since $D$ may be nonreduced, and its scheme structure determines
the level of the function we are going to construct, we give the
details of the gluing. Locally the ring of $C_0$ is the fibre
product of the rings of $X$ and of $C_2$ over the ring of $D$, by
Proposition~\ref{fl:prop:geometrization-theta}, and this remains
true after base change to any test scheme. Finite projective
modules over such a fibre product are equivalent to pairs of
finite projective modules over the two rings with an isomorphism
over the ring of $D$, compatibly with tensor products
\cite[Tag~0D2J]{StacksProject}. To pass to $G$-bundles choose a
faithful representation $G\to\operatorname{GL}_n$; the quotient
$\operatorname{GL}_n/G$ is affine, because $G$ is geometrically
reductive. A $G$-bundle is a vector
bundle of rank $n$ with a section of the associated bundle with
fibre $\operatorname{GL}_n/G$. The vector bundles glue by the
equivalence just quoted, and a section of a scheme affine over
$C_0$ is the same as a pair of compatible sections over the two
components. The same applies to isomorphisms. Hence, if
$\mathcal B_1$ and $\mathcal B_2$ are the stacks of bundles on
$X$ and on $C_2$ with a trivialization along $D$,
\[
 \Bun_G(C_0)\simeq
 [\mathcal B_1\times\mathcal B_2/G_D],\qquad
 G_D=\operatorname{Res}_{D/\mathbb F_q}(G\times D),
\]
and the choice of $\mathcal G_2$ with its trivialization gives
\begin{equation}\label{rw:eq:fixed-auxiliary-fibre}
 \Bun_{G,D}(X)\simeq
 \Bun_G(C_0)\times_{\Bun_G(C_2)}\{\mathcal G_2\}.
\end{equation}

\step{2}{the trace} The bundle $\mathcal G_0$ defines a point
$\mathcal G_1^{\rm fr}$ of the fibre
\eqref{rw:eq:fixed-auxiliary-fibre} over $\mathbb F_q$, which
$\mathsf{gl}$ maps to $\mathcal G_0$. For the member $\mathcal K$
of the family with nonzero trace at $\mathcal G_0$, the stalk of
$\mathsf{gl}^*\mathcal K$ at $\mathcal G_1^{\rm fr}$ is the stalk
of $\mathcal K$ at $\mathcal G_0$, with the same action of
Frobenius. So
\[
 \operatorname{Str}\bigl(\operatorname{Frob}_q,
       (\mathsf{gl}^*\mathcal K)_{\mathcal G_1^{\rm fr}}\bigr)
 =\operatorname{Str}\bigl(\operatorname{Frob}_q,
       \mathcal K_{\mathcal G_0}\bigr)
 \ne0.
\]

\step{3}{the Hecke structure} A modification of a bundle on
$C_0$ at points of $X-\operatorname{supp}D$ does not change its
restriction to $C_2$. So the Hecke correspondence of
$\Bun_{G,D}(X)$ with legs in $X-\operatorname{supp}D$ is the
base change by $\mathsf{gl}$ of the Hecke correspondence of
$\Bun_G(C_0)$, for the projection to the source and for the
projection to the target. The formal neighbourhoods of the legs
are the same for $X$ and for $C_0$, so the two correspondences
have the same Satake kernels; this includes the loci where legs
coincide, where one uses the sum of the graphs of the legs. Let
$h_0$ and $h_1$ be the projections of a bounded part of the
correspondence of $C_0$ and $A_H$ the kernel, and let
$h_0^{X}$, $h_1^{X}$ and $A_H^{X}$ be the corresponding objects
for $X$. Since $h_1$ is proper on a bounded part, proper base
change gives
\[
 (\mathsf{gl}\times\mathrm{id}_{U^I})^*h_{1,!}
     (h_0^*\mathcal K\otimes A_H)
 \simeq h_{1,!}^{X}
 \bigl((h_0^{X})^*\mathsf{gl}^*\mathcal K\otimes A_H^{X}\bigr).
\]
Base change isomorphisms are compatible with maps of
representations, with convolution and with restriction to
diagonals. So the isomorphisms (F1) of the family on
$\Bun_G(C_0)$ give isomorphisms (F1) for its pullback, with the
same compatibilities. Everything is defined over $\mathbb F_q$,
so the isomorphisms (F2) pull back as well and (F3) is preserved.
\end{proof}

\subsection{Geometric realization when $p$ does not divide the order of the Weyl group}

\begin{theorem}[Geometric realization]
\label{fl:thm:weyl-prime-realization}
Let $G/F$ be split, simply connected and semisimple, and suppose
that $p\nmid|W_G|$. For every semisimple elliptic parameter
$\sigma:\Gamma_F\to\widehat G(k)$ there are an open compact
subgroup $K\subset G(\mathbb A_F)$ and a nonzero cusp form
$\varphi_\sigma$ on $G(F)\backslash G(\mathbb A_F)/K$ such that
\[
 S^{\rm fun}_{I,f,\boldsymbol\gamma}\varphi_\sigma
 =f\bigl((\sigma(\gamma_i))_{i\in I}\bigr)\varphi_\sigma
\]
for every excursion datum $(I,f,\boldsymbol\gamma)$ with
$\boldsymbol\gamma\in\Gamma_F^I$. In particular the excursion
summand of $\sigma$ in the space of cusp forms of level $K$ is
not zero.
\end{theorem}

The proof occupies the rest of this subsection. It assembles the
results of the preceding sections in three stages, which produce a
family of sheaves on the special fibre and a rational point at
which one of them has nonzero trace. The step which is new here is
Proposition~\ref{rw:prop:restricted-family}: the family restricted
to bundles on $X$ has the structure required by
Theorem~\ref{fl:thm:arithmetic-family-trace}.

If $G$ is trivial the constant function has the required
properties. Otherwise the Weyl group contains a reflection, so
$p\ne2$. We apply the construction to the parameter
$\sigma^\dagger=\vartheta_G\sigma$, which is again continuous,
finitely ramified, semisimple and elliptic. The reason is that
the function obtained at the end has the parameter
$\vartheta_G\sigma^\dagger$
(Corollary~\ref{fl:cor:arithmetic-family-eigenfunction}), which
is conjugate to $\sigma$.

\medskip\noindent\emph{The smooth curve and its local system.}\ By
Lemmas~\xref{I}{fl:lem:arithmetic-finite-coefficients}
and~\xref{I}{fl:lem:arithmetic-monodromy-quotient} the parameter
$\sigma^\dagger$ has values in a finite extension of
$\mathbb Q_\ell$, its arithmetic and geometric monodromy groups
$\mathsf{Mon}_{\sigma^\dagger}^{\rm ar}$ and
$\mathsf{Mon}_{\sigma^\dagger}^{\rm geom}$ are reductive, and the
quotient of the first by the second is finite and cyclic.
Theorem~\ref{fl:thm:marked-lifting} lifts $\sigma^\dagger$ to
characteristic zero.
Proposition~\ref{fl:prop:geometrization-theta} gives a proper
family $\mathcal C$ of curves with a theta characteristic, whose
special fibre is $C_0=X\cup_DC_2$ and whose generic fibre is
smooth of characteristic zero, and
Proposition~\ref{fl:prop:geometrized-parameter} gives a local
system $\rho$ on the geometric generic fibre such that
\[
 \mathsf{Mon}_{\sigma^\dagger}^{\rm geom}\subset \mathsf{Mon}_{\rho}\subset \mathsf{Mon}_{\sigma^\dagger}^{\rm ar},\qquad
 \overline{\langle \mathsf{Mon}_{\rho},g\rangle}
     =\mathsf{Mon}_{\sigma^\dagger}^{\rm ar},
\]
where $g$ is the image under $\sigma^\dagger$ of the chosen
arithmetic Frobenius element. These data satisfy the conditions
of Setup~\ref{rw:setup:auxiliary-curve}: $\mathsf{Mon}_\rho$ is
reductive, the quotient in (2) is finite, and the centralizer in
(3) is the centralizer of
$\mathsf{Mon}_{\sigma^\dagger}^{\rm ar}$, which is finite because
$\sigma^\dagger$ is elliptic and $G$ is semisimple. By
Lemma~\ref{fl:lem:geometric-centralizer-torus} the group
\[
 Z_\rho=C_{\widehat G}(\mathsf{Mon}_{\rho}),\qquad
 \alpha=\operatorname{Ad}(g)|_{Z_\rho},
\]
is reductive, its identity component is a torus, and $1-\alpha$
is an isogeny of this torus. Since
$\mathsf{Mon}_{\sigma^\dagger}^{\rm geom}\subset\mathsf{Mon}_\rho$,
the group $Z_\rho$ centralizes the image under $\sigma^\dagger$
of the geometric fundamental group. It will be the group $Z$ of
Setup~\ref{rw:setup:trace}.

\medskip\noindent\emph{The family and the trace of its
coefficient.}\ Choose the
divisor $D_{\rm aux}$ on the second component as in
Lemma~\ref{fl:lem:closed-return-puncture}. For a finite-dimensional
representation $W$ of $Z_\rho$ let
\[
 P_W=\mathcal O_{\mathfrak F_\rho}\otimes W,
 \qquad P_{\rm reg}=P_{k[\pi_0(Z_\rho)]} .
\]
Section~\ref{fl:sec:punctured-spectral-fibre} attaches to these
objects the sheaves $\mathcal F_{P_W}$ on the stack of bundles of
the generic fibre, with their Hecke identities and their
compatibility with Frobenius
(Lemma~\ref{fl:lem:coarse-covariance}). By
Proposition~\ref{fl:prop:puncture-exact-trace}, whose hypothesis
on weights holds by Lemma~\ref{fl:lem:closed-return-puncture},
Frobenius and its inverse have nonzero supertrace on
$\Gamma(\mathfrak F_\rho,P_{\rm reg})$.

\medskip\noindent\emph{A rational bundle with nonzero trace.}\ By
Theorem~\ref{fl:thm:compact-automorphic-family} the whole family
extends over the base $S$. The functor
$P\mapsto\mathcal F_P$ is extended, and not only the object
$\mathcal F_{P_{\rm reg}}$; so the comparison with a microstalk is
natural in $P$, and by
Lemma~\ref{fl:lem:scalar-coefficient-covariance} the two actions
of Frobenius differ by one scalar. These arguments are carried
out in Sections~\ref{fl:sec:noncharacteristic}
and~\ref{fl:sec:conservation}, and their conclusion is
Proposition~\ref{fl:prop:composite-trace-nonzero}: there is a
bundle $\mathcal G_0\in\Bun_G(C_0)(\mathbb F_q)$ at which
$\mathcal F_{P_{\rm reg},s}$ has nonzero trace of geometric
Frobenius. (Geometric Frobenius is the inverse of the Frobenius
automorphism used in Lemma~\ref{fl:lem:coarse-covariance}, see
Remark~\ref{rw:rem:trace-conventions}; this is why both Frobenius
and its inverse were considered in the preceding paragraph.)

\begin{proposition}[The family on bundles on $X$]
\label{rw:prop:restricted-family}
With the data just constructed, let
\[
 \mathcal F_W^{X}=
 \mathsf{gl}^*\mathcal F_{P_W,s}
 \qquad\text{on }\Bun_{G,D}(X),
\]
with $\mathsf{gl}$ as in
Proposition~\ref{fl:prop:passive-bundle-restriction} for the
bundle $\mathcal G_0$. Then $W\mapsto\mathcal F_W^X$ is a family
with the
structure (F1)--(F3) of Setup~\ref{rw:setup:trace}, for the group
$Z=Z_\rho$ with its automorphism $\alpha$ and for the local system
on $X-\operatorname{supp}D$ which
is the restriction of the local system $\mathcal E$ on the base
$S$, namely $\sigma^\dagger$
(Proposition~\ref{fl:prop:geometrized-parameter}). The Frobenius
structure on the Satake kernels which enters (F3) is that of
\cite[(3.5) and Propositions~4.10--4.14]{VLa18}.
\end{proposition}
\begin{proof}
By
Proposition~\ref{fl:prop:passive-bundle-restriction} it suffices
to see that the functor $W\mapsto\mathcal F_{P_W,s}$ on
$\Bun_G(C_0)$ has this structure, with legs in $U^\circ_s$, and
this is obtained from Lemma~\ref{fl:lem:coarse-covariance} as
follows.

\step{1}{the Hecke identities \textup{(F1)}} For $P=P_W$ and a decomposition
$V_\rho=\bigoplus_aW_a\boxtimes L_a$ into isotypic parts, with
$W_a$ irreducible and
$L_a=\underline{\operatorname{Hom}}_{Z_\rho}(W_a,V_\rho)$, the
Hecke identity \eqref{fl:eq:puncture-family-hecke} reads
\[
 \mathsf H_V(\mathcal F_{P_W})
  \simeq\bigoplus_a\mathcal F_{P_{W\otimes W_a}}\boxtimes L_a .
\]
The functor $W\mapsto\mathcal F_{P_W}$ is additive and $Z_\rho$
is reductive, so
$\mathcal F_{P_{W\otimes W_a}}=\bigoplus_{W'}\mathcal F_{P_{W'}}
\otimes\operatorname{Hom}_{Z_\rho}(W',W\otimes W_a)$, the sum
being over the irreducible representations. Hence the right-hand
side is
\[
 \bigoplus_{W'}\mathcal F_{P_{W'}}\boxtimes
   \underline{\operatorname{Hom}}_{Z_\rho}(W',W\otimes V_\rho)
 =\mathcal F(W\otimes V_\rho)
\]
in the notation of Setup~\ref{rw:setup:trace}. The same
computation applies to every finite set of legs. The
isomorphisms are natural in $W$ because the Hecke identities are
natural in $P$, and their compatibility with maps of
representations $V$, with restriction to diagonals and with
convolution is the compatibility asserted in
Lemma~\ref{fl:lem:coarse-covariance}(1). By
Theorem~\ref{fl:thm:compact-automorphic-family} these
isomorphisms, with their compatibilities, extend over $S$, for
the Hecke functors defined by the kernels
$\mathcal S^{\rm val}_{I,V}$. The restriction of these Hecke
functors to the fibre over $s$ is the Hecke functor of that
fibre, by proper base change and
Lemma~\ref{fl:lem:relative-satake-kernels}(1) and~(3). So the
restriction to $s$ has the isomorphisms (F1).

\step{2}{the Frobenius covariance \textup{(F2)}} Let $u_C$ be the arithmetic Frobenius of the curve
and $c:u_C^*\rho\simeq\rho$ the descent isomorphism, with matrix
$g$ in the marked fibre. Pullback of local systems by $u_C$ acts
on $BZ_\rho$ through
$z\mapsto c\,u_C^*(z)\,c^{-1}=\alpha(z)$. The spectral map of
Lemma~\ref{fl:lem:coarse-covariance} is the transport, the inverse
of this pullback, so
\[
 u_{\mathfrak F}^*P_W=P_{(\alpha^{-1})^*W},
 \qquad
 u_{\rm aut}^*\mathcal F_{P_W}
   \simeq\mathcal F_{P_{(\alpha^{-1})^*W}}.
\]
This covariance extends over $S$. On the special fibre
$u_{\rm aut}^*$ is inverse to $\operatorname{Fr}^*$, and the
inverse of the covariance is
$\operatorname{Fr}^*\mathcal F_W\simeq\mathcal F_{\alpha^*W}$.

\step{3}{the compatibility \textup{(F3)}} The inverse covariance acts on the legs by
$u_C^{-1}$, and the corresponding isomorphism of local systems is
$\theta=(u_C^{-1})^*(c^{-1})$, with matrix $g^{-1}$ in the marked
fibre. It is an equivariant map
$\alpha^*\operatorname{Fr}^*V_\rho\to V_\rho$ under $Z_\rho$. The
compatibility of the covariance with the Hecke identities, in
Lemma~\ref{fl:lem:coarse-covariance}(2), read in the inverse
direction, is (F3). It is preserved by the extension over $S$ and
by the restriction to $s$, like all the maps which enter it.

\step{4}{the Frobenius structure of the Satake kernels} The Frobenius
structure obtained in this way must be the one used in (F3). The
semilinear pullback of the Satake kernels on the generic fibre,
and the comparison maps, are compatible with convolution and with
fusion, and so are their extensions, by
Lemma~\ref{fl:lem:relative-satake-kernels}(3) and the uniqueness
of ULA extensions. So on the special fibre we have two Frobenius
structures on the Satake kernels compatible with the tensor
structure: this one, and that of
\cite[(3.5) and Propositions~4.10--4.14]{VLa18}. The kernels are
taken with their Tate twists. On the open stratum of the Schubert
variety of a coweight $\lambda$ the kernel is the constant sheaf
with the shift and twist $[d_\lambda](d_\lambda/2)$, where
$d_\lambda=\langle2\rho_G,\lambda\rangle$ is even because $G$ is
simply connected. Both structures restrict there to the canonical
structure of the constant sheaf and of the Tate twist, for which
the semilinear comparison was the canonical one. An isomorphism
between intersection complexes is determined by its restriction to
the open stratum, so the two structures agree on the kernel of
every irreducible representation, for one leg, and by naturality
on all the kernels. The tensor structure gives the same
conclusion: for one leg the ratio of the two structures is an
automorphism of the Satake functor compatible with tensor
products. By the Satake equivalence it is given by an element of
$\widehat G$ which commutes with $\widehat G$, that is, by an
element of the centre of $\widehat G$, and this centre is trivial
because $G$ is semisimple and simply connected. For several legs
the two structures agree by factorization and fusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl:thm:weyl-prime-realization}]
\step{1}{the parameter} Let $\varphi_\sigma$ be the trace function
of the member of the family of
Proposition~\ref{rw:prop:restricted-family} for the regular
representation of $\pi_0(Z_\rho)$. The sheaf
$\mathcal F_{P_{\rm reg},s}$ has nonzero trace at $\mathcal G_0$, so
$\varphi_\sigma$ is not zero
(Proposition~\ref{fl:prop:passive-bundle-restriction}). On this
representation the arithmetic closing map sends $e_\gamma$ to
$e_{\alpha(\gamma)}$, and its inverse is the map $\lambda_R$ of
Setup~\ref{rw:setup:trace}. By
Theorem~\ref{fl:thm:arithmetic-family-trace} the linear form
defined by $\varphi_\sigma$ on functions with compact support is
an eigenvector of the excursion operators for tuples in the Weil
group, with the eigenvalues of $\sigma^\dagger$. By
Corollary~\ref{fl:cor:arithmetic-family-eigenfunction},
$\varphi_\sigma$ is a cusp form with compact support and an
eigenfunction of the excursion operators for all Galois tuples,
with parameter $\vartheta_G\sigma^\dagger$, that is, $\sigma$ up
to conjugation. (See Remark~\ref{rw:rem:convention-robust} for
the dependence of this step on conventions.)

\step{2}{the level} Write $D=\sum_vn_vv$ and
\[
 K_D=\prod_{v\notin\operatorname{supp}D}G(\mathcal O_v)
 \times\prod_{v\in\operatorname{supp}D}
 \ker\!\left(G(\mathcal O_v)\longrightarrow
             G(\mathcal O_v/\mathfrak m_v^{n_v})\right).
\]
Since $G$ is smooth, $G(\mathcal O_v)$ maps onto
$G(\mathcal O_v/\mathfrak m_v^{n_v})$, so a trivialization along
$D$ is the same as a level structure for $K_D$, also when $D$ is
not reduced. For split simply connected $G$ the points of
$\Bun_{G,D}(X)$ over $\mathbb F_q$ are
$G(F)\backslash G(\mathbb A_F)/K_D$
\cite[Remark~8.21]{VLa18}, and $\varphi_\sigma$ is a function on
this set. The bundle $\mathcal G_0$, its restriction to $C_2$
and the trivialization are defined over $\mathbb F_q$, and the
values of $\varphi_\sigma$ lie in a finite extension of
$\mathbb Q_\ell$. So the conclusion holds for the given field $F$
and the given prime $\ell$.
\end{proof}

\begin{remark}[Independence of conventions]
\label{rw:rem:convention-robust}
Which of $\sigma$ and $\vartheta_G\sigma$ is the parameter of
$\varphi_\sigma$ depends on conventions of several of the works
we use: whether the Hecke functor attached to $V$ in
\cite{AGKRRV2022,GR2025} corresponds to the functor
$\mathsf H_{I,V}$ of \cite{VLa18} or to the one attached to the
dual representation, and the transposition in
Proposition~\xref{I}{fl:prop:cuspidal-excursion-character}. The two
normalizations of the Satake equivalence which occur, and the
effect of passing from one to the other, are described in
\cite[Section~\xnum{I}{rw:sec:satake-convention}]{HuI}. The
existence statement of
Theorem~\ref{fl:thm:weyl-prime-realization} does not depend on
them: by Lemma~\xref{I}{rw:lem:chevalley-dual-summand} the cuspidal
excursion summand of $\sigma$ at a given level is not zero if and
only if that of $\vartheta_G\sigma$ is not zero. For the same
reason it does not matter whether $\vartheta_G$ is an involution
or only has inner square.
\end{remark}

\begin{remark}
The condition $p\nmid|W_G|$ is used in two places. In
Theorem~\ref{fl:thm:marked-lifting} it makes the images of wild
inertia lie in tori, so that the parameter lifts to characteristic
zero with a divisor of ramification independent of the finite
quotient. In Lemma~\ref{fl:lem:fixed-maximal-detectors} it makes
the invariant form nondegenerate on all Levi subalgebras. There is
no hypothesis on the ramification of $\sigma$ or on the component
group of the centralizer of its geometric monodromy; these affect
the curves $C_2$ and $C$ and the level of $\varphi_\sigma$ only.
\end{remark}

\subsection{The example of Section~\ref{fl:sec:low-rank-example}, concluded}

For the parameter $\sigma:\Gamma_F\to S_3\subset
\operatorname{PGL}_2(k)$ over $F=\mathbb F_5(t)$ of
Sections~\ref{fl:sec:low-rank-example}
and~\ref{rw:sec:example-curve}, the
theorem gives the following. The group is
$G=\operatorname{SL}_2$, and $p=5$ does not divide $|W_G|=2$. The
genus of the smooth curve is $841$, and its special fibre is
$C_0=\mathbb P^1\cup_DC_2$, with $D$ a divisor of degree $58$ on
$\mathbb P^1$ which contains the points where $\sigma$ is
ramified. The group $Z_\rho$ has two elements, the perfect complex
$P_{\rm reg}$ is $\mathcal O\otimes k[\mu_2]$. On its global sections
the arithmetic supertrace is $(1-5)^3=-64$, and the geometric one
is $(1-5^{-1})^3=64/125$. Since these numbers are not zero,
Proposition~\ref{fl:prop:composite-trace-nonzero} provides a
bundle on $C_0$ over $\mathbb F_5$ at which the trace function of
$\mathcal F_{P_{\rm reg},s}$ does not vanish, and the theorem
provides a nonzero cusp form on
$\operatorname{SL}_2(F)\backslash\operatorname{SL}_2(\mathbb A_F)/K_D$
with parameter $\sigma$. What the construction does not give is a
formula: neither the bundle nor any value of the cusp form is
determined explicitly, and the level $K_D$ is far from minimal.
(For this group the result also follows from
\cite{HuIII}; the example is meant to show the
size of the objects.)

\appendix
\section{Computer checks}
\label{rw:app:computer}

Some of the computations in this paper were also carried out by
computer. No proof depends on such a computation: in each case the
argument is given in the text, and the program is a check on it.
The programs are written in Python, with the library SymPy, and are
in the directory \texttt{anc} of the source of this paper. They
compute with matrices, for subspaces of Lie algebras.

\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}
                    >{\raggedright\arraybackslash}p{.31\textwidth}
                    >{\raggedright\arraybackslash}p{.38\textwidth}@{}}
\toprule
Statement & What is checked & Program and range\\
\midrule
\endfirsthead
\toprule
Statement & What is checked & Program and range\\
\midrule
\endhead
\bottomrule
\endfoot
Lemma~\ref{fl:lem:fixed-maximal-detectors}(2) &
the primes dividing the discriminant of the invariant form on the
span of the simple coroots of each standard Levi divide $|W_G|$ &
\texttt{\footnotesize check\_kappa.py}; $A_n$, $B_n$, $C_n$, $D_n$ for $n\le6$,
and all exceptional types\\
Lemma~\ref{rw:lem:hecke-cotangent-projections}, step~3;
Lemma~\ref{fl:lem:quadric-detection};
Lemma~\ref{fl:lem:graded-morse-chart}, step~1;
Lemma~\ref{rw:lem:poincare-kernel} &
the rank of the pairing \eqref{fl:eq:root-hessian}, with
degenerate cases as controls; the identities of the chart of the
universal conic; the graded Lagrangian complement; the recurrence
and the rank for a truncation in Laurent polynomials &
\texttt{\footnotesize check\_transverse\_chart.py}; five blocks
and orders of pole in
$\mathfrak{gl}_2,\mathfrak{gl}_3,\mathfrak{gl}_4$, $66$ graded cases
with initial dimension at most $10$, and the chart identities
symbolically\\
\end{longtable}
\endgroup

\section*{Notation}
\addcontentsline{toc}{section}{Notation}
\markboth{Notation}{}
\label{rw:sec:notation}
The table lists notation used in more than one section, with the
place where it is introduced.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
                    >{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\toprule
Notation & Meaning and location \\
\midrule
\endfirsthead
\toprule
Notation & Meaning and location \\
\midrule
\endhead
\bottomrule
\endfoot
\(X,F,\Gamma_F,W_F\) & The original curve, its function field, its
absolute Galois group and its Weil group
(Section~\ref{fl:sec:parameters-parameters}).\\
\(p,q,\ell,k\) & The geometric characteristic, size of the constant
field, coefficient prime, and \(k=\overline{\mathbb Q}_\ell\).\\
\(K_{\rm geom}\) & The characteristic-zero geometric field of the
smooth curve \(C\), distinct from \(k\)
(Section~\ref{fl:sec:punctured-spectral-fibre}).\\
\(\deg_F,d_v\) & Arithmetic Galois degree and the degree of a closed
point \(v\); geometric Frobenius at \(v\) has degree \(-d_v\).\\
\(\operatorname{Fr}_q,\Frob_q\) & The \(q\)-power map of a scheme
and geometric Frobenius acting on sheaf cohomology, respectively.\\
\(G,\widehat G,M,\widehat M\) & The split group, its dual, a Levi
subgroup and the corresponding dual Levi.\\
\(\sigma,\nu_\sigma\) & The prescribed parameter and its character
on excursion data, defined by \eqref{fl:eq:main-full-label}.\\
\(\vartheta_G,\sigma^\dagger\) & The Chevalley involution
preserving the pinning, and \(\vartheta_G\sigma\)
(Section~\ref{fl:sec:parameters-parameters}).\\
\(e=(I,f,\boldsymbol\gamma)\), \(S_e\), \(S_e^{\mathrm{fun}}\) & An
excursion datum, its excursion operator on functions with compact
support, and the transposed operator on all functions
(\cite[Definitions~\xnum{I}{fl:def:weil-excursion-datum}
and~\xnum{I}{fl:def:function-excursion-action}]{HuI}).\\
\(C_0=X\cup_D C_2\) & The curve, geometrically reduced and
Gorenstein, obtained by gluing \(X\) and the auxiliary component
\(C_2\) along the divisor \(D\), which
determines the level of \(\varphi_\sigma\)
(Section~\ref{fl:sec:geometrization}).\\
\(S,\eta,\xi,s\) & The spectrum of a valuation ring of rank two
and its three points (Section~\ref{fl:sec:valued-nodal-family}).\\
\(D_{\rm aux},\rho\) & The additional divisor on the auxiliary
component, and the unramified local system on the smooth proper
curve in characteristic zero
(Setup~\ref{rw:setup:auxiliary-curve}).\\
\(\mathcal E\) & The local system on the smooth locus of the
family of curves over \(S\)
(Lemma~\ref{fl:lem:composed-parameter-gluing}).\\
\(\mathsf e\) & The embedding of quasi-coherent complexes into the
spectral category (Section~\ref{fl:sec:punctured-spectral-fibre}).\\
\(\mathsf{gl}\) & The gluing morphism
\(\Bun_{G,D}(X)\to\Bun_G(C_0)\)
(Proposition~\ref{fl:prop:passive-bundle-restriction}).\\
\(f\) & In an excursion datum \((I,f,\boldsymbol\gamma)\), a
function on \(\widehat G^I\); in
Sections~\ref{fl:sec:noncharacteristic}
and~\ref{fl:sec:conservation}, a test function on a chart.\\
\(I,\ I_{\rm in}\) & A finite set of legs; an inertia group
(Section~\ref{fl:sec:conservation}).\\
\(Z_\rho,\Pi_\rho\) & Centralizer of the geometric
monodromy and its component group
(Section~\ref{fl:sec:punctured-spectral-fibre}).\\
\(\mathfrak F_\rho,P_W\) & The derived fibre of the restriction
to the punctured curve, and the perfect complex
\(\mathcal O_{\mathfrak F_\rho}\otimes W\) on it.\\
\(\mathcal F_P\) & The automorphic sheaf attached to a perfect
complex \(P\) on \(\mathfrak F_\rho\).\\
\(\Delta_Y(\mathcal K)\) & The specialization cone of
\(\mathcal K\) on \(Y\); it vanishes exactly when \(\mathcal K\) is
universally locally acyclic (Section~\ref{fl:sec:noncharacteristic}).\\
\(\mathsf H_{I,V}\), \(\mathsf H_V\) & The Hecke functor attached
to a representation \(V\) of \(\widehat G^I\), with legs in the
smooth locus of the curve; \(\mathsf H_V\) when \(I\) has one
element (Section~\ref{rw:sec:geometric-route}).\\
\(\operatorname{Nilp}\) & The global nilpotent cone in the cotangent
stack of \(\Bun_G\).\\
\(\mu^-\) & The part of the microstalk at the regular nilpotent
point on which \(-1\in\mathbb G_m\) acts by \(-1\)
(Section~\ref{fl:sec:conservation}).\\
\end{longtable}
\endgroup

\medskip
The following terms are introduced in this paper, or are used in a
sense fixed here.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}
                    >{\raggedright\arraybackslash}p{.54\textwidth}@{}}
\toprule
Term & Where it is defined \\
\midrule
\endfirsthead
\toprule
Term & Where it is defined \\
\midrule
\endhead
parameter; semisimple; elliptic &
Definition~\ref{fl:def:intro-parameter}\\
excursion summand & Definition~\ref{fl:def:full-excursion-summand}\\
automorphic realization; to realize a parameter &
Section~\ref{rw:sec:II-introduction}, after \eqref{fl:eq:main-full-label}\\
Hecke family; Hecke family with Frobenius &
Definition~\ref{rw:def:hecke-family}\\
test function; specialization cone &
Section~\ref{fl:sec:noncharacteristic}\\
chosen modification & Section~\ref{rw:sec:hecke-geometry}\\
Hecke chart & Definition~\ref{rw:def:hecke-chart}\\
trace datum; matrix coefficient &
Definition~\ref{rw:def:coefficient-functions}\\
correspondence with kernel; its trace and pairing &
Definition~\ref{rw:def:correspondence-kernel}\\
\bottomrule
\end{longtable}
\endgroup

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}
\markboth{Statement on the use of AI}{}

The mathematical arguments of the three papers of this series were
developed with GPT-6 Astra Pro. The papers were then organized and
rewritten with Claude Fable~5.2, and in the course of this several
arguments were replaced or expanded. The three papers were then
reviewed in detail, line by line, by GPT and Claude models, in
sessions which had not taken part in writing them, and the errors
found in this way were corrected.

Boyang Hu organized the work and is responsible for the manuscript.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}